\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,arrows.meta,decorations.pathreplacing}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}

\definecolor{ink}{HTML}{16303f}
\definecolor{ocean}{HTML}{0f5f63}
\definecolor{quiet}{HTML}{4a5f6a}
\definecolor{tint}{HTML}{EAF3F3}
\definecolor{ruleclr}{HTML}{C5D5DA}
\definecolor{rust}{HTML}{9c4420}

\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{}}
\renewcommand{\headrulewidth}{0.5pt}
\makeatletter
\renewcommand{\headrule}{{\color{ruleclr}\hrule\@height\headrulewidth\@width\headwidth\vskip-\headrulewidth}}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\allowdisplaybreaks[2]
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\EE}{\mathbb E}
\newcommand{\PR}{\operatorname{Pr}}
\newcommand{\Q}{\mathbb Q}

\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\widehat H}
\newcommand{\cE}{\mathcal E}
\newcommand{\pre}{\mathrm{pre}}
\newcommand{\parn}{\operatorname{par}}

\newcommand{\ma}{\mathrm a}
\newcommand{\eps}{\varepsilon}
\newcommand{\ha}{\widehat a}
\newcommand{\hz}{\widehat z}
\newcommand{\zres}{z^{\mathrm r}}
\newcommand{\yall}{y^{\mathrm{all}}}
\newcommand{\yres}{y^{\mathrm r}}
\newcommand{\topt}{\mathsf R}
\newcommand{\ssub}{\subsetneq}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\Tsharp}{T^{\sharp}}
\newcommand{\comp}[1]{\overline{#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator*{\argmin}{arg\,min}

\title{\bfseries Breaking the 2-Approximation Barrier\\ for Constrained Forest Problems}
\author{Hong Li\\[2pt]
\small School of Mathematics and Statistics, Yunnan University\\
\small \texttt{honglimath@126.com}}
\date{}

\begin{document}
\maketitle
\thispagestyle{empty}

\begin{abstract}\noindent
For more than three decades, the primal--dual algorithm of Goemans and Williamson has stood at
approximation ratio~$2$ for the constrained forest problem---a general network design framework
that encompasses Steiner tree, Steiner forest, generalized Steiner problems, point-to-point
connection, and every connectivity requirement defined by a proper function. The same
primal--dual method also underpins a broader family of problems including $k$-MST, prize-collecting
Steiner tree (PCST), and prize-collecting Steiner forest (PCSF). In recent years, the factor-$2$
barrier has fallen across this family: for PCST, for Steiner forest, and most recently for $k$-MST
in the work of Gholami, Hajiaghayi, Jabbarzade, Mahdavi, and Yun. Inspired by these advances---and
in particular by the recent $k$-MST breakthrough---we ask whether the barrier of~$2$ can be broken
for the entire class of constrained forest problems at once.

We answer this question affirmatively. We give a polynomial-time $(2-\eps_0)$-approximation
algorithm for the constrained forest problem with $\eps_0=2^{-10^{39}}$, using only value queries
to the requirement function, and obtain the same guarantee relative to a linear relaxation
strengthened by two families of valid inequalities.
\end{abstract}

\paragraph{Use of AI, formal verification, and ongoing work.}
Under the author's direction, the main proof was obtained by GPT Astra, the manuscript was written
with Claude Opus and Gemini Neon, and formal verification in Lean was carried out with Codex; see
\mbox{\url{https://github.com/HongLiMath/constrained-forests-lean}}. Our goal is to arrive at a
short and much more human-readable version of the proof, while continuing to understand the
argument in depth, simplify it, and explore possible extensions.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}\label{s:intro}

Let $G=(V,E)$ be a graph with edge costs $c\colon E\to\Q_{\ge0}$.
A function $f\colon 2^{V}\to\{0,1\}$ is \emph{proper} if it satisfies the three axioms
\[
  f(V)=0,\qquad f(A)=f(V\setminus A),\qquad
  A\cap B=\emptyset,\ f(A)=f(B)=0\ \Longrightarrow\ f(A\cup B)=0 .
\]
A subset $A\subseteq V$ with $f(A)=0$ is called a \emph{zero set}, and a subset with $f(A)=1$ is
called \emph{nonzero}. A vertex $v\in V$ with $f(\{v\})=1$ is a \emph{terminal}. The
\emph{constrained forest problem} of Goemans and Williamson~\cite{GW95} asks for a minimum-cost
edge set meeting every nonzero cut:
\[
  \OPT=\min\bigl\{c(F)\ \bigm|\ F\subseteq E,\quad F\cap\delta(S)\ne\emptyset
        \ \text{whenever } f(S)=1\bigr\} .
\]
Equivalently, an edge set $F\subseteq E$ is feasible if and only if every connected component of
$(V,F)$ is a zero set. Indeed, if every component of $(V,F)$ is a zero set, then any set $S$ with
$F\cap\delta(S)=\emptyset$ is a disjoint union of components of $(V,F)$ and hence a zero set;
conversely, if some component $C$ of $(V,F)$ had $f(C)=1$, then $F$ would miss $\delta(C)$.
Feasibility is therefore checkable directly by querying $f$ on the connected components of $(V,F)$,
and removing cycles never destroys feasibility, so an optimal solution may always be taken to be a
forest. The function $f$ is accessed through a value oracle returning $f(S)$ on query $S$.

Only two closure properties of $f$ are ever used in this paper. The first is the definition itself;
the second is the subtraction rule
\begin{equation}\label{e:remove}
   Z\subseteq S,\ f(Z)=0\ \Longrightarrow\ f(S\setminus Z)=f(S).
\end{equation}
To verify \eqref{e:remove}, note that if $f(S\setminus Z)=0$ then $S=(S\setminus Z)\cup Z$ is a
disjoint union of zero sets and hence $f(S)=0$; conversely, if $f(S)=0$ and $f(S\setminus Z)=1$,
then $V\setminus(S\setminus Z)=(V\setminus S)\cup Z$ is a disjoint union of two zero sets, whence
$f(V\setminus(S\setminus Z))=0$, contradicting symmetry. It follows immediately that:
\begin{itemize}[leftmargin=1.8em]
\item the requirement $f(S)$ depends only on the set of terminals contained in $S$ (since non-terminal
  singletons are zero sets and can be peeled off one by one);
\item the restriction of $f$ to any zero set $U$ is again a proper function on $U$, and the function
  induced on preimages after contracting any subset of vertices is again proper;
\item moving a whole zero set into or out of a component leaves that component's requirement value
  unchanged.
\end{itemize}
That third property is the combinatorial engine of the entire paper: we may repeatedly \emph{split
a zero set off} from a satisfied component, or \emph{merge} two satisfied components together,
without ever jeopardizing feasibility.

\begin{theorem}[Main result]\label{t:main}
There is a polynomial-time $(2-\eps_0)$-approximation algorithm for the constrained forest problem
with a proper requirement function given by a value oracle, where $\eps_0=2^{-10^{39}}$.
\end{theorem}

The constant $\eps_0$ is independent of the graph size, the edge costs, the number of components in
an optimal forest, and the proper function $f$. The same rounding procedure also bounds the
integrality gap of the cut relaxation augmented by two families of valid inequalities by
$2-\eps_0$ (\cref{c:fractional}).

\subsection{Why two has been hard here}\label{s:whyhard}

The classic primal--dual algorithm of Agrawal, Klein, and Ravi~\cite{AKR95} and Goemans and
Williamson~\cite{GW95} grows dual moats simultaneously around all active (nonzero) components and
buys edges as they go tight, followed by reverse deletion. Its analysis compares the sum of degrees
of active components in the pruned forest with twice the number of active components. Because any
forest on $k$ vertices has total degree at most $2k-2$, the resulting guarantee is $2-2/n_T$ on
$n_T$ terminals. That $2/n_T$ saving is real on small instances, but vanishes as $n_T\to\infty$;
the regime of arbitrarily many terminals is the one this paper addresses.

Two deeper obstacles explain why neither standard LP rounding nor demand-pair algorithms can easily
break~$2$ here. First, the natural cut-covering LP relaxation has integrality gap~$2$: on a
unit-cost $n$-cycle in which every vertex is a terminal, setting $x_e=1/2$ on every edge satisfies
every cut constraint at cost $n/2$, whereas any spanning tree costs $n-1$. Second, in the oracle
model of proper functions, one cannot reduce to a fixed list of terminal demand pairs.

\begin{example}[Even components]\label{x:parity}
Mark an even number of vertices and set $f(S)=1$ if and only if $S$ contains an odd number of
marked vertices. This $f$ is proper, and its terminals are the marked vertices. Any pair of marked
vertices forms a zero set, so a solution is free to match them up arbitrarily---yet committing to a
pairing in advance can be arbitrarily costly. Place four marked vertices in two close pairs at
distance~$1$ inside each pair and distance~$L\gg1$ between the pairs: pairing locally costs~$2$,
whereas any fixed pairing across the two groups costs at least~$L$.
\end{example}

Thus an algorithm for general proper functions can never fix demand pairs ahead of time; every
connectivity question it asks must be posed directly to the oracle $f$ on the exact vertex subsets
it constructs.

\subsection{Related work and inspiration}\label{s:related}

Agrawal, Klein, and Ravi~\cite{AKR95} obtained the first $2$-approximation for Steiner forest, and
Goemans and Williamson~\cite{GW95} generalized the primal--dual method to arbitrary proper
functions, achieving $2-2/n_T$ for constrained forests and~$2$ for prize-collecting Steiner tree
(PCST); see~\cite{GWsurvey} for a survey. The primal--dual method was extended to higher
connectivity requirements by Williamson, Goemans, Mihail, and Vazirani~\cite{WGMV95}, and Jain's
iterative rounding~\cite{Jain01} gave ratio~$2$ for general survivable network design.

Over the past fifteen years, and especially in the last two years, the factor-$2$ barrier has
fallen across the major problems supported by the Goemans--Williamson framework:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Prize-collecting Steiner tree and forest:} Archer, Bateni, Hajiaghayi, and
  Karloff~\cite{ABHK11} broke~$2$ for PCST with ratio $1.9672$; Ahmadi, Gholami, Hajiaghayi,
  Jabbarzade, and Mahdavi~\cite{AGHJM24} recently improved PCST to $1.7994$ and also obtained a
  $2$-approximation for prize-collecting Steiner forest~\cite{AGHJM24a}, breaking the $2.54$ bound
  and bypassing the $9/4$ integrality gap of its natural LP.
\item \emph{Steiner forest:} After greedy and local-search analyses by Gupta and Kumar~\cite{GK15}
  and Gro\ss{} et al.~\cite{GGKMSSV18}, Ahmadi, Gholami, Hajiaghayi, Jabbarzade, and
  Mahdavi~\cite{AGHJM25} broke the factor-$2$ barrier with $\eps\approx10^{-11}$, and Gupta and
  Traub~\cite{GT26} simplified the approach and improved the ratio to $1.994$. Both algorithms
  explicitly require the demand pairs as part of the input.
\item \emph{$k$-MST:} Introduced by Ravi et al.~\cite{RSMRR96}, $k$-MST received constant-factor
  approximations~\cite{BRV99,AABV98,CRW04,AK06} culminating in Garg's $2$-approximation~\cite{Garg05}.
  Very recently, Gholami, Hajiaghayi, Jabbarzade, Mahdavi, and Yun~\cite{GHJMY26} broke the
  barrier of~$2$ for $k$-MST with ratio $1.94281$.
\end{itemize}
It was this last breakthrough---showing that even a cardinality-constrained tree problem built on
Goemans--Williamson growth can beat~$2$---that prompted us to ask whether the entire constrained
forest class could be pushed below~$2$ at once.

From~\cite{GHJMY26} we borrow the conceptual idea of \emph{retrospective accounting}: buying a
connection late can merge components that were paying for growth early, so future purchases can be
charged back against a recorded primal--dual growth history. (Re-running or recording growth
histories also plays a role in~\cite{GT26}.) However, our proof of \cref{t:main} is completely
self-contained and does \emph{not} invoke any $k$-MST approximation algorithm or metric label test;
dealing with arbitrarily many unknown connected components requires an entirely different
combinatorial route.

\subsection{Intuition and roadmap of the proof}\label{s:outline}

Because the argument has many moving parts, we sketch the entire mechanism here before introducing
technical notation.

\paragraph{1. Budget search with on-demand separation (\cref{s:rows,s:growth}).}
To escape the integrality gap~$2$ of the plain cut LP, we augment the cut constraints with two
further families of valid inequalities: \emph{three-way partition inequalities} (every partition
into three nonzero parts crosses at least two integral edges) and \emph{incompatibility
inequalities} (bounding the edges joining pairs of disjoint nonzero sets whose union is still
nonzero in terms of their degree surpluses). Rather than solving an LP over exponentially many
constraints upfront, we run a simple projection/relaxation search over budgets $B$: whenever our
rounding procedure encounters a partition that violates one of these valid inequalities, it aborts
and returns that violated row as a separating hyperplane. Thus the rounding algorithm only ever
needs to succeed when every partition it inspects satisfies the three valid families.

\paragraph{2. One contraction at a time, paid for in advance (\cref{s:local}).}
Given a fractional point $x$ scaled to an even capacity grid $y\approx 2x$, the rounding procedure
contracts one hard-to-separate zero set $U$ at a time (a set whose terminal trace $P$ is
inclusionwise minimal among sets with leaving capacity $r=y(\delta U)<2-\lambda$). When we contract
$U$ to a non-terminal transit vertex, we do not yet know which subset $R$ of edges leaving $U$ will
later be selected by the rest of the graph. To avoid enumerating subsets $R$, we run an internal
Goemans--Williamson growth inside $U$ and attach a fixed \emph{surcharge} $b_i\ge0$ to each leaving
edge $i$. Unrolling the growth backwards (\cref{l:back}) shows how to reconnect any future subset
$R$ of leaving edges at cost $K_0+\sum_{i\in R}b_i^0$. By splitting the saving $K_0-C_0$ of the
cheapest \emph{unconstrained} internal solution $C_0$ evenly across the first two leaving edges
used, we obtain the master accounting identity \eqref{e:identity}:
\[
  K - C_0 = (2-r)D + E_0 + S + \Bigl(1-\frac{r}{2}\Bigr)(K_0-C_0),
\]
where $K$ is the net drop in fractional cost caused by the contraction. Every term on the right is
nonnegative! Therefore, if a contraction step fails to save a fixed fraction $gK$, then the growth
duration $D$, the active-cut surplus $E_0$, the residual-distance slack $S$, and the gap $2Y-C_0$
between twice the dual and our best solution must \emph{all} be tiny compared with the dual $Y$.

\paragraph{3. Cutting away dead residual cost to isolate a strip (\cref{s:strip}).}
Near-tightness leaves one quantity uncontrolled: the total weighted residual cost $\sum y_e d_e$
inside $U$, which could hide huge terminal-free tendrils carrying zero slack in $S$. We remove it
geometrically. Picking the two residually farthest terminals $l,w$ at distance $\Delta$, we map
every vertex to horizontal and vertical coordinates $(q,h)$ measuring progress from $l$ to $w$ and
detour off the shortest $l$--$w$ axis. The smallness of $S$ forces every terminal to hug the axis
($h\le 300S$, \cref{l:height}) and guarantees abundant cheap horizontal cuts. Slicing at those cuts
and discarding terminal-free gaps leaves a collection of independent \emph{strips}. By averaging,
at least one strip inherits three decisive properties: (i)~every cut separating its terminals has
capacity at least~$2$; (ii)~its total boundary capacity is $2+O(\lambda)$; and (iii)~its terminal
minimum spanning tree has price $W\approx 2Y_\ma$, yet its largest single edge $p_i^*$ is tiny
compared with $W$ (\cref{l:stripmst}). From here on, we work inside this single strip; any
algorithmic branch saving a fixed fraction of $W$ yields a contradiction.

\paragraph{4. Terminal paths, price hierarchy, and lifting colourings (\cref{s:paths,s:lift}).}
Applying Mader's splitting-off theorem to all non-terminal vertices turns the strip's capacity into
a family of physical terminal-to-terminal trails. Kruskal's algorithm on the terminal shortest-path
metric yields a merge hierarchy whose bottleneck price identity \eqref{e:kr} accounts for the
entire cost $W$. Three-terminal prepurchases eliminate cheap Steiner stars so that every remaining
trail has length close to its bottleneck. Grouping the trails by the child pairs they join in the
hierarchy, we carve out pairwise disjoint physical \emph{cores} around the interiors of each group
(\cref{l:cores}).

A central subtlety appears here: every later combinatorial test is formulated on \emph{terminals},
yet our valid inequalities live on \emph{physical vertices}, and after splitting off non-terminals
two terminal colours might fight over the same shared transit vertex. \Cref{s:lift} resolves this
bridge once and for all. Everything outside the cores is summarized by a single cheap fractional
\emph{connection table} $z$ (\cref{l:table}), constructed via Bencz\'ur and Goemans's polygon
representation of near-minimum cuts (which turns the LP dual into a planar metric) and planar
padded decompositions. Adding $z$ to the terminal graph produces $\HH=H+z$, in which any terminal
colouring lifts to a physical vertex colouring with explicitly bounded overhead (\cref{l:colour}).

\paragraph{5. Refining the hierarchy into binary merges and cheap regions (\cref{s:prepare}).}
Our edge-exchange arguments need merges with exactly \emph{two} children, so that a tree edge
sitting inside one child has a clean binary choice of attachment from the parent. Kruskal merges
can have arbitrary arity, so \cref{s:prepare} (proved in \cref{a:arity}) refines the hierarchy in
two bounded rounds: a matching-and-cutting procedure handles branch nodes with very many children,
a tree-support closure drops arity to~$21$, and a geometric-scale stability round turns multi-way
merges into either direct zero-set deletions or binary merges. The small fraction ($\le 61\mu W$)
of price weight that cannot be made binary is merged into exceptional \emph{regions}. At each
binary node and region we obtain an independent local spanning tree distribution, assembling a
random \emph{base tree} $T$ whose expected cost is at most $F + u^{85}W$.

\paragraph{6. Tracing binary edges upward, chords, and double-counted swaps (\crefrange{s:tracking}{s:exchange}).}
Every binary merge contributes one \emph{binary edge} $e$ to the base tree $T$. We trace $e$ upward
through its ancestor blocks and watch the foreign capacity $\ha_A(e)$ crossing its split. Using a
geometric ladder of $b=64$ threshold groups $(\eta_j,\tau_j,\beta_j)$, each edge $e$ stops in one of
four ways:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Accumulation ($\ha$ reaches $\beta_j$):} Foreign capacity crosses $e$'s split. At
  binary steps, one cheap chord distribution serves all $64$ threshold groups simultaneously
  (\cref{s:acc}), while at region steps we separate short connections (handled directly by a
  3-per-stretch witness lemma) from long/foreign costs (handled by two-round cut covering) so that
  the region weight $62\mu W$ is never divided by the tiny threshold $\beta_b$ (\cref{s:region}).
  In both cases, bought chords put $e$ on a cycle with boundedly many \emph{prefix colours}, so
  same-colour deletion (\cref{l:same-colour}) converts any large mass of accumulation edges into a
  contradiction.
\item \emph{Strays and failed checks:} Rare events registered into a random charge $D_T$ whose
  expectation is at most $0.0008\,W_0$.
\item \emph{Swap ($u_A(e)\ge\eta_j$ at a binary parent):} The parent group $P_A$ has capacity at
  least $\eta_j$ on \emph{both} sides of $e$'s split! If one side is a zero set, we simply delete
  $e$ with probability $\ge\eta_j^2/10$. If both sides are nonzero, then $A$ itself must be a zero
  set, all swap edges of $A$ lie on a single path between two nonzero \emph{end pieces}, and every
  middle segment between two swap edges is a zero set (\cref{s:service}). Almost all surviving
  blocks $A$ are served by exactly two binary groups $P_A$ and $H_A$, each serving at most one
  block per child (\cref{l:nesting}). If either serving group is itself root-reaching, we can
  re-aim two representatives without changing the hierarchy and delete all of $S_A$
  (\cref{s:top}). Otherwise, \emph{both} $P_A$ and $H_A$ can independently execute a two-end
  patch-edge swap (using a physical four-endpoint crossing dichotomy when one group serves two
  blocks at once, \cref{s:exchange}). Because each block $A$ is counted \emph{twice}---once by
  $P_A$ and once by $H_A$---their combined weight satisfies $\sum w_A \le 0.51(W_0-\topt)+u^{20}W$!
\item \emph{Root-reaching ($\cE$):} The edge reaches the root with $\ha_P(e)<\beta_j$ and both
  sides nonzero.
\end{enumerate}

\paragraph{7. Fixing one tree and confronting the growth dual (\cref{s:finish}).}
In \cref{s:finish} we fix a single base tree $T$ bottom-up by conditional expectations,
simultaneously controlling the registration charge ($D_T\le 0.001 W_0$) and the
available saving ($B^*\le u^{35}W$). Averaging the four outcomes over all $64$ threshold groups
forces at least one group in which the root-reaching set $\cE$ carries \emph{more than half} of the
price: $W_0-\topt < 0.44 W$ (\cref{l:half}). Deleting $\cE$ from $T$ does \emph{not} yield a
feasible forest, because the edges of $\cE$ separate nonzero ends; however, because $\cE$ lies on a
single path and every stretch between two of its edges is a zero set, deleting $\cE$ leaves a
physical edge set $J_{\mathrm{fin}}$ of cost at most $0.45W$ with \emph{at most two} nonzero connected components.
Now we pull out the primal--dual growth history saved back in \cref{s:strip}. At every instant, an
active set either crosses an edge of $J_{\mathrm{fin}}$ (charging its growth to that edge's cost) or contains one
of the at most two nonzero components of $J_{\mathrm{fin}}$ (charging its growth to that component's final active
time $D_i^*$). Integrating yields $Y_\ma \le c(J_{\mathrm{fin}}) + 2D_i^* < 0.45W$, contradicting
$W\le(2+110\lambda)Y_\ma$!

\subsection{Organization, conventions, and notation}\label{s:read}

\Cref{s:rows} introduces the three valid inequality families, the capacity grid, and the complete
table of numerical constants (so no parameter is ever used before being defined). \Cref{s:growth}
presents Goemans--Williamson growth histories, reverse expansion (\cref{l:back}), and the budget
search reducing \cref{t:main} to the local rounding proposition (\cref{p:round}).
\Crefrange{s:local}{s:prepare} carry out the contraction accounting, strip isolation, terminal path
splitting, colouring lift, and reduction to binary merges and regions, including the tracking
tables $\hz_G$ used in tracing. \Crefrange{s:tracking}{s:finish} perform the upward tracing,
binary and regional chord coverings, root-reaching and two-end swaps, derandomization of the base
tree, and final contradiction, closing with a complete summary of the algorithm and its bit-length
bounds. Three technical components are proved in self-contained appendices: the connection table
and distance weighting (\cref{a:table}), the two bounded hierarchy refinements (\cref{a:arity}),
and the item-by-item finite error ledger together with an explicit counterexample and sanity-check
summary (\cref{a:audit}).

\paragraph{Conventions.}
Capacities are divisible rational numbers. A \emph{link} is an available connection with specified
endpoints, a nonnegative price, and (when relevant) a capacity; parallel links retain distinct
identities. For a capacity function $q$ on links, $q(L)$ denotes the total capacity of a link set
$L$, $q(A,B)$ denotes the capacity between disjoint vertex sets $A$ and $B$, and $q(\delta A)$
denotes the capacity leaving $A$; when $A$ is a subset of a ground set (such as $P\cup\{o\}$), we
write $\comp{A}$ for its complement. For a tree $T$ and a vertex set $A$, $T[A]$ denotes the
subgraph induced on $A$, the \emph{fundamental cut} of $e\in T$ is the bipartition produced by
$T-e$, and a link \emph{hits} (or \emph{passes}) $e$ when the unique path in $T$ between its
endpoints contains $e$. Any purchased link is expanded into physical edges of the original graph at
the end, each physical edge paid for at most once; accidental intersections created during
expansion only merge connected components, which preserves feasibility by \eqref{e:remove}.
Throughout, ``$A$ is nonzero'' abbreviates $f(A)=1$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.20}
\begin{tabularx}{\linewidth}{@{}p{.22\linewidth}Xr@{}}
\toprule
Notation & Meaning & Page\\
\midrule
\multicolumn{3}{@{}l}{\bfseries\color{ocean}Fractional point, constants, and growth}\\
$x,\ y^0,\ y$ & queried fractional point, its double $2x$, and rounded grid capacities
  & \pageref{e:grid}\\
$u,\ \xi,\ \mu,\ \lambda,\ g,\ \eps$ & fixed master constants (microscopic scale, region scale, saving)
  & \pageref{e:parameters}\\
$\eta_j,\ \tau_j,\ \beta_j$ & the $b=64$ threshold groups for swaps, attachments, and accumulations
  & \pageref{e:thresholds}\\
$Y,\ D,\ \A_s,\ d_e$ & dual value, finishing time, active sets, and residual edge costs
  & \pageref{s:growth}\\
$U,\ K,\ C_0,\ b_i$ & contracted set, capacity-cost drop, best internal cost, external surcharges
  & \pageref{e:local}\\
$E_0,\ S$ & active-cut surplus and residual-distance slack & \pageref{e:slack}\\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\bfseries\color{ocean}The strip, terminal paths, and colouring lift}\\
$P,\ Y_\ma,\ W,\ F$ & terminals, active time, internal capacity cost, cheapest strip candidate
  & \pageref{e:chosen}\\
$H^-,\ H,\ \HH$ & split graph, with virtual link, and with first connection table
  & \pageref{e:tether}\\
$c_\pre,\ L_*,\ p_*,\ D_*$ & three-point purchases, remaining MST cost, bottleneck, and total slack
  & \pageref{e:smallD}\\
$G,\ p_G,\ \alpha_G,\ \theta_G$ & path group, largest bottleneck, relative resolution and core scale
  & \pageref{e:theta}\\
$w_{ab},\ J_{\mathrm{dir}}$ & directed arc loss in a green core and total directed loss cost
  & \pageref{e:dirloss}\\
$R,\ z,\ \ell_{\mathcal B}$ & exterior network, first connection table, and level-weighted distance
  & \pageref{e:weight}\\
$R_G,\ z_G,\ \zres_G,\ \hz_G$ & core network and its full, restricted, and tracking tables
  & \pageref{e:zhat}\\
$B,\ B_2,\ B_3,\ B_4$ & error terms when lifting a terminal colouring to physical vertices
  & \pageref{e:colour-cost}\\
\addlinespace[3pt]
\multicolumn{3}{@{}l}{\bfseries\color{ocean}Hierarchy, base tree, and exchanges}\\
$k_B,\ p_B,\ r_B,\ s_B,\ t_B$ & child count, coarse price, boundary capacity, and surpluses of block $B$
  & \pageref{s:coarsetree}\\
$W_0,\ J,\ J_{\mathrm{all}}$ & binary level price sum, excess price, and total region+excess cost
  & \pageref{e:uniform}\\
$T,\ J_T,\ B^*$ & base tree, its excess+region price, and net saving $c_\pre+c'(T)-F$
  & \pageref{e:Bstar}\\
$a_A(e),\ \ha_A(e)$ & capacity across $T[A]-e$, before and after tracking tables $\hz_G$
  & \pageref{e:accum}\\
$\Tsharp,\ \yall_D,\ \yres_D$ & backup-augmented region tree, full and restricted region capacities
  & \pageref{s:region}\\
$P_A,\ H_A,\ S_A,\ w_A$ & parent group, dominant source, swap edges of $A$, and their price sum
  & \pageref{s:service}\\
$\cE,\ \topt$ & binary edges visible at root with two nonzero sides, and their price
  & \pageref{e:top}\\
$D_T,\ J_{\mathrm{fin}}$ & averaged registration charge, and the final comparison edge set
  & \pageref{s:finish}\\
\bottomrule
\end{tabularx}
\end{center}

\section{Valid Inequalities, Capacity Grid, and Parameters}\label{s:rows}

Before doing any optimization, we contract all zero-cost edges and delete any resulting self-loops.
Let $T_0\subseteq V$ be the set of remaining terminals, and write $n_T=|T_0|$, $m=|E|$, and
$N=|V|+m+2$. If $n_T=0$, the empty edge set is optimal and we stop; otherwise $n_T\ge2$ by symmetry
and $f(V)=0$. By querying $f$ on each connected component of $G$, we immediately detect
infeasibility if any component is nonzero. If $G$ is disconnected and feasible, we run our
algorithm independently on each connected component (noting that any valid inequality on a single
component lifts to the whole graph by placing all other components in the background). Thus we may
assume without loss of generality that $G$ is connected, $n_T\ge2$, and every edge has positive
cost.

\subsection{Three families of valid inequalities}\label{s:three}

Given a fractional vector $x\in[0,1]^E$, write $y^0=2x$. For a $3$-partition $(C_1,C_2,C_3)$ of
$V$, let $\delta(C_1,C_2,C_3)$ be the set of edges whose two endpoints lie in different parts (each
crossing edge counted once). For a family $\mathcal C=(C_1,\dots,C_l)$ of pairwise disjoint nonzero
subsets of $V$, let $I_{\mathcal C}$ be the set of edges whose endpoints lie in two distinct parts
$C_i,C_j$ satisfying $f(C_i\cup C_j)=1$ (we call such edges \emph{incompatible}). We use the
following three families of linear inequalities:
\begin{align}
 y^0(\delta S)&\ge 2 &&\text{whenever } f(S)=1,\label{e:cut}\\
 y^0\bigl(\delta(C_1,C_2,C_3)\bigr)&\ge 4 &&\text{whenever } f(C_1)=f(C_2)=f(C_3)=1,\label{e:triple}\\
 y^0(I_{\mathcal C})&\le 2\sum_{i=1}^{l}\bigl(y^0(\delta C_i)-2\bigr)
   &&\text{for every disjoint nonzero family $\mathcal C=(C_1,\dots,C_l)$}.\label{e:incompat}
\end{align}

\begin{lemma}[Validity of the three families]\label{l:valid}
Every integral feasible solution $x\in\{0,1\}^E$ satisfies \eqref{e:cut}--\eqref{e:incompat}.
Written in the form $a^{\top}x\ge b$, every inequality in \eqref{e:cut}--\eqref{e:incompat} has
integer coefficients $a_e\in\{0,1,2,3,4\}$ and a positive integer right-hand side $b\ge1$.
\end{lemma}

\begin{proof}
Let $F\subseteq E$ be a feasible edge set and $x=\ind{F}$, so $y^0=2\ind{F}$. For \eqref{e:cut},
feasibility requires $|F\cap\delta S|\ge1$, giving $y^0(\delta S)\ge2$. For \eqref{e:triple}, each
part $C_r$ ($r=1,2,3$) has $|F\cap\delta C_r|\ge1$, so the sum of degrees $\sum_{r=1}^3|F\cap\delta
C_r|=2|F\cap\delta(C_1,C_2,C_3)|$ is an even integer at least~$3$, hence at least~$4$; thus
$|F\cap\delta(C_1,C_2,C_3)|\ge2$ and $y^0(\delta(C_1,C_2,C_3))\ge4$.

For \eqref{e:incompat}, write $d_i=|F\cap\delta C_i|\ge1$ for each $i=1,\dots,l$. Consider any edge
$e\in F\cap I_{\mathcal C}$, joining $C_i$ and $C_j$ with $f(C_i\cup C_j)=1$. We claim that
$\max\{d_i,d_j\}\ge2$. Indeed, if $d_i=d_j=1$, then $e$ would be the sole edge of $F$ leaving $C_i$
and the sole edge of $F$ leaving $C_j$, so no edge of $F$ would leave $C_i\cup C_j$, forcing
$C_i\cup C_j$ to be a union of connected components of $(V,F)$ and hence a zero set---contradicting
$f(C_i\cup C_j)=1$. Charging each edge $e\in F\cap I_{\mathcal C}$ to an endpoint $C_i$ with
$d_i\ge2$ and noting that $d_i\le 2(d_i-1)$ for all integers $d_i\ge2$, we obtain
\[
  |F\cap I_{\mathcal C}|\ \le\ \sum_{i:\,d_i\ge2}d_i\ \le\ 2\sum_{i=1}^{l}(d_i-1),
\]
and multiplying by~$2$ gives \eqref{e:incompat}.

Finally, dividing by~$2$, \eqref{e:cut} reads $x(\delta S)\ge1$ (coefficients in $\{0,1\}$, $b=1$),
\eqref{e:triple} reads $x(\delta(C_1,C_2,C_3))\ge2$ (coefficients in $\{0,1\}$, $b=2$), and
rearranging \eqref{e:incompat} gives
\[
  2\sum_{i=1}^{l}x(\delta C_i)-x(I_{\mathcal C})\ \ge\ 2l .
\]
Here $b=2l\ge2$, and an edge $e$ has coefficient~$0$ if both endpoints lie in the same part $C_i$
or in the background $V\setminus\bigcup_i C_i$, coefficient~$2$ if it joins some $C_i$ to the
background, coefficient~$4$ if it joins $C_i$ and $C_j$ with $f(C_i\cup C_j)=0$, and coefficient
$4-1=3$ if it joins $C_i$ and $C_j$ with $f(C_i\cup C_j)=1$.
\end{proof}

Notice immediately how the second and third families strengthen the relaxation. The three-way
inequality \eqref{e:triple} eliminates the unit-cost cycle gap of \cref{s:whyhard}: partitioning a
cycle into three arcs leaves $y^0(\delta(C_1,C_2,C_3))=3<4$ at $x\equiv1/2$. The third family
\eqref{e:incompat} is genuinely stronger than \eqref{e:cut} and \eqref{e:triple} combined:

\begin{example}[$K_5$ separates the third family]\label{x:k5}
On the complete graph $K_5$ with full connectivity required ($f(S)=1$ for all
$\emptyset\ne S\ssub V$), set $x_e=2/7$ on all ten edges. Every nontrivial cut has at least~$4$
edges ($y^0(\delta S)\ge 16/7>2$) and every $3$-partition has at least~$7$ crossing edges
($y^0(\delta(C_1,C_2,C_3))\ge 28/7=4$), so both \eqref{e:cut} and \eqref{e:triple} hold. Yet taking
the five singletons as $\mathcal C$ gives $y^0(I_{\mathcal C})=40/7$ while
$2\sum_{i=1}^5(y^0(\delta C_i)-2)=2\cdot 5\cdot(16/7-2)=20/7<40/7$, strictly violating
\eqref{e:incompat}.
\end{example}

\paragraph{Separating the first family.}
Given $x\in[0,1]^E$, we test \eqref{e:cut} in polynomial time using a single
Gomory--Hu tree~\cite{GomoryHu61} for the capacities $x$. Suppose some nonzero set $S$ has
$x(\delta S)<1$. Every tree edge crossing $S$ has its two endpoints separated by $S$, so its
fundamental cut---being a minimum cut between those two endpoints---also has $x$-capacity strictly
below~$1$. We claim that at least one such fundamental cut is nonzero. Otherwise, fix an arbitrary
root of the Gomory--Hu tree; deleting all tree edges crossing $S$ partitions $V$ into components,
each equal to $V$ or a downward subtree minus pairwise disjoint downward subtrees. Since $V$ and
every removed downward subtree (a fundamental cut) are zero sets, \eqref{e:remove} implies that
every resulting component is a zero set. As $S$ is a disjoint union of such components, $f(S)=0$, a
contradiction. Thus querying $f$ on the $|V|-1$ fundamental cuts of the Gomory--Hu tree suffices to
either certify \eqref{e:cut} or return a violated cut.

By contrast, we \emph{never} separate \eqref{e:triple} or \eqref{e:incompat} globally. Instead,
whenever our rounding algorithm constructs a specific $3$-partition or disjoint nonzero family and
relies on \eqref{e:triple} or \eqref{e:incompat}, it lifts that partition back to the original
vertex set $V$ and evaluates the corresponding inequality directly on $x$; on a strict violation,
the algorithm immediately halts and returns that violated row $a^{\top}x\ge b$.

\subsection{The capacity grid}\label{s:grid}

Once $x\in[0,1]^E$ passes \eqref{e:cut}, set $q_0=N^5$ (recall $N=|V|+m+2$) and define the
rounded capacities
\begin{equation}\label{e:grid}
  y_e=\frac{2\lfloor q_0x_e\rfloor}{q_0-m} \qquad (e\in E).
\end{equation}
Since $q_0 x_e \ge \lfloor q_0 x_e\rfloor > q_0 x_e - 1$ and $m<N$, we have
\[
  c^{\top}y\ \le\ \frac{2q_0}{q_0-m}\,c^{\top}x\ \le\ 2\bigl(1+2N^{-4}\bigr)c^{\top}x ,
\]
and every positive capacity $y_e$ is an \emph{even} integer multiple of the common unit
$1/(q_0-m)$. Evenness is what enables Eulerian vertex splitting via Mader's theorem in
\cref{s:paths}. We discard edges with $y_e=0$.

\begin{lemma}[Preservation of the three families]\label{l:grid-preserve}
Assume $x\in[0,1]^E$ satisfies \eqref{e:cut}. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Any inequality of \eqref{e:cut}, \eqref{e:triple}, or \eqref{e:incompat} satisfied by
  $y^0=2x$ is also satisfied by $y$. All three families are likewise preserved under multiplying
  all capacities by a common factor $\alpha\ge1$.
\item Contractions (evaluating rows on preimages) and series subdivisions of edge copies (allowing
  subdivision vertices to take arbitrary colours, while judging requirements solely on original
  terminals) preserve validity: a strict violation on a contracted or subdivided graph yields a
  strictly violated row on the original $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), write $y_e = \frac{q_0}{q_0-m}y^0_e - \frac{2\{q_0 x_e\}}{q_0-m}$, where
$\{q_0 x_e\}\in[0,1)$. For any edge set $F\subseteq E$,
\[
  y(F)\ \ge\ \frac{q_0}{q_0-m}\,y^0(F) - \frac{2|F|}{q_0-m}\ \ge\ \frac{q_0 y^0(F)-2m}{q_0-m}.
\]
If $y^0(F)\ge 2$ (as in \eqref{e:cut}), then $q_0 y^0(F)-2m\ge 2(q_0-m)$, so $y(F)\ge 2$; if
$y^0(F)\ge 4$ (as in \eqref{e:triple}), then $q_0 y^0(F)-2m\ge 4q_0-2m>4(q_0-m)$, so $y(F)\ge 4$.
For \eqref{e:incompat}, every $C_i$ is nonzero so $y^0(\delta C_i)\ge 2$ by \eqref{e:cut}, whence
\[
  y(\delta C_i)-2\ \ge\ \frac{q_0 y^0(\delta C_i)-2m}{q_0-m}-2
  \ =\ \frac{q_0}{q_0-m}\bigl(y^0(\delta C_i)-2\bigr),
\]
while $y(I_{\mathcal C})\le\frac{q_0}{q_0-m}y^0(I_{\mathcal C})$, preserving \eqref{e:incompat}.
Multiplying all capacities by $\alpha\ge1$ scales the left-hand sides of \eqref{e:cut} and
\eqref{e:triple} up by $\alpha$, and in \eqref{e:incompat} multiplies $y(I_{\mathcal C})$ by
$\alpha$ while increasing $y(\delta C_i)-2$ to $\alpha y(\delta C_i)-2\ge\alpha(y(\delta C_i)-2)$.

For (ii), contracting vertices simply restricts attention to vertex sets that are unions of
contracted blocks, so any violated inequality on the quotient is an inequality of the same family on
preimages. When each copy of an original edge $e=uv$ is subdivided into a path of equal-capacity
segments and the interior vertices are assigned arbitrary colours, pushing the colouring back to
the original vertices $u,v$ (suppressing interior colour changes) cannot increase the left-hand
side of any row written as $a^{\top}x\ge b$. For \eqref{e:cut} and \eqref{e:triple} this is trivial
(an edge with differently coloured endpoints must change colour at least once along its subdivided
path). For \eqref{e:incompat}, recall from \cref{l:valid} that the pairwise colour-transition
weights are $0$ (same colour), $2$ (non-background to background), and $3$ or~$4$ (two distinct
non-background colours); since every nonzero transition weight lies in $\{2,3,4\}$ and $2+2\ge 4$,
these weights satisfy the triangle inequality, so suppressing interior colour changes along a path
never increases the total weight.
\end{proof}

\subsection{All constants of the proof and the two error scales}\label{s:constants}

We fix every numerical parameter of the proof right here, once and for all. Nothing in the paper
relies on a limit or subsequence argument, and no constant is ever used before it is defined.

The parameters are organized into four layers, running from the exchange tolerances at the top of
the proof down to the local saving $g$ demanded at each contraction:
\begin{equation}\label{e:parameters}
\begin{aligned}
 d&=2^{-18}, & b&=64, & M&=4096, & Q&=16384,\\
 \sigma_0&=\frac{1}{32b}=2^{-11}, & t^{\mathrm a}&=\frac{1}{128}, &
   u&=2^{-2200}, & \xi&=u^{100},\\
 l_0&=\frac{1}{\xi}, & \mu&=2^{-64}, &
   b_2&=\xi\,2^{-1440}, & \kappa&=b_2^{100},\\
 H_0&=\kappa^{-200}, & b_1&=\frac{1}{H_0}, &
   \nu&=\kappa^{4}, & \zeta&=\kappa^{4},\\
 R_0&=\log_2 H_0, & B_0&=1000 R_0, &
   K_2&=\frac{1}{\mu}=2^{64}, & L_2&=100 B_0 K_2,\\
 T_2&=10 K_2, & n_2&=L_2 T_2 + 4 L_2, &
   \lambda_{\mathrm c}&=2^{-L_2/2}, & \chi&=\theta_{\min}=2^{-10L_2},\\
 \gamma&=2^{-100 L_2}, & \lambda&=\gamma^{100}, &
   g&=\lambda^{6}, & \eps&=g^{2}=\lambda^{12}.
\end{aligned}
\end{equation}
Here $2^{1440}=A_{24}^{48}$, where $A_K=2^{20+2\lceil\log_2 K\rceil}$ is the scaling factor of
\cref{l:bounded} evaluated at $K=24$. From $d=2^{-18}$ we also derive the $b=64$ groups of
exchange thresholds ($j=1,\dots,b$):
\begin{equation}\label{e:thresholds}
\begin{aligned}
 \eta_1&=\frac{d}{4}=2^{-20}, &
   \tau_j&=\frac{\eta_j}{1024}=2^{-10}\eta_j, &
   \beta_j&=\frac{\eta_j}{4096}=2^{-12}\eta_j, &
   \eta_{j+1}&=\frac{\beta_j}{32}=2^{-17}\eta_j,\\
 h_{0,j}&=\frac{\eta_j^2}{10}, &
   t^{\mathrm r}_j&=\frac{\beta_j}{1024 Q}, &
   \rho^{(1)}_j&=\frac{\eta_j}{4096\cdot 10^6}, &
   \rho^{(2)}_j&=\frac{\beta_j}{10^6}.
\end{aligned}
\end{equation}

Let us verify two numerical facts immediately. First, for the smallest index $j=b=64$,
$\eta_{64}=2^{-20-17\cdot 63}=2^{-1091}$, $\tau_{64}=2^{-1101}$, $\beta_{64}=2^{-1103}$, and
$h_{0,64}=\eta_{64}^2/10=2^{-2182}/10>2^{-2186}$. Consequently, every small denominator appearing
anywhere in the exchange arguments---namely $\sigma_0$, $\eta_j$, $\tau_j$, $\beta_j$, $h_{0,j}$,
$t^{\mathrm r}_j$, $\rho^{(1)}_j$, $\rho^{(2)}_j$, $1/Q$, and $1/b$---strictly exceeds
$u=2^{-2200}$. Second, computing $\log_2(1/\eps)$ directly from \eqref{e:parameters} gives
$\log_2(1/\xi)=220000$, $\log_2(1/b_2)=221440$, $\log_2(1/\kappa)=100\cdot 221440$, and
$R_0=\log_2 H_0=20000\cdot(220000+1440)$. Then
$B_0=1000 R_0$, $L_2=100 B_0 K_2=10^5 R_0 2^{64}$, and
$\log_2(1/\eps)=12\cdot 100\cdot 100\,L_2=120000\,L_2$, so
\begin{equation}\label{e:exponent}
 \log_2(1/\eps)=120000\,L_2
   =120000\cdot 10^{5}\cdot 20000\cdot(220000+1440)\cdot 2^{64}
   \approx 9.804\times 10^{38}\ <\ 10^{39},
\end{equation}
confirming that $\eps > \eps_0 := 2^{-10^{39}}$.

\paragraph{The two error scales.}
To keep the arithmetic transparent throughout the paper, it helps to recognize that the proof
operates with exactly \emph{two} error scales:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{The microscopic scale ($\le u^{90}$, and far smaller quantities $\xi,\kappa,b_1,
  \lambda_{\mathrm c},\chi,\gamma,\lambda$):} Every boundary-capacity surplus, excess edge price
  $J$, non-green cost, directed path loss, restricted core table, and available tree saving $B^*$
  is bounded at this scale. Quantities at this scale remain negligible even after division by
  $u=2^{-2200}$ (or by any exchange threshold $\eta_j,\beta_j,\rho^{(2)}_j>u$).
\item \emph{The region-weight scale ($\mu=2^{-64}$):} The total price weight of buffer bands and
  exceptional regions ($J_{\mathrm{all}}, |W_0-W|, J_T, Z^{\mathrm{all}}$) is bounded by small
  multiples of $\mu W$. This is tiny compared with $1/Q=2^{-14}$ and $10^{-3}$, but \emph{huge}
  compared with $\beta_b=2^{-1103}$. That separation is precisely why \cref{s:region} isolates
  short regional connections from long/foreign costs, ensuring that $\mu W$ is \emph{never} divided
  by $\beta_b$.
\end{enumerate}

\section{Primal--Dual Growth, Reverse Expansion, and Budget Search}\label{s:growth}

Before stating the local rounding engine, we recall the Goemans--Williamson primal--dual growth
process~\cite{AKR95,GW95}, prove the reverse-expansion lemma that we will invoke three times later,
and immediately deduce how the main theorem reduces to a single local rounding statement via budget
search.

\subsection{Growth histories and reverse expansion}\label{s:back}

Consider any connected graph $U$ with edge costs $c_e\ge0$ and a proper function $f$ on $U$ (so
$f(U)=0$). Run the standard primal--dual growth process on $U$:
\begin{itemize}[leftmargin=1.8em]
\item Start at time $s=0$ with the connected components of the graph of zero-cost (initially tight)
  edges.
\item At any moment $s$, call a current connected component $A$ \emph{active} if $f(A)=1$, and
  \emph{inactive} if $f(A)=0$. While at least one active component exists, every active component
  raises a dual variable $y_A$ on its cut $\delta_U A$ at unit rate.
\item An edge $e\in E(U)$ becomes \emph{tight} as soon as the cumulative dual load collected on it
  reaches $c_e$. Whenever one or more edges become tight, merge all components joined by tight
  edges at once and update the family of active components.
\item Stop at time $D$ when every connected component is inactive (a zero set).
\end{itemize}
Write $\A_s$ for the family of active components at time $s\in[0,D)$, $a(s)=|\A_s|$, and define
\[
  Y=\int_0^D a(s)\,ds,\qquad
  d_e=c_e-\int_0^D\sum_{A\in\A_s}\ind{\{e\in\delta_U A\}}\,ds \qquad (e\in E(U)).
\]
Every integral is a finite sum over the event intervals between mergers. The \emph{residual costs}
$d_e$ are nonnegative, and we write $d(v,w)$ for the shortest-path distance in $U$ under $d_e$.

Two basic invariants hold throughout $[0,D)$. First, $a(s)\ge 2$ for every $s<D$: if only one
active component $A$ remained, every other component would be a zero set, so $U\setminus A$ would
be a disjoint union of zero sets, forcing $f(A)=f(U\setminus A)=0$ by symmetry. Second, every
active component has at least one active predecessor just before the event that formed it (since a
disjoint union of inactive zero sets is inactive); hence $a(s)$ is nonincreasing in $s$, and every
final component $C$ that was ever active has an active descendant throughout $[0,D_C)$, where $D_C$
denotes the last time any descendant of $C$ was active (and $D_C=0$ if $C$ was never active).

Moreover, if $x\in[0,1]^{E(U)}$ satisfies the cut constraints $x(\delta_U S)\ge 1$ for every
nonzero $S\subseteq U$, then weak duality gives
\begin{equation}\label{e:dualbound}
  Y=\int_0^D\sum_{A\in\A_s}1\,ds
   \ \le\ \int_0^D\sum_{A\in\A_s}x(\delta_U A)\,ds
   \ =\ \sum_{e\in E(U)} x_e\int_0^D\sum_{A\in\A_s}\ind{\{e\in\delta_U A\}}\,ds
   \ \le\ c^{\top}x .
\end{equation}

The next lemma adapts the reverse-deletion degree bound of~\cite{GW95} to connect an arbitrary
prescribed subset of vertices \emph{in addition} to satisfying $f$, pricing each prescribed vertex
explicitly. We use it in \cref{s:local} (to price future attachments to a contracted set) and in
\cref{s:cover} (for same-colour deletion).

\begin{lemma}[Reverse expansion]\label{l:back}
On a connected graph $U$ with proper function $f$, run the primal--dual growth above. Let
$\{u_i: i\in R\}$ be any finite list of prescribed vertices in $U$ (possibly empty) and let
$v_*\in U$ be any vertex. Then there is a feasible forest $F\subseteq E(U)$ in which all vertices
$\{u_i: i\in R\}$ lie in the same connected component, of cost at most
\begin{equation}\label{e:back}
  c(F)\ \le\ 2Y-2D+\sum_{i\in R}\Bigl(
      \int_0^D\ind{\{u_i\text{ lies in an inactive component at }s\}}\,ds
      + d(u_i,v_*)\Bigr).
\end{equation}
When $R=\emptyset$, the cost is at most $2Y-2\sum_C D_C$, where the sum runs over the final
components $C$ of the growth that contain terminals.
\end{lemma}

\begin{proof}
Work first on the quotient graph obtained by contracting each final component of the growth to a
single vertex. Connect every prescribed vertex $u_i$ ($i\in R$) to $v_*$ along a shortest path in
the residual costs $d_e$, take the union of these paths, and delete edges arbitrarily down to an
inclusion-minimal edge set $F_D$ that keeps all prescribed vertices connected (note that $v_*$
itself need not remain connected once all $u_i$ are joined). Notice that the strengthened
requirement ``satisfy $f$ and do not separate $\{u_i: i\in R\}$'' is itself a proper function: a
set is a zero set if and only if it is a zero set of $f$ and contains either all or none of the
prescribed vertices. The total residual cost of $F_D$ is at most $\sum_{i\in R} d(u_i,v_*)$.

Now unroll the growth backwards, one merger event at a time, maintaining a forest $F_s$ on the
quotient graph at time $s$ that is inclusion-minimal subject to the strengthened proper function.
Whenever we step backwards past a merger, we expand the merged components back into their
pre-merger pieces, add back all tight edges that became tight at that event, and prune down to an
inclusion-minimal feasible forest on the finer quotient. Because the restored tight edges have
zero residual cost and reconnect each expanded component, feasibility is preserved, the total
residual cost never increases, and edges kept at later times can only be deleted (never re-added)
at earlier times.

Fix any event interval $I\subseteq[0,D)$ of length $\Delta s>0$, and inspect the pruned forest
$F_s$ on the quotient graph during $I$. Every active component $A\in\A_s$ has $\deg_{F_s}(A)\ge1$
(otherwise $A$ would be an isolated nonzero component, contradicting feasibility). Every inactive
leaf $L$ of $F_s$ must contain at least one prescribed vertex $u_i$ ($i\in R$): otherwise $L$
would be a zero set of the strengthened requirement hanging by a single edge $e$ off an already
satisfied component, so by \eqref{e:remove} deleting $e$ would keep $F_s$ feasible, contradicting
inclusion-minimality. Write $a=a(s)$ for the number of active quotient vertices, $\ell_{\mathrm{in}}$
for the number of inactive leaves of $F_s$, and $k_{\mathrm{in}}$ for the number of non-isolated
inactive quotient vertices of $F_s$. Because $F_s$ is a forest on $a+k_{\mathrm{in}}$ non-isolated
vertices with at least one connected component, its total degree is at most
$2(a+k_{\mathrm{in}})-2$, while every non-leaf non-isolated inactive vertex has degree at least~$2$
and every inactive leaf has degree~$1$. Subtracting the inactive degrees yields
\[
  \sum_{A\in\A_s}\deg_{F_s}(A)
  \ \le\ 2(a+k_{\mathrm{in}})-2 - \bigl(2(k_{\mathrm{in}}-\ell_{\mathrm{in}})+\ell_{\mathrm{in}}\bigr)
  \ =\ 2a(s)-2+\ell_{\mathrm{in}}.
\]
Each inactive leaf contains at least one $u_i$ ($i\in R$) whose component at time $s$ is inactive,
so $\ell_{\mathrm{in}}\le\sum_{i\in R}\ind{\{u_i\text{ is inactive at }s\}}$. (If $F_s$ has no
edges at all, $a(s)$ would be~$0$, impossible for $s<D$.)

Since the final forest $F=F_0$ is a subset of $F_s$ on the edges between components at time $s$,
the dual load collected by $F$ during $I$ is
\[
  \sum_{e\in F}\sum_{A\in\A_s}\ind{\{e\in\delta_U A\}}\,\Delta s
  \ \le\ \sum_{A\in\A_s}\deg_{F_s}(A)\,\Delta s
  \ \le\ \Bigl(2a(s)-2+\sum_{i\in R}\ind{\{u_i\text{ is inactive at }s\}}\Bigr)\Delta s.
\]
Summing over all event intervals and adding the residual cost $\sum_{e\in F}d_e\le\sum_{i\in R}
d(u_i,v_*)$ yields \eqref{e:back}.

Finally, when $R=\emptyset$, we start with $F_D=\emptyset$, so no edge is ever kept between
distinct final components. The degree bound therefore applies independently inside each final
component $C$ that still has at least one active descendant at time $s$---allowing us to subtract
$2$ separately for each such $C$. By the active-predecessor property, the interval of times $s$ on
which $C$ has an active descendant is exactly $[0,D_C)$, so integrating yields $2Y-2\sum_C D_C$.
\end{proof}

Applying \cref{l:back} to the whole graph $G$ with $R=\emptyset$ yields the classical
Goemans--Williamson forest of cost $A_0\le 2Y-2D$. Because $a(s)\le n_T$ for all $s$, we have
$Y\le n_T D$ and hence $2Y-2D\le(2-2/n_T)Y$. Combined with \eqref{e:dualbound}, for every
fractional vector $x\in[0,1]^E$ satisfying \eqref{e:cut},
\begin{equation}\label{e:gw}
  A_0\ \le\ \Bigl(2-\frac{2}{n_T}\Bigr)c^{\top}x .
\end{equation}

\subsection{The rounding assertion and budget search}\label{s:project}

The heart of the paper is the following rounding-with-separation guarantee, proved in
\crefrange{s:local}{s:finish}.

\begin{proposition}[Rounding assertion]\label{p:round}
Let $N\ge 1/\eps$ and let $x\in[0,1]^E$ be rational, with constants $\eps,g$ from
\eqref{e:parameters} and grid capacities $y$ from \eqref{e:grid}. There is a polynomial-time
procedure that returns either a row of \eqref{e:cut}--\eqref{e:incompat} strictly violated by $x$,
or a feasible forest of cost at most $(1-g)\,c^{\top}y$.
\end{proposition}

We now show why \cref{p:round} immediately implies \cref{t:main} and a fractional integrality-gap
bound, using the Agmon--Motzkin--Schoenberg relaxation method~\cite{Agmon54,MS54} to search over
budgets without ever needing a global separation oracle for \eqref{e:triple} or \eqref{e:incompat}.

\begin{proof}[Proof of \cref{t:main} assuming \cref{p:round}]
Begin by computing the Goemans--Williamson forest of cost $A_0$ via \cref{l:back} with
$R=\emptyset$. If $A_0=0$ we are done. Since the indicator $x=\ind{F^*}$ of an optimal forest
$F^*$ satisfies \eqref{e:cut}, \eqref{e:gw} yields $A_0\le(2-2/n_T)\OPT$, and in particular
$\OPT\in[A_0/2, A_0]$. If $N<1/\eps$, then $2/n_T > 2/N > 2\eps > \eps_0$, so this forest already
achieves cost at most $(2-\eps_0)\OPT$. (Checking whether $N<1/\eps$ merely compares the bit
length of $N$ with the explicit integer $\log_2(1/\eps)<10^{39}$ in \eqref{e:exponent}.)

Assume now that $N\ge 1/\eps$, and put $\eta_0=g/10$. Define a geometric grid of budgets $B$
starting at $A_0/2$ and multiplying by $1+\eta_0$ at each step until reaching $A_0$ (truncating
the last budget to $A_0$). Since $\OPT\in[A_0/2,A_0]$, the first budget $B\ge\OPT$ satisfies
$B\le(1+\eta_0)\OPT$.

For each budget $B$, define the closed convex polytope
\[
  \mathcal P_B=\bigl\{w\in[0,1]^E:\ c^{\top}w\le B\bigr\}.
\]
Starting at $v=0\in\mathcal P_B$, iterate the following step at most
$K_{\max}=\lfloor 16m^2/d_0^2\rfloor+1$ times, where $d_0=\eta_0/(1+\eta_0)$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Form the slightly inflated query point $x\in[0,1]^E$ with $x_e=\min\{1,(1+\eta_0)v_e\}$, and
  call the procedure of \cref{p:round} on $x$.
\item If \cref{p:round} returns a feasible forest, record it and move to the next budget $B$.
\item If \cref{p:round} returns a strictly violated row $a^{\top}x < b$ from
  \eqref{e:cut}--\eqref{e:incompat}, update
  \begin{equation}\label{e:projection}
    v\ \longleftarrow\ \operatorname{proj}_{\mathcal P_B}\Bigl(v+\frac{d_0}{16m}\,a\Bigr),
  \end{equation}
  where $\operatorname{proj}_{\mathcal P_B}$ is the Euclidean projection onto $\mathcal P_B$.
\end{enumerate}

Let us verify why this update makes strict geometric progress whenever $\mathcal P_B$ contains an
integral feasible solution $v^*\in\{0,1\}^E$. By \cref{l:valid}, $a$ has integer entries in
$\{0,1,2,3,4\}$ (so $\|a\|_2^2\le 16m$), $b$ is a positive integer, and $a^{\top}v^*\ge b$. Let $s$
be the sum of $a_e$ over those coordinates $e$ where $x_e$ was capped at~$1$ (so
$(1+\eta_0)v_e\ge 1$). Since $a^{\top}x<b$ and $a_e\ge 0$, $s$ is an integer strictly smaller than
$b$, hence $b-s\ge 1$. On the remaining coordinates $x_e=(1+\eta_0)v_e$, so
\[
  a^{\top}v\ =\ \sum_{e:\,\text{capped}}a_e v_e + \sum_{e:\,\text{uncapped}}a_e v_e
  \ <\ s + \frac{b-s}{1+\eta_0},
\]
and therefore
\[
  a^{\top}(v^*-v)\ \ge\ b - a^{\top}v\ >\ (b-s)\Bigl(1-\frac{1}{1+\eta_0}\Bigr)
  \ \ge\ \frac{\eta_0}{1+\eta_0}\ =\ d_0 .
\]
Because Euclidean projection onto the closed convex set $\mathcal P_B$ is nonexpansive and fixes
$v^*\in\mathcal P_B$, setting $\alpha_{\mathrm{step}}=d_0/(16m)$ gives
\begin{align*}
  \bigl\|\operatorname{proj}_{\mathcal P_B}(v+\alpha_{\mathrm{step}} a)-v^*\bigr\|_2^2
  &\le \|v+\alpha_{\mathrm{step}} a - v^*\|_2^2 \\
  &= \|v-v^*\|_2^2 - 2\alpha_{\mathrm{step}}\,a^{\top}(v^*-v) + \alpha_{\mathrm{step}}^2\|a\|_2^2 \\
  &\le \|v-v^*\|_2^2 - \frac{2d_0^2}{16m} + \frac{d_0^2}{(16m)^2}\cdot 16m
   \ =\ \|v-v^*\|_2^2 - \frac{d_0^2}{16m}.
\end{align*}
Since $\|0-v^*\|_2^2\le m$, after at most $K_{\max}=\lfloor 16m^2/d_0^2\rfloor+1$ steps at any
budget $B\ge\OPT$, \cref{p:round} cannot return another violated row and must therefore return a
feasible forest.

To compute the projection $\operatorname{proj}_{\mathcal P_B}(w)$ in exact rational arithmetic: by
the KKT conditions, if $w'=\operatorname{clip}_{[0,1]^E}(w)$ already satisfies $c^{\top}w'\le B$
then $w'$ is the projection; otherwise the projection has the form
$w_e(\theta)=\operatorname{clip}_{[0,1]}(w_e-\theta c_e)$ for the unique $\theta>0$ satisfying
$c^{\top}w(\theta)=B$. As $\theta$ varies, $c^{\top}w(\theta)$ is strictly decreasing and
piecewise linear with at most $2m$ breakpoints (where $w_e-\theta c_e\in\{0,1\}$), so finding the
active interval and solving a single linear equation yields $\theta$ exactly. Each step multiplies
the common denominator of $v$ by at most a factor determined by $d_0$, $16m$, and the fixed integer
representation of $c$, keeping bit lengths polynomial throughout the $O(m^2)$ iterations. (Both
the number of budgets $O(\eta_0^{-1}\log 2)$ and $K_{\max}$ are constants times polynomials in $m$,
since $g$ is an absolute constant.)

Finally, return the cheapest feasible forest recorded across all budgets (including the initial
Goemans--Williamson forest). At the first budget $B\ge\OPT$, we have $B\le(1+\eta_0)\OPT$, hence
$c^{\top}x\le(1+\eta_0)c^{\top}v\le(1+\eta_0)B\le(1+\eta_0)^2\OPT$. By \eqref{e:grid},
\cref{p:round}, and $N^{-4}\le\eps^4=g^8$ (as $N\ge 1/\eps$), the returned forest has cost at most
\begin{equation}\label{e:budget}
  (1-g)\,c^{\top}y
  \ \le\ 2(1-g)\bigl(1+2g^{8}\bigr)\bigl(1+g/10\bigr)^{2}\OPT
  \ \le\ (2-g)\OPT\ \le\ (2-\eps_0)\OPT ,
\end{equation}
using $g<1/10$ in the penultimate inequality.
\end{proof}

\begin{corollary}[Fractional guarantee]\label{c:fractional}
Assuming \cref{p:round}, any rational point $x\in[0,1]^E$ satisfying
\eqref{e:cut}--\eqref{e:incompat} can be rounded in polynomial time to a feasible forest of cost at
most $(2-\eps_0)\,c^{\top}x$.
\end{corollary}

\begin{proof}
If $N<1/\eps$, \eqref{e:gw} gives cost at most $(2-2/n_T)c^{\top}x\le(2-\eps_0)c^{\top}x$.
Otherwise run \cref{p:round} directly on $x$: no row of \eqref{e:cut}--\eqref{e:incompat} can be
violated, so it returns a forest of cost at most
$(1-g)\,c^{\top}y\le 2(1-g)(1+2g^8)c^{\top}x\le(2-\eps_0)c^{\top}x$.
\end{proof}

\begin{remark}[Avoiding hard-coded constants]\label{r:noconstant}
The budget search above uses the explicit constant $g$ of \eqref{e:parameters}. If one prefers an
algorithm that does not even read $g$ as a hard-coded parameter, one can wrap the budget search in
an outer loop trying $\lambda=2^{-j}$ and $g'=1/k$ for $2\le j,k\le N+2$ and outputting the cheapest
feasible forest found; once $N\ge 1/\eps$, the pair $(\lambda,g)$ of \eqref{e:parameters} is
included in the loop and the same guarantee follows.
\end{remark}

\section{Local Contraction and the Accounting Identity}\label{s:local}

We now begin the proof of \cref{p:round}. Throughout \crefrange{s:local}{s:finish}, we are given
$N\ge 1/\eps$, a rational point $x\in[0,1]^E$ that has already passed the Gomory--Hu cut test
\eqref{e:cut}, and the corresponding positive-support graph equipped with the even grid capacities
$y$ of \eqref{e:grid}.

The rounding algorithm proceeds iteratively, contracting one hard-to-separate vertex set $U$ at a
time until no terminal remains. The core obstacle is clear: when we contract $U$ to a single
non-terminal transit vertex, we do not yet know which subset $R$ of edges leaving $U$ will later be
selected by the rest of the graph, and the cost of expanding $U$ back into a feasible subgraph
depends on $R$. Enumerating subsets $R$ would be exponential. Our device is to commit in advance
to a nonnegative \emph{surcharge} $b_i$ on each edge $i$ leaving $U$, add $b_i$ to its cost in the
contracted graph, and guarantee that for \emph{every} subset $R$ later selected we can expand $U$
inside itself at cost at most $C_0+\sum_{i\in R}b_i$. The resulting accounting identity
\eqref{e:identity} is the engine of the whole proof: if a contraction fails to save a fixed
fraction $g$ of the fractional cost it removes, then the internal primal--dual growth history of
$U$ must be almost perfectly tight.

As contractions accumulate, costs and vertex sets evolve, while requirements are always evaluated
on preimages in the original graph. Until a violated row of \eqref{e:cut}--\eqref{e:incompat} is
returned, every nonzero subset in the current graph has boundary capacity at least~$2$ by
\cref{l:grid-preserve}.

\subsection{Choosing a minimal set and the surcharge contract}\label{s:localprob}

Let $T$ denote the set of remaining terminals in the current graph, and put $t=2-\lambda$ with
$\lambda$ from \eqref{e:parameters}. Choose a vertex subset $U$ with nonempty terminal trace
$P=U\cap T$ and leaving capacity $r=y(\delta U)<t$, subject to:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item $P$ is inclusionwise minimal among all sets with nonempty terminal trace and leaving capacity
  strictly below~$t$;
\item subject to having terminal trace $P$, $U$ minimizes $r=y(\delta U)$.
\end{enumerate}
To find $U$ in polynomial time, initialize with the full vertex set $V$ (which has
$r=0<t$ and trace $T$). While the current trace $P'$ can be strictly shrunk: for every ordered pair
of distinct terminals $a,b\in P'$, contract all terminals outside $P'$ together with
$b$ into a sink $t_{\mathrm{sink}}$, keep $a$ as source, and compute a minimum $a$--$t_{\mathrm{sink}}$
cut under $y$. If any such cut has capacity strictly below~$t$, replace $P'$ by the smaller
nonempty terminal trace on the $a$-side and repeat. Once no further shrinking is possible, one
minimum cut separating $P$ from all terminals outside $P$ minimizes $r$.

Several structural properties follow immediately:
\begin{itemize}[leftmargin=1.8em]
\item $U$ is a zero set ($f(U)=0$), because $y(\delta U)=r<t<2$ whereas every nonzero set has cut
  capacity at least~$2$ by \eqref{e:cut}.
\item $|P|\ge 2$, because a single terminal has cut capacity at least~$2>t$.
\item We may assume the positive-capacity subgraph induced on $U$ is connected: every connected
  component of $U$ has leaving capacity at most $r<t$, so a terminal-free component can be dropped
  without changing $P$ or increasing $r$, and two components both containing terminals would
  contradict the inclusion-minimality of $P$.
\end{itemize}

Index the edges leaving $U$ by $i$ (called \emph{external edges}), where edge $i$ has inner
endpoint $u_i\in U$ and capacity $y_i$. For any subset $X\subseteq U$, write
\[
  p(X)=y(X,U\setminus X),\qquad a(X)=\sum_{i:\,u_i\in X}y_i
\]
for its internal cut capacity inside $U$ and the external capacity attached to $X$. Notice that
$y(\delta X)=p(X)+a(X)$ and $y(\delta(U\setminus X))=p(X)+r-a(X)$.
\begin{itemize}[leftmargin=1.8em]
\item Whenever $X\subseteq U$ misses at least one terminal of $P$ (i.e., $P\not\subseteq X$), the
  complement $U\setminus X$ has nonempty terminal trace. Either that trace is strictly smaller than
  $P$ (giving $p(X)+r-a(X)\ge t>r$), or it equals $P$ (giving $p(X)+r-a(X)\ge r$ by minimality of
  $r$). In both cases,
  \begin{equation}\label{e:misses}
    p(X)\ \ge\ a(X)\qquad (X\subseteq U,\ P\not\subseteq X).
  \end{equation}
\item Whenever $X\subseteq U$ \emph{splits} $P$ (both $X\cap P$ and $(U\setminus X)\cap P$ are
  nonempty), both $X$ and $U\setminus X$ have nonempty terminal traces strictly contained in $P$, so
  minimality of $P$ yields
  \begin{equation}\label{e:split}
    p(X)+a(X)\ \ge\ t,\qquad p(X)+r-a(X)\ \ge\ t \qquad (X\text{ splits }P).
  \end{equation}
\end{itemize}
Both \eqref{e:misses} and \eqref{e:split} survive equal-capacity subdivision of internal edges,
since compressing along a series path never increases a cut capacity.

\paragraph{What one contraction step must deliver.}
Let $I=\sum_{e\in E(U)}y_e c_e$ be the internal capacity-weighted cost of $U$ under the current
round's costs. In this step we fix a base cost $C_0\ge0$ and a surcharge $b_i\ge0$ for each
external edge $i$, with the following \emph{expansion guarantee}: for every subset $R$ of external
edges that may later be selected, we can compute an internal edge set inside $U$ of cost at most
\[
  C_0 + \sum_{i\in R} b_i
\]
that satisfies all internal requirements of $f$ on $U$ and places all endpoints $\{u_i: i\in R\}$ in
a single connected component (for $|R|\le 1$ no extra connectivity is needed). We then contract $U$
to a single non-terminal vertex (since $f(U)=0$), raise the cost of each external edge $i$ from
$c_i$ to $c_i+b_i$, and delete any resulting internal edges of $U$.

The goal of the local step is to achieve
\begin{equation}\label{e:local}
  K\ :=\ I - \sum_i y_i b_i\ \ge\ 0,\qquad C_0\ \le\ (1-g)\,K .
\end{equation}
Let us check that establishing \eqref{e:local} at every contraction step proves \cref{p:round}.
Each contraction deletes all terminals in $P$ ($|P|\ge 2$) and replaces $U$ by a non-terminal, so
at most $|V|/2$ contractions occur before no terminal remains (at which point the empty set is a
feasible solution on the fully contracted graph). In each step, contracting $U$ removes $I$ from
the total capacity-weighted cost $\sum_e y_e c_e$ and adds $\sum_i y_i b_i$ to the external edges,
so the total capacity-weighted cost drops by exactly $K\ge0$. Since the final capacity-weighted
cost is nonnegative, the telescoping sum of $K$ over all contraction steps is at most the initial
$c^{\top}y$.

We now unroll the contractions in reverse order, maintaining a feasible forest on the current
graph whose cost (measured in the current round's surcharged edge costs) is at most the sum of
$C_0$ over the steps already expanded. At each expansion of a contracted vertex $U$: first prune
any cycles or parallel copies (keeping a forest, so every external edge $i$ is present at most once
in the current edge set $R$ incident to $U$); then replace the surcharges $\sum_{i\in R}b_i$
already paid on the edges of $R$ by the promised internal expansion of $U$ of cost at most
$C_0+\sum_{i\in R}b_i$, and restore the original edge costs $c_i$ on $R$. The net increase in
actual cost is at most $C_0$. Because every complete internal component created inside $U$ is a
zero set, and the component uniting $\{u_i: i\in R\}$ is also a zero set (as $U$ is a zero set and
all other internal components are zero sets, using \eqref{e:remove}), expanding $U$ leaves the
requirement value of the outside component incident to $R$ unchanged by \eqref{e:remove}. Finally
pruning cycles yields a feasible forest in the original graph of cost at most
$\sum C_0\le(1-g)\sum K\le(1-g)\,c^{\top}y$, proving \cref{p:round}.

\subsection{The accounting identity}\label{s:identity}

To construct the surcharges $b_i$, run the primal--dual growth of \cref{s:back} on the connected
subgraph induced by $U$ with $f$ restricted to $U$, loading internal edges $E(U)$ only. Retain
$Y,D,\A_s$, the residual costs $d_e$ ($e\in E(U)$), the residual shortest-path metric $d(\cdot,\cdot)$
inside $U$, and the final growth components. Define
\begin{align*}
  K_0 &= 2Y-2D,\qquad
  v_*\in\argmin_{v\in P}\sum_i y_i\,d(u_i,v),\\
  b_i^0 &= d(u_i,v_*)+\int_0^D\ind{\{u_i\text{ lies in an inactive component at }s\}}\,ds .
\end{align*}
Let $C_0$ be the least cost of a feasible internal solution on $U$ with \emph{no} prescribed
external endpoints found by our algorithm across all branches described in this paper. Since
\cref{l:back} with $R=\emptyset$ always supplies one candidate of cost at most $K_0=2Y-2D$, we
automatically have $0\le C_0\le K_0$. Set the surcharge on each external edge $i$ to be
\begin{equation}\label{e:premium}
  b_i\ =\ b_i^0 + \frac{K_0-C_0}{2}\ \ge\ 0 .
\end{equation}
Why does \eqref{e:premium} satisfy the expansion guarantee for every subset $R$ of external edges?
\begin{itemize}[leftmargin=1.8em]
\item If $|R|\le 1$, no connectivity among external endpoints is needed, so we simply use the $C_0$
  solution; its cost is $C_0\le C_0+\sum_{i\in R}b_i$.
\item If $|R|\ge 2$, we invoke \cref{l:back} on $R$ with root $v_*$, obtaining a feasible internal
  forest connecting all $\{u_i: i\in R\}$ at cost at most
  \[
    K_0 + \sum_{i\in R} b_i^0
    \ \le\ C_0 + |R|\,\frac{K_0-C_0}{2} + \sum_{i\in R} b_i^0
    \ =\ C_0 + \sum_{i\in R} b_i ,
  \]
  because $|R|\ge 2$ and $K_0-C_0\ge0$!
\end{itemize}
Sharing the unconstrained saving $K_0-C_0$ equally between the first two leaving edges used is what
completely eliminates any need to enumerate subsets $R$ before contracting $U$.

Next, define two nonnegative slack quantities:
\begin{equation}\label{e:slack}
  E_0=\int_0^D\sum_{A\in\A_s}\bigl(y(\delta A)-2\bigr)\,ds\ \ge\ 0,
  \qquad
  S=\sum_{e\in E(U)}y_e d_e - \min_{v\in P}\sum_i y_i\,d(u_i,v)\ \ge\ 0 .
\end{equation}
Here $\delta A$ denotes the \emph{full} cut of $A$ in the ambient graph (including external edges
leaving $U$), so every active $A\in\A_s$ is nonzero and satisfies $y(\delta A)\ge 2$, proving
$E_0\ge0$. To verify $S\ge0$, fix any $v\in P$ and consider the level sets
$X_z=\{w\in U:\ d(w,v)>z\}$ for $z\ge0$. Because $v\in P\setminus X_z$, \eqref{e:misses} gives
$p(X_z)\ge a(X_z)$ for every $z\ge0$. Integrating over $z\in[0,\infty)$: an internal edge $e=ab\in
E(U)$ crosses $X_z$ only for $z$ strictly between $d(a,v)$ and $d(b,v)$, an interval of length
$|d(a,v)-d(b,v)|\le d_e$; meanwhile an external endpoint $u_i$ lies in $X_z$ for $z\in[0,d(u_i,v))$,
an interval of length $d(u_i,v)$. Hence
\[
  \sum_{e\in E(U)}y_e d_e\ \ge\ \int_0^{\infty} p(X_z)\,dz
  \ \ge\ \int_0^{\infty} a(X_z)\,dz\ =\ \sum_i y_i\,d(u_i,v),
\]
proving $S\ge0$.

Now compute $I-\sum_i y_i b_i^0$ exactly. Decomposing $c_e=d_e+\int_0^D\sum_{A\in\A_s}
\ind{\{e\in\delta_U A\}}\,ds$ for each internal edge $e\in E(U)$, and observing that
$y(\delta_U A)=y(\delta A)-\sum_{i:\,u_i\in A}y_i$, we have
\begin{align*}
  I\ =\ \sum_{e\in E(U)}y_e c_e
  &= \sum_{e\in E(U)}y_e d_e + \int_0^D\sum_{A\in\A_s}y(\delta_U A)\,ds \\
  &= \sum_{e\in E(U)}y_e d_e + \int_0^D\sum_{A\in\A_s}\bigl(y(\delta A)-2\bigr)\,ds \\
  &\qquad + 2\int_0^D|\A_s|\,ds - \sum_i y_i\int_0^D\ind{\{u_i\text{ is active at }s\}}\,ds .
\end{align*}
Since $\int_0^D\ind{\{u_i\text{ active}\}}\,ds = D - \int_0^D\ind{\{u_i\text{ inactive}\}}\,ds$,
and $\sum_i y_i = r$, substituting the definitions of $E_0, S, b_i^0$ yields
\[
  I - \sum_i y_i b_i^0\ =\ 2Y - rD + E_0 + S .
\]
Finally, substituting $b_i = b_i^0 + (K_0-C_0)/2$ into $K=I-\sum_i y_i b_i$, subtracting $C_0$, and
using $2Y = K_0 + 2D$, we obtain the master accounting identity:
\begin{equation}\label{e:identity}
  \boxed{\ \ K - C_0\ =\ (2-r)D + E_0 + S + \Bigl(1-\frac{r}{2}\Bigr)(K_0-C_0).\ \ }
\end{equation}
Because $r<t=2-\lambda$, we have $2-r>\lambda>0$ and $1-r/2>\lambda/2>0$. Every term on the right
of \eqref{e:identity} is nonnegative! In particular $K\ge C_0\ge0$ holds automatically, and any one
of the four terms on the right being at least $gK$ immediately gives \eqref{e:local}.

\subsection{The standing assumption for a failing step}\label{s:failing}

To prove \cref{p:round}, we argue by contradiction:

\begin{quote}\itshape
\textbf{Standing assumption for \crefrange{s:local}{s:finish}:} On a fixed local step $U$ with
$N\ge 1/\eps$, the procedure returns no violated row of \eqref{e:cut}--\eqref{e:incompat}, and
\eqref{e:local} fails---that is, $K>0$ and $K-C_0 < gK$.
\end{quote}

A word on how this assumption interacts with the algorithm: every object built below is an actual
feasible forest on $U$ (or on a strip of $U$) unless explicitly labelled a \emph{comparison} edge
set. The symbols $C_0$ and (later) $F$ denote the minimum cost over all feasible candidates built
by the algorithm; they appear in the analysis solely as lower bounds, never as numerical inputs to
the algorithm. Whenever a construction relies on a structural precondition deduced from the
standing assumption, the algorithm checks that precondition explicitly and skips that branch if it
fails (retaining the ordinary Goemans--Williamson forest as fallback). Whenever an argument deduces
$f(S)=0$ from a valid inequality of \eqref{e:triple} or \eqref{e:incompat}, the algorithm queries
$f(S)$ directly and, if $f(S)=1$, lifts the constructed partition back to the original graph and
evaluates the inequality on $x$; our upper bounds prove that under the standing assumption a strict
violation is then guaranteed.

Let us record the immediate consequences of the standing assumption. From $K-C_0 < gK$ we have
$(1-g)K < C_0 \le K_0 \le 2Y$, and since $g<1/3$ and $K>0$ this yields $K \le 3Y$ and $Y>0$. Thus
$K-C_0 < gK \le 3gY = 3\lambda^6 Y$. Reading off the four nonnegative terms of \eqref{e:identity}
using $2-r>\lambda$ and $1-r/2>\lambda/2$, together with $2Y-C_0=(K_0-C_0)+2D$ and the second bound
$C_0\le 2Y - 2\sum_C D_C$ of \cref{l:back}, we obtain:
\begin{equation}\label{e:tight}
\begin{aligned}
  D&\le 3\lambda^{5}Y, & E_0+S&\le 3\lambda^{6}Y, & K_0-C_0&\le 6\lambda^{5}Y,\\
  2Y-C_0&\le 12\lambda^{5}Y, & \sum_C D_C&\le 6\lambda^{5}Y , &&
\end{aligned}
\end{equation}
where the last sum runs over all final growth components $C$ inside $U$ that contain terminals.

Two remarks about \eqref{e:tight} are worth noting. First, since $Y\le |P|D$ and
$D\le 3\lambda^5 Y$, we have $|P|\ge (3\lambda^5)^{-1}$---many terminals, right in the regime where
$2-2/|P|$ approaches~$2$.
Second, \eqref{e:tight} does \emph{not} bound the residual sum $\sum_{e\in E(U)}y_e d_e$: long,
expensive terminal-free paths hanging off $P$ could make $\sum y_e d_e$ arbitrarily large while
contributing zero to the slack $S$. Removing those terminal-free regions is the task of the next
section.

\section{Isolating a Strip of Small Residual Cost}\label{s:strip}

The residual costs $d_e$ measure what edges still cost after subtracting their primal--dual growth
load. Although \eqref{e:tight} forces the residual-distance slack $S$ to be tiny ($\le 3\lambda^6 Y$),
$\sum_{e\in E(U)}y_e d_e$ itself can be arbitrarily large. Our remedy is geometric: using the two
residually farthest terminals to define horizontal and vertical coordinates on $U$, we show that
all terminals sit tightly along one axis and that cutting along abundant cheap coordinate levels
discards all terminal-free residual cost, leaving independent \emph{strips} whose internal residual
cost is negligible.

\subsection{Two distance coordinates and the coarea bound}\label{s:coord}

Pick a pair of terminals $l,w\in P$ maximizing the residual distance $d(l,w)$, and write
$\Delta=d(l,w)$. For every vertex $v\in U$, define the horizontal and vertical coordinates
\[
  q(v)=\frac{d(l,v)-d(w,v)+\Delta}{2},\qquad
  h(v)=\frac{d(l,v)+d(w,v)-\Delta}{2}.
\]
Intuitively, $q(v)$ measures progress from $l$ ($q=0$) to $w$ ($q=\Delta$), while $h(v)$ measures
the detour off a shortest $l$--$w$ path. By the triangle inequality, $0\le q(v)\le\Delta$ and
$h(v)\ge 0$ for every $v\in U$. Moreover, for any terminal $v\in P$, maximality of $\Delta$ gives
$d(l,v)\le\Delta$ and $d(w,v)\le\Delta$, which rearranges immediately to
\begin{equation}\label{e:term-height}
  h(v)\ \le\ \min\bigl\{q(v),\,\Delta-q(v)\bigr\}\qquad (v\in P).
\end{equation}
For any internal edge $e=ab\in E(U)$, writing $\Delta_e q = q(a)-q(b)$ and $\Delta_e h = h(a)-h(b)$,
the identity $\frac12|x-y|+\frac12|x+y|=\max\{|x|,|y|\}$ applied to $x=d(l,a)-d(l,b)$ and
$y=d(w,a)-d(w,b)$ yields
\[
  |\Delta_e q| + |\Delta_e h|
  \ =\ \max\bigl\{|d(l,a)-d(l,b)|,\ |d(w,a)-d(w,b)|\bigr\}
  \ \le\ d_e .
\]
Because tight edges of the growth have $d_e=0$, both $q$ and $h$ are constant on every final growth
component. Throughout, we take coordinate levels in general position (avoiding the finitely many
vertex values of $q$ and $h$), which affects no integral.

For $0<s<\Delta$ and $z>0$, define the level sets $A_s=\{v\in U:\ q(v)<s\}$ and
$H_z=\{v\in U:\ h(v)>z\}$, and abbreviate $p_s=p(A_s)$. Since $A_s$ contains $l$ and excludes $w$,
it splits $P$, so adding the two inequalities of \eqref{e:split} (and taking their maximum) gives
\begin{equation}\label{e:coord-cuts}
  p_s\ \ge\ t-\frac{r}{2}+\Bigl|a(A_s)-\frac{r}{2}\Bigr|\ \ge\ \frac{r}{2},\qquad
  p(H_z)\ \ge\ a(H_z),
\end{equation}
where the second inequality applies \eqref{e:misses} to $H_z$ (which excludes $l$ since $h(l)=0$).
Now integrate $p_s$ over $s\in(0,\Delta)$ and $p(H_z)$ over $z\in(0,\infty)$ edge by edge: an
internal edge $e$ crosses $A_s$ on an interval of length $|\Delta_e q|$ and crosses $H_z$ on an
interval of length $|\Delta_e h|$, while each external endpoint $u_i$ belongs to $H_z$ on
$(0,h(u_i))$. Thus
\[
  \int_0^{\Delta}p_s\,ds = \sum_{e\in E(U)}y_e|\Delta_e q|,\quad
  \int_0^{\infty}p(H_z)\,dz = \sum_{e\in E(U)}y_e|\Delta_e h|,\quad
  \int_0^{\infty}a(H_z)\,dz = \sum_i y_i h(u_i).
\]
On the other hand, averaging the two rooted weighted distance sums at $l\in P$ and $w\in P$ gives
\[
  \min_{v\in P}\sum_i y_i\,d(u_i,v)
  \ \le\ \frac12\sum_i y_i\bigl(d(l,u_i)+d(w,u_i)\bigr)
  \ =\ \frac{r\Delta}{2}+\sum_i y_i h(u_i).
\]
Subtracting this from $\sum_{e\in E(U)}y_e d_e$ in \eqref{e:slack} produces the coarea inequality:
\begin{equation}\label{e:coarea}
  \int_0^{\Delta}\Bigl(p_s-\frac{r}{2}\Bigr)\,ds
  + \int_0^{\infty}\bigl(p(H_z)-a(H_z)\bigr)\,dz
  + \sum_{e\in E(U)}y_e\bigl(d_e-|\Delta_e q|-|\Delta_e h|\bigr)\ \le\ S .
\end{equation}
All three terms on the left are nonnegative by \eqref{e:coord-cuts} and $|\Delta_e q|+|\Delta_e h|
\le d_e$. Intuitively, \eqref{e:coarea} tells us three things at once: almost every horizontal
slice $q=s$ has crossing capacity near $r/2$; almost every vertical slice $h=z$ has crossing
capacity near its enclosed external capacity; and almost all residual cost travels monotonically in
$(q,h)$.

\begin{lemma}[All terminals hug the axis]\label{l:height}
Every terminal $v\in P$ satisfies $h(v)\le 300 S$.
\end{lemma}

\begin{proof}
If $\Delta=0$ then $h(v)=0$ for all $v\in P$. Assume $\Delta>0$, fix $\sigma=1/100$, and consider
any level $z\in(0,\Delta/2)$. Set $A=\{q<z\}$, $B=\{q>\Delta-z\}$ (disjoint from $A$), and
$H'=H_z$. By Markov's inequality applied to the three integrals
$\int_0^{\Delta/2}(p_z-r/2)\,dz$, $\int_0^{\Delta/2}(p_{\Delta-z}-r/2)\,dz$, and
$\int_0^{\Delta/2}(p(H_z)-a(H_z))\,dz$---whose sum is at most $S$ by \eqref{e:coarea}---outside an
exceptional set of levels $z\in(0,\Delta/2)$ of total measure at most $3S/\sigma=300S$, we
simultaneously have
\[
  p(A)\le\frac{r}{2}+\sigma,\qquad p(B)\le\frac{r}{2}+\sigma,\qquad p(H')\le a(H')+\sigma .
\]
Call such a level $z$ \emph{admissible}. At an admissible $z$, \eqref{e:coord-cuts} implies
$|a(A)-r/2|\le \sigma+(r-t)<\sigma$ and similarly $|a(B)-r/2|<\sigma$ (as $r<t$). Because $A$ and
$B$ are disjoint, $a(A)+a(B)\ge r-2\sigma$, so the region outside $A\cup B$ carries at most
$2\sigma$ of external capacity:
\[
  a\bigl(U\setminus(A\cup B)\bigr)\ \le\ 2\sigma .
\]

Decompose $H'$ into the three disjoint pieces $C=A\cap H'$, $C'=B\cap H'$, and
$F'=H'\setminus(A\cup B)$. Because $l\in A\setminus H'$ and $w\notin A\setminus H'$, the set
$A\setminus H'$ splits $P$, so \eqref{e:split} gives $p(A\setminus H')+a(A\setminus H')\ge t>r$.
Meanwhile $p(A)+a(A)\le (r/2+\sigma)+(r/2+\sigma)=r+2\sigma$. Subtracting the upper bound for $A$
from the lower bound for $A\setminus H'$ and expanding
$p(A\setminus H')-p(A)=y(C,A\setminus H')-y(C,U\setminus A)$ and $a(A\setminus H')-a(A)=-a(C)$
gives
\[
  y(C,A\setminus H')\ \ge\ a(C)+y(C,U\setminus A)-2\sigma .
\]
By symmetry, $y(C',B\setminus H')\ge a(C')+y(C',U\setminus B)-2\sigma$. Now observe that every edge
leaving $H'$ comes from $C$, $C'$, or $F'$, and $C$ is separated from $A\setminus H'$ while $C'$ is
separated from $B\setminus H'$, so
\[
  p(H')\ \ge\ y(C,A\setminus H')+y(C',B\setminus H')+y(F',U\setminus H').
\]
Combining this with $p(H')\le a(H')+\sigma = a(C)+a(C')+a(F')+\sigma$ and the two lower bounds
above cancels $a(C)$ and $a(C')$, leaving
\[
  y(C,U\setminus A)+y(C',U\setminus B)+y(F',U\setminus H')\ \le\ a(F')+5\sigma .
\]
Every edge leaving $F'$ either goes to $C$ (and thus lies in $y(C,U\setminus A)$ since $F'$ is
disjoint from $A$), or goes to $C'$ (lying in $y(C',U\setminus B)$), or leaves $H'$ altogether
(lying in $y(F',U\setminus H')$). Therefore $p(F')$ is bounded by the left-hand side! Since
$F'\subseteq U\setminus(A\cup B)$ has $a(F')\le 2\sigma$, we conclude
\[
  p(F')+a(F')\ \le\ 2a(F')+5\sigma\ \le\ 9\sigma\ =\ \frac{9}{100}\ <\ t .
\]
Because $F'$ misses $l$, \eqref{e:split} forbids $F'$ from containing any terminal of $P$. Yet by
\eqref{e:term-height}, every terminal $v\in P$ with $h(v)>z$ automatically has $z<q(v)<\Delta-z$
and therefore lies in $F'$. Consequently, no terminal can have height above any admissible
$z\in(0,\Delta/2)$. Since the non-admissible levels in $(0,\Delta/2)$ have measure at most $300S$
and every terminal has $h(v)\le\Delta/2$, every terminal satisfies $h(v)\le 300S$.
\end{proof}

\subsection{Cutting away high vertices and terminal-free intervals}\label{s:cut}

First cut off the top of $U$. By \eqref{e:coarea} and \cref{l:height}, the integral of
$p(H_z)-a(H_z)$ over $z>300S$ is at most $S$, so the set of levels above $300S$ where
$p(H_z)-a(H_z)>\lambda$ has measure at most $S/\lambda$. Hence we can pick a general-position
height cutoff $z_*$ satisfying
\[
  \max_{v\in P}h(v)\ <\ z_*\ \le\ 300S+\frac{2S}{\lambda}+\lambda Y,\qquad
  p(H_{z_*})-a(H_{z_*})\ \le\ \lambda .
\]
Delete $H_{z_*}$ from $U$. Every original internal edge crossing from a surviving vertex into
$H_{z_*}$ now counts as an external edge of the remaining vertex set $U'=U\setminus H_{z_*}$ at
its original capacity. The new total external capacity is
\[
  r'\ =\ r - a(H_{z_*}) + p(H_{z_*})\ \le\ r+\lambda\ <\ 2 .
\]
Because $H_{z_*}$ contains no terminal, every subset $X\subseteq U'$ that splits $P$ still has
internal plus new-external cut capacity at least~$t$ (simply placing the deleted part $H_{z_*}$ on
the far side of the cut in $U$).

Next, slice horizontally. Call a general-position level $s\in(0,\Delta)$ \emph{good} if
$p_s-r/2\le\lambda$; by \eqref{e:coarea}, the bad levels have total length at most $S/\lambda$.
After deleting $H_{z_*}$, the internal capacity crossing a good level $s$ inside $U'$ is at most
$p_s\le r/2+\lambda < 1+\lambda$. Applying the cut condition to $A_s\cap U'$ and $U'\setminus A_s$
shows that each side of a good level already carries external capacity (within $U'$) at least
$t-(1+\lambda)=1-2\lambda$ and at most $r'-(1-2\lambda)\le 1+2\lambda$.

Between every pair of consecutive distinct terminal abscissae $q(v_1)<q(v_2)$ that contain at least
one good level between them, pick one good level in the leftmost good interval and one in the
rightmost good interval (or two good levels inside the single good interval if there is only one),
cut at both, and discard the terminal-free gap between them. By placing each cut within distance
$\lambda Y/(4|P|)$ of its adjacent bad interval or terminal abscissa, the total width of all
retained good intervals is kept at most $\lambda Y$. Discard any terminal-free piece; the surviving
connected pieces carrying terminals are the \emph{strips} $V_1,V_2,\dots$ (\cref{f:strip}). (If
$\Delta=0$ or no good level exists, treat all of $U'$ as one strip.)

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.96cm,y=.96cm,>=Latex,font=\small]
 \fill[tint] (0,0) rectangle (3.1,1.67);
 \fill[tint] (4.25,0) rectangle (8.15,1.67);
 \fill[tint] (9.85,0) rectangle (13,1.67);
 \fill[black!6] (0,1.67) rectangle (13,2.55);
 \draw[->,quiet] (-.15,0)--(13.6,0) node[right]{$q$};
 \draw[->,quiet] (0,-.12)--(0,2.85) node[above]{$h$};
 \draw[densely dashed,rust] (0,1.67)--(13,1.67);
 \node[left,rust] at (0,1.67){$z_*$};
 \foreach \x in {3.1,4.25,8.15,9.85}{\draw[ocean,thick] (\x,0)--(\x,1.67);}
 \foreach \x/\y in {0/0,1.75/.78,2.65/.38,4.6/.45,5.5/1.05,7.85/.46,10.32/.58,11.8/.92,13/0}
     {\fill[ink] (\x,\y) circle (2pt);}
 \foreach \x/\y in {1/.38,3.58/.96,5.98/2.08,7/.25,8.54/.28,9.48/1.27,11.18/2.16}
     {\draw[quiet,fill=white] (\x,\y) circle (1.85pt);}
 \node[below] at (0,-.05){$l$};
 \node[below] at (13,-.05){$w$};
 \node[below,ocean] at (1.6,-.05){$V_1$};
 \node[below,ocean] at (6.2,-.05){$V_2$};
 \node[below,ocean] at (11.3,-.05){$V_3$};
 \node[quiet] at (3.2,2.12){deleted: above height cutoff $z_*$};
 \node[quiet,rotate=90,font=\tiny] at (9.0,.84){discarded gap};
\end{tikzpicture}
\caption{The two residual coordinates $(q,h)$. Solid dots are terminals, hollow dots non-terminals.
Every final growth component lies completely inside one region because tight edges have zero
residual cost. Within each shaded strip $V_i$, only internal edges may be bought; edges crossing
the vertical interfaces or the top cutoff $z_*$ count as external to $V_i$.}
\label{f:strip}
\end{figure}

Let $P_i=V_i\cap P$ be the terminal set of strip $V_i$, let $r_i$ be its total external capacity
(counting the vertical interfaces and edges leaving $U'$), and let $p_i(\cdot),a_i(\cdot)$ denote
internal and external cut capacities for $V_i$. Each inner strip has two vertical interfaces (each
contributing at most $1+\lambda$) and inherits at most $r'-2(1-2\lambda)\le 5\lambda$ of external
capacity from $U'$, giving $r_i\le 2+7\lambda$; an end strip has one interface ($\le 1+\lambda$)
and external capacity from $U'$ at most $r'-(1-2\lambda)\le 1+3\lambda$, giving $r_i\le 2+4\lambda$
(and with no vertical cuts, $r_i=r'<2$). Hence for every strip $V_i$,
\begin{equation}\label{e:strip}
\begin{gathered}
 f(P_i)=0,\qquad r_i\le 2+7\lambda,\\
 p_i(X)+a_i(X)\ge t,\qquad p_i(X)\ge t-\frac{r_i}{2}\ge 1-5\lambda
   \qquad (X\subseteq V_i\text{ splits }P_i).
\end{gathered}
\end{equation}
Here $f(P_i)=0$ holds because every final growth component is constant in $(q,h)$ and therefore
lies wholly inside or wholly outside $V_i$, so $V_i$ is a union of final zero-set components. The
cut lower bounds follow by placing $U\setminus V_i$ on the far side of $X$ (and symmetrically of
$V_i\setminus X$). Consequently, each strip $V_i$ is an independent feasible subproblem, and taking
the union of feasible solutions across all strips yields a feasible solution on $U$.

Now bound the residual cost remaining inside the strips. Let $R_i=\sum_{e\in E(V_i)}y_e d_e$. Every
edge $e\in E(V_i)$ has both abscissae inside the retained interval of $V_i$ (total retained width
across all strips is at most $S/\lambda+\lambda Y$, namely the bad levels plus the retained good
intervals) and both ordinates in $[0,z_*]$. Summing $d_e=|\Delta_e q|+|\Delta_e h|+(d_e-|\Delta_e
q|-|\Delta_e h|)$ over all internal edges of all strips, using the three terms of \eqref{e:coarea}
together with the baseline $r/2$ along the retained horizontal width and the baseline $a(H_z)\le r$
along $z\in[0,z_*]$, we get
\begin{equation}\label{e:reswidth}
  \sum_i R_i
  \ \le\ S + \frac{r}{2}\Bigl(\frac{S}{\lambda}+\lambda Y\Bigr) + r z_*
  \ \le\ S + \Bigl(\frac{S}{\lambda}+\lambda Y\Bigr) + 2\Bigl(300S+\frac{2S}{\lambda}+\lambda Y\Bigr)
  \ \le\ 10\lambda Y ,
\end{equation}
using $r<2$ and $S\le 3\lambda^6 Y$ from \eqref{e:tight}.

Let $Y_i$ be the total active time of all growth components whose final component lies in $V_i$,
and $E_i$ their contribution to $E_0$. Since every final component containing terminals lies in a
unique strip, $\sum_i Y_i = Y$ and $\sum_i E_i\le E_0$. Every edge inside $E(V_i)$ collected dual
load only from active sets inside $V_i$ (and we no longer have to pay for loads on edges leaving
$V_i$), so the internal capacity cost $I_i=\sum_{e\in E(V_i)}y_e c_e$ satisfies
\begin{equation}\label{e:stripcost}
  \sum_i Y_i = Y,\qquad \sum_i E_i \le E_0,\qquad I_i \le 2Y_i + E_i + R_i .
\end{equation}

\begin{lemma}[The largest terminal MST edge is cheap]\label{l:stripmst}
In the internal shortest-path metric of strip $V_i$ under the current edge costs $c_e$, let $p_i^*$
be the largest edge weight of a minimum spanning tree on $P_i$, and let $D_i^*=\max_{C\subseteq V_i}
D_C$ over the final growth components $C\subseteq V_i$ containing terminals. Then
\[
  p_i^*\ \le\ \frac{R_i}{t-r_i/2} + 4D_i^*,\qquad \sum_i p_i^*\ \le\ 20\lambda Y .
\]
\end{lemma}

\begin{proof}
First, we show that inside any final component $C\subseteq V_i$ containing terminals, every vertex
$v\in C$ lies at original-cost distance at most $D_C$ from some terminal in $C$. For each $v\in C$,
let $s_v\in[0,D_C]$ be the first time $v$ belongs to a growth component containing at least one
terminal; before $s_v$, the component of $v$ is terminal-free and hence inactive, so $v$ pays no
dual load before $s_v$. We prove by induction on merger events that at time $s$, every vertex $w$
that has joined a terminal-containing component by time $s$ is at original-cost distance at most
$s$ from some terminal in its component. At $s=0$, every tight edge has cost~$0$, so the claim
holds trivially. At an event time $s>0$, suppose a tight edge $e=vu$ attaches a previously
terminal-free component (containing $u$) to a vertex $v$ already reached by a terminal at time
$s_v\le s$. By the induction hypothesis, $v$ is at distance at most $s_v$ from a terminal. Since
$v$ could be active only during $[s_v,s]$ and $u$ was inactive throughout $[0,s)$, the tight edge
$vu$ collected dual load at most $s-s_v$, so $c_{vu}\le s-s_v$. Every tight edge inside the
terminal-free component of $u$ had cost~$0$, so every vertex in that component is now at distance
at most $s_v+(s-s_v)=s$ from a terminal! (Simultaneous mergers at time $s$ are handled in one step
by taking connected components of tight edges.) Setting $s=D_C$ proves the claim. In particular,
every tight edge inside $C$ collected at most $2D_C$ of load and hence has cost at most $2D_C$.
Walking along a spanning tree of tight edges of $C$ and mapping every vertex to its nearest
terminal within $D_C\le D_i^*$ connects all terminals of $C$ using terminal-to-terminal jumps of
original cost at most $D_i^* + 2D_i^* + D_i^* = 4D_i^*$.

Second, fix any terminal $v_0\in P_i$ and integrate the cut bound $p_i(\{w\in V_i: d_{V_i}(w,v_0)>z\})
\ge t-r_i/2$ of \eqref{e:strip} over $z$ up to the maximum residual distance from $v_0$ to another
terminal of $P_i$: this shows that every pair of terminals in $P_i$ has internal residual distance
at most $R_i/(t-r_i/2)$. Consider a shortest residual path $\pi$ in $V_i$ between any two terminals
of $P_i$, and decompose $\pi$ into maximal segments running between consecutive visits to
terminal-containing final components. Along any such segment, every interior vertex lies in a
terminal-free final component and therefore paid zero dual load; only the two endpoint edges leaving
and entering terminal-containing final components could collect load, each at most $D_i^*$. Thus
the original length of that segment exceeds its residual length by at most $2D_i^*$. Extending its
two endpoints inside their respective final components to terminals adds at most $D_i^*$ at each
end. Hence every pair of terminals in $P_i$ is joined by a chain of terminal-to-terminal paths,
each of original cost at most $R_i/(t-r_i/2)+4D_i^*$ (with jumps inside any final component at most
$4D_i^*$). By the cycle property of MSTs, $p_i^*\le R_i/(t-r_i/2)+4D_i^*$. Summing over $i$ using
$t-r_i/2\ge 1-5\lambda>2/3$, \eqref{e:reswidth}, \eqref{e:tight}, and $\sum_i D_i^*\le\sum_C D_C$
yields $\sum_i p_i^*\le \frac32(10\lambda Y)+4(6\lambda^5 Y)\le 20\lambda Y$.
\end{proof}

\subsection{Selecting a representative strip and scaling}\label{s:chosen}

Inside each strip $V_i$, the algorithm keeps the ordinary Goemans--Williamson forest restricted to
the final components in $V_i$ (which has cost at most $2Y_i$) together with every strip candidate
constructed in \crefrange{s:paths}{s:finish}, and lets $F_i\le 2Y_i$ be the least cost found.
Because solutions across strips combine independently, $C_0\le\sum_i F_i$, whence
$\sum_i(2Y_i-F_i)\le 2Y-C_0\le 12\lambda^5 Y$ by \eqref{e:tight}. Combining \eqref{e:tight},
\eqref{e:reswidth}, \eqref{e:stripcost}, and \cref{l:stripmst} gives
\[
  \sum_i\Bigl((2Y_i-F_i)+E_i+R_i+p_i^*+\sum_{C\subseteq V_i}D_C\Bigr)
  \ \le\ (12\lambda^5+3\lambda^6+10\lambda+20\lambda+6\lambda^5)\,Y
  \ <\ 100\lambda Y .
\]
Averaging over the strips with $Y_i>0$ (weighted by $Y_i/Y$), there exists at least one strip $V_i$
with $Y_i>0$ satisfying
\begin{equation}\label{e:chosen}
  (2Y_i-F_i)+E_i+R_i+p_i^*+\sum_{C\subseteq V_i}D_C\ \le\ 100\lambda Y_i .
\end{equation}
From here through \cref{s:finish}, we fix one such strip in the analysis and write $Y_\ma=Y_i$,
$F=F_i$, and $P=P_i$. (The algorithm simply runs every construction below in \emph{every} strip,
never needing to know which strip satisfies \eqref{e:chosen}.)

\paragraph{Shrinking the support and normalizing cuts to two.}
For the capacity-based constructions only---distances and edge purchases continue to use the entire
induced subgraph of the strip, so \cref{l:stripmst} is unaffected---choose an inclusionwise minimal
subset $V_i'\subseteq V_i$ containing $P$ that minimizes its leaving capacity $y(\delta V_i')$
(computed by one minimum cut). Treat $V_i\setminus V_i'$ as exterior (background-coloured) in all
subsequent capacity tests. The leaving capacity can only decrease (so still $\le 2+7\lambda$),
\eqref{e:strip} continues to hold on $V_i'$, and the positive-capacity subgraph induced on $V_i'$
is connected (two components containing terminals would each have leaving capacity at least $t$,
totaling $2t>2+7\lambda$, and a terminal-free component would violate minimality).

Finally, multiply every retained capacity on $V_i'$ (including its leaving capacity) by the common
factor $2/t = 2/(2-\lambda) > 1$. By \cref{l:grid-preserve}(i), all three valid inequality
families remain valid; this scales the unit capacity uniformly without changing the evenness of the
multiplicity of each edge. Write $r$ for the rescaled leaving capacity of $V_i'$ and $W$ for its
rescaled internal capacity cost. Using $2/t = 1 + \lambda/(2-\lambda) \le 1+\lambda$ and
\eqref{e:stripcost}--\eqref{e:chosen}, we obtain
\begin{equation}\label{e:stripW}
  \text{every cut splitting }P\text{ has capacity}\ \ge 2,\qquad
  r\ \le\ 2+12\lambda,\qquad
  W\ \le\ (2+110\lambda)Y_\ma .
\end{equation}
We store the primal--dual growth history of this strip; it sits untouched until the final
contradiction in \cref{s:finish}.

\section{Terminal Paths, Price Schedule, Private Cores, and Directed Loss}\label{s:paths}

We now work inside the chosen strip, where every cut splitting $P$ has capacity at least~$2$, the
boundary capacity is $r\le 2+12\lambda$, and $W\le(2+110\lambda)Y_\ma$. In this section we eliminate
all non-terminal vertices to turn the capacity into a family of physical terminal-to-terminal
trails, organize their costs via Kruskal's bottleneck hierarchy, eliminate cheap $3$-stars by
prepurchase, group the trails using a carefully scheduled two-scale rounding, carve out pairwise
disjoint physical \emph{cores} for the groups, and define the directed edge loss inside each core.

\subsection{Even splitting off and the Kruskal price identity}\label{s:split}

Identify everything outside the shrunk support $V_i'$ into a single outside node $o$. Counted in
units of the common capacity quantum $\frac{2}{t(q_0-m)}$, every vertex (including $o$) has even
degree, so the multigraph is Eulerian and hence has no bridge. Eliminate every vertex outside
$P\cup\{o\}$ one by one via Mader's edge-splitting theorem~\cite{Mader78,LauYung13}, which
preserves all pairwise edge connectivities among the remaining vertices. Because every splitting
step preserves even degrees, the graph stays Eulerian and bridgeless throughout, guaranteeing an
admissible splitting pair at every step; a polynomial-time implementation tests candidate pairs of
incident units by minimum-cut checks on the remaining vertex pairs. Whenever two parallel units
collapse into a self-loop, we discard the loop and record the closed trail it traced.

Each surviving unit corresponds to a physical trail (which may revisit vertices):
\begin{itemize}[leftmargin=1.8em]
\item a \emph{terminal path} $A$ connects two distinct terminals in $P$, with capacity $m_A$ and
  original physical length $c_A$;
\item an \emph{access path} connects $o$ to a terminal in $P$;
\item all discarded loops are \emph{closed trails} (including trails running from $o$ back to $o$).
\end{itemize}
Only internal edge lengths inside $V_i'$ are ever charged, and purchased connections never route
through $o$. Let $H^-$ be the resulting capacity multigraph on $P\cup\{o\}$ formed by the terminal
and access paths. Before splitting, every cut separating $o$ from any terminal $v\in P$ had
capacity at least $\min\{2,r\}$ (at least~$2$ if it splits $P$ by \eqref{e:stripW}, and at least
$r$ if it encloses all of $P$ by minimality of $V_i'$). Since splitting preserves pairwise
connectivities, the total access capacity $r_0=H^-(\delta o)$ satisfies $r_0\ge\min\{2,r\}$, and
hence
\begin{equation}\label{e:tether}
  0\ \le\ r-r_0\ \le\ (r-2)_+\ \le\ 12\lambda ,
\end{equation}
while every nonempty proper subset $X\ssub P$ still satisfies $H^-(\delta X)\ge 2$. Adding a single
\emph{virtual link} of capacity $(2-r_0)_+$ between $o$ and an arbitrary terminal yields a graph
$H$ in which \emph{every} nontrivial cut (including $\delta o$) has capacity at least~$2$ and
$H(\delta o)=\max\{2,r_0\}\le 2+12\lambda$. The virtual link is used strictly for cut counting
(and \cref{l:table}) and is never bought.

\paragraph{The bottleneck hierarchy and price identity.}
Equip $P$ with the internal shortest-path metric of the entire strip (allowing zero-cost links
between terminals that have already been paid for and identified). Identify any terminals at
distance~$0$, calling the resulting equivalence classes \emph{sites}; each site inherits the value
of $f$ on its original terminal preimage and remains in the hierarchy even if its requirement value
becomes~$0$ (and since $V_i$ is a disjoint union of inactive final growth components, $f(P)=0$). Running Kruskal's algorithm on the sites---merging all pairs at the same edge weight
simultaneously---produces a merge tree whose leaves are the sites. Each internal node
(block) $B$ has $k_B\ge 2$ children and a merge price $p_B>0$; leaves have price~$0$. The price
$p(a,b)$ of the lowest common ancestor of two sites $a,b$ is the minimum over all chains from $a$
to $b$ of the maximum step length (their \emph{bottleneck}), which satisfies the ultrametric
(strong triangle) inequality $p(a,c)\le\max\{p(a,b),p(b,c)\}$. For each terminal path $A$ with
endpoints $a,b$, write $p_A=p(a,b)$ (with $p_A=0$ if $a,b$ are already identified).

Write $r^-_D=H^-(\delta D)$ (including access links) for the boundary capacity of any block $D$,
and $L=\sum_B(k_B-1)p_B$ for the current terminal MST cost. Assigning every terminal path $A$ to
the lowest common ancestor $B$ of its two endpoints yields the exact identity:
\begin{equation}\label{e:kr}
  \sum_A m_A p_A - L\ =\ \Bigl(1-\frac{r_0}{2}\Bigr)p_{\mathrm{root}}
     + \frac{1}{2}\sum_{D\ne\mathrm{root}}\bigl(p_{\parn(D)}-p_D\bigr)\bigl(r^-_D-2\bigr).
\end{equation}
Indeed, a terminal path belongs to node $B$ precisely when its endpoints lie in two distinct
children of $B$, so the total capacity of terminal paths charged to $B$ is
$\frac12\bigl(\sum_{D\text{ child of }B}r^-_D - r^-_B\bigr)$. Summing against $p_B$ over all
internal nodes $B$ and using $p_D=0$ for leaves and $r^-_{\mathrm{root}}=r_0$:
\begin{align*}
  \sum_A m_A p_A - L
  &= \frac12\sum_B p_B\sum_{D\text{ child of }B}(r^-_D-2) + \sum_B(k_B-1)p_B
     - \frac12\sum_B p_B(r^-_B-2) - L \\
  &= \frac12\sum_{D\ne\mathrm{root}}p_{\parn(D)}(r^-_D-2)
     - \frac12\sum_{D\ne\mathrm{root}}p_D(r^-_D-2) - \frac12 p_{\mathrm{root}}(r_0-2),
\end{align*}
which is \eqref{e:kr}.

Initially $p_{\mathrm{root}}=p_i^*$, $c_A\ge p_A$ for every terminal path, and $r^-_D\ge 2$ for
every non-root block $D$. Because the terminal MST itself is a feasible solution on the strip, we
have $F\le L$. By \eqref{e:kr}, \eqref{e:tether}, \eqref{e:chosen}, and \eqref{e:stripW},
\begin{equation}\label{e:lowerW}
  W\ \ge\ \sum_A m_A p_A\ \ge\ L - \Bigl(\frac{r_0}{2}-1\Bigr)_+ p_i^*
   \ \ge\ F - 6\lambda p_i^*\ \ge\ (2-101\lambda)Y_\ma .
\end{equation}
Thus $L$, $F$, and $W$ are all within $O(\lambda W)$ of $2Y_\ma$, and any feasible strip candidate
costing $(1-\alpha)W$ for a fixed $\alpha>0$ will contradict \eqref{e:chosen}.

\subsection{Three-terminal prepurchases}\label{s:prepurchase}

To prevent physical trails of different groups from passing close to each other far away from
terminals, we eliminate all cheap Steiner $3$-stars. For any three distinct sites $x_1,x_2,x_3$,
the ultrametric inequality forces their three pairwise bottlenecks in nondecreasing order to have
the form $a,b,b$ with $0<a\le b$. Whenever there exist three sites with bottlenecks $a,b,b$ and a
physical vertex $v$ of the strip whose shortest-path distances to the three sites satisfy
\[
  \dist(v,x_1)+\dist(v,x_2)+\dist(v,x_3)\ <\ (1-\gamma)(a+b),
\]
we buy those three shortest paths, add zero-cost edges solely between $x_1,x_2,x_3$ (identifying
them into one site), and update the shortest-path metric and bottleneck hierarchy. Earlier
zero-cost identifications may be used freely. Notice three clean properties:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Identifying $x_1,x_2,x_3$ drops the terminal MST cost by \emph{exactly} $a+b$: at every
  threshold below $a$ the number of connected components drops by~$2$, on $[a,b)$ it drops by~$1$,
  and at $b$ and above it is unchanged; taking the shortest-path closure changes no bottleneck.
\item Testing only physical vertices $v$ as centres suffices: along any physical edge, the distance
  to a fixed site is the minimum of two affine functions (hence concave), so the sum of three
  distances is concave along every edge and attains its minimum at an endpoint.
\item Each prepurchase strictly reduces the number of sites by~$2$, so at most $|P|/2$ rounds occur.
\end{enumerate}

After each prepurchase, record the feasible candidate consisting of all prepurchases bought so far
plus the remaining terminal MST. Let $c_\pre$ be the final prepurchase cost, $L_*$ the final MST
cost, and $p_*$ its largest edge weight ($p_*\le p_i^*$). Since each prepurchase saves at least
$\gamma$ times the drop in MST cost, the final candidate costs at most $L-\gamma(L-L_*)$, which
must be at least $F$; hence $\gamma(L-L_*)\le L-F$ and $c_\pre\le L-L_*$. Defining the total
post-prepurchase slack
\[
  D_*\ :=\ W - L_* + \Bigl(\frac{r_0}{2}-1\Bigr)_+ p_* ,
\]
combining \eqref{e:chosen}, \eqref{e:stripW}, and \eqref{e:lowerW} yields
\begin{equation}\label{e:smallD}
  D_* + c_\pre + p_* + |W-F| + |W-L_*| + \sum_{C\subseteq V_i} D_C
  \ \le\ 10^4\,\frac{\lambda}{\gamma}\,W\ \le\ \gamma^{90}W .
\end{equation}
In particular $L_*>0$, so at least two sites remain. Writing $\ell_A=c_A-p_A\ge0$ for the
\emph{metric slack} of terminal path $A$ (still priced along its original trail) and $Z_{\mathrm{end}}$
for the total internal capacity cost of all access paths and closed trails, \eqref{e:kr} on the
post-prepurchase sites implies $D_*\ge0$ and
\begin{equation}\label{e:Dpay}
  \sum_A m_A\ell_A + Z_{\mathrm{end}}
  + \frac12\sum_{D\ne\mathrm{root}}\bigl(p_{\parn(D)}-p_D\bigr)\bigl(r^-_D-2\bigr)
  \ \le\ D_* .
\end{equation}
Observe the payoff of \cref{s:strip}: the entire internal cost $Z_{\mathrm{end}}$ of all access
paths and closed trails is paid off in full right here, inside $D_*\le\gamma^{90}W$.

From this point forward, $\dist(\cdot,\cdot)$ denotes the current shortest-path distance in the
strip (using the prepurchased zero-cost edges), and $d(v)=\min_{x\in P}\dist(v,x)$ denotes the
distance from a physical point $v$ to the nearest site. (The residual metric of \cref{s:strip} is
never used again.)

\subsection{Two-scale price rounding and path grouping}\label{s:schedule}

We now round the bottleneck merge prices and group the terminal paths. Before giving the formulas,
let us explain the \emph{ordering subtlety} that forces a two-scale schedule.

Later, we will colour each \emph{group} of terminal paths as a single monochromatic unit during
colour tests at the merges of our partition tree. For that to work, the two endpoint groups of a
path group must match whole children of the merge being tested. However, rounding nearby prices
together amalgamates merges! For example, suppose sites $a$ and $b$ merge at bottleneck price~$17$,
and site $c$ joins $\{a,b\}$ at price~$18$. Before rounding, all paths from $\{a,b\}$ to $c$ form a
single group; after rounding~$17$ and~$18$ to the same coarse price, the merge has three children
$a,b,c$, and that old group straddles two different child pairs $(\{a\},\{c\})$ and $(\{b\},\{c\})$,
so it can no longer be coloured as a unit at that merge.

Our remedy is to separate the dyadic price bands into \emph{regular bands} (where path grouping
strictly matches the coarse-level children that will later be refined) and rare \emph{buffer bands}
(where grouping remains finer and the entire branch nodes will later be absorbed into exceptional
regions). Furthermore, inside each regular period the rounding resolution degrades gently from high
prices to low prices so that short end segments near terminals cross only a geometrically negligible
weight of lower-band coarse prices (\cref{l:weighted}).

\paragraph{Stage 1: Synchronized microprices.}
Set $m'=1/(2\gamma)$. For every positive bottleneck price $p=2^j(1+x)$ with $j\in\mathbb Z$ and
$x\in[0,1)$, choose a single common shift $v\in[0,1)$ and define the \emph{microprice}
\[
  \bar p\ =\ \frac{2^j}{1-2\gamma}\Bigl(1+\frac{\lfloor m'x+v\rfloor}{m'}\Bigr),
\]
keeping $\bar 0=0$. Check three elementary properties: (i)~$\bar p$ is nondecreasing in $p$;
(ii)~$p\le \bar p\le (1+5\gamma)p$, and any two distinct positive microprices differ by a ratio of
at least $1+\gamma$; (iii)~under a uniform random shift $v\in[0,1)$, $\EE[\lfloor m'x+v\rfloor]=m'x$,
so $\EE[\bar p]=p/(1-2\gamma)$. By linearity of expectation, the last sum of \eqref{e:kr} evaluated
at $\bar p$ has expectation at most $D_*/(1-2\gamma)\le 2D_*$, and amalgamating equal-price merges
leaves it unchanged. As $v$ varies over $[0,1)$, $\bar p$ is piecewise constant with at most
one breakpoint per distinct bottleneck price, so enumerating those breakpoints deterministically
finds a shift $v$ achieving at most $2D_*$.

\paragraph{Stage 2: Dyadic band schedule and coarse prices.}
Recall the constants $K_2=1/\mu=2^{64}$, $L_2=100B_0 K_2$, $T_2=10K_2$, and $n_2=L_2T_2+4L_2$ from
\eqref{e:parameters}. Partition positive microprices into dyadic bands $[2^j,2^{j+1})$. For an
integer phase $q_*\in\{0,\dots,n_2-1\}$, moving from high prices down to low prices, set
\begin{equation}\label{e:schedule}
  a_j\ =\ (q_*-j)\bmod n_2,\qquad
  s_j\ =\ \begin{cases}
    2L_2 - \lfloor a_j/T_2\rfloor, & a_j < L_2 T_2,\\[2pt]
    L_2/2, & a_j \ge L_2 T_2 .
  \end{cases}
\end{equation}
Bands with $a_j<L_2 T_2$ are \emph{regular bands} (note $s_j$ steps down from $2L_2$ to $L_2+1$,
decreasing by~$1$ every $T_2$ dyadic levels), and bands with $a_j\ge L_2 T_2$ (a contiguous run of
$4L_2$ bands per period of length $n_2$) are \emph{buffer bands} (which reset the resolution before
the next regular period begins). Divide each band $[2^j,2^{j+1})$ into $2^{s_j}$ equal half-open
intervals, and define the \emph{coarse price} $\pi(p)$ to be the right endpoint of the interval
containing $\bar p$ (with $\pi(0)=0$). Empty intervals are never listed. Coarse prices preserve
order, and since $p\le\bar p\le(1+5\gamma)p$ and the interval width is $2^{j-s_j}\le 2^{-s_j}\bar p$,
\begin{equation}\label{e:roundprice}
  p\ \le\ \pi(p)\ \le\ \bigl(1+2\cdot 2^{-s_j}\bigr)p ,
\end{equation}
with $\lambda_{\mathrm c}=2^{-L_2/2}$ bounding the worst-case relative rounding step $2^{-s_j}$.

Merging sites at coarse prices produces the \emph{initial hierarchy} $\mathcal B$; from now on,
$p_B$ denotes the coarse price of a branch node $B$ of $\mathcal B$ (or of an equal-price
refinement of $B$). Choose the phase $q_*\in\{0,\dots,n_2-1\}$ to minimize the sum of $(k-1)\bar p$
over all microprice merges landing in buffer bands. Under a uniform phase $q_*$, each band lands in
a buffer with probability $4L_2/n_2 = 4/(T_2+4) < 4/T_2 = 0.4\,\mu$, and amalgamating equal-price
levels preserves the sum of $(k-1)$ over merges inside each band. Using $k_B\le 2(k_B-1)$,
\eqref{e:roundprice}, and $L_*\le(1+\gamma^{90})W$, the optimal phase $q_*$ (found by checking only
the polynomial set of residues at which an occupied band enters or leaves the buffer range) gives
\begin{equation}\label{e:buffer}
  \sum_{B\ \text{an initial branch node in a buffer band}} k_B p_B\ \le\ 10\mu W .
\end{equation}

\paragraph{Fine levels and path groups.}
Define the \emph{fine levels} as follows: inside a regular band, each coarse interval is a fine
level; inside a buffer band, each distinct microprice is its own fine level. Levels are ordered by
the microprice interval order (so no accidental merge occurs at a band boundary), and every coarse
level is a union of consecutive fine levels. Assign every terminal path $A$ with $p_A>0$ to the
\emph{group} $G$ determined by the unordered pair of fine-level children in which its two endpoints
first merge. Let $p_G$ be the maximum original bottleneck $p_A$ in $G$, let $j$ be the dyadic band
of the microprice of $G$, and set
\begin{equation}\label{e:theta}
  (\alpha_G,\theta_G)\ =\
  \begin{cases}
    (2^{-s_j},\ 2^{12-s_j}), & \text{if } G\text{ is in a regular band},\\[2pt]
    (\gamma,\ 2^{-10L_2}), & \text{if } G\text{ is in a buffer band}.
  \end{cases}
\end{equation}
Any two original bottlenecks $p_A,p_{A'}$ in the same group $G$ lie in the same fine level, so
their ratio is at most $1+5\alpha_G$. Crucially: in a regular band, the two fine children of $G$
are literally two coarse-level children of its initial branch node in $\mathcal B$; in a buffer
band, each fine child of $G$ is a union of coarse-level children entering that coarse bin, and the
two unions are \emph{disjoint} (because components entering a coarse bin only merge inside it).

\subsection{Proximity of different groups}\label{s:separate}

Treat each physical edge copy as a continuous interval of length $c_e$, with distinct copies
meeting only at physical vertices. A point $v$ along a terminal path $A$ divides $A$ into two arms
leading to its two endpoints $a_1,a_2\in P$. By the ultrametric inequality, the nearest site to $v$
must have bottleneck at least $p_A$ with at least one of $a_1,a_2$, so the longer arm has length at
least $p_A-d(v)$. Subtracting from $c_A=p_A+\ell_A$ gives the arm bound:
\begin{equation}\label{e:arm}
  d(v)\ \le\ \text{length of the shorter arm of }A\text{ at }v\ \le\ d(v)+\ell_A .
\end{equation}
By the concavity of distances along edges noted in \cref{s:prepurchase}, the three-terminal
stopping condition holds at interior points of edges too, so \eqref{e:arm} and the following lemma
apply at all physical points (vertices and edge interiors).

\begin{lemma}[Proximity of different groups]\label{l:near}
Let $v\in A$ and $w\in A'$ be physical points on terminal paths of two distinct groups. Then
\[
  d(v)\ \le\ 2\dist(v,w)+\ell_A+\ell_{A'}+
  \begin{cases}
    \gamma(p_A+p_{A'}), & p_A\ne p_{A'},\\[2pt]
    6\alpha_G(p_A+p_{A'}), & p_A=p_{A'},
  \end{cases}
\]
where $G$ is either group when $p_A=p_{A'}$ (both lying in the same band). Whenever $p_A\ge p_{A'}$,
the coefficient of $\dist(v,w)$ can be taken to be~$1$.
\end{lemma}

\begin{proof}
Suppose first $p_A>p_{A'}$. We claim that some endpoint $a$ of $A$ has bottleneck at least $p_A$
with both endpoints of $A'$: otherwise each endpoint of $A$ would have bottleneck strictly below
$p_A$ with some endpoint of $A'$, and since the two endpoints of $A'$ have bottleneck $p_{A'}<p_A$,
the ultrametric inequality would connect the two endpoints of $A$ below $p_A$, a contradiction.
Apply the three-terminal stopping condition to $a$ and the two endpoints of $A'$, whose two smaller
pairwise bottlenecks sum to at least $p_A+p_{A'}$. Forming a $3$-star centred at $w$ by following
both arms of $A'$ (total length $c_{A'}$), travelling from $w$ to $v$ (length $\dist(v,w)$), and
following the arm of $A$ from $v$ to $a$ (length at most $c_A-d(v)$, since the other arm has length
at least $d(v)$), we get
\[
  (1-\gamma)(p_A+p_{A'})\ \le\ c_{A'}+\dist(v,w)+c_A-d(v).
\]
Rearranging using $c_A=p_A+\ell_A$ and $c_{A'}=p_{A'}+\ell_{A'}$ yields
$d(v)\le\dist(v,w)+\ell_A+\ell_{A'}+\gamma(p_A+p_{A'})$. If $p_A<p_{A'}$, swap $A$ and $A'$ to
bound $d(w)$ with coefficient~$1$ and combine with $d(v)\le d(w)+\dist(v,w)$.

Now suppose $p_A=p_{A'}$. Since $A$ and $A'$ lie in different groups at the same bottleneck price,
they lie in the same band and share $(\alpha_G,\theta_G)$. We claim that some endpoint $a$ of $A$
has bottleneck at least $p_A/(1+5\alpha_G)$ with both endpoints of $A'$: otherwise each endpoint of
$A'$ would lie in one of the two fine-level children of $A$ (since any two bottlenecks in the same
fine level have ratio at most $1+5\alpha_G$), forcing $A'$ to connect the same pair of fine-level
children as $A$ and hence lie in the same group. Comparing the same $3$-star centred at $w$ against
$(1-\gamma)\bigl(p_{A'}+p_A/(1+5\alpha_G)\bigr)$ yields
\[
  d(v)\ \le\ \dist(v,w)+\ell_A+\ell_{A'}+\gamma(p_A+p_{A'})+\frac{5\alpha_G}{1+5\alpha_G}p_A
  \ \le\ \dist(v,w)+\ell_A+\ell_{A'}+6\alpha_G(p_A+p_{A'}),
\]
using $\gamma\le\alpha_G$.
\end{proof}

\subsection{Carving out private cores for the groups}\label{s:cores}

First, set aside all terminal paths $A$ with $p_A=0$ or $\ell_A>\gamma p_A$. Since
$c_A = p_A+\ell_A < (1+1/\gamma)\ell_A \le (2/\gamma)\ell_A$ for $\ell_A>\gamma p_A$ (and
$c_A=\ell_A$ for $p_A=0$), \eqref{e:Dpay} shows that their total capacity cost is at most
$2D_*/\gamma$. Call the remaining terminal paths \emph{candidates}. Setting a path aside never
deletes its link from $H^-$ or $H$; it only changes how the path is handled during colour lifting.

For each group $G$ with at least one candidate, let $K_G$ be the physical union of its candidate
trails, and define the $1$-Lipschitz potential
\[
  \phi_G(v)\ =\ \min\bigl\{d(v),\ 1.2\,\theta_G p_G - \dist(v,K_G)\bigr\}.
\]
Choose a threshold $h_G\in[\theta_G p_G,\,1.1\,\theta_G p_G]$ avoiding all vertex values and
piecewise-linear breakpoints of $\phi_G$, and define the \emph{core} of $G$ to be the open
physical neighbourhood $\{\phi_G>h_G\}$ (\cref{f:core}). Taking a slight physical neighbourhood of
$K_G$ rather than $K_G$ itself ensures that foreign trails passing through a shared physical vertex
enter and exit the core cleanly across well-defined boundary points.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[tint,rounded corners=10pt] (1.55,-.62) rectangle (8.45,1.22);
 \draw[ocean,dashed,rounded corners=12pt] (1.1,-.85) rectangle (8.9,1.45);
 \draw[ink,very thick] (0,0) .. controls (2,.9) and (8,.9) .. (10,0);
 \draw[ink,very thick] (0,0) .. controls (3,-1.1) and (7,-1.1) .. (10,0);
 \fill[ink] (0,0) circle (2.6pt) node[left]{$a$};
 \fill[ink] (10,0) circle (2.6pt) node[right]{$a'$};
 \draw[rust,thick] (4.4,1.95) -- (6.9,-1.5);
 \node[rust,anchor=west,font=\footnotesize] at (4.5,2.02){a foreign trail};
 \fill[rust] (4.929,1.22) circle (2.2pt);
 \fill[rust] (6.262,-.62) circle (2.2pt);
 \node[ocean,anchor=east,font=\footnotesize] at (1.05,1.45){threshold band};
 \node[ink,font=\footnotesize] at (3.25,.25){core of $G$};
 \draw[<->,quiet] (0,-1.85)--(1.55,-1.85);
 \node[quiet,font=\footnotesize,anchor=north] at (.78,-1.88){$\le h_G+\ell_A$};
 \draw[<->,quiet] (8.45,-1.85)--(10,-1.85);
 \node[quiet,font=\footnotesize,anchor=north] at (9.22,-1.88){end segment};
\end{tikzpicture}
\caption{Candidate paths of a group $G$ between sites $a,a'$, its core $\{\phi_G>h_G\}$, and the
threshold band $\{\theta_G p_G\le\phi_G\le 1.1\theta_G p_G\}$. Each crossing of the core boundary
by a foreign trail is counted in $b_G$ and equipped with two links to sites $l(v),r(v)$ in the two
fine children of $G$.}
\label{f:core}
\end{figure}

\begin{lemma}[Disjoint cores and bounded foreign crossings]\label{l:cores}
One can choose thresholds $h_G\in[\theta_G p_G,\,1.1\,\theta_G p_G]$ in polynomial time and set
aside a further subset of paths and cores so that the surviving candidates (called \emph{green
paths}) satisfy:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item The cores of all surviving groups (together with their threshold bands
  $\{\phi_G\ge\theta_G p_G\}$) are pairwise disjoint. Each green path crosses the boundary of its
  own core exactly twice, leaving a unique \emph{core segment} and two \emph{end segments}, each of
  length at most $h_G+\ell_A\le 1.2\,\theta_G p_G$.
\item For every surviving core $G$, let $m_G>0$ be the total capacity of its green paths and let
  $b_G$ be the total capacity-weighted number of \emph{foreign crossings} (entries and exits of all
  other trails across the boundary of the core of $G$). Then $b_G\le\chi m_G$.
\item At every foreign crossing point $v$ on the boundary of a surviving core $G$, there exist two
  sites $l(v),r(v)$---one in each fine-level child of $G$---at distance at most $2p_G$ from $v$.
  The total unweighted capacity cost of: (a)~all non-green terminal paths (those set aside),
  (b)~all access paths and closed trails, (c)~all foreign trail portions running inside cores, and
  (d)~the two links from each foreign crossing $v$ to $l(v)$ and $r(v)$ (each at capacity of that
  crossing), sums to at most $2^{-70L_2}W$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Disjointness.} Suppose two distinct groups $G,G'$ had a common point $v$ with
$\phi_G(v)\ge\theta_G p_G$ and $\phi_{G'}(v)\ge\theta_{G'}p_{G'}$. Put
$M'=\max\{\theta_G p_G,\theta_{G'}p_{G'}\}$, so $d(v)\ge M'$. By definition of $\phi_G$, there are
points $v_1\in K_G$ and $v_2\in K_{G'}$ with $\dist(v,v_1)\le 0.2\,\theta_G p_G\le 0.2M'$ and
$\dist(v,v_2)\le 0.2M'$, hence $\dist(v_1,v_2)\le 0.4M'$ and $d(v_1)\ge d(v)-0.2M'\ge 0.8M'$. Let
$v_1\in A$ and $v_2\in A'$; without loss of generality $p_A\ge p_{A'}$ (reversing $G,G'$ if
needed). Applying the coefficient-$1$ form of \cref{l:near} to $(v_1,v_2)$ and noting that
candidates satisfy $\ell_A\le\gamma p_A$ and $\ell_{A'}\le\gamma p_{A'}$:
\begin{itemize}[leftmargin=1.8em]
\item if $p_A>p_{A'}$, then $d(v_1)\le 0.4M'+2\gamma(p_A+p_{A'})\le 0.4M'+4\gamma p_G$; since
  $\gamma=2^{-100L_2}$ and $\theta_G\ge 2^{-10L_2}$, $4\gamma p_G < 0.01\theta_G p_G\le 0.01M'$;
\item if $p_A=p_{A'}$, then $G,G'$ share the same band and $(\alpha_G,\theta_G)$, so
  $d(v_1)\le 0.4M'+14\alpha_G p_G < 0.4M'+0.01\theta_G p_G$ by \eqref{e:theta} (since
  $14\cdot 2^{-12}<0.01$ in a regular band and $14\gamma\ll 2^{-10L_2}$ in a buffer band).
\end{itemize}
In both cases $d(v)\le d(v_1)+0.2M' \le 0.61M'$, contradicting $d(v)\ge M'$.

\emph{Own crossings.} On a candidate path $A$ of $G$, $\dist(v,K_G)=0$, so $\phi_G(v)=\min\{d(v),
1.2\theta_G p_G\}$, and crossing the threshold $h_G\le 1.1\theta_G p_G$ is simply crossing the
level $d=h_G$. At the midpoint of $A$, \eqref{e:arm} gives $\max_{v\in A}d(v)\ge c_A/2-\ell_A =
p_A/2-\ell_A/2 > 1.1\theta_G p_G$, so $A$ crosses $h_G$ at least twice. Because $d$ is
$1$-Lipschitz, the total variation of $d$ along $A$ is at most $c_A=p_A+\ell_A$, while climbing up
to $\max d$ and back down already accounts for $2\max d\ge p_A-2\ell_A$. Letting $N_A(h)$ be the
number of crossings of $d=h$ along $A$, the coarea formula for piecewise-linear functions yields
\[
  \int_0^{\max d}\bigl(N_A(h)-2\bigr)\,dh\ \le\ c_A - 2\max d\ \le\ 3\ell_A .
\]
Whenever $N_A(h)>2$, we have $N_A(h)\le 2(N_A(h)-2)$ and $1\le N_A(h)-2$. Choosing $h_G$ uniformly
in $[\theta_G p_G,1.1\theta_G p_G]$ (width $0.1\theta_G p_G$), for each candidate $A\in G$ the
expectation of $m_A\bigl(p_G N_A(h_G) + c_A\bigr)\ind{\{N_A(h_G)>2\}}$ is at most
\[
  \frac{m_A(2p_G + c_A)\cdot 3\ell_A}{0.1\,\theta_G p_G}\ \le\ \frac{100\,m_A\ell_A}{\theta_{\min}},
\]
using $c_A\le(1+\gamma)p_G$ and $\theta_G\ge\theta_{\min}=2^{-10L_2}$. Summing over all candidates
and using \eqref{e:Dpay} gives total expectation at most $200D_*/\theta_{\min}$. Whenever a
candidate crosses exactly twice, one crossing precedes the midpoint and one follows it, so
\eqref{e:arm} bounds the length of each end segment by $h_G+\ell_A$.

\emph{Foreign crossings.} Suppose a candidate $A'$ of another group $G'\ne G$ meets the threshold
band or core $\{\phi_G\ge\theta_G p_G\}$ at $v$, and let $v_1\in A\subseteq K_G$ satisfy
$\dist(v,v_1)\le 0.2\theta_G p_G$. If $p_A=p_{A'}$, \cref{l:near} gives
$d(v)\le 0.4\theta_G p_G+14\alpha_G p_G < \theta_G p_G$, impossible. Thus $p_A\ne p_{A'}$, and
\cref{l:near} gives
\[
  d(v)\ \le\ 0.4\theta_G p_G + 2\gamma(p_G+p_{A'})\ \le\ 0.5\,d(v) + 2\gamma p_{A'}
\]
(as $0.4\theta_G p_G+2\gamma p_G\le 0.5\theta_G p_G\le 0.5d(v)$), whence $d(v)\le 4\gamma p_{A'}$.
By \eqref{e:arm}, every such point $v$ lies within length $d(v)+\ell_{A'}\le 5\gamma p_{A'}$ of one
of the two ends of $A'$ (total length at most $10\gamma p_{A'}$ per trail $A'$). Because the
threshold bands of different groups are pairwise disjoint, each infinitesimal segment of $A'$ lies
in at most one band, so the total capacity-weighted length of all foreign candidates inside all
threshold bands is at most $10\gamma\sum_{A'}m_{A'}p_{A'}\le 10\gamma W$. The paths initially set
aside, access paths, and closed trails have total capacity cost at most
$2D_*/\gamma+D_*\le 4\gamma^{89}W$ by \eqref{e:smallD}--\eqref{e:Dpay}.

\emph{Choosing the thresholds deterministically.} Since $\phi_G$ is $1$-Lipschitz, a trail segment
of length $L_{\mathrm{band}}$ inside the band of width $0.1\theta_G p_G$ has expected number of
boundary crossings at most $10 L_{\mathrm{band}}/(\theta_G p_G)$. Any candidate of $G$ that crosses
its own threshold more than twice is set aside and all of its crossings are counted as foreign in
$b_G$; let $C_{\mathrm{many}}$ denote the total capacity cost of these multiply-crossing paths.
Summing expectations over all groups $G$ yields
\[
  \EE\Bigl[\sum_G b_G p_G + C_{\mathrm{many}}\Bigr]
  \ \le\ \frac{200D_*}{\theta_{\min}} + \frac{10}{\theta_{\min}}\bigl(10\gamma W+4\gamma^{89}W\bigr)
  \ \le\ 1000\cdot 2^{-90L_2}W ,
\]
using $D_*\le\gamma^{90}W$, $\gamma=2^{-100L_2}$, and $\theta_{\min}=2^{-10L_2}$. Because each
group's contribution depends only on its own $h_G$ and is piecewise constant between finitely many
critical values of $\phi_G$ on the physical segments, minimizing independently over the intervals
between critical values for each $G$ achieves this bound deterministically in polynomial time.

\emph{Discarding overloaded cores.} For every group $G$ with $m_G=0$ or $b_G>\chi m_G$ (recall
$\chi=2^{-10L_2}$), cancel its core and set aside all of its green paths. Since each path has
$c_A\le(1+\gamma)p_G$, the additional capacity cost set aside is at most
\[
  (1+\gamma)\sum_{G:\,b_G>\chi m_G}m_G p_G\ \le\ \frac{1+\gamma}{\chi}\sum_G b_G p_G
  \ \le\ 2000\cdot 2^{-80L_2}W .
\]
No recounting is needed because other surviving cores already counted those trails as foreign. At
each foreign crossing $v$ on the boundary of a surviving core $G$, pick a point $v_1$ on an
original candidate $A\subseteq K_G$ within $0.2\theta_G p_G$ of $v$ and let $l(v),r(v)$ be the two
endpoints of $A$; they lie in the two fine-level children of $G$ and satisfy
$\dist(v,l(v)),\dist(v,r(v))\le 0.2\theta_G p_G + c_A \le 2p_G$ (even if $A$ itself was later set
aside). Adding: (a)~initially set-aside paths ($2D_*/\gamma$), multiply-crossing paths
($C_{\mathrm{many}}$), and cancelled-core paths ($2000\cdot 2^{-80L_2}W$); (b)~access paths and
closed trails ($D_*$); (c)~foreign interior lengths (bounded by $10\gamma W$ plus non-green trails);
and (d)~two foreign links of length $\le 2p_G$ per crossing ($\le 4\sum_G b_G p_G$), the grand total
is well below $2^{-70L_2}W$, proving~(iii).
\end{proof}

\subsection{The oriented core digraph and directed loss}\label{s:dirloss}

We record here one further geometric object built directly on the surviving green cores; we will
use its total loss $J_{\mathrm{dir}}$ when marking bad binary groups in \cref{s:service}, and its
reachability structure in the four-endpoint linking of \cref{s:exchange}.

For each surviving green group $G$ and each of the \emph{two} choices of labelling its two
fine-level children as \emph{left} and \emph{right}, let $d_L(v)$ be the current strip distance
from a physical point $v$ to the chosen left fine child of $G$, and build a directed graph inside
the core of $G$ as follows:
\begin{itemize}[leftmargin=1.8em]
\item Insert every green path of $G$ as directed arcs oriented from its left endpoint to its right
  endpoint: inside the core use the physical core segment, and attach two virtual arcs---one from
  the left site to the core entrance and one from the core exit to the right site---priced by the
  original end-segment lengths and carrying the path's capacity (using dedicated endpoint copies so
  paths cannot switch at a site).
\item Insert every foreign trail segment lying inside the core of $G$ in \emph{both} directions,
  each with that trail's capacity and original segment length.
\end{itemize}
Assign every directed arc $(a,b)$ of length $c_{ab}$ the nonnegative \emph{directed loss}
\begin{equation}\label{e:dirloss}
  w_{ab}\ :=\ c_{ab} - d_L(b) + d_L(a)\ \ge\ 0 ,
\end{equation}
which measures by how much moving along $(a,b)$ falls short of making direct progress away from the
left fine child ($w_{ab}\ge0$ by the triangle inequality for $d_L$). Recording both orientations
ensures that once $G$ lands in a binary node $i$ later, the digraph oriented from $i$'s left child
to $i$'s right child is already included in our global loss bound.

\begin{lemma}[Total directed loss]\label{l:dirloss}
Summing capacity times directed loss $w_{ab}$ over all arcs of all surviving green groups and both
orientations yields
\[
  J_{\mathrm{dir}}\ :=\ \sum_G \sum_{\text{both orientations}}\ \sum_{(a,b)\text{ in core }G} y_{ab}\,w_{ab}
  \ \le\ 100\,\lambda_{\mathrm c}\,W .
\]
\end{lemma}

\begin{proof}
Fix one surviving green group $G$ and one of its two orientations. Along any green path $A$ of
group $G$ from its left site $x_L$ (where $d_L(x_L)=0$) to its right site $x_R$, the directed
losses telescope to $c_A - d_L(x_R)$. Because $x_L$ and $x_R$ lie in different fine-level children
of $G$, the bottleneck between $x_R$ and any site in the left fine child is at least
$p_G/(1+5\alpha_G)$, so $d_L(x_R)\ge p_G/(1+5\alpha_G)$. Meanwhile $c_A\le(1+\gamma)p_G$, so the
total loss along $A$ in this orientation is at most
\[
  c_A - d_L(x_R)\ \le\ \Bigl(1+\gamma-\frac{1}{1+5\alpha_G}\Bigr)p_G\ \le\ 6\alpha_G p_G
  \ \le\ 6\lambda_{\mathrm c} p_G .
\]
For every foreign segment inside the core, the losses in its two opposite directions sum to
$(c_{ab}-d_L(b)+d_L(a))+(c_{ab}-d_L(a)+d_L(b))=2c_{ab}$, and by \cref{l:cores}(iii) the total
capacity cost of all foreign segments inside all cores is at most $2^{-70L_2}W\ll\lambda_{\mathrm c}W$.
Summing over all green paths (using $\sum_G m_G p_G\le W$) and both orientations gives
$J_{\mathrm{dir}}\le 12\lambda_{\mathrm c}W + 4\cdot 2^{-70L_2}W\le 100\lambda_{\mathrm c}W$.
\end{proof}

\section{Lifting a Terminal Colouring Back to the Graph}\label{s:lift}

Every combinatorial test from \cref{s:prepare} onwards is formulated as a colouring of the sites
$P$ inside the terminal graph. However, our valid inequalities \eqref{e:triple} and
\eqref{e:incompat} live on the \emph{physical vertices} of the original graph. After Mader's
splitting eliminated the non-terminal vertices, a cheap terminal cut need not extend cheaply to a
physical vertex cut: two differently coloured terminal paths may share an interior transit vertex
that can take only one colour.

This section constructs the bridge back to the physical graph. Having already isolated pairwise
disjoint cores for the green groups in \cref{l:cores}, we now capture the entire remaining
physical network outside the cores on all near-minimum terminal cuts at once by a single cheap
fractional \emph{connection table} $z$ (\cref{l:table}), weight its connection costs so it also
pays for crossing many hierarchy levels (\cref{l:weighted}), and prove the colouring-lift bound
(\cref{l:colour}). A reader willing to take \cref{l:table,l:weighted} on trust can verify their
proofs in \cref{a:table} and proceed directly to \cref{s:prepare} after reading \cref{s:counting}.

\subsection{A fractional connection table for all near-minimum cuts}\label{s:table}

\begin{lemma}[Covering many cuts at once]\label{l:table}
Let $H$ be a capacity graph of minimum cut at least~$2$, and let $\mathcal N$ be a
family of nontrivial cuts of $H$ of boundary capacity at most $2.2$. Restrict these cuts to an
arbitrary subset $P'$ of designated points (discarding any point not in $P'$). Let $R$ be a
network containing $P'$ together with arbitrary transit vertices, edge capacities $b$,
and edge costs $c\ge0$, and put $Z=c^{\top}b$. Suppose links between designated points in
$P'$ are priced by a pseudometric $\ell$ that does not exceed the shortest-path distance in $R$.
For each restricted cut with designated trace $S\subseteq P'$, let $q_R(S)$ be the minimum cut
capacity in $R$ separating $S$ from $P'\setminus S$. Then one can compute in polynomial time
a nonnegative link table $z$ on $\binom{P'}{2}$ of polynomial support satisfying
\[
  z(\delta S)\ \ge\ q_R(S)\quad\text{for every restricted cut }S,
  \qquad \sum_{uv}\ell(u,v)\,z_{uv}\ \le\ C_{\mathrm p}\,Z ,
\]
where $C_{\mathrm p}=10^6$ is an absolute constant.
\end{lemma}

The full proof and the explicit derivation of $C_{\mathrm p}=10^6$ are given in \cref{a:table}.
Here is the mechanism behind it. By Karger--Stein contraction~\cite{KargerStein96}, a graph of
minimum cut at least~$2$ has only polynomially many cuts of capacity at most $2.2$, so the
minimum-cost fractional covering LP enforcing $z(\delta S)\ge q_R(S)$ has polynomial size and can
be solved directly. Taking any feasible LP dual $u_S\ge 0$ defines a cut metric
$d(a,b)=\sum_S u_S|\ind{S}(a)-\ind{S}(b)|\le\ell(a,b)$ on $P'$. The key structural fact is that
$d$ is the restriction of a \emph{planar} shortest-path metric: by Bencz\'ur and Goemans's
representation of near-minimum cuts strictly below $6/5$ times the minimum cut~\cite{BG08}
(extending the cactus representation of~\cite{DKL76}), each crossing component of cuts is
represented by diagonals of a convex polygon whose dual graph is planar, and different crossing
components glue into each other's atoms like a tree of planar graphs. Planarity supplies a padded
decomposition at every scale~\cite{AGGNT19,KPR93,KRS01}, which lets us randomly map every transit
vertex of $R$ to a nearby designated point in $P'$ with expected $d$-stretch at most
$C_{\mathrm p}=10^6$. Because the preimage of every cut $S$ is a legal cut of $R$, strong LP
duality bounds the optimum table cost by $C_{\mathrm p}Z$. The random mapping is purely an
analysis tool; the algorithm computes $z$ deterministically by solving the LP.

\subsection{The exterior network outside the cores}\label{s:network}

Build the exterior network $R$ as follows. Keep every piece of every internal trail segment that
lies \emph{outside} all surviving cores of \cref{l:cores}, and drop the external edges incident to
$o$. Whenever any trail crosses the boundary of a surviving core, place an \emph{interface point}
on that trail copy. At the two interface points of a green path's own core, attach no extra edge
yet. At every foreign interface point $v$ (on the boundary of a surviving core $G$), attach two
links of capacity equal to that crossing's capacity---one to $l(v)$ and one to $r(v)$---each
priced by the internal strip distance $\dist(v,l(v))$ or $\dist(v,r(v))$ (at most $2p_G$ by
\cref{l:cores}(iii)). If the inner endpoint of an access path happens to lie inside a core, the
colour of that core decides whether its external edge to $o$ crosses colours, while any colour
change along the rest of the access path back to its terminal is counted separately.

Observe that the segments of $R$ fall into two parts:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item the two \emph{end segments} of every surviving green path (each of length at most
  $h_G+\ell_A\le 1.2\,\theta_G p_G$); and
\item all \emph{non-end-segment} parts of $R$---namely the non-green terminal paths, access paths,
  closed trails, and the foreign links at foreign interface points---whose total unweighted
  capacity cost is at most $2^{-70L_2}W$ by \cref{l:cores}(iii).
\end{enumerate}

\subsection{Distance weighting and the first connection table}\label{s:weighted}

Having an unweighted cheap table $z$ is not yet enough: in \cref{s:prepare}, a single link of $z$
whose endpoints sit in different blocks at many nearby hierarchy levels will be charged the parent
price $p_{\parn(D)}$ once at \emph{every} level it leaves, which could far exceed its physical
length. We prevent this by baking the hierarchy-level charge directly into the link price $\ell$
passed to \cref{l:table}.

With $\mathcal B$ the initial coarse-price hierarchy of \cref{s:schedule} and $p_B$ its coarse
prices, define for $v,w\in P$
\[
  d_{\mathcal B}(v,w)=\sum_{D\ne\mathrm{root}}p_{\parn(D)}\bigl|\ind{D}(v)-\ind{D}(w)\bigr|,\qquad
  \ell_{\mathcal B}(v,w)=\dist(v,w)+d_{\mathcal B}(v,w),
\]
where the sum includes the leaves $D=\{x\}$ of $\mathcal B$. Let $\mathcal P$ be the set of
distinct positive coarse prices occurring in $\mathcal B$. Recall that $d(v)$ denotes the current
strip distance from a physical point $v$ to the nearest site in $P$. Weight the length of every
physical curve $Q$ in $R$ by the distance-dependent density
\begin{equation}\label{e:weight}
  w(t)=1+32\sum_{p\in\mathcal P}\ind{[p/16,\,p/8]}(t),\qquad
  \tilde c(Q)=\int_Q w\bigl(d(v)\bigr)\,ds .
\end{equation}
The foreign links of $R$ are weighted along their realizing shortest paths in the strip. Notice
that this weighting is used \emph{solely} inside the LP of \cref{l:table} and in its cost bound;
whenever a link of $z$ is actually purchased later, it pays its original physical distance
$\dist(u,v)$.

\begin{lemma}[Distance weighting]\label{l:weighted}
The function $\ell_{\mathcal B}$ is a pseudometric on $P$ that does not exceed the weighted
shortest-path distance $\tilde c$ in $R$. Under the band schedule \eqref{e:schedule} and the
parameters \eqref{e:parameters}, the total weighted capacity cost of $R$ is at most
$H_0^{-1000}W$.
\end{lemma}

The proof is in \cref{a:weighted}. Intuitively, any physical path joining two sites of original
bottleneck $p_0>0$ must climb to distance at least $p_0/2$ from the sites, passing twice through
every band $[p/16,p/8]$ with $p\le\pi(p_0)\le 2p_0$ and accumulating at least
$2\cdot 32(p/8-p/16)=4p$ of weight, which dominates the at most $2p$ contribution of price $p$ to
$d_{\mathcal B}$. Meanwhile, on the short end segments of a green path in a regular band $j$ (up
to height $h_G\le 1.1\cdot 2^{12-s_j}p_G$), the band schedule \eqref{e:schedule} ensures that
every coarse price $p\le 16h_G$ comes from a band whose resolution exponent has already dropped by
at least $8B_0$ (or from the next period at least $4L_2$ dyadic bands lower), making the weighted
integral converge to at most $2^{-7B_0}p_A$. All non-end-segment parts of $R$ have unweighted cost
at most $2^{-70L_2}W$, which stays negligible even multiplied by the global weight upper bound
$w\le 2^{2L_2+10}$.

\paragraph{The first connection table $z$ and the working graph $\HH$.}
Apply \cref{l:table} to the family $\mathcal N$ of all nontrivial cuts of $H$ of capacity at most
$2.2$, with designated points $P'=P$, link price $\ell_{\mathcal B}$, and network $R$ equipped with
weighted costs \eqref{e:weight}. This produces a polynomial-size connection table
$z$ on $\binom{P}{2}$. Define our working terminal capacity graph
\[
  \HH\ :=\ H + z ,
\]
and write $r_A=\HH(\delta A)$ for the boundary capacity of any terminal set $A\subseteq P$. Since
$z$ has no link incident to $o$, $\HH(\delta o)=H(\delta o)\le 2+12\lambda$. Writing $c(z)$ for
the cost of $z$ under actual physical distances $\dist(u,v)$, the LP connection cost
$\sum_{uv}\ell_{\mathcal B}(u,v)z_{uv}$ equals $c(z)+\sum_{D\ne\mathrm{root}}p_{\parn(D)}
z(\delta D)$, so \cref{l:table} (with $C_{\mathrm p}=10^6$) and \cref{l:weighted} give
\begin{align}
  c(z)+\sum_{D\ne\mathrm{root}}p_{\parn(D)}\,z(\delta D)
    &\ \le\ 10^{6}H_0^{-1000}W,
    & \HH(\delta o)&\ \le\ 2+12\lambda,\label{e:table1}\\
  q_R(X)\ \le\ z(\delta X)
    &\ \le\ \HH(\delta X)-2
    & (\emptyset\ne X&\ssub P,\ \HH(\delta X)\le 2.2).\label{e:table1-cut}
\end{align}
The second inequality in \eqref{e:table1-cut} holds simply because $\HH(\delta X)=H(\delta X)+
z(\delta X)$ and every nontrivial cut of $H$ has $H(\delta X)\ge 2$. Every internal link of $\HH$
(either a terminal path of $H^-$ priced at its original length $c_A$, or a link of $z$ priced at
$\dist(u,v)$) may be purchased; the boundary links incident to $o$ (access paths plus the virtual
link) are used for counting only. A terminal path whose endpoints were identified by prepurchase
still participates in physical colour tests along its original trail.

\paragraph{Complete core tables $z_G$ for a batch of green groups.}
Later, once the exceptional regions are fixed in \cref{s:prepare}, we will also need to lift
colourings \emph{inside} the cores of green groups belonging to regions. For any surviving green
group $G$, define its \emph{core network} $R_G$ as follows: take all physical trail segments
inside the core of $G$ (both its own green paths and all foreign segments inside the core). At
each of the two interface points of every green path of $G$, attach a link to the corresponding
endpoint site of that path, with the path's capacity and priced at the original end-segment
length. At each foreign interface point $v$ on the boundary of the core of $G$, attach one link to
$l(v)$ with the crossing's capacity and priced at $\dist(v,l(v))\le 2p_G$. Take as designated
points $P_G\subseteq P$ the set of sites used by these attachments (all of which lie in the two
fine-level children of $G$). Applying \cref{l:table} to the cuts of $H$ of capacity at most $2.2$
restricted to $P_G$, with network $R_G$ (at \emph{unweighted} original prices) and link price
$\dist$, produces a connection table $z_G$ on $\binom{P_G}{2}$ whose entries are real purchasable
links. By \cref{l:cores}(iii), for any batch $\mathcal D$ of green groups, the total unweighted
capacity cost of all networks $R_G$ ($G\in\mathcal D$) is at most the total original cost of the
green paths in $\mathcal D$ plus $2^{-70L_2}W$, so \cref{l:table} gives
\begin{equation}\label{e:table2}
  \sum_{G\in\mathcal D} c(z_G)
  \ \le\ 10^{6}\Bigl(\sum_{G\in\mathcal D}\sum_{A\in G\text{ green}} m_A c_A + 2^{-70L_2}W\Bigr).
\end{equation}
Core tables never redefine the hierarchy $\mathcal B$.

\subsection{The counting rule for lifting a terminal colouring}\label{s:counting}

Suppose we colour pairwise disjoint terminal sets $X_1,\dots,X_l\ssub P$, each in its own
distinct non-background colour, and colour $o$ together with $P\setminus\bigcup_j X_j$ in the
\emph{background} colour. We only invoke the lifting rule below when every $X_j$ is nonempty and
satisfies $\HH(\delta X_j)\le 2.2$ (so $H(\delta X_j)\le 2.2$ as well, ensuring that each $X_j$
belongs to the near-minimum cut family covered by \cref{l:table}).

Let $\mathcal D'$ be a designated batch of green groups for which a valid core table (either the
complete table $z_G$, or the restricted table $\zres_G$ introduced in \cref{s:sources} when
applicable) is available to cover the traces $X_j\cap P_G$. Define the two table-cut error sums
\[
  B=\sum_{j=1}^l z(\delta X_j),\qquad
  B_2=\sum_{j=1}^l\sum_{G\in\mathcal D'} z^{\mathrm{use}}_G(\delta X_j),
\]
where $z^{\mathrm{use}}_G$ denotes the core table used for $G\in\mathcal D'$ (restricted to its
designated set $P_G$).

We extend the terminal colouring to all physical points of the strip (working copy by copy at core
interface points, with every physical vertex of $R$ and of each core assigned a single colour, so
colours are compressed back to the original graph via \cref{l:grid-preserve}(ii)) as follows:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Exterior network $R$:} For each colour $j=1,\dots,l$, choose an inclusionwise minimal
  minimum-cut extension $U_j\subseteq V(R)$ separating $X_j$ from $P\setminus X_j$ in $R$; by
  \eqref{e:table1-cut}, its cut capacity in $R$ is $q_R(X_j)\le z(\delta X_j)$. The sets
  $U_1,\dots,U_l$ are pairwise disjoint: if $U_j\cap U_{j'}\ne\emptyset$, replacing $(U_j,U_{j'})$
  by $(U_j\setminus U_{j'}, U_{j'}\setminus U_j)$ cannot increase the sum of their two cuts (by
  submodularity of cut capacity: $b(\delta(U_j\setminus U_{j'}))+b(\delta(U_{j'}\setminus U_j))
  \le b(\delta U_j)+b(\delta U_{j'})$), contradicting minimality. Colour each $U_j$ in colour~$j$
  and $V(R)\setminus\bigcup_j U_j$ in background; the total capacity of edges of $R$ joining
  different colours is at most $\sum_j q_R(X_j)\le B$.
\item \emph{Cores in $\mathcal D'$:} Apply the exact same disjoint minimum-extension colouring to
  each network $R_G$ ($G\in\mathcal D'$); the total capacity of colour-changing edges across all
  $R_G$ ($G\in\mathcal D'$) is at most $B_2$.
\item \emph{Every remaining core $G\notin\mathcal D'$:} Use one of two rules:
  \begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
  \item \emph{Rule~1 (one fine child monochromatic):} If at least one fine-level child of $G$ is
    monochromatic (all of its sites have the same colour), assign that entire colour to the whole
    core of $G$. The other fine child may carry arbitrarily many colours.
  \item \emph{Rule~2 (forced single colour):} Assign the whole core of $G$ one designated colour.
    In this case we record $b_G$ into an error sum $B_3$, and we record the total capacity of all
    green paths of $G$ whose two endpoints \emph{both} have colours different from the designated
    core colour into an error sum $B_4$.
  \end{enumerate}
\end{itemize}
(In \cref{s:exchange} we will add one exceptional multi-colour rule for cores of a single binary
group receiving two requests, which again counts its $b_G$ in $B_3$ and adds an explicit error
term \eqref{e:fourway-colour}.)

\begin{lemma}[Cost of lifting a terminal colouring]\label{l:colour}
Without the exceptional rule of \cref{s:exchange}, the physical colouring constructed above has
total capacity between different colours in the subdivided graph at most
\begin{equation}\label{e:colour-cost}
  H^-(\text{edges between colours}) + 10\,(B+B_2+B_3+B_4) + (r-r_0),
\end{equation}
where $H^-(\text{edges between colours})$ counts both terminal paths and access paths whose two
endpoints in $P\cup\{o\}$ receive different colours.

Moreover, if only Rule~1 is used (so $\mathcal D'=\emptyset$ and $B_2=B_3=B_4=0$), then listing
the colour transfers between the two endpoints of every green path together with the transfers from
each access-path terminal to the background, and comparing that list with the actual edges between
colours in the subdivided graph by unordered colour pair, the sum of absolute capacity differences
over all unordered colour pairs is at most $10B+(r-r_0)$. (Paths set aside are not listed as
intended transfers in this comparison.)
\end{lemma}

\begin{proof}
Every original vertex receives a unique colour (since the cores and $R$ share no vertices other
than subdivided interface copies, and interface colour mismatches between the inner and outer copy
count as one colour change along the subdivided edge copy). Let us sum the colour changes piece by
piece.

\emph{1. Colour changes outside the green paths' own core segments.}
Inside $R$, edges joining different colours have total capacity at most $B$; inside the cores of
$\mathcal D'$, at most $B_2$. Next examine every foreign interface point $v$ on the boundary of a
core $G$:
\begin{itemize}[leftmargin=1.8em]
\item If $G$ uses Rule~1, say with its left fine child monochromatic in colour $c_0$, then the
  whole core has colour $c_0$ and $l(v)$ has colour $c_0$. Since $R$ contains a link from $v$ to
  $l(v)$ of capacity equal to that crossing, whenever the outer copy at $v$ has colour $\ne c_0$
  that link changes colour inside $R$, so its capacity is already paid for inside $B$.
\item If $G$ uses Rule~2, the total capacity of all foreign interface points of $G$ is at most
  $b_G$, counted in $B_3$.
\item If $G\in\mathcal D'$, both $R$ and $R_G$ contain a link from $v$ to $l(v)$ of capacity equal
  to that crossing; if the outer copy at $v$ (coloured by $R$) differs from the inner copy at $v$
  (coloured by $R_G$), at least one of those two links changes colour, already paid for inside
  $B+B_2$.
\end{itemize}
Summing over all foreign interfaces, the total wrong-colour capacity across foreign interfaces is
at most $B+B_2+B_3$. Adding internal changes in $R$ and in $\mathcal D'$ (ignoring, for now, own
core segments of green paths), the total colour-change capacity along all trail portions outside
green paths' own core segments is at most
\[
  (B+B_2) + (B+B_2+B_3)\ =\ 2B + 2B_2 + B_3 .
\]

\emph{2. Green paths' own core segments and interfaces.}
Follow an end segment of a green path $A$ from its terminal endpoint $x$ to its own core interface
point $u$. Every segment it traverses (in $R$ or through foreign cores) is disjoint from all
green paths' own core segments, and different trail copies never share capacity. Thus the total
capacity of green-path own interfaces whose outer colour differs from the colour of the
corresponding terminal $x$ is at most $2B+2B_2+B_3$. Similarly, for $G\in\mathcal D'$, $R_G$
contains a link from $u$ to $x$, so the capacity of own interfaces whose \emph{inner} colour
differs from $x$ is at most $B_2$.

Now consider a green path $A$ of group $G$ whose two endpoints have colours $c_1,c_2$:
\begin{itemize}[leftmargin=1.8em]
\item If $G$ uses Rule~1 and both outer interface colours match $c_1,c_2$, then the monochromatic
  core (whose colour equals either $c_1$ or $c_2$) together with its two interfaces changes colour
  $0$ times if $c_1=c_2$ and exactly $1$ time---precisely between $\{c_1,c_2\}$---if $c_1\ne c_2$.
\item If $G$ uses Rule~2 and both outer interface colours match $c_1,c_2$, the same holds unless
  both $c_1$ and $c_2$ differ from the core colour, in which case the path is counted in $B_4$ and
  changes colour at most $2$ extra times (once entering and once leaving the core).
\item If $G\in\mathcal D'$, changes inside the core are already counted in $B_2$, and inner
  interface mismatches add at most $B_2$.
\item Each outer interface whose colour fails to match its terminal adds at most $1$ extra colour
  change (totaling at most $2B+2B_2+B_3$).
\end{itemize}

\emph{3. Access paths and closed trails at $o$.}
If the external edge of an access path incident to $o$ disagrees with the intended transfer from
its terminal endpoint to background, at least one colour change must occur along the access path
between its terminal and $o$, charging at most $2B+2B_2+B_3$ once more. Finally, closed trails
with both endpoints at $o$ have external edges of total capacity $r-r_0$. Summing all error terms
over $H^-(\text{edges between colours})$ gives
\begin{align*}
  (2B+2B_2+B_3) &+ (2B+2B_2+B_3) + (2B+2B_2+B_3) + B_2 + 2B_4 + (r-r_0) \\
  &\le\ 10(B+B_2+B_3+B_4) + (r-r_0),
\end{align*}
proving \eqref{e:colour-cost}.

For the second statement (Rule~1 only, so $B_2=B_3=B_4=0$), the colour changes outside green-path
core segments total at most $2B$. Each green path with a wrong outer interface colour (total
capacity $\le 2B$) can both cancel one intended transfer and introduce one unintended transfer,
contributing at most $2\cdot 2B = 4B$ to the $\ell_1$ difference across unordered colour pairs;
likewise each access path whose external edge disagrees with its intended transfer (total capacity
$\le 2B$) contributes at most $4B$; and closed trails at $o$ contribute $r-r_0$. Adding gives
$2B+4B+4B+(r-r_0)=10B+(r-r_0)$.
\end{proof}

\paragraph{Testing a family of incompatible edges.}
Suppose $X_1,\dots,X_l\ssub P$ are pairwise disjoint \emph{nonzero} terminal sets, each with
$\HH(\delta X_j)\le 2.2$, and suppose Rule~1 suffices for every surviving core. Lift this colouring
to the subdivided graph by \cref{l:colour} (placing everything outside the shrunk support in the
background and taking preimages of contracted vertices). Because no violated row of
\eqref{e:incompat} is returned, \cref{l:grid-preserve} ensures that \eqref{e:incompat} holds on the
subdivided colour classes $\widetilde X_1,\dots,\widetilde X_l$:
\[
  y(I_{\widetilde{\mathcal C}})\ \le\ 2\sum_{j=1}^l\bigl(y(\delta\widetilde X_j)-2\bigr).
\]
By the second part of \cref{l:colour}, the total $\ell_1$ difference by unordered colour pair
between the actual subdivided edges and the green-path + access-path transfers is at most
$10B+(r-r_0)$. Because each unordered pair meets at most two non-background classes,
$\sum_j y(\delta\widetilde X_j)\le \sum_j H^-(\delta X_j) + 2\bigl(10B+(r-r_0)\bigr) \le
\sum_j\HH(\delta X_j) + 20B + 2(r-r_0)$. Meanwhile, the capacity of incompatible green paths
exceeds $y(I_{\widetilde{\mathcal C}})$ by at most $10B+(r-r_0)$. Substituting
$B=\sum_j z(\delta X_j)\le \sum_j(\HH(\delta X_j)-2)$ from \eqref{e:table1-cut} yields:
\begin{equation}\label{e:incomp-bound}
  \sum_{\substack{A\text{ green joining }X_i,X_j\\ i\ne j,\ f(X_i\cup X_j)=1}} m_A
  \ \le\ 2\sum_{j=1}^l\bigl(\HH(\delta X_j)-2\bigr) + 50B + 5(r-r_0)
  \ \le\ 52\sum_{j=1}^l\bigl(\HH(\delta X_j)-2\bigr) + 5(r-r_0).
\end{equation}
Notice that \eqref{e:incomp-bound} tests the entire family $(X_1,\dots,X_l)$ simultaneously in a
single call to \eqref{e:incompat}, so the access error $5(r-r_0)$ is \emph{not} multiplied by $l$.

\section{Charging Most of the Price to Binary Merges}\label{s:prepare}

The edge-exchange arguments in \crefrange{s:tracking}{s:exchange} all share one structural
premise: at a merge of the hierarchy, a tree edge sitting inside one child has two clear attachment
options from its parent, so we can re-aim the parent's representative from one side to the other.
For that dichotomy to exist, the merge must be \emph{binary} (have exactly two children). The
initial coarse hierarchy $\mathcal B$ of \cref{s:schedule} can have arbitrarily high arity, so this
section refines $\mathcal B$ by equal-price block insertions until almost all of the tree price
sits at binary merges, while collecting the remaining exceptional nodes into \emph{regions} whose
total price weight is at most $61\mu W$.

From now on we work in $\HH=H+z$ and reuse $y_e$ for the capacity of an internal link $e$ of $\HH$
(reverting to the original grid capacity only when lifting a colouring back to the original graph).
Every real terminal path keeps its original length $c_A$, every link of $z$ has cost $\dist(u,v)$,
and the virtual boundary link at $o$ takes no part in purchasing. A \emph{partition tree} is a
tree whose leaves are the sites $P$ and whose internal nodes (\emph{branch nodes}) partition
their site sets into the site sets of their children; an internal link \emph{belongs} to the lowest
common ancestor of its two endpoints (loops created by prepurchase belong to no node). Recall
$r_A=\HH(\delta A)$.

\subsection{Coarse-level errors and incompatible connections}\label{s:coarsetree}

Start from the initial coarse-price hierarchy $\mathcal B$ of \cref{s:schedule}, with branch-node
prices $p_B$ and child counts $k_B$. Initial branch nodes in buffer bands take no part in
equal-price refinement and will be absorbed directly into regions. For every internal link $e$ of
$\HH$ belonging to branch node $B(e)$, define its \emph{adjusted price}
\[
  c'_e\ :=\ \max\bigl\{c_e,\,p_{B(e)}\bigr\},
\]
and for each branch node $B$ define its children's total degree surplus and its own degree surplus:
\[
  s_B\ =\ \sum_{U\text{ child of }B}(r_U-2),\qquad t_B\ =\ r_B-2 .
\]
Write $L_{\mathrm c}=\sum_B(k_B-1)p_B$, $E=\sum_B p_B(s_B+t_B)$, and
$J=\sum_{e\text{ internal}} y_e(c'_e-p_{B(e)})$ for the excess price above belonging levels. Also
write $J_{\mathrm{ng}}$ for the total capacity times belonging price $p_{B(e)}$ of all internal
links of $\HH$ that are \emph{not} green paths (that is, terminal paths set aside in \cref{s:cores}
plus links of the table $z$).

\paragraph{Colouring whole children of regular-band nodes.}
Equal-price refinement is performed strictly inside initial branch nodes of regular bands. Suppose
that at an initial regular-band branch node $B$ (or at an equal-price refinement of one), we colour
several whole children $X_1,\dots,X_l$ each in its own non-background colour and everything else
($o$ and all remaining children) in background. We verify that \emph{every surviving green group
$G$ has at least one monochromatic fine-level child}, so Rule~1 of \cref{s:counting} always applies:
\begin{itemize}[leftmargin=1.8em]
\item If $G$ belongs to the initial regular-band node $B$ itself, its two fine children are two
  initial children of $B$, which an equal-price refinement of $B$ never splits, so both fine
  children are monochromatic.
\item If $G$ belongs to a strict descendant of $B$, both endpoints of $G$ lie inside a single
  initial child of $B$, hence carry the same colour.
\item If $G$ belongs to a strict ancestor of $B$ (even if that ancestor lies in a buffer band),
  then $B$ lies wholly inside a single initial child of that ancestor; since the two fine children
  of $G$ share no initial child (\cref{s:schedule}), at least one fine child of $G$ is disjoint
  from $B$ and therefore entirely background.
\end{itemize}

Let $I_B$ denote the set of internal links belonging to $B$ whose two endpoint children are both
nonzero and whose union is also nonzero. At each initial regular-band branch node $B$, apply
\eqref{e:incomp-bound} simultaneously to the family of all nonzero children $U$ of $B$ with
$r_U\le 2.2$. Any child $U$ with $r_U>2.2$ satisfies $r_U-2>0.2$ and hence $r_U\le 11(r_U-2)$, so
all such high-degree children contribute total degree at most $11s_B$. Adding the incompatible
non-green links (paid by $J_{\mathrm{ng}}$) and summing $p_B y(I_B)$ over all regular-band branch
nodes $B$ gives
\[
  \sum_{B\text{ regular}} p_B\,y(I_B)\ \le\ (52+11)E + 5(r-r_0)\sum_B p_B + J_{\mathrm{ng}}
  \ =\ 63E + 5(r-r_0)\sum_B p_B + J_{\mathrm{ng}} .
\]
In \cref{a:patherrors}, we check every pre-refinement error term explicitly from \eqref{e:smallD},
\eqref{e:table1}, \cref{l:cores}, and \cref{l:dirloss}, obtaining the unified pre-refinement bound:
\begin{equation}\label{e:all-errors}
\begin{gathered}
  p_{\mathrm{root}} + |L_{\mathrm c}-W| + E + J + \sum_{B\text{ regular}} p_B\,y(I_B)
  + J_{\mathrm{ng}} + J_{\mathrm{dir}}\\
  {}+ c_\pre + p_* + |W-F| + |W-L_*| + (\chi+\lambda_{\mathrm c}+r-r_0)W
  \ \le\ b_1^{300}W .
\end{gathered}
\end{equation}

We also note one immediate consequence of whole-children colouring used repeatedly in \cref{a:arity}:
\emph{if two whole children $U_1,U_2$ of a regular-band branch node satisfy $r_{U_1},r_{U_2}\le
2+\Delta_0$ (with $\Delta_0\le 0.2$) and their mutual capacity satisfies $\HH(U_1,U_2) >
22\Delta_0 + (r-r_0)$, then
whenever $f(U_1)=f(U_2)=1$ we must have $f(U_1\cup U_2)=0$.} Indeed, colouring $U_1$ and $U_2$ in
two non-background colours (Rule~1 only) gives $B\le 2\Delta_0$ and
$H^-(\text{between colours})\le \HH(\text{between colours})\le r_{U_1}+r_{U_2}-\HH(U_1,U_2)
\le 4+2\Delta_0-\HH(U_1,U_2)$, so \eqref{e:colour-cost} bounds the physical $3$-way crossing
capacity strictly below $4$, returning a violated row of \eqref{e:triple} if $f(U_1\cup U_2)=1$.

\subsection{The refined partition tree and its explicit bounds}\label{s:prepstate}

Recall the constants $\mu=2^{-64}$, $u=2^{-2200}$, $\xi=u^{100}$, $\kappa=b_2^{100}$,
$H_0=\kappa^{-200}$, and $b_1=1/H_0$ from \eqref{e:parameters}. We divide regular-band initial
branch nodes into \emph{large} ($k_B\ge H_0$) and \emph{small} ($k_B<H_0$); buffer-band nodes
belong to neither class. Call $k_B p_B$ the \emph{weight} of a branch node (initially
$\sum_B k_B p_B\le 2L_{\mathrm c}\le 3W$).

Our hierarchy refinement executes three steps in \cref{a:arity}, each keeping the whole-tree
feasible candidates it generates:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Large branch nodes (\cref{a:large}):} On the unrefined initial tree $\mathcal B$,
  compute a maximum matching on cheap compatible edges at each large branch node, test leaf and
  chain zero-set deletions, and cut the surviving degree-two chains into equal-price blocks of
  boundary capacity at most $2+\kappa^2$, then refine each block into local graphs of arity at most
  $10$.
\item \emph{First bounded round on small branch nodes (\cref{a:reduce}):} Independently on the
  same unrefined $\mathcal B$, apply \cref{l:reduce} with $H=H_0$ to the low-surplus non-root
  regular-band small branch nodes, refining their local graphs via common tree-support closures
  down to arity at most $21$ with new-block boundary capacity at most $2+\kappa^2$.
\item \emph{Second bounded round (\cref{a:bounded}):} Combine the disjoint refinements of~(a)
  and~(b) and apply \cref{l:bounded} with $K=24$ and $X_0=\xi$ to all kept small branch nodes and
  newly inserted blocks, refining almost all of them to binary nodes with new-block boundary
  capacity at most $2+\xi$.
\end{enumerate}
Let $\mathcal U$ denote the collection of all branch nodes that are \emph{dropped} after step~(c)
(consisting of the root, all buffer-band nodes, the upper remainders of the large branch nodes,
non-participants, cancelled participants, and the rare topmost multi-way nodes of arity~$3$--$5$
whose direct parent did not participate). Merging every maximal connected component of adjacent
dropped nodes in $\mathcal U$ into a single node produces the \emph{regions}; every remaining
internal node is a \emph{binary node}.

\begin{lemma}[Preparing the partition tree]\label{l:prepare}
Under the standing assumption, the refinement above produces in polynomial time a
partition tree whose internal nodes are partitioned into \emph{binary nodes} and \emph{regions}
(the root being a region, and every non-root region being a direct child of a binary node),
together with the set $\mathcal U$ of pre-merge dropped branch nodes, satisfying:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Dropped weight and degree surpluses:} With $k_B,p_B,s_B,t_B$ evaluated after all
  insertions and before merging $\mathcal U$ into regions,
  \begin{equation}\label{e:dropped}
    \sum_{B\in\mathcal U} k_B p_B\ \le\ 61\mu W,\qquad
    \sum_B p_B(s_B+t_B)\ \le\ 7\xi W .
  \end{equation}
\item \emph{Region-scale costs vs.\ microscopic excess:} Every binary node $i$ has a price $p_i$
  (nonincreasing downwards) and a \emph{group $i$} of internal links belonging to it, of total
  capacity $m_i$. Write $W_0=\sum_{i\text{ binary}}p_i$. Every internal link $e$ retains its
  pre-merge adjusted price $c'_e=\max\{c_e,p_{B(e)}\}$ (not below its own node's price or any
  binary node under it), and writing $J_i=\sum_{e\in i}y_e(c'_e-p_i)$ and
  \[
    J_{\mathrm{all}}\ :=\ \sum_{i\text{ binary}}J_i + \sum_{e\text{ in a region}}y_e c'_e ,
  \]
  we have the region-scale bounds
  \begin{equation}\label{e:region-scale}
    J_{\mathrm{all}}\ \le\ 62\mu W,\qquad |W_0-W|\ \le\ 62\mu W ,
  \end{equation}
  while the excess price $J=\sum_{e\text{ internal}}y_e(c'_e-p_{B(e)})$ (with $B(e)$ the pre-merge
  belonging node) satisfies $\sum_{i\text{ binary}}J_i\le J$ and the uniform microscopic bounds:
  \begin{equation}\label{e:uniform}
  \begin{gathered}
    J + J_{\mathrm{dir}} + J_{\mathrm{ng}} + c_\pre + |W-F| + p_* + |W-L_*|
      + \sum_{C\subseteq V_i}D_C\ \le\ u^{90}W,\\
    0\le r_A-2\le u^{90},\qquad |m_i-1|\le u^{90},\qquad \chi+\lambda_{\mathrm c}+r-r_0\le u^{90},
  \end{gathered}
  \end{equation}
  where $r_A-2\le u^{90}$ holds for every internal node $A$ (root included) and every direct child
  of a binary node (even when it is a leaf).
\item \emph{Local spanning tree distributions and baseline price:} Between the children of every
  node (binary or region) there is a polynomially supported distribution of local spanning trees
  whose marginal probability for every internal link $e$ is at most $(1+u^{90})y_e$ (a binary node
  $i$ picks a single representative link $e\in i$ with probability $y_e/m_i$). Sampling these local
  trees independently across all nodes yields a random spanning tree $T$ on $P$ (called the
  \emph{base tree}) satisfying $\PR(e\in T)\le(1+u^{90})y_e$ for every internal link $e$, whose
  induced subgraph $T[A]$ is a tree on every block $A$ and whose expected adjusted cost satisfies
  \begin{equation}\label{e:tree-baseline}
    c_\pre + \EE\,c'(T) - F\ \le\ u^{85}W .
  \end{equation}
\item \emph{Green-group alignment:} Every surviving green group $G$ belongs entirely to one node of
  the partition tree. If that node is binary, the two fine-level children of $G$ lie inside the
  node's two children respectively. If that node is a region $D$ (with $G$ originating at pre-merge
  node $B\in\mathcal U$), then the sets of children of $B$---and likewise the sets of boundary
  children of $D$---met by the two fine children of $G$ are disjoint.
\end{enumerate}
\end{lemma}

The proof of \cref{l:prepare} is given in \cref{a:arity}, with all finite numerical checks
tabulated in \cref{a:audit}. Pause to notice the crucial cancellation behind \eqref{e:tree-baseline}:
even though the total price weight of regions is $J_{\mathrm{all}}\le 62\mu W$ (far larger than
$u^{85}W$), the expected cost $\EE\,c'(T)$ counts the level prices of the pre-merge nodes
$B\in\mathcal U$ \emph{exactly once} (at weight $(k_B-1)p_B$), so those level prices cancel against
$L_{\mathrm c}=\sum_B(k_B-1)p_B\approx F$! Indeed, the belonging capacity of each pre-merge node
$B$ is $k_B-1+(s_B-t_B)/2$, so inflating marginals by at most $1+u^{90}$ gives
\[
  c_\pre + \EE\,c'(T) - F
  \ \le\ c_\pre + (1+u^{90})\Bigl(L_{\mathrm c}+\frac12\sum_B p_B s_B + J\Bigr) - F
  \ \le\ u^{85}W .
\]

\subsection{Sources, regional tracking tables, and the two-stage base-tree plan}\label{s:sources}

We now prepare the two core tables for every green group $G$ belonging to a region $D$---building
them right here, \emph{before} the base tree $T$ is chosen or any tracing begins, so that every
later section uses one consistent definition with no backtracking.

Fix a region $D$, formed by merging a connected component of pre-merge dropped nodes
$B\in\mathcal U$. We keep the two notions of children strictly separate throughout the paper: the
\emph{children of $D$} are its boundary children after the merge, whereas the \emph{children of
$B$} ($B\in\mathcal U$) are its children before the merge. For every green group $G$ belonging to
region $D$, let $B\in\mathcal U$ be its pre-merge branch node. First build the complete core table
$z_G$ of \cref{s:weighted} on the designated point set $P_G$ of $R_G$ (which includes all green
path endpoints of $G$ and all $l(v)$ for foreign crossings $v$ of $G$). Notice that every site
$x\in P_G$ has a real strip connection of length at most $2p_B$ to a site in a \emph{different}
child of $B$: if $x$ is a green-path endpoint, take that green path; if $x=l(v)$, take the original
candidate path of $G$ from $l(v)$ to $r(v)$ chosen in \cref{l:cores}(iii) (which need not be green,
and $r(v)$ need not lie in $P_G$), since the two fine children of $G$ meet disjoint sets of
children of $B$ by \cref{l:prepare}(4).

To avoid ever dividing the green-path cost inside $R_G$ by the tiny threshold $\beta_b$, we also
build a \emph{restricted core table} $\zres_G$ that ignores cuts separating nearby sites of $P_G$.
Define the set of \emph{short pairs}
\[
  \mathcal L_G\ :=\ \bigl\{xy\in\tbinom{P_G}{2}:\ \dist(x,y)\le 10p_B\bigr\},
\]
and call the connected components of the graph $(P_G,\mathcal L_G)$ the \emph{classes} of $G$.
Among all nontrivial cuts of $H$ of capacity at most $2.2$, keep only those that do \emph{not}
separate any class on $P_G$ (different classes may still take the same or different sides). Let
$Z_G^{\mathrm{out}}$ be the unweighted capacity cost of the \emph{foreign} segments and foreign
links in $R_G$ (excluding the green paths of $G$ and their end segments); by \cref{l:cores}(iii),
$\sum_G Z_G^{\mathrm{out}}\le 2^{-70L_2}W$.

\begin{lemma}[Restricted core table]\label{l:restricted}
For every green group $G$ belonging to a region, one can compute in polynomial time a
nonnegative table $\zres_G$ of real terminal links on $\binom{P_G}{2}$ such that for the trace
$X\subseteq P_G$ of every kept cut (separating no class of $G$),
\[
  \zres_G(\delta X)\ \ge\ q_{R_G}(X),\qquad
  c\bigl(\zres_G\bigr)\ \le\ 2C_{\mathrm p}\,Z_G^{\mathrm{out}} .
\]
\end{lemma}

\begin{proof}
In the core network $R_G$, identify all designated points belonging to the same class, and contract
all segments and both end links of every green path of $G$. We verify that no two distinct classes
are accidentally merged by this contraction: every complete green path has length at most
$(1+\gamma)p_G\le 2p_B$, so if two green paths intersect physically, their endpoints lie at strip
distance at most $4p_B\le 10p_B$ and therefore already belong to the same class! Moreover, every
vertex contracted into a class lay at strip distance at most $2p_B$ from some site of that class
(trivially true also for any $l(v)$ not incident to a green path). For any kept cut (which does not
separate any class), its minimum extension capacity in the contracted network $R_G'$ is at least
$q_{R_G}(X)$, because contracting vertices only restricts the set of legal extensions.

Define the direct distance between two distinct classes $C_1,C_2$ as
$\min_{x\in C_1,y\in C_2}\dist(x,y)>10p_B$, let $\ell^*$ be the shortest-path closure of these
direct distances on the classes, and double the price of every surviving edge in $R_G'$ (all of
which are foreign segments and foreign links, of total original capacity cost $Z_G^{\mathrm{out}}$).
We claim that $\ell^*$ does not exceed the doubled shortest-path distance in $R_G'$. Take any path
in $R_G'$ between two classes and split it at every class vertex it visits. Any subpath between two
consecutive distinct classes $C_1,C_2$ is realized in $R_G$ by foreign segments and links of some
original length $v$; adding at most $2p_B$ at each end reaches two sites $x\in C_1$ and $y\in C_2$,
so the direct distance $w$ between $C_1$ and $C_2$ satisfies $10p_B < w \le v + 4p_B$. Since
$4p_B < 0.4w$, this implies $0.6w < v$ and hence $w < 2v$. Summing over subpaths proves that
$\ell^*$ is bounded by the doubled metric of $R_G'$. (Taking the shortest-path closure $\ell^*$ is
necessary because contracting a class lets a path jump between two distant sites of the same class
at zero cost.)

Pick one representative site per class in $H$ and apply \cref{l:table} to the kept cuts, the
contracted network $R_G'$ (with doubled edge prices, total cost $2Z_G^{\mathrm{out}}$), and link
price $\ell^*$ (using the empty table if there is only one class). Expand each resulting
inter-class link along its shortest $\ell^*$-path, replacing each step by a pair of sites
$(x,y)$ realizing the direct distance between those two classes. Whenever a kept cut separates two
classes, at least one expanded step must cross the cut, and the total cost is unchanged (since only
a fractional cover is required, consecutive steps need not meet at the same site). This yields
$\zres_G$ with $c(\zres_G)\le C_{\mathrm p}(2Z_G^{\mathrm{out}})$.
\end{proof}

Now define the \emph{tracking table} $\hz_G$ for every green group $G$ belonging to a region $D$:
\begin{equation}\label{e:zhat}
  \hz_G\ :=\ \zres_G + \sum_{xy\in\mathcal L_G}\ind{xy},
\end{equation}
where each short pair $xy\in\mathcal L_G$ carries unit capacity~$1$ (these unit pairs are never
purchased individually; they act as a tripwire in tracing). Record all three tables $z_G$,
$\zres_G$, and $\hz_G$ at the region $D$ (even if both endpoints of some link happen to lie inside
the same child of $D$). Note the immediate and crucial \emph{tripwire property}:
\begin{quote}\itshape
Whenever a non-background terminal colour $X\ssub P$ has $\HH(\delta X)\le 2.2$ and the sum of
$\hz_G(\delta X)$ over a collection of region green groups is strictly less than~$1$, \emph{no}
short pair of $\mathcal L_G$ can cross $\delta X$ in any of those groups. Hence $X$ separates no
class of $G$, so \cref{l:restricted} applies and $\zres_G(\delta X)=\hz_G(\delta X)$ legally covers
$q_{R_G}(X)$ inside $B_2$!
\end{quote}
Every three-cut and one-cut colour test in \crefrange{s:tracking}{s:exchange} satisfies
$\sum\hz_G(\delta X)\le 6d < 1$ and therefore uses $\hz_G$ directly; the sole place where the
complete table $z_G$ is needed is the regional two-cut colour test in \cref{s:bottomup}, where the
total unit-pair capacity separated need not be below~$1$.

\paragraph{Sources, the base tree $T$, and the two-stage architecture.}
From here on, call each binary node $i$ and each region $D$ (as a whole) a \emph{source}: each
source corresponds to one independent local choice---one representative link for a binary node, or
one local spanning tree for a region. In a sampled base tree $T$, the representative link $e$ of a
binary node $i$ is called a \emph{binary edge}, with level price $p_e:=p_i$ and group index
$i(e):=i$; a tree edge inside a region pays its full adjusted price $c'_e$. Put
\[
  J_T\ :=\ \sum_{e\text{ binary}}\bigl(c'_e-p_{i(e)}\bigr) + \sum_{e\text{ in a region}} c'_e ,
\]
so that $c'(T)=W_0+J_T$. Since $T$ (together with the prepurchases $c_\pre$) is itself a feasible
strip candidate, its \emph{available net saving}
\begin{equation}\label{e:Bstar}
  B^*\ =\ B^*(T)\ :=\ c_\pre + c'(T) - F\ =\ c_\pre + W_0 + J_T - F\ \ge\ 0
\end{equation}
bounds the net saving (in adjusted prices $c'$) that \emph{any} feasible modification built on $T$
can achieve over $T$: if a modification saves $\Delta_{\mathrm{save}}$ in binary level prices while
spending $\Delta_{\mathrm{buy}}$ on extra links/excess prices to produce a feasible candidate, then
that candidate costs at most $c_\pre + c'(T) - \Delta_{\mathrm{save}} + \Delta_{\mathrm{buy}}\ge F$,
which rearranges immediately to
\begin{equation}\label{e:saving-rule}
  \Delta_{\mathrm{save}}\ \le\ \Delta_{\mathrm{buy}} + B^* .
\end{equation}

To keep the probabilistic logic completely transparent across \crefrange{s:tracking}{s:finish}, we
separate two stages cleanly:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Stage~1 (Bottom-up registrations on the random tree $T$):} As we trace binary edges
  upward in \cref{s:acc,s:service}, a handful of rare unfavourable events (strays, unclean blocks,
  too many entries into a region, failed zero-side deletions, failed two-source entry checks) have
  small conditional probabilities under the independent local tree distributions. We
  \emph{register} each such event into a random charge $D_T$. In \cref{s:fixtree} (\cref{l:fix-tree}),
  we derandomize $T$ bottom-up by conditional expectations to fix \emph{one} deterministic base
  tree $T$ simultaneously satisfying $D_T\le 0.001\,W_0$, $B^*\le u^{35}W$, and $J_T\le 100\mu W$.
\item \emph{Stage~2 (Post-selection candidates on the fixed tree $T$):} Once $T$ is fixed with
  $B^*\le u^{35}W$ and $J_T\le 100\mu W$, every chord-and-delete scheme (\cref{s:acc,s:region,s:service})
  and swap scheme (\cref{s:top,s:exchange}) starts from that fixed $T$, uses fresh (independently
  derandomized) choices of chords or replacement links, and applies \eqref{e:saving-rule}.
\end{itemize}

\section{Small Cuts of the Base Tree and Upward Tracing}\label{s:tracking}

Before running the chord and swap exchanges on the base tree $T$, we assemble two reusable tools:
(i)~a general cut-covering and same-colour deletion mechanism (\cref{l:same-colour}) that converts
any set of chords creating cycles with few \emph{prefix colours} into a direct cost saving; and
(ii)~the upward accumulation tracker $\ha_A(e)$ together with the three-cut colour test
(\cref{l:clean}) that bounds the number of prefix colours inside any clean block.

\subsection{Covering one- and two-edge cuts, and same-colour deletion}\label{s:cover}

Suppose we add a set of purchased internal links to the base tree $T$ and contract those links,
keeping all edges of $T$ (some of which may become parallel edges or self-loops). In the resulting
connected multigraph, identify any two vertices that cannot be separated by removing at most two
edges; this relation is transitive (if $u,v$ are $3$-edge-connected and $v,w$ are $3$-edge-connected,
so are $u,w$), and every cut of size~$1$ or~$2$ is preserved. Ignoring self-loops, the quotient
multigraph is a \emph{cactus}: every edge lies on at most one simple cycle (including $2$-cycles of
parallel edges), because two vertices lying on two distinct cycles sharing an edge would have three
edge-disjoint paths between them and would have been identified. Double every bridge of the cactus
to obtain an Eulerian multigraph, take an Euler tour, and order the vertices by first appearance
(listing original vertices inside each identified block consecutively). Because the Euler tour
crosses every bridge cut twice and every $2$-edge cycle cut twice, one side of every $1$-edge or
$2$-edge cut forms a contiguous circular interval in this cyclic order.

\begin{lemma}[Covering circular intervals]\label{l:intervals}
Suppose every cut in a designated family of cuts on a vertex set has one side consecutive in a
common circular order. Then given weighted links, one can compute in polynomial time
a link subset covering the entire family at cost at most~$12$ times that of any feasible fractional
cover.
\end{lemma}

\begin{proof}
Break the circular order at an arbitrary point to obtain a linear order $1,2,\dots,n$, and represent
each cut by the side that does not wrap around, an interval $[i,j]$ with $1\le i\le j\le n$.
Represent each link $ab$ ($a<b$) by the point $(a,b)\in\mathbb R^2$. A link $ab$ crosses the cut
$[i,j]$ if and only if
\[
  i\le a\le j < b \qquad\text{or}\qquad a < i\le b\le j .
\]
Given any feasible fractional cover $x$, assign each interval $[i,j]$ to whichever of these two
conditions carries fractional mass at least $1/2$; then $2x$ is a feasible fractional cover for
each of the two modes separately.

Observe that each mode is a weighted \emph{three-sided (bottomless) rectangle stabbing} problem: in
the first mode, interval $[i,j]$ corresponds to the bottomless rectangle
$[i,j]\times[j+\frac12,\infty)$ in coordinates $(a,b)$; in the second mode, negating $a$ turns
$[i,j]$ into $[i,j]\times[-i+\frac12,\infty)$ in coordinates $(b,-a)$. We claim the LP integrality
gap of weighted three-sided rectangle stabbing is at most~$3$. Indeed, for any rational fractional
cover $x'$, pick an integer $k\ge1$ such that every $3k x'_p$ is an integer, duplicate each point
$p$ exactly $3k x'_p$ times, and perturb the duplicate coordinates infinitesimally so all
coordinates become distinct without altering membership in the finitely many rectangles. Every
rectangle now contains at least $3k$ points. By the bottomless-rectangle colouring theorem of
Asinowski et al.~\cite{ACCC13}, there is a $k$-colouring of the points such that every bottomless
rectangle containing at least $3k-2$ points sees all $k$ colours. The cheapest colour class
(removing duplicates) stabs every rectangle at cost at most $\frac{1}{k}\sum_p (3k x'_p)c_p =
3c^{\top}x'$.

The duplication is purely for the integrality-gap proof. Algorithmically, we solve each mode
\emph{exactly} in polynomial time by an interval dynamic program on the $x$-coordinates of the
points (breaking ties among equal $x$-coordinates by a tiny fixed perturbation that preserves
rectangle membership, so all $x$-coordinates are distinct). A subproblem on an open interval $(L,R)$ asks for the minimum-cost subset of points inside
$(L,R)$ stabbing all rectangles whose horizontal projection lies strictly inside $(L,R)$. In an
optimal solution to a nonempty subproblem, consider a chosen point $p=(p_x,p_y)$ of maximum
ordinate $p_y$: it must stab every rectangle in the subproblem whose horizontal projection contains
$p_x$, and the remaining rectangles split cleanly into two independent subproblems on $(L,p_x)$ and
$(p_x,R)$! Enumerating $p$ over all points in $(L,R)$ solves every subproblem in $O(n^3)$ time.
Combining the two modes yields cost at most $2\cdot(3c^{\top}(2x))=12\,c^{\top}x$.
\end{proof}

\begin{lemma}[Two rounds of cut covering]\label{l:two-rounds}
Assign the internal links an auxiliary capacity $y^*\ge0$ and a purchasable price $c^*$, of
total capacity cost $Z=\sum_e y^*_e c^*_e$. For any threshold $t_0>0$, one can buy links in
polynomial time of total cost at most $24Z/t_0$ such that, after adding and
contracting the bought links, every cut of $T$ that no bought link crosses and that cuts at most
two edges of $T$ has $y^*$-capacity strictly below $2t_0$ (and every $1$-edge cut has
$y^*$-capacity strictly below $t_0$).
\end{lemma}

\begin{proof}
In Round~1, enumerate all $1$-edge cuts of $T$ with $y^*$-capacity at least $t_0$ (a circular
family on the Euler tour of $T$); using $y^*/t_0$ as a feasible fractional cover, \cref{l:intervals}
buys links of cost at most $12Z/t_0$ covering them all. Contract the bought links into a cactus. In
Round~2, enumerate all $2$-edge cuts formed by two edges of a single cycle of the cactus whose
$y^*$-capacity is at least $t_0$; again this family is circular on the cactus Euler tour, so
\cref{l:intervals} buys links of cost at most $12Z/t_0$ covering them all. Contracting bought links
creates no new cut. After both rounds, every uncovered $1$-edge cut (bridge) has $y^*$-capacity
$<t_0$, every uncovered $2$-edge cut of one cycle has $y^*$-capacity $<t_0$, every cut of two
bridges is the symmetric difference of two bridge cuts and hence has $y^*$-capacity $<2t_0$, and no
$2$-edge cut can consist of one bridge and one cycle edge.
\end{proof}

\paragraph{Prefix colours on a cycle.}
After contracting a set of purchased links into a cactus, consider a batch of candidate binary tree
edges lying on one simple cycle of the cactus. Treat each cycle vertex together with all trees
hanging off it as a single block, and orient the cycle arbitrarily. For each candidate edge $e$ on
the cycle, let $\mathrm{pre}(e)$ be the union of all blocks preceding $e$ from a fixed starting
vertex along the cycle. Declare two candidate edges $e,e'$ on the same cycle to have the same
\emph{prefix colour} if the symmetric difference of their prefixes (the arc between $e$ and $e'$)
is a zero set. By \eqref{e:remove}, if two of the three arcs among three edges on a cycle are zero
sets then so is the third, so prefix colour is an equivalence relation. Two candidate edges share a
prefix colour if and only if the $2$-edge cut $\{e,e'\}$ does not need to be covered (both sides
are zero sets, since the full strip is a zero set). Because $e,e'$ are original edges of $T$, that
$2$-edge cut is simply the symmetric difference of their two fundamental cuts in $T$, so testing
prefix colour requires only pairwise queries to $f$.

\begin{lemma}[Same-colour deletion]\label{l:same-colour}
Suppose that after purchasing a set of links of cost $C_{\mathrm{buy}}$ and contracting them, every
binary edge in a candidate batch $\mathcal C_{\mathrm{cand}}$ becomes a non-bridge of the cactus,
and on every cycle of the cactus the edges of $\mathcal C_{\mathrm{cand}}$ have at most $q$
distinct prefix colours. Then one can build a feasible strip forest in polynomial
time saving at least $\frac{1}{3q}\sum_{e\in\mathcal C_{\mathrm{cand}}}p_e - C_{\mathrm{buy}}$
relative to $c'(T)=W_0+J_T$. In particular, by \eqref{e:saving-rule},
\[
  \sum_{e\in\mathcal C_{\mathrm{cand}}} p_e\ \le\ 3q\bigl(C_{\mathrm{buy}} + B^*\bigr).
\]
\end{lemma}

\begin{proof}
On each cycle of the cactus, pick the prefix colour whose candidate edges in
$\mathcal C_{\mathrm{cand}}$ have the largest sum of level prices $p_e$ (at least a $1/q$ fraction
of the cycle's candidate level price), and keep those selected edges. Buy all purchased links (cost
$C_{\mathrm{buy}}$) together with all edges of $T$ \emph{not} selected, and contract them. In the
contracted graph, only the selected edges remain, and \emph{every} nonzero cut crosses at least
three selected edges: it cannot cross~$1$ edge (no candidate is a bridge), and it cannot cross~$2$
edges (every $2$-edge cut of two selected edges lies on one cycle and has the same prefix colour,
hence is a zero set!). Therefore setting $x_e=1/3$ on every selected edge satisfies the cut
constraints \eqref{e:cut} on the contracted graph. Running the ordinary primal--dual growth of
\cref{l:back} (with $R=\emptyset$) on the contracted graph produces a feasible forest costing at
most $2Y\le 2\sum_{e\text{ selected}}\frac13 c'_e = \frac23\sum_{e\text{ selected}}c'_e$, saving at
least $\frac13\sum_{e\text{ selected}}c'_e \ge \frac13\sum_{e\text{ selected}}p_e \ge
\frac{1}{3q}\sum_{e\in\mathcal C_{\mathrm{cand}}}p_e$ relative to $c'(T)$. Subtracting
$C_{\mathrm{buy}}$ and applying \eqref{e:saving-rule} gives the displayed bound.
\end{proof}

\subsection{Tracing upward from a binary tree edge}\label{s:trace}

Let $e$ be a binary edge of the base tree $T$ with group $i(e)$, and let $A$ be any block
(ancestor node in the partition tree) containing $e$. Removing $e$ from the induced subtree $T[A]$
partitions the sites of $A$ into two sides $X$ and $Y'$. Define the \emph{accumulated crossing
capacity} of $e$ inside $A$, both without and with the regional tracking tables $\hz_G$ of
\eqref{e:zhat}:
\begin{equation}\label{e:accum}
\begin{aligned}
  a_A(e) &\ :=\ \HH(X,Y') - m_{i(e)},\\
  \ha_A(e) &\ :=\ a_A(e) + \sum_{\substack{G\text{ whose tracking table }\hz_G\text{ is recorded}\\
      \text{at }A\text{ or a descendant of }A}} \hz_G(X,Y').
\end{aligned}
\end{equation}
Both $a_A(e)$ and $\ha_A(e)$ start at~$0$ when $A$ is the binary node $i(e)$ itself, and both are
nondecreasing as $A$ climbs its ancestor chain: when entering the parent block $B$ of $A$, every
pair of earlier sites in $A$ stays on its previous side of $T[B]-e$, while the increment
$\ha_B(e)-\ha_A(e)$ is precisely the capacity of links belonging to $B$ (plus any tracking tables
$\hz_G$ recorded at $B$, if $B$ is a region) whose two endpoints fall on opposite sides of
$T[B]-e$. Every link of group $i(e)$ always crosses $(X,Y')$, and both endpoints of any tracking
table $\hz_G$ lie inside its recording region.

Recall $d=2^{-18}$ from \eqref{e:parameters} and the uniform microscopic bounds \eqref{e:uniform}:
$r_A\in[2,2+u^{90}]$ and $|m_{i(e)}-1|\le u^{90}$. Suppose $\ha_A(e)\le d$. Since both sides $X$
and $Y'$ are nonempty proper subsets of $P$, we have $\HH(\delta X)\ge 2$ and $\HH(\delta Y')\ge 2$.
Writing $\HH(X,\comp{A})$ for the capacity in $\HH$ between $X$ and the complement
$\comp{A}=(P\cup\{o\})\setminus A$ (so $\HH(\delta X)=\HH(X,Y')+\HH(X,\comp{A})$ and
$\HH(X,\comp{A})+\HH(Y',\comp{A})=r_A$), we obtain
\[
  \HH(X,\comp{A})\ =\ \HH(\delta X) - m_{i(e)} - a_A(e)\ \ge\ 2 - (1+u^{90}) - a_A(e)
  \ =\ 1 - a_A(e) - u^{90},
\]
and subtracting the symmetric lower bound for $\HH(Y',\comp{A})$ from $r_A\le 2+u^{90}$ yields
\begin{equation}\label{e:sides}
  1 - a_A(e) - 3u^{90}\ \le\ \HH(X,\comp{A}),\,\HH(Y',\comp{A})\ \le\ 1 + a_A(e) + 3u^{90}.
\end{equation}
This holds at the root $A=P$ as well, with $\comp{P}=\{o\}$.

\paragraph{One path and clean blocks.}
Inside any block $A$, \emph{all binary edges $e\in T[A]$ satisfying $\ha_A(e)\le d$ lie on a single
simple path of $T[A]$}: otherwise, three such edges would have three pairwise disjoint outer sides
in $T[A]$, each sending at least $1-d-3u^{90}$ of capacity to $\comp{A}$, totaling at least
$3-3d-9u^{90}>2+u^{90}\ge r_A$, a contradiction. Furthermore, if there are at least two such edges,
consider the two outermost edges on this path; the two disjoint outer sides together absorb at
least $2(1-d-3u^{90})$ of the boundary capacity $r_A\le 2+u^{90}$, so the entire middle stretch
between the two outermost edges (including all branches of $T[A]$ hanging off that stretch)
receives total external capacity at most $2d+7u^{90}$ from $\comp{A}$ (empty if there is at most
one such edge).

Call block $A$ \emph{clean} if no actual edge of the base tree $T$ enters this middle stretch from
$\comp{A}$. Conditioned on $T[A]$ (which completely determines which edges have $\ha_A(e)\le d$ and
what the middle stretch is), all sources outside $A$ remain independent with marginal probabilities
at most $(1+u^{90})y_e$, so by the union bound the conditional probability that $A$ is \emph{not}
clean is at most
\[
  (1+u^{90})(2d+7u^{90})\ \le\ 2d + 10u^{90}.
\]
The root $A=P$ has no tree edges from $o$ and is automatically clean. The same geometry and
cleanness bound hold with $d$ replaced by any smaller threshold (such as $\beta$).

\paragraph{Colour tests on at most three tree edges.}
Suppose we cut at most three binary edges $e_1,\dots,e_k$ ($k\le 3$) of $T[A]$ satisfying
$\ha_A(e_r)\le d$, colour the resulting pieces of $A$ using two non-background colours and the
background colour (with $\comp{A}$ always background), and suppose each non-background colour class
$X_j$ has $\HH(\delta X_j)\le 2.2$. Let us evaluate the error terms of \cref{l:colour}:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Region green groups inside $A$:} Use the restricted core table $\zres_G$ (counted via
  $\hz_G$). Any link of $\hz_G$ joining two different colours must cross at least one of the $k\le 3$
  cut edges along its tree path in $T[A]$, so for each of the two non-background colours $X_j$,
  $\sum_{G\text{ in }A}\hz_G(\delta X_j)\le\sum_{r=1}^k \ha_A(e_r)\le 3d$, giving
  $B_2\le 2\cdot 3d = 6d < 1$. Because $B_2<1$, the tripwire property of \eqref{e:zhat} guarantees
  that \emph{no} short pair in $\mathcal L_G$ is separated, so \cref{l:restricted} legally extends
  both colours through every region core inside $A$! (Any region green group belonging \emph{outside}
  $A$ has at least one fine child disjoint from $A$ by \cref{l:prepare}(4), hence monochromatic
  background, so it uses Rule~1.)
\item \emph{Binary green groups inside $A$:} If at least one child of a binary node $i$ inside $A$
  is monochromatic, use Rule~1. Otherwise, \emph{both} children of $i$ contain at least one cut
  edge, so $i$ must be the lowest common ancestor of two cut edges; with $k\le 3$ cut edges, there
  are at most $k-1\le 2$ (and certainly at most~$3$) such binary nodes! For each such binary node
  $i$, apply Rule~2 to all its green groups, giving every core the colour of the left endpoint of
  $i$'s representative tree edge in $T$ (with left/right fixed by the two children of $i$). Since
  each binary group has capacity $m_i\le 1+u^{90}$ and each core has $b_G\le\chi m_G$, this incurs
  $B_3\le 3\chi(1+u^{90})$. Moreover, if a green path of $i$ has its left endpoint coloured
  differently from the left endpoint of $i$'s representative, then the tree path in $T[A]$ joining
  those two left endpoints must cross some cut edge $g$ inside the left child of $i$; since the
  right child of $i$ and the left endpoint of the representative lie on the same side of $g$, that
  green path crosses $T[A]-g$ and does not belong to group $i(g)$, so its capacity is counted in
  $a_A(g)\le d$! Summing over the at most $k\le 3$ cut edges gives $B_4\le 3d$.
\end{itemize}
Notice that when $k=1$ (a single cut edge), no binary node can have cut edges in both children, so
$B_3=B_4=0$ automatically. And if every cut edge satisfies $\ha_A(e_r)\le\beta<d$, every $d$ above
tightens to $\beta$ ($B_2\le 6\beta$, $B_4\le 3\beta$).

\begin{lemma}[At most two colours in a clean block]\label{l:clean}
Along the simple path of binary edges $e\in T[A]$ satisfying $\ha_A(e)\le d$, there are at most two
prefix colours (when classified by whether the stretch of $T[A]$ between two edges is a zero set).
When $A$ is clean, the same bound applies to the $2$-edge cuts of the whole base tree $T$.
\end{lemma}

\begin{proof}
Suppose for contradiction that three edges $e_1,e_2,e_3$ along the path had three distinct prefix
colours. Colour the two adjacent middle stretches (between $e_1,e_2$ and between $e_2,e_3$,
including their hanging branches in $T[A]$) in two distinct non-background colours $X_1,X_2$, and
colour everything else (both outer sides and $\comp{A}$) background. Because the three prefix
colours are distinct, $X_1$, $X_2$, and $X_1\cup X_2$ (hence $\comp{X_1\cup X_2}$) are all nonzero.

Each middle $X_j$ receives at most $2d+7u^{90}$ from $\comp{A}$ and crosses two of the three cuts,
each carrying capacity $m_{i(e_r)}+a_A(e_r)\le 1+d+u^{90}$, so
$\HH(\delta X_j)\le 2(1+d+u^{90}) + (2d+7u^{90}) \le 2+4d+9u^{90} < 2.2$.
Thus $B = z(\delta X_1)+z(\delta X_2)\le (\HH(\delta X_1)-2)+(\HH(\delta X_2)-2)\le 8d+18u^{90}$.
The total crossing capacity in $\HH$ between the three colours counts the three cut edges plus the
external capacity entering $X_1\cup X_2$, totaling at most
$3(1+d+u^{90}) + (2d+7u^{90}) = 3+5d+10u^{90}$. Applying \cref{l:colour} with the three-cut error
bounds ($B_2\le 6d$, $B_3\le 3\chi(1+u^{90})$, $B_4\le 3d$) gives physical $3$-way crossing
capacity at most
\[
  (3+5d+10u^{90}) + 10\bigl(8d+18u^{90} + 6d + 3\chi(1+u^{90}) + 3d\bigr) + (r-r_0)
  \ \le\ 3 + 200d + u^{20}\ <\ 4,
\]
contradicting \eqref{e:triple} (so a violated row would have been returned). Finally, when $A$ is
clean, no edge of $T$ enters either middle from $\comp{A}$, so each middle is literally one side of
the corresponding $2$-edge cut of the whole tree $T$.
\end{proof}

\paragraph{A general two-cut consequence.}
Suppose $A$ is a zero set (including the root $A=P$) and two binary edges $e_1,e_2$ on the path of
$T[A]$ both satisfy $\ha_A(e_r)<\beta\le d$, with both whole outer sides $X_{\mathrm{left}}$ and
$X_{\mathrm{right}}$ nonzero. Then \emph{the entire middle stretch $M_{\mathrm{mid}}$ between $e_1$
and $e_2$ must be a zero set}. For otherwise, colour $X_{\mathrm{left}}$ and $M_{\mathrm{mid}}$ in
two non-background colours and everything else ($X_{\mathrm{right}}\cup\comp{A}$) background.
Because $f(A)=0$, $f(P)=0$, and $f(X_{\mathrm{right}})=1$, \eqref{e:remove} implies that the
terminal set of the background class satisfies
$f(X_{\mathrm{right}}\cup(P\setminus A))=f(P\setminus(A\setminus X_{\mathrm{right}}))
=f(A\setminus X_{\mathrm{right}})=f(X_{\mathrm{right}})=1$! So all three colour classes are nonzero. By
\eqref{e:sides}, $\HH(\delta X_{\mathrm{left}})\le 2+2\beta+4u^{90}$ and
$\HH(\delta M_{\mathrm{mid}})\le 2+4\beta+9u^{90}$, giving $B\le 6\beta+13u^{90}$, while the
three-colour crossing capacity in $\HH$ is at most $3+3\beta+5u^{90}$ (the two internal cuts of
capacity at most $1+\beta+u^{90}$ each, plus the external capacity entering
$X_{\mathrm{left}}\cup M_{\mathrm{mid}}$, which equals $r_A-\HH(X_{\mathrm{right}},\comp{A})
\le 1+\beta+3u^{90}$). Lifting
via \cref{l:colour} ($B_2\le 4\beta$, $B_3\le 2\chi(1+u^{90})$, $B_4\le 2\beta$) yields physical
crossing capacity at most $3+200\beta+u^{20}<4$, contradicting \eqref{e:triple}.

\paragraph{The increment at a binary parent.}
Suppose the parent $B$ of block $A$ is a binary node; write $P_A:=B$ for its binary group (the
\emph{parent group} of $A$). For any binary group $i$ and subset $D\subseteq P$, write $y_i(D)$
for the total capacity of links in group $i$ having a designated endpoint in $D$. For any binary
edge $e\in T[A]$ splitting $T[A]-e$ into $X$ and $Y'$, define
\[
  u_A(e)\ :=\ \min\bigl\{y_{P_A}(X),\ y_{P_A}(Y')\bigr\}.
\]
Notice two immediate properties:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Predictability:} $u_A(e)$ depends solely on $T[A]$ and the fixed capacity graph $\HH$,
  so it is known \emph{before} the representative of $P_A$ is sampled. When the representative of
  $P_A$ attaches in $X$, the increment $a_B(e)-a_A(e)$ equals $y_{P_A}(Y')$; when it attaches in
  $Y'$, the increment equals $y_{P_A}(X)$.
\item \emph{Nesting of small sides:} Fix a threshold $z\le d$. For all $e\in T[A]$ with
  $\ha_A(e)\le d$ and $u_A(e)\le z$, call the side of $T[A]-e$ receiving less capacity from $P_A$
  (at most $z$) the \emph{small side} of $e$ (breaking ties arbitrarily). For fixed $A$, \emph{all
  these small sides are nested} (form a chain under inclusion). Indeed, the splits of tree edges in
  $T[A]$ never cross, so any two small sides $S_1,S_2$ are either nested, disjoint, or cover $A$.
  They cannot be disjoint: each small side $S_r$ has $\HH(S_r,\comp{A})\ge 1-d-3u^{90}$ by
  \eqref{e:sides} and gets at most $z$ from $P_A$, so it must get at least $1-d-z-3u^{90}$ from
  $\comp{A}$ \emph{outside} $P_A$, yet the total capacity entering $A$ from outside $P_A$ is
  $r_A - m_{P_A}\le 1+2u^{90} < 2(1-d-z-3u^{90})$. Nor can $S_1\cup S_2=A$: together they receive
  at most $2z$ of $P_A$'s capacity, whereas $P_A$ sends $m_{P_A}\ge 1-u^{90}>2z$ into $A$.
  Consequently, the union of all small sides is simply the largest small side, so $P_A$ has total
  capacity at most $z$ inside the union of all small sides!
\end{enumerate}

\section{Threshold Tracing and Shared Binary Chords}\label{s:acc}

We now trace every binary tree edge $e$ of $T$ upward through its ancestor blocks and classify how
it terminates. To handle accumulation across binary steps without multiplying our purchase cost by
the number of thresholds, we run the tracing simultaneously across the $b=64$ geometric threshold
groups $(\eta_j,\tau_j,\beta_j)$ fixed in \eqref{e:thresholds}. Because an edge that accumulates at
a binary step still has $\ha_B(e)<d$ at the stopping node, \emph{one} single chord distribution per
binary node serves all $64$ threshold groups simultaneously, amortizing the chord purchase over all
$b=64$ groups.

\subsection{Tracing until an edge stops}\label{s:tracing}

Recall $b=64$, $d=2^{-18}$, $M=4096$, $Q=16384$, and the $b$ threshold groups
$\eta_1=d/4$, $\tau_j=\eta_j/1024$, $\beta_j=\eta_j/4096$, $\eta_{j+1}=\beta_j/32$ from
\eqref{e:parameters}--\eqref{e:thresholds}. Fix one threshold group $j\in\{1,\dots,b\}$ and drop
the index $j$ from $\eta,\tau,\beta$.

For every binary tree edge $e\in T$, start at its own binary node $i(e)$ (where $\ha=0$) and walk
upward along its ancestor chain in the partition tree. At each step we move from a child block $A$
(where $\ha_A(e)<\beta$ holds as long as the trace has not stopped) to its direct parent $B$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Binary step with large $u_A(e)$:} If $B$ is a binary node and $u_A(e)\ge\eta$, stop and
  record a \emph{swap} at $(A,B)$.
\item \emph{Binary step with small $u_A(e)$:} If $B$ is a binary node and $u_A(e)<\eta$, inspect
  where the representative of $B=P_A$ attaches in $A$. If it falls on the small side of $T[A]-e$,
  stop and record a \emph{stray}. Otherwise it falls on the large side, so the accumulation
  increases by exactly $u_A(e)$ (that is, $\ha_B(e)-\ha_A(e)=u_A(e)$).
\item \emph{Region step:} If $B$ is a region, the increment is $\ha_B(e)-\ha_A(e)$ (including both
  internal $\HH$-links of $B$ and tracking tables $\hz_G$ recorded at $B$).
\end{enumerate}
In cases~2 (no stray) and~3, if the increment pushes the accumulation to $\ha_B(e)\ge\beta$, stop
and record an \emph{accumulation}. If $e$ reaches the root $P$ without ever stopping, call $e$
\emph{root-reaching}.

Each outcome corresponds to a distinct charging mechanism: swaps are handled in
\crefrange{s:service}{s:exchange}, accumulations in this section (binary increments) and
\cref{s:region} (region increments), strays and check failures via registrations, and
root-reaching edges by the final dual contradiction in \cref{s:finish}.

\paragraph{Registering strays.}
When case~2 occurs at $(A,B)$, both $T[A]$ and $u_A(e)<\eta$ are known before the representative of
$B=P_A$ is sampled. The probability that $P_A$'s representative falls on the small side is at most
$u_A(e)/m_{P_A}\le u_A(e)/(1-u^{90})\le 2u_A(e)$. Whenever a stray occurs, we register a loss of
$p_e$ into the random charge $D_T$ (averaged over the $b$ groups). Its conditional expectation at
the moment of testing is at most $2p_e u_A(e)$. Along any realized history of edge $e$ up to its
stray or stop, all previous non-stray binary increments summed to less than $\beta$, and the final
tested step had $u_A(e)<\eta$, so $\sum u_A(e) < \beta+\eta$. Summing over all binary edges $e$,
the total conditional-expectation budget of stray registrations in group $j$ is at most
$2(\beta+\eta)W_0$.

\paragraph{Capped increments and check registrations.}
For every positive increment $\ha_B(e)-\ha_A(e)>0$ occurring in case~2 (no stray) or case~3, only
the portion needed to reach $\beta$ counts: define
\[
  t\ :=\ \min\bigl\{\ha_B(e)-\ha_A(e),\ \beta-\ha_A(e)\bigr\},\qquad w\ :=\ \frac{t}{\beta}\in(0,1].
\]
For every binary edge $e$ and fixed threshold group, $\sum w \le 1$ along its trace, with equality
$\sum w = 1$ whenever $e$ stops at an accumulation. At each positive increment, perform one check:
\begin{itemize}[leftmargin=1.8em]
\item if $B$ is a binary node, check whether $B$ is \emph{clean} (\cref{s:trace});
\item if $B$ is a region, check whether at most $M=4096$ actual edges of $T$ enter $B$ from
  $\comp{B}$.
\end{itemize}
If the check fails, register $wp_e$ into $D_T$; if it passes, call the increment \emph{effective}.
Conditioned on $T[B]$ (and before sources outside $B$ are revealed), $t$ and $w$ are completely
determined. For a binary node $B$, the conditional failure probability of cleanness is at most
$2d+10u^{90}$ (\cref{s:trace}). For a region $B$, the expected number of tree edges entering $B$
from $\comp{B}$ is at most $(1+u^{90})r_B\le(1+u^{90})(2+u^{90})<3$, so by Markov's inequality the
conditional probability that more than $M$ edges enter $B$ is at most $3/M$. Summing over all
binary edges $e$ (each having $\sum w\le 1$), the total conditional-expectation budget of all check
registrations in group $j$ is at most
\[
  \Bigl(2d + \frac{3}{M} + 10u^{90}\Bigr)W_0 .
\]

Notice the key structural fact about binary increments: an increment at a binary step is counted
only when there is \emph{no} stray, in which case
\[
  \ha_B(e)\ =\ \ha_A(e) + u_A(e)\ <\ \beta + \eta\ \le\ \beta_1 + \eta_1\ <\ d ,
\]
even if $e$ crossed $\beta$ and stopped! That single inequality $\ha_B(e)<d$ is what allows a
single three-cut colour test (\cref{l:clean}) at $B$ to govern all $64$ threshold groups at once.

\subsection{Binary steps share one chord distribution}\label{s:binarychords}

We now work on the \emph{fixed} base tree $T$ selected in \cref{s:fixtree} (which satisfies
$B^*\le u^{35}W$). Fix any binary node $B$ and one of its two children $A$, and look at all binary
edges $e\in T[A]$ that received an effective positive binary increment at $(A,B)$ in at least one
of the $b=64$ threshold groups. Every such edge satisfies $\ha_A(e)\le d$ and $u_A(e)<\eta_1<d$,
their small sides in $T[A]$ are nested (\cref{s:trace}), and the representative of $B$ in $T$ lies
\emph{outside} all of those small sides (since no stray occurred).

Let $w_e(B)$ be the sum over all $j\in\{1,\dots,b\}$ of the effective binary weights $w$ earned by
$e$ at $B$. Writing $u'=u_A(e)$, we claim:
\begin{equation}\label{e:wsum}
  w_e(B)\ \le\ \sum_{j:\ u'<\eta_j}\min\Bigl\{1,\,\frac{u'}{\beta_j}\Bigr\}
  \ \le\ \min\Bigl\{\frac{25}{24},\,\frac{2u'}{\beta_b}\Bigr\}.
\end{equation}
Indeed, if no index satisfies $u'<\eta_j$, then $w_e(B)=0$. Otherwise let $l$ be the largest index
with $u'<\eta_l$. Then term $l$ is at most~$1$, term $l-1$ is at most
$u'/\beta_{l-1} < \eta_l/\beta_{l-1} = 1/32$, and each earlier term shrinks by a further factor
$\beta_{j+1}/\beta_j=2^{-17}$, so the sum is at most
$1 + \frac{1}{32}\sum_{k\ge 0}2^{-17k} < 1 + \frac{1}{24} = \frac{25}{24}$. Likewise,
$\sum_{j\le l} u'/\beta_j \le \frac{u'}{\beta_b}\sum_{k\ge 0}2^{-17k} < \frac{2u'}{\beta_b}$.

\paragraph{Prefix sampling of shared chords.}
Recall $\sigma_0=1/(32b)=2^{-11}$. For each binary node $B$ and each child $A$ of $B$, order the
links of group $B$ by their endpoint in $A$ so that the links entering each nested small side form
a prefix of this ordering. Take a prefix of total capacity up to $\frac{25}{48}\beta_b$ (splitting
the last link fractionally if needed). Sample \emph{at most one} chord from this prefix, giving
each capacity amount $y'$ selection probability $2\sigma_0 y'/\beta_b$ (and selecting nothing with
the remaining probability; the total selection probability is at most
$\frac{2\sigma_0}{\beta_b}\cdot\frac{25\beta_b}{48}=\frac{25}{24}\sigma_0<1$). Perform this
single-chord trial independently for each child $A$ of every binary node $B$.

Because each link $e'$ of binary group $i$ pays $c'_{e'} = p_i + (c'_{e'}-p_i)$, and the total
selection probability across both children of $i$ is at most $2\cdot\frac{25}{24}\sigma_0 =
\frac{25}{12}\sigma_0$ while each link $e'\in i$ is selected with probability at most
$2\cdot\frac{2\sigma_0}{\beta_b}y_{e'} = \frac{4\sigma_0}{\beta_b}y_{e'}$ (summing over its two
ends), the expected total cost of all chords purchased across all binary nodes is at most
\begin{equation}\label{e:chord-cost}
  \EE\bigl[c'(\text{chords})\bigr]
  \ \le\ \sigma_0\Bigl(\frac{25}{12}\,W_0 + \frac{4}{\beta_b}\sum_{i\text{ binary}} J_i\Bigr)
  \ \le\ \sigma_0\Bigl(\frac{25}{12}\,W_0 + \frac{4J}{\beta_b}\Bigr).
\end{equation}
Crucially, \eqref{e:chord-cost} involves only the microscopic binary excess sum
$\sum_i J_i\le J\le u^{90}W$---never the region-scale cost $J_{\mathrm{all}}$!

Now check the hitting probability for a fixed binary edge $e\in T$. At any binary ancestor $B$
where $w_e(B)>0$, the small side of $e$ receives capacity $u'=u_A(e)$ from group $B$ (all lying in
a prefix of the ordering). If $u'\le \frac{25}{48}\beta_b$, the entire small side lies inside the
sampled prefix, so a chord enters the small side with probability
$\frac{2\sigma_0 u'}{\beta_b}\ge \sigma_0 w_e(B)$ by \eqref{e:wsum}; if $u'>\frac{25}{48}\beta_b$,
the entire sampled prefix lies inside the small side, giving probability
$\frac{25}{24}\sigma_0\ge\sigma_0 w_e(B)$ again by \eqref{e:wsum}! Whenever a chord of group $B$
enters the small side of $e$, its other endpoint lies in the opposite child of $B$ while the
representative of $B$ in $T$ attaches outside the small side, so the tree path in $T$ between the
chord's endpoints must pass through $e$; say then that $e$ is \emph{hit} by $B$.

Across different binary ancestors $B$ of $e$, the chord trials are independent and satisfy
$\sum_B w_e(B)\le b$ (since each of the $b$ threshold groups contributes at most~$1$ to $e$). Using
$1-e^{-x}\ge x-x^2/2$ and $\sigma_0\sum_B w_e(B)\le \sigma_0 b = 1/32$,
\[
  \PR(e\text{ is hit})
  \ \ge\ 1 - \prod_B\bigl(1-\sigma_0 w_e(B)\bigr)
  \ \ge\ 1 - \exp\Bigl(-\sigma_0\sum_B w_e(B)\Bigr)
  \ \ge\ \frac{63}{64}\,\sigma_0\sum_B w_e(B) .
\]

\begin{lemma}[A hit edge has at most two prefix colours]\label{l:joint}
After contracting all chords purchased in any realization of the trials above, every hit binary
edge $e$ is a non-bridge, and on every cycle of the resulting cactus the hit edges have at most
two prefix colours.
\end{lemma}

\begin{proof}
If $e$ is hit by a bought chord of $B$, that chord closes a fundamental cycle through $e$, so $e$
is not a bridge. Suppose for contradiction that some cycle of the cactus carried three hit edges
$e_1,e_2,e_3$ of three distinct prefix colours. For each $e_r$, pick a binary ancestor $B_r$ whose
bought chord hits $e_r$ (recall $B_r$ passed the cleanness check and satisfies
$\ha_{B_r}(e_r)<d$). Let $B$ be a deepest (inclusionwise minimal) node among $B_1,B_2,B_3$, say
$B=B_1$. The tree path in $T$ joining the two endpoints of $B$'s bought chord passes through $e_1$
and lies entirely inside $T[B]$. Because that bought chord was contracted, it cannot cross any
$2$-edge cut of the cycle; hence its tree path in $T[B]$ must also pass through $e_2$ and $e_3$
(otherwise $e_1$ together with $e_2$ or $e_3$ would separate its endpoints). Thus $e_1,e_2,e_3$ all
lie inside $T[B]$. Since $B_2$ and $B_3$ contain $e_2$ and $e_3$ respectively and are no deeper
than $B$, both $B_2$ and $B_3$ must be equal to $B$ or strict ancestors of $B$. By monotonicity of
$\ha$, all three edges satisfy $\ha_B(e_r)\le\ha_{B_r}(e_r)<d$. Since $B$ is clean, \cref{l:clean}
forbids three distinct prefix colours on the cycle, a contradiction.
\end{proof}

By \cref{l:joint} and \cref{l:same-colour} (with $q=2$), any realization of the chord trials yields
a feasible strip candidate with net saving at least $\frac16\sum_{e\text{ hit}}p_e -
c'(\text{chords})$ relative to $c'(T)$. Because the hitting probability of each $e$ remains an
explicit product of independent per-node survival probabilities as individual child trials are
fixed one by one, deterministic conditional expectations select a concrete set of chords achieving
at least the expected net saving:
\[
  \frac16\cdot\frac{63}{64}\,\sigma_0\sum_e p_e\sum_B w_e(B)
  - \sigma_0\Bigl(\frac{25}{12}\,W_0 + \frac{4J}{\beta_b}\Bigr)\ \le\ B^* .
\]
Dividing by $\frac{63}{384}\sigma_0 b$, noting that $\frac{6\cdot 64}{63}\cdot\frac{25}{12} =
\frac{800}{63} < 13$, and using $B^*\le u^{35}W$, $J\le u^{90}W$, and $\sigma_0,\beta_b>u$:
\begin{equation}\label{e:binary-charge}
  \frac{1}{b}\sum_e p_e\sum_B w_e(B)
  \ \le\ \frac{6\cdot 64}{63\,b}\Bigl(\frac{B^*}{\sigma_0}+\frac{25}{12}W_0+\frac{4J}{\beta_b}\Bigr)
  \ \le\ \frac{13}{b}\,W_0 + u^{20}W .
\end{equation}
Notice that even though one binary edge $e$ can earn increments in many threshold groups, the
saving is realized once when $e$ is hit, while \eqref{e:binary-charge} directly bounds the
average over all $b=64$ groups of the effective binary weight earned by all edges!

\subsection{A five-colour lemma using only cleanness of children}\label{s:twosides}

In \cref{s:service} we will also buy chords at a binary node $B$ where $\ha_B$ may already be
large, knowing only that $\ha_A(e)\le d$ inside a child $A$ of $B$ and that both children of $B$
are clean. The following variant of \cref{l:joint} handles that situation cleanly.

\begin{lemma}[The two sides of a binary node]\label{l:two-sides}
Assign each candidate binary tree edge $e$ a designated binary ancestor $B$ such that: (i)~$e$
lies inside one child $A$ of $B$ with $\ha_A(e)\le d$; (ii)~both direct children of $B$ are clean;
and (iii)~a purchased chord belonging to group $B$ hits $e$. Then after contracting all these
purchased chords, every candidate edge is a non-bridge with at most five prefix colours per cycle.
\end{lemma}

\begin{proof}
Each candidate lies on the fundamental cycle of its bought chord. Suppose a cycle carried six
candidates $e_1,\dots,e_6$ of six distinct prefix colours, and let $B$ be a deepest node among
their six designated binary nodes (say designated for $e_1$). The tree path in $T$ between the
endpoints of $B$'s bought chord passes $e_1$, hence must pass all six edges (as no $2$-edge cut of
the cycle separates its endpoints). That tree path consists solely of a path inside the left child
$A_1$ of $B$, the representative edge of $B$, and a path inside the right child $A_2$ of $B$. For
any $e_r$ lying inside $A_1$ (or $A_2$), its designated binary node cannot be strictly deeper than
$B$, so it is either $B$ or an ancestor of $B$; by monotonicity of $\ha$, $\ha_{A_1}(e_r)\le d$
(respectively $\ha_{A_2}(e_r)\le d$). Since both $A_1$ and $A_2$ are clean, \cref{l:clean} shows
that the candidates inside $A_1$ contribute at most~$2$ prefix colours, those inside $A_2$ at
most~$2$ prefix colours, and the representative edge of $B$ itself at most~$1$ prefix colour---at
most~$5$ colours in total, a contradiction.
\end{proof}

\subsection{What remains for the regions}\label{s:regionleft}

We have now bounded all effective \emph{binary} increments by \eqref{e:binary-charge}. Fix one
threshold group $j\in\{1,\dots,b\}$ and consider all binary edges $e$ that stopped at an
\emph{accumulation} ($\sum w = 1$ across binary and region steps). Split these accumulation edges
into two classes:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item those whose sum of effective \emph{region} weights $w$ is strictly below $1/128$: their
  effective region contribution sums to at most $W_0/128$;
\item those whose sum of effective region weights $w$ is at least $1/128$ (equivalently, effective
  region accumulation at least $\beta/128$): these are handled in \cref{s:region}.
\end{enumerate}

\section{The Two Costs of a Region}\label{s:region}

Why does \cref{s:regionleft}'s second class need its own section rather than a single call to
\cref{l:two-rounds}? Recall the two error scales from \cref{s:constants}: the total price weight
of regions is $J_{\mathrm{all}}\le 62\mu W = 62\cdot 2^{-64}W$, whereas the smallest accumulation
threshold is $\beta_b=2^{-1103}$. A naive call to \cref{l:two-rounds} on all region links and
complete core tables $z_G$ with threshold $\beta_b/(512Q)$ would divide $J_{\mathrm{all}}$ by
$\beta_b$, blowing up the cost far past $W$!

We avoid dividing $\mu W$ by $\beta_b$ by separating two distinct tasks:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Finding a witness chord:} Whenever an edge $e$ accumulates $\ge\beta/128$ across
  regions, either a \emph{short} link (of price $\le 10p_B$) or short pair of $\mathcal L_G$
  crosses $e$'s split, OR at least $\beta/256$ of \emph{long/foreign} capacity ($\yres_D$) crosses
  it. For short links we never divide by $\beta$: a direct combinatorial selection
  (\cref{l:three-per}) picks at most~$3$ witnesses per stretch of every child at total cost
  $O(\mu W)$. Only the tiny long/foreign cost $Z^{\mathrm r}\le u^{85}W$ is ever divided by
  $\beta$!
\item \emph{Bounding prefix colours on a cycle:} To prove that a region cycle carries at most
  $Q=16384$ prefix colours, the three-way colour test only needs the complete regional capacity
  crossing two cuts to be below a fixed constant $2t^{\mathrm a}=1/64$---not down to $\beta_b$!
\end{enumerate}
Hence each region carries two capacities, $\yall_D$ (full cost $\le 7\cdot 10^7\mu W$, covered at
constant threshold $t^{\mathrm a}=1/128$) and $\yres_D$ (restricted cost $\le u^{85}W$, covered at
small threshold $t^{\mathrm r}=\beta/(1024Q)$).

Throughout this section, the base tree $T$ is fixed (with $B^*\le u^{35}W$ from \cref{l:fix-tree}).
Recall from \cref{l:prepare} that $\mathcal U$ is the set of pre-merge dropped branch nodes making
up the regions, satisfying \eqref{e:dropped}--\eqref{e:region-scale}, and that the children of a
region $D$ (its boundary children) and the children of a pre-merge node $B\in\mathcal U$ are kept
strictly distinct.

\subsection{Backup trees and short connections at each dropped branch node}\label{s:shortlinks}

All links purchased in this subsection are used strictly for the region chord-and-delete candidate
of this section.

\paragraph{Step 1: Buy a local backup tree inside every dropped branch node.}
For every $B\in\mathcal U$, buy a real spanning tree on the children of $B$:
\begin{itemize}[leftmargin=1.8em]
\item If $B$ is an initial branch node of $\mathcal B$, its original children are already connected
  in the strip metric by links of cost at most $p_B$; since each current child of $B$ is a union of
  original children, contracting those unions still leaves a spanning tree on the $k_B$ children of
  $B$ with every edge costing at most $p_B$, for total cost at most $(k_B-1)p_B\le k_B p_B$.
\item If $B$ is an equal-price inserted branch node, then $t_B\le\xi$ (by \cref{l:bounded}), so its
  local spanning tree distribution (\cref{a:bounded}) has marginals inflated by at most $1+2\xi<2$,
  which guarantees a spanning tree of actual cost at most twice the belonging capacity cost of $B$.
\end{itemize}
Summing over all $B\in\mathcal U$ using \eqref{e:dropped} and \eqref{e:region-scale}, the total
cost of all backup trees is at most $61\mu W + 2J_{\mathrm{all}} \le 200\mu W$.

Inside each region $D$, combine the backup trees of all $B\in\mathcal U$ composing $D$ with the
subtrees $T[C']$ inside every boundary child $C'$ of $D$ to form a new spanning tree $\Tsharp$ on
$D$. (We keep the original base tree $T$ for the analysis; $\Tsharp$ is purely a geometric tool for
selecting short witnesses inside $D$.) By construction, $\Tsharp[B]$ and $\Tsharp[C]$ are connected
subtrees for every $B\in\mathcal U$ inside $D$ and every child $C$ of $B$. Furthermore, if a binary
edge $e\in T[D]$ (which necessarily lies inside some boundary child of $D$) is \emph{not} hit by
any backup edge of $D$, then removing $e$ from $\Tsharp$ produces the \emph{exact same} bipartition
of $D$ as removing $e$ from $T[D]$: both trees contain $e$ and have the same subtrees inside all
boundary children, and no edge of $\Tsharp$ other than $e$ crosses the split $T[D]-e$.

\paragraph{Step 2: Selecting short witnesses (at most three per stretch).}
For each pre-merge node $B\in\mathcal U$, list two classes of selectable short connections (every
pair having strip distance at most $10p_B$):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Cross-child connections:} all pairs of sites in $B$ at strip distance at most $10p_B$
  that lie in two \emph{different} children of $B$ (each quoted by its shortest strip path). Note
  that these include the endpoint pairs of all $\HH$-links belonging to $B$ with $c'_e\le 10p_B$.
\item \emph{Same-child connections:} all short pairs $xy\in\mathcal L_G$ (for any green group $G$
  originating at $B$) whose two endpoints happen to lie in the \emph{same} child of $B$. By
  \cref{s:sources}, every endpoint $x\in P_G$ of a same-child connection also possesses at least one
  cross-child connection (of length $\le 2p_B\le 10p_B$) to another child of $B$!
\end{itemize}
For both classes, the endpoint path on $\Tsharp$ lies entirely inside $\Tsharp[B]$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  pt/.style={circle,fill=ink,inner sep=0pt,minimum size=4.4pt},
  an/.style={circle,fill=rust,inner sep=0pt,minimum size=5.2pt}]
 \fill[tint,rounded corners=9pt] (-.7,-.65) rectangle (11.3,1.42);
 \node[quiet,anchor=west,font=\footnotesize] at (-.55,1.12){child $C$ of $B$, contracted tree $R_C$};
 \draw[ink,thick] (0,0)--(10.6,0);
 \foreach \x in {0,1.06,2.12,3.18,4.24,5.3,6.36,7.42,8.48,9.54,10.6}{\node[pt] at (\x,0){};}
 \node[an] at (0,0){}; \node[an] at (5.3,0){}; \node[an] at (10.6,0){};
 \node[rust,anchor=north east,font=\footnotesize] at (.05,-.12){anchor};
 \node[rust,anchor=north,font=\footnotesize] at (5.3,-.14){anchor};
 \node[rust,anchor=north west,font=\footnotesize] at (10.55,-.12){anchor};
 \draw[<->,ocean] (0,.44) -- (5.3,.44);
 \node[ocean,anchor=south,font=\footnotesize] at (2.65,.46){stretch};
 \draw[<->,ocean] (5.3,.44) -- (10.6,.44);
 \node[ocean,anchor=south,font=\footnotesize] at (7.95,.46){stretch};
 \draw[rust,thick] (3.18,0) .. controls (2.8,-1.25) and (.6,-1.25) .. (0,-.05);
 \node[rust,anchor=north,font=\footnotesize] at (1.65,-1.05){cross-child: prefix of a stretch};
 \draw[ocean,thick,densely dashed] (6.36,0) .. controls (7.1,-1.25) and (9.6,-1.25) .. (10.6,-.05);
 \node[ocean,anchor=north,font=\footnotesize] at (8.48,-1.05){same-child: covers remaining middle};
\end{tikzpicture}
\caption{Inside a child $C$ of a dropped branch node $B\in\mathcal U$. After contracting unmarked
edges of $\Tsharp[C]$ to form $R_C$, the leaves, branch vertices, and backup-tree anchors partition
$R_C$ into stretches. Two cross-child connections cover the longest prefix and suffix of each
stretch; if any middle remains uncovered, a single same-child connection covers all of it at once.}
\label{f:region}
\end{figure}

\begin{lemma}[At most three short connections per stretch]\label{l:three-per}
Fix $B\in\mathcal U$. For each child $C$ of $B$, mark every binary edge $e\in\Tsharp[C]$ whose
split $(X,Y')$ of $\Tsharp[C]-e$ satisfies
\begin{equation}\label{e:mark}
  \HH(X,Y') - m_{i(e)}\ \le\ d .
\end{equation}
Then one can select in polynomial time at most $30(k_B+s_B)$ selectable short
connections at $B$ (cross-child and same-child) such that every marked edge hit (on $\Tsharp$) by
any selectable short connection at $B$ is hit by at least one selected connection.
\end{lemma}

\begin{proof}
Fix a child $C$ of $B$. Contract every unmarked edge of $\Tsharp[C]$ to obtain a tree $R_C$ whose
edges are precisely the marked edges inside $C$ (if there are none, select nothing for $C$). Every
leaf of $R_C$ corresponds to a whole leaf side $X_{\mathrm{leaf}}\ssub C$ bounded by a single
marked edge $e$. Because $\HH(\delta X_{\mathrm{leaf}})\ge 2$ while its capacity to
$C\setminus X_{\mathrm{leaf}}$ is at most $m_{i(e)}+d\le 1+d+u^{90}$, the capacity leaving $C$ from
$X_{\mathrm{leaf}}$ is at least $1-d-u^{90} > 1/2$. Since the leaf sides are pairwise disjoint, the
number of leaves $l_C$ of $R_C$ satisfies $l_C < 2r_C$ (note that this holds even if $r_C$ is far
above~$2$).

Call the attachment points in $C$ of the local backup tree of $B$ the \emph{anchors}, and mark
their images in $R_C$. Let $g_C$ be the degree of $C$ in the local backup tree of $B$ (so $C$ has
at most $g_C$ anchors). Deleting no edges, split $R_C$ at all leaves, branch vertices (degree
$\ge 3$), and anchors to decompose the edge set of $R_C$ into edge-disjoint paths called
\emph{stretches}, whose interior vertices all have degree~$2$ in $R_C$ and are not anchors. A tree
with $l_C$ leaves has at most $2l_C-3$ maximal degree-$2$ paths, and each of the at most $g_C$
anchors splits at most one path in two, so the number of stretches is at most
$2l_C + g_C \le 4r_C + g_C$.

Now examine how selectable connections hit edges of a single stretch $S_{\mathrm{str}}$
(\cref{f:region}):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Cross-child connections:} Inside $\Tsharp[C]$, the $\Tsharp$-path of any cross-child
  connection either does not meet $C$, or runs from one site in $C$ to an anchor, or joins two
  anchors. Because $S_{\mathrm{str}}$ has no internal branch vertices or anchors, the edges of
  $S_{\mathrm{str}}$ hit by a cross-child connection must form either the empty set, a prefix of
  $S_{\mathrm{str}}$, a suffix of $S_{\mathrm{str}}$, or the whole stretch. Selecting one witness
  for the longest covered prefix and one for the longest covered suffix of $S_{\mathrm{str}}$ (at
  most $2$ connections) covers every edge of $S_{\mathrm{str}}$ hit by any cross-child connection!
\item \emph{Same-child connections:} Suppose a contiguous middle sub-stretch $S_{\mathrm{mid}}
  \subseteq S_{\mathrm{str}}$ remains uncovered after the two cross-child witnesses. Consider any
  site $x\in C$ that possesses a cross-child connection to another child of $B$, and let $a(x)$ be
  the anchor through which that cross-child connection exits $C$. For every edge $e\in
  S_{\mathrm{mid}}$, $x$ and $a(x)$ must lie on the \emph{same} side of $\Tsharp[C]-e$ (otherwise
  that cross-child connection would hit $e$, contradicting that $S_{\mathrm{mid}}$ is uncovered).
  Because $S_{\mathrm{mid}}$ contains no anchor in its interior, every anchor lies consistently on
  either the left side or the right side of the entire sub-stretch $S_{\mathrm{mid}}$; hence every
  site $x\in C$ with a cross-child connection also lies strictly to the left or strictly to the
  right of all of $S_{\mathrm{mid}}$! Since both endpoints of any same-child connection in $C$
  have cross-child connections, any same-child connection hitting \emph{one} edge of
  $S_{\mathrm{mid}}$ must have one endpoint to the left of $S_{\mathrm{mid}}$ and the other to
  the right, so it hits \emph{every} edge of $S_{\mathrm{mid}}$ at once! Selecting just~$1$ such
  same-child connection (if any exists) covers all remaining hit edges of $S_{\mathrm{str}}$. (A
  same-child connection inside another child $C'\ne C$ never meets $\Tsharp[C]$.)
\end{itemize}
Thus at most~$3$ connections per stretch suffice. Summing over all children $C$ of $B$, using
$\sum_C g_C = 2(k_B-1)$ and $\sum_C r_C = 2k_B + s_B$, the total number of connections selected at
$B$ is at most
\[
  3\sum_C (4r_C + g_C)\ =\ 3\bigl(4(2k_B+s_B) + 2(k_B-1)\bigr)\ \le\ 30(k_B+s_B).
\]
Every step requires only tree contraction, pair enumeration, and path checks.
\end{proof}

To see why the third (same-child) connection is genuinely needed, imagine $C$ as a long path whose
two endpoints each have a single backup edge to different sibling children and no other cross-child
connections: neither cross-child connection hits any edge of the path, yet a short same-child pair
joining the two endpoints hits the entire path at once (\cref{f:region}).

Since every selected connection at $B$ costs at most $10p_B$, summing over all $B\in\mathcal U$
using \eqref{e:dropped} bounds their total purchase cost by
\begin{equation}\label{e:short-cost}
  300\sum_{B\in\mathcal U}(k_B+s_B)p_B\ \le\ 300(61\mu + 7\xi)W\ \le\ 19000\,\mu W .
\end{equation}

\subsection{Two regional capacities and two calls to two-round covering}\label{s:bottomup}

For each region $D$, define two auxiliary capacities (links of second tables priced at actual strip
distance $\dist$, all other links priced at $c'_e$):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Complete regional capacity $\yall_D$:} all internal $\HH$-links belonging to $D$,
  together with all \emph{complete} core tables $z_G$ of green groups belonging to $D$.
\item \emph{Restricted regional capacity $\yres_D$:} only those internal $\HH$-links belonging to
  some pre-merge $B\in\mathcal U$ inside $D$ that are \emph{long} ($c'_e>10p_B$), together with all
  \emph{restricted} core tables $\zres_G$ of green groups belonging to $D$.
\end{itemize}
Each link is tagged by its originating region $D$ (in particular, a link of $\zres_G$ or $z_G$ is
included even if both endpoints lie in the same boundary child of $D$). Let $Z^{\mathrm{all}}$ and
$Z^{\mathrm r}$ be the sums of capacity times price over all regions $D$ for $\yall_D$ and
$\yres_D$ respectively. By \eqref{e:table2} (with $C_{\mathrm p}=10^6$), \eqref{e:region-scale},
\eqref{e:uniform}, and \cref{l:restricted}, noting that every long link ($c'_e>10p_B$) satisfies
$c'_e < 2(c'_e-p_B)$:
\begin{equation}\label{e:short-Z}
\begin{aligned}
  Z^{\mathrm{all}} &\ \le\ J_{\mathrm{all}} + 10^{6}\bigl(J_{\mathrm{all}} + 2^{-70L_2}W\bigr)
    \ \le\ 7\cdot 10^{7}\mu W ,\\
  Z^{\mathrm r} &\ \le\ 2J + 2\cdot 10^{6}\cdot 2^{-70L_2}W\ \le\ u^{85}W .
\end{aligned}
\end{equation}

\begin{lemma}[Witnesses for effective region accumulations]\label{l:short-witness}
Fix a threshold group $j\in\{1,\dots,b\}$ (dropping index $j$), and let $e\in T$ be an
accumulation edge whose effective region weights $w$ sum to at least $1/128$ (so its effective
region increments total at least $\beta/128$). Then at least one of the following holds:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item At some region $D$ along $e$'s trace whose entry check ($\le M$ entries) succeeded, a backup
  edge already bought at $D$ or a short connection selected by \cref{l:three-per} inside $D$ hits
  $e$ on the original base tree $T$.
\item Summed over all regions $D$ along $e$'s trace that passed the entry check, the $\yres_D$
  capacity crossing the fundamental cut of $e$ in $T$ is at least $\beta/256$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose~(2) fails, so the total $\yres_D$-capacity crossing $T-e$ across all regions along $e$'s
trace that passed the entry check is strictly less than $\beta/256$. Because the effective region
increments of $e$ across those same regions total at least $\beta/128 > \beta/256$---and every
increment in $\ha_D(e)-\ha_A(e)$ comes either from $\yres_D$, from a short $\HH$-link ($c'_e\le
10p_B$), or from a unit short pair in $\mathcal L_G$---there must exist some region $D$ along $e$'s
trace that passed the entry check where at least one selectable short connection (either an
$\HH$-link with $c'_e\le 10p_B$ from some $B\in\mathcal U$ in $D$, or a short pair of $\mathcal L_G$
from some $B\in\mathcal U$ in $D$) crosses the split $T[D]-e$.

If any backup edge of $D$ already hits $e$ on $T$, then~(1) holds and we are done. Otherwise, as
noted in \cref{s:shortlinks}, switching from $T[D]$ to $\Tsharp$ leaves the bipartition of $D$
across $e$ completely unchanged. Let $A$ be the boundary child of $D$ containing $e$; by the
tracing invariant on entering $D$, $\ha_A(e)<\beta$. Walk upward from $A$ through the pre-merge
dropped branch nodes $B\in\mathcal U$ inside $D$, and let $B$ be the \emph{first} (deepest) node
on this chain at which some selectable short connection of $B$ crosses the split $\Tsharp-e$; let
$C$ be the direct child of $B$ containing $A$. (Such a $B$ exists on this chain because $\Tsharp$
is connected inside every $B'\in\mathcal U$ and every child $C'$ of $B'$; note that a same-child
pair of $\mathcal L_G$ with both ends in $C$ is still considered at its originating node $B$.)

Now inspect the split $(X,Y')$ of $\Tsharp[C]-e$. Its $\HH$-crossing capacity inside $A$ (other
than $e$'s own group $i(e)$) is $a_A(e)\le\ha_A(e)<\beta$. Any additional $\HH$-link crossing
$\Tsharp[C]-e$ originates from a dropped node strictly below $B$, and by minimality of $B$ cannot
be a short link ($c'_e\le 10p_{B'}$), so it must be a long link in $\yres_D$! Since~(2) failed,
the total capacity of all such long links is strictly below $\beta/256$. Hence
\[
  \HH(X,Y') - m_{i(e)}\ <\ \beta + \frac{\beta}{256}\ <\ d ,
\]
so $e$ satisfies the marking criterion \eqref{e:mark} at $(B,C)$! Therefore \cref{l:three-per}
selected a short connection at $B$ hitting $e$ on $\Tsharp$---and since $e$'s split on $\Tsharp$
agrees with its split on $T[D]$, that selected connection hits $e$ on $T$, giving~(1).
\end{proof}

\paragraph{Two calls to two-round covering.}
Recall $t^{\mathrm r}=\beta/(1024Q)$ and $t^{\mathrm a}=1/128$ from
\eqref{e:parameters}--\eqref{e:thresholds}. On the fixed base tree $T$, apply \cref{l:two-rounds}
twice:
\begin{itemize}[leftmargin=1.8em]
\item once to $\sum_D\yres_D$ with threshold $t^{\mathrm r}=\beta/(1024Q)$ (cost $\le 24 Z^{\mathrm r}/t^{\mathrm r}$);
\item once to $\sum_D\yall_D$ with threshold $t^{\mathrm a}=1/128$ (cost $\le 24 Z^{\mathrm{all}}/t^{\mathrm a}$).
\end{itemize}
Buy all links returned by both calls together with all backup trees ($\le 200\mu W$) and all
selected short connections ($\le 19000\mu W$ by \eqref{e:short-cost}). Using \eqref{e:short-Z} and
$t^{\mathrm r}>u$, the total purchase cost is at most
\begin{equation}\label{e:short-purchase}
  C_{\mathrm{reg}}\ \le\ 19200\,\mu W + \frac{24 Z^{\mathrm r}}{t^{\mathrm r}}
  + \frac{24 Z^{\mathrm{all}}}{t^{\mathrm a}}
  \ \le\ 19200\,\mu W + 24 u^{84} W + 24\cdot 128\cdot 7\cdot 10^7\,\mu W
  \ \le\ 2.2\cdot 10^{11}\,\mu W .
\end{equation}
Notice the triumph of the two-cost split: the \emph{only} division by $\beta$ in the entire region
section acts on $Z^{\mathrm r}\le u^{85}W$, leaving $Z^{\mathrm{all}}$ multiplied solely by the
constant $24/t^{\mathrm a}=3072$!

\begin{lemma}[At most $Q$ prefix colours on a region cycle]\label{l:short-colours}
After contracting all links bought in \eqref{e:short-purchase}, every accumulation edge $e$ of
\cref{l:short-witness} is a non-bridge, and every cycle of the resulting cactus carries at most
$Q=16384$ prefix colours among these edges.
\end{lemma}

\begin{proof}
In case~1 of \cref{l:short-witness}, a bought backup edge or selected short connection hits $e$,
so $e$ is not a bridge. In case~2, the $1$-edge fundamental cut of $e$ carries $\sum_D\yres_D$-capacity
at least $\beta/256 > t^{\mathrm r}$, so Round~1 of \cref{l:two-rounds} bought a link hitting $e$,
making $e$ a non-bridge as well.

Suppose for contradiction that some cycle of the cactus carried $Q+1$ edges $e_0,e_1,\dots,e_Q$ of
\cref{l:short-witness} having $Q+1$ distinct prefix colours. Choose $e$ among them whose stopping
branch node in \cref{s:tracing} is deepest (inclusionwise minimal). We exhibit a region $D$ along
$e$'s trace that passed the $\le M$ entry check and contains a witness link (either a bought short
connection/backup edge, or a link in $\yres_D$) whose tree path on $T$ passes through \emph{all}
$Q+1$ selected edges:
\begin{itemize}[leftmargin=1.8em]
\item In case~1 of \cref{l:short-witness}, the bought connection hitting $e$ at region $D$ was
  contracted, so it cannot cross any $2$-edge cut of the cycle and therefore its tree path in $T$
  must pass through all $Q+1$ edges.
\item In case~2, for each of the $Q$ other selected edges $e'$, the $2$-edge cut $\{e,e'\}$ is not
  crossed by any bought link, so by \cref{l:two-rounds} the symmetric difference of the fundamental
  cuts of $e$ and $e'$ has total $\sum_D\yres_D$-capacity strictly below $2t^{\mathrm r}$. Across
  all $Q$ other edges, the capacity of $\yres_D$ crossing $T-e$ that fails to also cross every
  $T-e'$ is strictly less than $2Q t^{\mathrm r} = \beta/512$. Subtracting this from the at least
  $\beta/256$ of $\yres_D$-capacity crossing $T-e$ over regions passing the entry check leaves at
  least $\beta/512 > 0$ of $\yres_D$-capacity at some check-passing region $D$ whose tree path
  passes through all $Q+1$ edges! (That witness link is used only to certify the tree path inside
  $T[D]$ and need not be bought.)
\end{itemize}

Because the witness belongs to region $D$, its tree path lies entirely inside $T[D]$, so all $Q+1$
selected edges lie on a single simple path of $T[D]$. Since $D$ is either $e$'s stopping node or a
strict descendant of it, every other selected edge $e'$ has its stopping node equal to $D$ or an
ancestor of $D$; hence every selected edge lies inside a boundary child $C'$ of $D$ where it still
satisfies $\ha_{C'}(e')<\beta<d$.

Partition the $Q+1$ edges along that path of $T[D]$ into $\lfloor(Q+1)/3\rfloor = 5461$
consecutive disjoint triples, and inspect the two adjacent middle stretches (with hanging branches
in $T[D]$) of each triple. Middles of distinct triples are pairwise disjoint. Because $D$ passed
the entry check, at most $M=4096$ actual tree edges enter $D$ from $\comp{D}$, so at least
$5461-4096 = 1365 > 300$ triples have \emph{no} actual tree edge entering either of their two
middles from $\comp{D}$. Because the total boundary capacity of $D$ is $r_D\le 2+u^{90}<3$, by
averaging over these $>300$ disjoint pairs of middles, at least one triple has both middles free of
external tree edges and receiving combined external capacity strictly less than $3/300 = 1/100$
from $\comp{D}$.

Because neither middle of this chosen triple receives an external tree edge, each middle $X_1,X_2$
is literally one side of a $2$-edge cut of the cycle in $T$, and since the three edges of the
triple have distinct prefix colours, $X_1$, $X_2$, and $\comp{X_1\cup X_2}$ are all nonzero!
Moreover, no bought link crosses either $2$-edge cut, so by \cref{l:two-rounds} (applied to
$\sum_D\yall_D$ with threshold $t^{\mathrm a}=1/128$), each middle $X_r$ ($r=1,2$) has
$\yall_D(\delta X_r) < 2t^{\mathrm a} = 1/64$.

Now colour $X_1$ and $X_2$ in two non-background colours and everything else background. Inside
each boundary child $C'$ of $D$, the three cuts satisfy $\ha_{C'}\le d$, so the boundary capacity
of each middle $X_r$ in $\HH$ is bounded by two boundary-child cuts ($\le 1+d+u^{90}$ each), its
$\yall_D$-capacity ($<2t^{\mathrm a}$), and its external capacity from $\comp{D}$ ($<1/100$),
giving
\[
  \HH(\delta X_r)\ \le\ 2(1+d+u^{90}) + 2t^{\mathrm a} + \frac{1}{100}
  \ \le\ 2 + 2d + 2t^{\mathrm a} + \frac{1}{100} + 10u^{90}\ <\ 2.2 .
\]
Hence $B = z(\delta X_1)+z(\delta X_2) \le 4d + 4t^{\mathrm a} + 2/100 + 20u^{90}$. To bound $B_2$,
use the \emph{complete} table $z_G$ for green groups belonging to $D$ itself (whose cuts are
counted inside $\yall_D$, contributing at most $2t^{\mathrm a}$ per middle, hence $\le 4t^{\mathrm a}$
total), and use the restricted table $\hz_G$ inside the boundary children of $D$ (contributing at
most $6d<1$ total across the three cuts, so \cref{l:restricted} applies legally!). Inside boundary
children, binary nodes with cut edges in both children contribute $B_3\le 3\chi(1+u^{90})$ and
$B_4\le 3d$; whole boundary children of one colour incur zero internal error; and nodes above $D$
have at least one side completely background (Rule~1). Finally, the total $\HH$-crossing capacity
between the three colours is at most $3(1+d+u^{90}) + 4t^{\mathrm a} + 1/100$. Applying
\cref{l:colour} yields a physical $3$-way crossing capacity of at most
\[
  3(1+d) + 4t^{\mathrm a} + \frac{1}{100}
  + 10\Bigl(13d + 8t^{\mathrm a} + \frac{2}{100}\Bigr) + u^{20}
  \ <\ 3.87\ <\ 4,
\]
contradicting \eqref{e:triple}!
\end{proof}

Applying \cref{l:same-colour} with $q=Q=16384$, \eqref{e:short-purchase}, and $B^*\le u^{35}W$,
the total level price of all accumulation edges with effective region weight at least $1/128$ in a
fixed threshold group is at most
\begin{equation}\label{e:region-charge}
  3Q\bigl(B^* + 2.2\cdot 10^{11}\mu W\bigr)
  \ =\ 49152\bigl(u^{35} + 2.2\cdot 10^{11}\cdot 2^{-64}\bigr)W
  \ <\ 0.0006\,W .
\end{equation}
Combining \eqref{e:region-charge} with \cref{s:regionleft}, the entire region contribution to
accumulation edges in every threshold group is at most $W_0/128 + 0.0006\,W$.

\section{A Merge with Two Attachment Positions}\label{s:service}

We now turn to binary tree edges $e$ that stopped at a \emph{swap} in case~1 of \cref{s:tracing}:
at child block $A$ with binary parent group $P_A$, we have $\ha_A(e)<\beta$ and $u_A(e)\ge\eta$.
Geometrically, this means the parent group $P_A$ has substantial capacity ($\ge\eta$) attaching to
\emph{both} sides of the split $T[A]-e$. The goal of this section is to dispose of all degenerate
or exceptional cases---zero sides, spread-out external sources, region-dominated blocks, and marked
high-loss groups---leaving a single clean core structure in which $A$ is a zero set served by
exactly two unmarked binary groups $P_A$ and $H_A$, with all swap edges of $A$ sitting on one path
between two nonzero \emph{end pieces}.

Fix one threshold group $j\in\{1,\dots,b\}$ (dropping index $j$). For a swap edge $e$ at child
block $A$, write $P_A$ for its binary parent group and $R_A$ for all remaining capacity entering
$A$ from $\comp{A}$ outside $P_A$ (note $R_A$ has total capacity $r_A - m_{P_A} \in
[1-u^{90},\,1+2u^{90}]$). Every judgement up to the swap depends solely on $T[A]$.

\subsection{When one side of the split is a zero set}\label{s:zeroside}

Suppose at least one side $X$ of $T[A]-e$ satisfies $f(X)=0$. Before $P_A$ and the sources outside
$A$ are revealed, $T[A]$ is fixed and determines $X$. Since $u_A(e)\ge\eta$, the side $A\setminus X$
receives at least $\eta$ of capacity from $P_A$, so the probability that $P_A$'s representative
avoids $X$ is at least $\eta/m_{P_A}\ge\eta/2$. Independently of $P_A$, by \eqref{e:sides} the
capacity entering $X$ from outside $P_A$ is at most $\HH(X,\comp{A})-\eta\le 1+\beta-\eta+3u^{90}$,
so the expected number of actual tree edges from sources other than $P_A$ entering $X$ is at most
$(1+u^{90})(1+\beta-\eta+3u^{90}) \le 1+\beta-\eta+5u^{90}$. By Markov's inequality, no source
other than $P_A$ enters $X$ with probability at least $\eta-\beta-5u^{90}$. By independence of
$P_A$ and the other external sources, \emph{no actual external edge of $T$ enters $X$ at all} with
conditional probability at least
\[
  \frac{\eta}{2}\bigl(\eta-\beta-5u^{90}\bigr)\ \ge\ \frac{\eta^2}{10}\ =\ h_0 .
\]
Whenever this success event occurs on $T$, $X$ is one full side of the fundamental cut $T-e$ of the
entire base tree $T$ and is a zero set! Notice that \emph{all} binary edges of $T$ whose
fundamental cut has a zero side can be deleted from $T$ simultaneously: orienting each cut away
from an arbitrary fixed root vertex gives a laminar family of zero sets, so peeling them off
bottom-up preserves feasibility by \eqref{e:remove}.

Accordingly, for every swap edge $e$ with a zero side, we register the \emph{signed loss}
\[
  p_e\Bigl(1 - \frac{\ind{\{\text{success}\}}}{h_0}\Bigr)
\]
into $D_T$. Its conditional expectation at the moment of registration is at most
$p_e(1 - h_0/h_0) = 0$! On the other hand, on the fixed base tree $T$ selected in \cref{s:fixtree},
deleting all simultaneously successful zero-side edges produces a feasible forest saving their
total level price, so by \eqref{e:saving-rule} the sum of $p_e$ over all actual successes is at
most $B^*$. Restoring the negative term $-\ind{\{\text{success}\}}p_e/h_0$ to recover the total
price of zero-side swap edges therefore adds at most $B^*/h_0 \le B^*/u$!

\subsection{Two nonzero end pieces and zero-set middles}\label{s:endpieces}

Assume now that \emph{both} sides $X,Y'$ of $T[A]-e$ are nonzero. We first prove that $A$ itself
must be a zero set ($f(A)=0$). Suppose to the contrary that $f(A)=1$. Colour $X$ and $Y'$ in two
non-background colours and $\comp{A}$ in background; all three classes are nonzero. By
\eqref{e:sides}, $\HH(\delta X),\HH(\delta Y')\le 2+2\beta+4u^{90}<2.2$, so $B\le 4\beta+8u^{90}$.
The three-colour crossing capacity in $\HH$ is $m_{i(e)}+a_A(e)+r_A\le 3+\beta+2u^{90}$. Applying
the single-cut test of \cref{s:trace} ($B_2\le 2\beta<1$, $B_3=B_4=0$) in \cref{l:colour} bounds
the physical $3$-way crossing capacity by $3+\beta+10(6\beta)+u^{20} < 4$, contradicting
\eqref{e:triple}!

Collect all binary edges $e\in T[A]$ that stop at a swap at $A$ with both sides nonzero into a set
$S_A$. Since every $e\in S_A$ satisfies $\ha_A(e)<\beta<d$, \cref{s:trace} ensures that all edges
of $S_A$ lie on a single simple path of $T[A]$ (\cref{f:endpieces}). Call the two outermost whole
sides along this path the two \emph{end pieces} of $A$ (coinciding with $X,Y'$ when $|S_A|=1$).
Every edge $e\in S_A$ satisfies:
\begin{itemize}[leftmargin=1.8em]
\item both end pieces are nonzero, each with boundary capacity at most $2+2\beta+4u^{90}$;
\item $P_A$ sends capacity at least $\eta$ to each end piece (since $u_A(e)\ge\eta$ for the
  outermost cuts);
\item the remaining external capacity $R_A$ sends at least $\eta-\beta-4u^{90}$ to each end piece
  (because each end piece receives $\ge 1-\beta-3u^{90}$ from $\comp{A}$ by \eqref{e:sides}, while
  $P_A$ has total capacity $m_{P_A}\le 1+u^{90}$ and already devotes at least $\eta$ to the
  \emph{other} end piece, leaving at most $1+u^{90}-\eta$ of $P_A$ for this end piece);
\item all middle stretches outside the two end pieces together receive at most $2\beta+7u^{90}$ of
  capacity from $\comp{A}$;
\item by the general two-cut consequence of \cref{s:trace} (since $f(A)=0$ and both end pieces are
  nonzero), the entire stretch between any two edges of $S_A$ is a zero set---and hence deleting
  \emph{any} subset of $S_A$ splits off only zero-set middles between the two end pieces!
\end{itemize}
All of these properties are completely determined by $T[A]$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  pt/.style={circle,fill=ink,inner sep=0pt,minimum size=4pt}]
 \fill[tint,rounded corners=9pt] (-.35,-.95) rectangle (11.35,1.15);
 \node[quiet,anchor=west,font=\footnotesize] at (-.3,.86){block $A$ (a zero set), tree $T[A]$};
 \draw[ink,thick] (.2,0)--(11,0);
 \foreach \x in {.2,.9,1.6,3.0,3.7,4.4,5.8,6.5,7.9,8.6,9.3,10.3,11}{\node[pt] at (\x,0){};}
 \foreach \x in {.9,1.6}{\draw[ink,thick] (\x,0)--++(-.35,-.55); \node[pt] at ($(\x,0)+(-.35,-.55)$){};}
 \foreach \x in {8.6,9.3}{\draw[ink,thick] (\x,0)--++(.35,-.55); \node[pt] at ($(\x,0)+(.35,-.55)$){};}
 \foreach \x in {2.3,5.1,7.2,9.8}{\draw[rust,very thick] (\x,-.3)--(\x,.3);}
 \node[rust,anchor=south,font=\footnotesize] at (2.3,.3){$e_1$};
 \node[rust,anchor=south,font=\footnotesize] at (5.1,.3){$e_2$};
 \node[rust,anchor=south,font=\footnotesize] at (7.2,.3){$e_3$};
 \node[rust,anchor=south,font=\footnotesize] at (9.8,.3){$e_4$};
 \draw[ocean,rounded corners=5pt] (0,-.72) rectangle (2.3,.42);
 \draw[ocean,rounded corners=5pt] (9.8,-.72) rectangle (11.2,.42);
 \node[ocean,anchor=north,font=\footnotesize] at (1.15,-.74){end piece};
 \node[ocean,anchor=north,font=\footnotesize] at (10.5,-.74){end piece};
 \node[quiet,anchor=north,font=\footnotesize] at (6.1,-.74){middles: zero sets};
 \draw[rust,->] (1.0,1.45)--(1.0,.5);
 \draw[rust,->] (10.4,1.45)--(10.4,.5);
 \node[rust,anchor=south,font=\footnotesize] at (5.7,1.4){$P_A$ has $\ge\eta$ of capacity at each end piece};
\end{tikzpicture}
\caption{The swap edges $S_A=\{e_1,\dots,e_4\}$ of a zero-set block $A$, lying along one simple
path of $T[A]$. Every middle stretch between two edges of $S_A$ is a zero set, so any subset of
$S_A$ may be deleted as long as the two nonzero end pieces stay properly handled.}
\label{f:endpieces}
\end{figure}

\subsection{When the remaining external sources are spread out}\label{s:spread}

Recall that $R_A$ includes access edges to $o$ and the virtual edge, neither of which ever enters a
base tree; only binary groups and regions count as actual sources. Call a zero-set block $A$ with
binary parent $P_A$ \emph{spread out} if no single actual source other than $P_A$ supplies capacity
at least $1-\tau$ entering $A$ (we do not even require $S_A\ne\emptyset$ for this bound).

We prove that the parent prices of all spread-out zero-set blocks satisfy:
\begin{equation}\label{e:spread}
  \sum_{A\text{ spread out}} p_{P_A}\ \le\ u^{80}W .
\end{equation}
To prove \eqref{e:spread}, sample a \emph{fresh} random base tree $T_{\mathrm{fresh}}$ from the
independent local distributions of \cref{l:prepare}(3) (completely independent of $T$, with
$c_\pre+\EE\,c'(T_{\mathrm{fresh}})-F\le u^{85}W$ by \eqref{e:tree-baseline}). For a fixed
spread-out block $A$, let $x_1,x_2,\dots$ be the independent probabilities that the various actual
sources other than $P_A$ send at least one tree edge of $T_{\mathrm{fresh}}$ into $A$. Each
satisfies $x_k\le(1+u^{90})(1-\tau)\le 1-\tau/2$, and their sum is at most
$(1+u^{90})(1+2u^{90})\le 1+10u^{90}$. What is the probability $\prod_k(1-x_k)$ that \emph{none}
of these sources hits $A$? Observe that replacing any two numbers $a,b$ with $a+b\le 1-\tau/2$ by
their single sum $a+b$ strictly decreases the product, because $(1-a)(1-b) = 1-(a+b)+ab \ge
1-(a+b)$. Iterating this merge until no two remaining terms sum to at most $1-\tau/2$ leaves at
most \emph{three} terms (four terms could be paired into two pairs each exceeding $1-\tau/2$, giving
total sum $>2-\tau > 1+10u^{90}$, impossible). Each surviving term is at most $1-\tau/2$, so
\[
  \PR(\text{no source other than }P_A\text{ hits }A)\ =\ \prod_k(1-x_k)
  \ \ge\ \Bigl(\frac{\tau}{2}\Bigr)^3\ \ge\ u^4 .
\]
Whenever this event succeeds for $A$, $A$ has only a single edge leaving it in $T_{\mathrm{fresh}}$,
namely the representative of $P_A$, and since $f(A)=0$ we can delete that representative to save
$p_{P_A}$! All successful zero-set blocks $A$ can have their parent representatives deleted
simultaneously (forming a laminar family of zero sets by \eqref{e:remove}), with each binary group
$P_A$ counted at most twice (once for each of its two children). Derandomizing $T_{\mathrm{fresh}}$
source by source to maximize $\frac12\sum_{A\text{ succeeds}}p_{P_A} - c'(T_{\mathrm{fresh}})$
yields a feasible candidate whose saving cannot exceed $c_\pre+\EE\,c'(T_{\mathrm{fresh}})-F\le
u^{85}W$:
\[
  \frac12\,u^4\sum_{A\text{ spread out}} p_{P_A}\ \le\ u^{85}W
  \quad\Longrightarrow\quad
  \sum_{A\text{ spread out}} p_{P_A}\ \le\ 2\,u^{81}W\ \le\ u^{80}W ,
\]
proving \eqref{e:spread}.

\subsection{When one dominant source supplies most of the remaining boundary}\label{s:dominant}

If a block $A$ with $S_A\ne\emptyset$ is not spread out, then there is a unique actual source
$H_A\ne P_A$ supplying at least $1-\tau$ of actual capacity entering $A$. Since the rest of $R_A$
outside $H_A$ has capacity at most $(1+2u^{90})-(1-\tau)=\tau+2u^{90}$, while $R_A$ sends at least
$\eta-\beta-4u^{90}$ to each end piece of $A$, the dominant source $H_A$ sends capacity at least
\[
  \eta-\beta-\tau-6u^{90}\ \ge\ \frac{\eta}{2}
\]
to \emph{each} of the two end pieces of $A$! (Here capacity is the total capacity supplied by $H_A$;
if $H_A$ is a region, several of its tree edges may enter $A$ at once.)

\begin{lemma}[Nesting restriction on a dominant source]\label{l:nesting}
Suppose $A$ and $D\ssub A$ both have nonempty swap sets $S_A,S_D$ and dominant sources $H_A,H_D$.
Then no single source $i$ can simultaneously be in $\{P_A,H_A\}$ at $A$ and equal $H_D$ at $D$. In
consequence, each of the two children of a binary group $i$ contains at most one block $A$ (with
$S_A\ne\emptyset$) for which $i\in\{P_A,H_A\}$.
\end{lemma}

\begin{proof}
Suppose for contradiction that a source $i\in\{P_A,H_A\}$ also satisfies $i=H_D$ for some
$D\ssub A$. Because $i\in\{P_A,H_A\}$, $i$ originates outside $A$, and because $i=H_D$, $i$
supplies at least $1-\tau$ of capacity entering $D$ from outside $A$; since $i$'s total capacity
entering $A$ is at most $1+2u^{90}$ (either $m_i\le 1+u^{90}$ if $i=P_A$, or at most $r_A-m_{P_A}
\le 1+2u^{90}$ if $i=H_A$), its capacity entering $A\setminus D$ is at most $\tau+2u^{90}$.

Pick any edge $e\in S_A$. Because $i$ sends at least $\eta/2 > \tau+2u^{90}$ to \emph{each} of the
two end pieces of $A$, $D$ must contain sites on \emph{both} sides of the split $T[A]-e$. Since
$T[D]$ is a connected subtree of $T[A]$, the edge $e$ must lie inside $T[D]$ (and hence its own
binary group $i(e)$ lies entirely inside $D$). Next, compute the boundary capacity of $A\setminus D$:
\[
  \HH\bigl(\delta(A\setminus D)\bigr)
  \ =\ r_A + r_D - 2\,\HH(D,\comp{A}) - 2\,\HH(D,A\setminus D)\ \le\ r_A + r_D - 2(1-\tau)
  \ \le\ 2 + 2\tau + 2u^{90} ,
\]
where we used $\HH(D,\comp{A})\ge 1-\tau$ (from $i$ alone!). This forbids the split $T[A]-e$ from
cutting $A\setminus D$ into two nonempty parts: if both parts of $A\setminus D$ were nonempty,
each would have $\HH$-boundary capacity at least~$2$, whereas the capacity between them inside $A$
is at most $a_A(e)<\beta$ (since $i(e)$ lies wholly inside $D$), forcing
$\HH(\delta(A\setminus D))\ge 4-2\beta$, contradicting $2+2\tau+2u^{90}<4-2\beta$. Therefore
$A\setminus D$ lies wholly on one side of $T[A]-e$. Consequently, the \emph{opposite} side $X$ of
$T[A]-e$---which contains one of the two end pieces of $A$---lies completely inside $D$!

Now look at the \emph{other} main source $j\in\{P_A,H_A\}\setminus\{i\}$ of $A$. Source $j$ also
originates outside $A$, and because $j$ serves $A$, it must send capacity at least $\eta/2$ to both
end pieces of $A$, hence at least $\eta/2$ into $X\subseteq D$. On the other hand, since $D\ssub A$,
the parent group $P_D$ of $D$ belongs to a block inside $A$ (either $A$ itself or a strict
sub-block of $A$), so $P_D$ sends capacity $m_{P_D}\ge 1-u^{90}$ into $D$ from \emph{inside} $A$.
Since $r_D\le 2+u^{90}$, the \emph{total} capacity entering $D$ from outside $A$ is at most
$r_D-m_{P_D}\le 1+2u^{90}$. Since $i$ alone already uses at least $1-\tau$ of that capacity
entering $D$ from outside $A$, source $j\ne i$ has capacity at most $\tau+2u^{90}<\eta/2$ entering
$D$, contradicting that $j$ sends at least $\eta/2$ to $X\subseteq D$!

Finally, consider any binary group $i$ and one of its two children $C'$. Every block
$A\subseteq C'$ with $i\in\{P_A,H_A\}$ receives capacity at least $1-\tau-u^{90}$ from $i$ out of
$i$'s total capacity $m_i\le 1+u^{90}$. Because two disjoint blocks inside $C'$ cannot both
receive $\ge 1-\tau-u^{90} > m_i/2$ from $i$, any two such blocks $A,D\subseteq C'$ must be
nested in the partition tree, say $D\ssub A$. Since $D\ssub A\subseteq C'$, $i$ cannot be $P_D$
(as $P_D$ is contained inside $A$), so $i=H_D$, which we just ruled out!
\end{proof}

An immediate consequence of \cref{l:nesting} bounds all blocks dominated by a region: if $H_A$ is a
region, then all blocks $A$ (with $S_A\ne\emptyset$) having $H_A$ as their dominant source are
pairwise disjoint (two nested blocks $D\ssub A$ would violate \cref{l:nesting}!). Every link from
region $H_A$ into $A$ belongs to $H_A$ and therefore has adjusted price $c'_e\ge p_{P_A}$ (since
$H_A$ is an ancestor of $P_A$), and each link has only two endpoints, so
\begin{equation}\label{e:regdom}
\begin{aligned}
  (1-\tau)\sum_{A:\ H_A\text{ a region},\ S_A\ne\emptyset} p_{P_A}
  \ &\le\ 2\sum_{e\text{ in a region}} y_e c'_e\ \le\ 2 J_{\mathrm{all}},\\
  \sum_{A:\ H_A\text{ a region},\ S_A\ne\emptyset} p_{P_A}\ &\le\ 200\mu W ,
\end{aligned}
\end{equation}
using $J_{\mathrm{all}}\le 62\mu W$ from \eqref{e:region-scale}.

\subsection{Marking bad binary groups and clearing the three easy batches}\label{s:marking}

Recall the oriented core digraph and total directed loss $J_{\mathrm{dir}}$ defined in
\cref{s:dirloss}, as well as the non-green link cost $J_{\mathrm{ng}}$ from \cref{s:coarsetree};
by \eqref{e:uniform}, $J_{\mathrm{dir}} + J_{\mathrm{ng}}\le u^{90}W$. Mark a binary group $i$ as
\emph{bad} if either:
\begin{itemize}[leftmargin=1.8em]
\item the sum of directed losses (capacity times $w_{ab}$, summed over both orientations) across all
  green groups inside $i$ exceeds $u^{30} p_i$; or
\item the total capacity of non-green links inside group $i$ (set-aside paths and links of $z$)
  exceeds $u^{30}$.
\end{itemize}
By Markov's inequality on $J_{\mathrm{dir}}+J_{\mathrm{ng}}\le u^{90}W$, the sum of $p_i$ over
all marked binary groups is at most $u^{60}W$. If a block $A$ (with $S_A\ne\emptyset$) has $P_A$
marked or has a binary $H_A$ marked, then $p_{P_A}$ is at most the price of that marked group
(since $H_A$ is an ancestor of $P_A$), and by \cref{l:nesting} each marked binary group is charged
this way at most twice (once per child), so
\begin{equation}\label{e:marked}
  \sum_{A:\ P_A\text{ or binary }H_A\text{ marked}} p_{P_A}\ \le\ 2\,u^{60}W .
\end{equation}

\paragraph{Clearing the three easy batches together.}
Put together all blocks $A$ (with $S_A\ne\emptyset$) that are either spread out, region-dominated,
or have a marked $P_A$ or binary $H_A$. Whether $A$ belongs to this union (and what $S_A$ is)
depends only on capacity data, marks, and $T[A]$, so it is known \emph{before} the parent $P_A$ is
revealed! When the parent binary node $B=P_A$ is processed:
\begin{itemize}[leftmargin=1.8em]
\item If either direct child of $B$ fails to be \emph{clean}, register $p_e$ for every $e\in S_A$
  into $D_T$. Because each child fails cleanness with conditional probability at most
  $2d+10u^{90}$, the union bound gives conditional failure probability at most $4d+20u^{90}$, so
  the total expected registration budget of this check across all blocks is at most
  $(4d+20u^{90})W_0$.
\item On the fixed tree $T$, for every surviving block $A$ in the three batches (where both
  children of $B=P_A$ are clean), buy two cheapest links in $P_A$---one attaching to each end piece
  of $A$. Because each end piece receives capacity at least $\eta$ from $P_A$, the minimum-cost
  link in $P_A$ attaching to an end piece costs at most $p_{P_A} + J_{P_A}/\eta$. Each parent $P_A$
  is counted at most twice (once per child), so by \eqref{e:spread}, \eqref{e:regdom},
  \eqref{e:marked}, and $\sum_i J_i\le J\le u^{90}W$, the total cost of these bought chords is at
  most
  \[
    2\bigl(u^{80} + 200\mu + 2u^{60}\bigr)W + \frac{4J}{\eta}\ \le\ 500\mu W .
  \]
  For every edge $e\in S_A$, the two bought chords attach on opposite sides of $T[A]-e$, so at
  least one of them hits $e$ on $T$ (as its endpoint in the opposite child of $P_A$ connects back
  to the side of $T[A]-e$ where $P_A$'s representative attached). By \cref{l:two-sides} (five
  prefix colours per cycle) and \cref{l:same-colour} (with $q=5$), the total level price of all
  edges in $S_A$ across these three batches that passed the cleanness check is at most
  \begin{equation}\label{e:easy-swaps}
    15\bigl(B^* + 500\mu W\bigr)\ <\ 10^{-6}\,W .
  \end{equation}
\end{itemize}

\subsection{Blocks served by two unmarked binary groups}\label{s:twogroups}

Every remaining block $A$ (with $S_A\ne\emptyset$) has \emph{both} $P_A$ and $H_A$ as unmarked
binary groups, together supplying capacity at least $m_{P_A} + (1-\tau) \ge 2-\tau-u^{90}$
entering $A$. Require the \emph{two-source entry check}: in the base tree $T$, the \emph{only}
edges entering $A$ from $\comp{A}$ are the single representative of $P_A$ and the single
representative of $H_A$, and both attach inside the two end pieces of $A$ (not in any middle
stretch). Whenever this check fails, register $p_e$ for every $e\in S_A$ into $D_T$.

Let us bound the conditional failure probability of this check given $T[A]$ (before $P_A$ and all
sources outside $A$ are revealed):
\begin{itemize}[leftmargin=1.8em]
\item the capacity entering $A$ from all sources other than $P_A$ and $H_A$ is at most
  $r_A - (2-\tau-u^{90}) \le \tau+2u^{90}$, so some third source hits $A$ with probability at most
  $(1+u^{90})(\tau+2u^{90})\le\tau+4u^{90}$;
\item the capacity of $H_A$ lying outside $A$ is at most $m_{H_A}-(1-\tau)\le\tau+u^{90}$, so
  $H_A$'s representative misses $A$ with probability at most $(\tau+u^{90})/(1-u^{90})\le
  \tau+3u^{90}$;
\item the middle stretches of $A$ outside the two end pieces receive total external capacity at
  most $2\beta+7u^{90}$, so some edge of $P_A$ or $H_A$ lands in a middle stretch with probability
  at most $(1+u^{90})(2\beta+7u^{90})\le 2\beta+10u^{90}$.
\end{itemize}
By the union bound, the conditional failure probability is at most $2\tau+2\beta+20u^{90}$, giving
a total expected registration budget of at most $(2\tau+2\beta+20u^{90})W_0$.

Keep all blocks $A$ that pass this entry check. When a binary group $i$ equals $P_A$ or $H_A$, we
say that $i$ \emph{serves} $A$; by \cref{l:nesting}, every binary group serves at most one kept
block inside each of its two children.

\begin{lemma}[An inner kept block stays whole]\label{l:inner}
If $D\ssub A$ are two strictly nested kept blocks, then no edge of $S_A$ lies inside $T[D]$, and
both serving groups $P_D,H_D$ originate strictly inside $A$.
\end{lemma}

\begin{proof}
First, $P_D$ belongs to a block inside $A$. We claim $H_D$ must also belong to a block inside $A$:
otherwise $H_D$ originates outside $A$, so either $H_D\in\{P_A,H_A\}$ (contradicting
\cref{l:nesting}), or $H_D\notin\{P_A,H_A\}$ supplies at least $1-\tau$ entering $D\ssub A$ from
outside $A$, contradicting that all sources outside $\{P_A,H_A\}$ together supply at most
$\tau+2u^{90}$ entering $A$!

Now suppose for contradiction that some edge $e\in S_A$ lay inside $T[D]$. By monotonicity of
$\ha$, $\ha_D(e)\le\ha_A(e)<\beta$. Pick any edge $e'\in S_D$ (which also has $\ha_D(e')<\beta$).
Both $e$ and $e'$ lie on the path of low-accumulation edges inside $T[D]$, and their middle stretch
receives at most $2\beta+7u^{90}$ from $\comp{D}$. Because $P_D$ sends at least $\eta$ to each
outer side of $T[D]-e'$, $P_D$ must send at least $\eta-2\beta-7u^{90}$ to \emph{both} sides of
$T[D]-e$. Yet $P_D$ belongs inside $A$, and its opposite child (not containing $D$) lies entirely
on \emph{one} side of $T[A]-e$; therefore all links of $P_D$ attaching to the other side of
$T[D]-e$ cross the split $T[A]-e$ inside $A$! That forces $a_A(e)\ge\eta-2\beta-7u^{90}>\beta$,
contradicting $\ha_A(e)<\beta$.
\end{proof}

Thus, whenever two kept blocks $D\ssub A$ are strictly nested, both serving groups of $D$ live
inside $A$ and the entire block $D$ sits on one side of every split $T[A]-e$ ($e\in S_A$). For
every kept block $A$, write $w_A=\sum_{e\in S_A}p_e$. The next two sections bound $\sum_A w_A$:
\cref{s:top} when at least one serving group of $A$ is root-reaching, and \cref{s:exchange} when
neither is.

\section{Root-Reaching Splits and Representative-Preserving Swaps}\label{s:top}

We now work on the fixed base tree $T$ (with $B^*\le u^{35}W$ from \cref{l:fix-tree}) and fix one
threshold group $j\in\{1,\dots,b\}$, dropping the index $j$ from $\eta,\tau,\beta$ and setting
$\rho=\rho^{(1)}_j=\eta/(4096\cdot 10^6)$.

Define the set of \emph{root-reaching} binary edges of $T$ with two nonzero sides, and their total
level price:
\begin{equation}\label{e:top}
  \cE\ :=\ \bigl\{e\text{ binary}:\ \ha_P(e)<\beta,\ \text{both sides of }T-e\text{ are nonzero}\bigr\},
  \qquad \topt\ :=\ \sum_{e\in\cE} p_e ,
\end{equation}
where $P$ is the full merged site set of the strip (the root of the partition tree). Notice that
$\cE$ may be slightly larger than the edges that never stopped in \cref{s:tracing} (an edge might
have stopped earlier yet still happen to have $\ha_P(e)<\beta$), and if a binary edge $e$ reaches
the root with one side a zero set, then its other side is also a zero set (as $f(P)=0$); all such
zero-side edges can be deleted from $T$ simultaneously, so by \eqref{e:saving-rule} their total
level price is at most $B^*\le u^{35}W$. By \cref{s:trace} applied at the root $A=P$, $\cE$ lies on
a single simple path of $T$, and every stretch between two edges of $\cE$ is a zero set.
Meanwhile, every edge $e\in S_A$ of a kept block $A$ incurs increment at least $\eta>\beta$ on
entering $P_A$, so $S_A\cap\cE=\emptyset$.

Call a binary group \emph{in $\cE$} if its representative tree edge in $T$ belongs to $\cE$. This
section handles all kept blocks $A$ from \cref{s:twogroups} at least one of whose serving groups
$P_A,H_A$ lies in $\cE$, proving
\begin{equation}\label{e:toroot}
  \sum_{A:\ P_A\text{ or }H_A\text{ in }\cE} w_A\ \le\ u^{20}W .
\end{equation}
Why does \eqref{e:toroot} matter so much? Because in \cref{s:exchange} every remaining block $A$
will be served strictly by binary groups \emph{outside} $\cE$, lowering the price pool of the
serving groups from $W_0$ to $W_0-\topt$!

\subsection{Merging the outer side into one end piece}\label{s:mergeouter}

Let $A$ be a kept block with at least one serving group in $\cE$; pick a serving group
$i\in\{P_A,H_A\}$ belonging to $\cE$, and write $k$ for the other serving group of $A$. Remove the
representative edge of $i$ from the full base tree $T$, and let $L$ denote the connected component
of $T-i$ \emph{not} containing $A$.

Check the geometry of $L$ relative to $i$ and $k$: because the boundary of $A$ in $T$ consists
exclusively of the single representative edge of $i$ and the single representative edge of $k$, the
opposite child of binary node $i$ (the child not containing $A$) lies completely inside $L$, while
the opposite child of binary node $k$ lies completely \emph{outside} $L$. (To see the latter
directly: both $i$ and $k$ are ancestors of $A$, so their branch nodes lie on the same ancestor
chain; hence the opposite child of $k$ contains neither $A$ nor the representative of $i$, and it
is joined directly to $A$ by the representative of $k$, placing it on the $A$-side of $T-i$.)
Therefore, re-choosing the representative of $i$ inside group $i$ and the representative of $k$
inside group $k$ keeps $L$ strictly attached to $i$'s opposite child and keeps $k$'s opposite child
strictly outside $L$.

\begin{lemma}[One cut and one root-reaching edge]\label{l:root-cut}
For every edge $e\in S_A$ and either side $X$ of $T[A]-e$, we have $f(L\cup X)=0$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $f(L\cup X)=1$. Since $i\in\cE$, $L$ is nonzero; since $e\in S_A$,
$X$ is nonzero; and since $f(P)=0$, the complement $\comp{L\cup X}=P\setminus(L\cup X)$ is also
nonzero. Colour $L$ and $X$ in two distinct non-background colours and everything else ($o$ and
$\comp{L\cup X}$) in background.

By \eqref{e:sides} (at the root $P$ for $i\in\cE$, and inside $A$ for $e\in S_A$), both $L$ and
$X$ have $\HH$-boundary capacity at most $2+2\beta+4u^{90}<2.2$, so the first connection table has
$B=z(\delta L)+z(\delta X)\le 4\beta+8u^{90}$. Moreover, $X$ contains an entire end piece of $A$,
and group $i$ sends capacity at least $\eta/2$ from that end piece to its opposite child (which
lies wholly inside $L$), so $\HH(L,X)\ge\eta/2$. Hence the crossing capacity between the three
colours in $\HH$ is at most
\[
  \HH(\delta L)+\HH(\delta X)-\HH(L,X)\ \le\ 4+4\beta-\frac{\eta}{2}+8u^{90}.
\]

We now lift both non-background colours via \cref{l:colour} and bound the core error terms:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Binary groups:} Rule~1 of \cref{s:counting} is available for \emph{every} binary node
  $j$:
  (a)~if $j$ lies strictly inside $A$, only the single cut $e$ splits $A$, so at least one child of
  $j$ does not contain $e$ and is monochromatic ($X$ or background);
  (b)~if $j=i$, its opposite child lies wholly inside $L$ and is monochromatic;
  (c)~if $j$ is a strict ancestor of $A$ other than $i$, its opposite child is disjoint from $X$
  and does not contain the representative edge of $i$ (since $i$ and $j$ lie on the same ancestor
  chain), so that opposite child lies wholly inside $L$ or wholly outside $L$, hence monochromatic;
  (d)~if $j$ is disjoint from $A$ and not an ancestor of $A$, then $j$ does not meet $X$ and does
  not contain $i$'s representative, so $j$ lies wholly inside $L$ or wholly outside $L$ and is
  monochromatic.
  Thus $B_3=B_4=0$!
\item \emph{Region green groups:} Use the tracking table $\hz_G$ (\cref{l:restricted}). For green
  groups belonging to regions inside $A$, extend the colour of $X$ (note $L$ is disjoint from $A$),
  with table cuts summing to at most $\ha_A(e)<\beta$. For green groups belonging to regions
  \emph{outside} $A$, first extend the colour of $L$ alone (as if $X$ were background), with table
  cuts summing to at most $\ha_P(i)<\beta$. The total tracking-table cut capacity is at most
  $2\beta<1$, so the tripwire property of \eqref{e:zhat} guarantees that no short pair of
  $\mathcal L_G$ is separated and \cref{l:restricted} legally supplies $B_2\le 2\beta$!
\item \emph{Correction where regions outside $A$ touch $X$:} Because the regions outside $A$
  extended $L$ with $X$ treated as background, we must pay for any interface points of a region
  $D$ outside $A$ whose target terminal lies in $X$:
  \begin{enumerate}[label=\arabic*.,leftmargin=1.8em]
  \item If an own-path interface point of a green group $G$ in $D$ belongs to a site in $X$, then
    $D$ must be a strict ancestor of $A$ and the other endpoint of that path lies outside $A$.
    Because both $P_A$ and $H_A$ are binary groups (not regions!), every such path belongs to the
    residual capacity entering $A$ outside $\{P_A,H_A\}$, totaling at most
    $r_A - m_{P_A} - (1-\tau)\le\tau+2u^{90}$.
  \item If a foreign interface point $v$ on the boundary of $G$ in $D$ has $l(v)\in X$, then
    $r(v)\notin A$ because the sets of boundary children of $D$ met by the two fine children of $G$
    are disjoint (\cref{l:prepare}(4)). Since $R$ attaches links from $v$ to \emph{both} $l(v)\in X$
    and $r(v)\notin A$, at least one of those two links changes colour in $R$, so the total
    capacity of such foreign interfaces is at most $B$. (When $l(v)\notin X$, both tables agree on
    the colour of $l(v)$.)
  \end{enumerate}
  Counting both items as interface wrong colours in the proof of \cref{l:colour} adds at most
  $10(\tau+2u^{90}+B)$ to \eqref{e:colour-cost}.
\end{itemize}
Summing everything in \eqref{e:colour-cost} (including $r-r_0\le u^{90}$), the actual physical
$3$-way crossing capacity is at most
\[
  4 - \frac{\eta}{2} + 4\beta + 10\bigl(8\beta + 2\beta + \tau\bigr) + u^{20}
  \ =\ 4 - \frac{\eta}{2} + 104\beta + 10\tau + u^{20}\ <\ 4
\]
(since $\tau=\eta/1024$ and $\beta=\eta/4096$). Thus \eqref{e:triple} would return a violated row,
contradicting the standing assumption.
\end{proof}

\subsection{Replacing two representatives simultaneously}\label{s:tworeps}

Each kept block $A$ with at least one serving group in $\cE$ prepares a \emph{plan}: arbitrarily
order the two end pieces of $A$, let $i\in\cE$ sample a replacement representative link
proportionally to capacity restricted to the first end piece, and let $k$ sample a replacement
representative link proportionally to capacity restricted to the second end piece (in each group,
the restricted capacity is at least $\eta/2$, so link probabilities are inflated by at most
$2/\eta$). If \emph{only} this single plan is executed, replacing $i$ and $k$'s representatives in
$T$ leaves every edge $e\in S_A$ cutting off a block $L\cup X$ from the new tree (where $X$ is the
side of $T[A]-e$ containing the first end piece), and by \cref{l:root-cut} every $L\cup X$ is a
zero set, so all edges of $S_A$ can be deleted simultaneously!

To execute plans across many blocks simultaneously without interference:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Try each block's plan independently with probability $\rho=\eta/(4096\cdot 10^6)$, sampling
  its two replacement representatives independently.
\item Two tried plans \emph{conflict} if they use a common serving group (in $\{i,k\}$); execute
  only the tried plans that have no conflicting trial.
\item For an executed plan at block $A$ and an edge $e\in S_A$, \emph{cancel} the deletion of $e$
  if any other tried plan (even one not executed) either:
  (a)~uses $e$'s own binary group $i(e)$; or
  (b)~samples a replacement link whose endpoints cross $\delta A$, cross $\delta L$, or cross the
  split $T[A]-e$ inside $A$.
\end{enumerate}

Let us verify feasibility of all uncancelled deletions. Because each binary group still retains
exactly one representative after all executed replacements, the new spanning tree $T'$ has the
\emph{exact same} hierarchy as $T$. For any kept (uncancelled) edge $e\in S_A$ of an executed plan:
$e$ itself was not replaced; no other replacement link crosses $T[A]-e$ inside $A$, so $T'[A]-e$
has the exact same sides as $T[A]-e$; no other replacement link enters $A$, so the only edges of
$T'$ leaving $A$ are the new representatives of $i$ and $k$ (landing on opposite end pieces of
$A$); and no other replacement link crosses $L$, so $L$ still has $i$'s new representative as its
sole leaving edge in $T'$. Therefore removing $e$ from $T'$ cleanly disconnects the exact zero set
$L\cup X$ (by \cref{l:root-cut}). Orienting all kept cuts away from a fixed root gives a laminar
family of zero sets, so all kept edges $e$ can be deleted from $T'$ simultaneously while preserving
feasibility by \eqref{e:remove}!

Now bound the cancellation probability of a fixed edge $e\in S_A$ conditioned on $A$'s plan being
tried. By \cref{l:nesting}, every binary group participates in at most~$2$ plans (at most one per
child). Thus:
\begin{itemize}[leftmargin=1.8em]
\item at most $2$ other plans share $i$ or $k$ (conflicts), and at most $2$ other plans use
  $i(e)$: total probability at most $4\rho$;
\item every other plan is tried with probability $\rho$, each binary group participates in at most
  $2$ plans, and each link's selection probability inside its group is inflated by at most
  $2/\eta$; summing over all binary groups whose links cross $\delta A$, $\delta L$, or $T[A]-e$
  inside $A$ (total capacity at most $r_A + \HH(\delta L) + m_{i(e)} + a_A(e) \le 6 + 3\beta +
  10u^{90}$), the probability of condition~(b) is at most
  $\frac{4\rho}{\eta}\bigl(r_A+\HH(\delta L)+m_{i(e)}+a_A(e)\bigr)$.
\end{itemize}
By the union bound, since $\rho=\eta/(4096\cdot 10^6)$, the total conflict-plus-cancellation
probability for $e$ is at most
\[
  4\rho + \frac{4\rho}{\eta}\bigl(6 + 3\beta + 10u^{90}\bigr)\ <\ 10^{-3}.
\]
Because every replacement link replaces an existing representative of the same binary group $g'$,
its level price $p_{g'}$ cancels out, and we only pay its excess price $c'_{e'}-p_{g'}$. Across all
plans (even unexecuted ones), each group $g'$ is tried at most twice, so the expected total excess
price of all sampled replacements is at most $\frac{4\rho}{\eta}\sum_{g'} J_{g'}\le
\frac{4\rho}{\eta}J$.

Consider the pairwise lower bound on the net saving: credit every tried plan $A$ with its full
potential saving $w_A$, deduct $p_e$ for every other tried plan that conflicts with $A$ or cancels
$e\in S_A$, and subtract the excess price of all sampled replacement links (repeated deductions
only underestimate the true saving!). Because every term in this lower bound depends on the random
choices of at most \emph{two} plans, its conditional expectation is computable in polynomial time
from the explicit finite distributions as plans are fixed one by one. Deterministic conditional
expectations therefore produce a feasible candidate with net saving at least
\[
  \rho\bigl(1-10^{-3}\bigr)\sum_{A:\ P_A\text{ or }H_A\text{ in }\cE} w_A
  - \frac{4\rho}{\eta}\,J\ \le\ B^* .
\]
Dividing by $0.999\rho$ and using $B^*\le u^{35}W$, $J\le u^{90}W$, and $\rho,\eta>u$ gives
\[
  \sum_{A:\ P_A\text{ or }H_A\text{ in }\cE} w_A
  \ \le\ \frac{B^* + 4\rho J/\eta}{0.999\rho}\ \le\ u^{20}W ,
\]
proving \eqref{e:toroot}.

\section{Using Both Ends of One Group at Once}\label{s:exchange}

Every kept block $A$ still unaccounted for has \emph{both} serving groups $P_A$ and $H_A$ unmarked
binary groups, \emph{neither} belonging to $\cE$. Each such block $A$ issues one \emph{request} of
value $w_A$ to $P_A$ and one request of value $w_A$ to $H_A$. By \cref{l:nesting}, every binary
group receives at most two requests, and if it receives two they come from inside its two opposite
children respectively. Each binary group $i$ that receives at least one request prepares a single
\emph{operation} with itself as the \emph{main group} (paying at most one extra edge of price
$\approx p_i$ to serve its request(s)). Because every block $A$ gets \emph{two} independent chances
to be saved---once via $P_A$'s operation and once via $H_A$'s operation---counting each block's
saving twice is what yields the factor $0.51<1$ in \eqref{e:bothends}!

The central geometric difficulty arises when a main group $i$ receives \emph{two} requests, from
blocks $A$ and $D$ in its two opposite children: $i$ must supply a \emph{main edge} joining the
two through ends and a \emph{patch edge} joining the two patch ends. Either enough physical green
paths of $i$ cross inside its cores---allowing us to assemble the two edges as \emph{intersecting}
physical paths at cost $\le 2.005\,p_i$ (so all four ends are joined together and the union of the
two patch remnants need not be a zero set!)---or the absence of crossings yields a monotone
reachability colouring that forces the union of the two patch remnants to be a zero set via
\eqref{e:triple}! We begin by establishing this four-endpoint dichotomy using the oriented core
digraph already built in \cref{s:dirloss}.

Fix one threshold group $j\in\{1,\dots,b\}$ (dropping index $j$), and set
$\rho=\rho^{(2)}_j=\beta/10^6$. All sums over $A$ in this section run over the remaining kept
blocks (with $P_A,H_A\notin\cE$).

\subsection{Four-endpoint linking inside an unmarked binary group}\label{s:quadruples}

Let $i$ be an unmarked binary group receiving two requests, from blocks $A$ (inside $i$'s left
child) and $D$ (inside $i$'s right child). Inside $A$, designate its two end pieces as the
\emph{through end} and the \emph{patch end} (we specify which is which in \cref{s:requests} below);
do the same inside $D$. Thus each side ($A$ on the left, $D$ on the right) has two non-stray
endpoint \emph{types} (through and patch). An endpoint of a green path of $i$ that lies in neither
end piece of its side is called a \emph{stray end}. How much green capacity can have a stray end?
On $A$'s side, $i$ sends at most $\tau+2u^{90}$ outside $A$ and at most $2\beta+7u^{90}$ into the
middles of $A$; the same holds on $D$'s side. Thus the total capacity of green paths in $i$ having
at least one stray end is at most
\[
  L\ :=\ 2\tau + 4\beta + 20u^{90}.
\]
What we will later colour are the two \emph{patch remnants} $X\ssub A$ and $X'\ssub D$ (each taking
its own non-background colour, everything else background), where $X$ always contains $A$'s patch
end and never $A$'s through end, and $X'$ always contains $D$'s patch end and never $D$'s through
end. Hence all non-stray endpoints of the same type always carry the exact same colour regardless
of which cuts inside $S_A,S_D$ are kept!

Recall from \cref{s:dirloss} the oriented core digraph of each green group $G$ belonging to $i$,
oriented from $i$'s left child to $i$'s right child, with nonnegative directed arc losses
$w_{ab}=c_{ab}-d_L(b)+d_L(a)$. Because $i$ is unmarked (\cref{s:marking}):
\begin{itemize}[leftmargin=1.8em]
\item the sum of capacity times directed loss across all cores of green groups in $i$ is at most
  $u^{30}p_i$;
\item the non-green capacity in $i$ is at most $u^{30}$, so the total green capacity in $i$ lies in
  $[1-2u^{30},\,1+u^{90}]$;
\item since $i$ lies in a regular band (all buffer bands were merged into regions), every green
  group $G$ in $i$ satisfies $p_G\le p_i$ by \eqref{e:roundprice}.
\end{itemize}

\paragraph{Searching for crossing quadruples.}
Fix $a=10^{-3}$. Assign every non-stray endpoint (of each of the four types) an initial
\emph{balance} equal to the capacity of the green path copy it represents. Repeatedly search for a
physical point $v$ inside one core of $i$ such that all four types---both left types (through and
patch in $A$) and both right types (through and patch in $D$)---possess endpoints with positive
remaining balance linked to $v$ in the core digraph by directed paths of total loss at most
$a p_i$ (the two left paths directed \emph{into} $v$, and the two right paths directed \emph{out
of} $v$). Whenever such a quadruple of four paths meeting at $v$ exists, take the minimum of their
four remaining balances as one \emph{unit}, record the quadruple, and subtract that unit from all
four endpoint balances. Stop as soon as the total units extracted reaches $\beta$ (truncating the
last unit so the total is exactly $\beta$) or no such quadruple exists. Finding quadruples
requires only shortest-path computations under $w_{ab}$ inside the polynomial-size core digraphs.

Inspect any recorded quadruple unit meeting at $v$: concatenating the left-through-to-$v$ path with
the $v$-to-right-through path yields a physical \emph{through path}, and concatenating the
left-patch-to-$v$ path with the $v$-to-right-patch path yields a physical \emph{patch path} that
\emph{physically intersects} the through path at $v$! Along each of these two paths, the left
endpoint $x_L$ has $d_L(x_L)=0$, the right endpoint $x_R$ has $d_L(x_R)\le(1+\gamma)p_G\le
(1+\gamma)p_i$, and the directed loss sums to at most $2a p_i$; telescoping \eqref{e:dirloss} along
both paths shows that their combined physical length is at most
\begin{equation}\label{e:fourway-cost}
  2\bigl((1+\gamma)p_i + 2a p_i\bigr)\ \le\ (2 + 4a + 2\gamma)p_i\ \le\ 2.005\,p_i .
\end{equation}
Because the two paths intersect physically at $v$, expanding them connects \emph{all four}
endpoints into one component, so the union of the two patch remnants need not be tested for
zero-ness at all! If $\beta$ units are extracted, sampling a quadruple proportionally to unit
weights ensures that any designated endpoint falls into a subset of sites with probability at most
$1/\beta$ times that subset's original green-endpoint capacity in $i$.

\paragraph{The reachability colouring when fewer than $\beta$ units exist.}
Suppose the search terminates with total extracted units strictly below $\beta$. Delete every
endpoint whose balance dropped to~$0$ (total original capacity across all four types at most
$4\beta$) together with every stray endpoint (total capacity at most $L$). Now choose a loss
threshold $s\in[a p_i/2,\,a p_i]$. For every point $v$ inside every core of $i$, record:
\begin{itemize}[leftmargin=1.8em]
\item its \emph{source set}: the subset of the two left types that can reach $v$ from a surviving
  (positive-balance) left endpoint by a directed path of loss at most $s$;
\item its \emph{target set}: the subset of the two right types reachable from $v$ to a surviving
  right endpoint by a directed path of loss at most $s$.
\end{itemize}
Because no quadruple of loss at most $a p_i\ge s$ remains, \emph{no point $v$ carries all four
types} (cannot have both left types in its source set and both right types in its target set).

Call a directed arc $(u,v)$ in the core digraph \emph{broken} at threshold $s$ if either the source
set fails to grow along $(u,v)$ (some left type is in $u$'s source set but not in $v$'s) or the
target set fails to shrink along $(u,v)$ (some right type is in $v$'s target set but not in $u$'s).
For a fixed left type, $(u,v)$ breaks for that type only when $s$ lies in the half-open interval
$[\mathrm{loss}(u),\,\mathrm{loss}(u)+w_{uv})$, of length at most $w_{uv}$; the same holds for
each right type. Summing over all~$4$ types and averaging over $s\in[a p_i/2,\,a p_i]$ (window
length $a p_i/2 = 5\cdot 10^{-4}p_i$), enumerating the finitely many breakpoints of $s$
deterministically finds a threshold $s$ whose total capacity of broken arcs is at most
\[
  \frac{4\cdot u^{30}p_i}{a p_i/2}\ =\ 8000\,u^{30}.
\]
Note that a foreign segment whose two opposite arcs are both unbroken has identical source and
target sets at both endpoints.

Now assign every point $v$ inside the cores of $i$ an explicit physical colour:
\begin{quote}\itshape
If $v$ has \emph{exact} source-set size~$1$, give $v$ the colour of that unique left type;
otherwise, if $v$ has \emph{exact} target-set size~$1$, give $v$ the colour of that unique right
type; otherwise, give $v$ the background colour.
\end{quote}
Check how many colour changes occur along every green path and foreign segment inside the cores of
$i$:
\begin{itemize}[leftmargin=1.8em]
\item Along a green path $A'$ with \emph{neither} endpoint removed and \emph{no} broken arc: every
  interior point $v$ of $A'$ has its left endpoint's type in its source set (since the path from
  the left endpoint is unbroken) and its right endpoint's type in its target set. Because no point
  carries all four types, the source set can grow from size~$1$ to size~$2$ at most once along
  $A'$, and whenever it has size~$2$ the target set must have size~$1$ (its right endpoint's
  type)! Therefore the colour along $A'$ starts at the left endpoint's colour and switches at most
  once to the right endpoint's colour---matching the intended terminal colour transfer with
  \emph{zero} extra colour changes!
\item Along a green path with no broken arc but at least one removed endpoint (total capacity at
  most $4\beta+L$): along the unbroken path, membership in each of the four types is monotone and
  changes at most once, so the colour changes at most $4$ times internally plus at most $2$
  endpoint transfers ($6$ changes total).
\item Along a green path with $r_{\mathrm{br}}\ge 1$ broken arcs (including broken virtual endpoint
  arcs): splitting the path at its broken arcs leaves $r_{\mathrm{br}}+1$ unbroken stretches, with
  at most $4(r_{\mathrm{br}}+1)+r_{\mathrm{br}}+2\le 11r_{\mathrm{br}}$ colour changes, totaling at
  most $11\cdot 8000u^{30}<10^5 u^{30}$.
\item Along foreign segments inside cores: only broken foreign arcs can change colour, totaling at
  most $8000u^{30}$.
\end{itemize}
Therefore, adding the core colouring above as the exceptional multi-colour rule in \cref{l:colour}
(counting $b_G$ of $i$'s cores in $B_3\le\chi(1+u^{90})$) adds an extra colour-change capacity of
at most
\begin{equation}\label{e:fourway-colour}
  10\bigl(4\beta + L\bigr) + 10^{6}u^{30}
\end{equation}
to the right-hand side of \eqref{e:colour-cost}. Crucial feature: because the colour of every
physical point $v$ is determined explicitly by its reachability sets, coinciding physical vertices
automatically receive a unique colour, and the bound \eqref{e:fourway-colour} applies uniformly to
\emph{every} pair of patch remnants $(X,X')$ (since stray ends are already paid for in $L$).

\subsection{One request, two requests, and retiring the patch ends}\label{s:requests}

We now specify the operation prepared by every binary group $i\notin\cE$ that receives one or two
requests.

\paragraph{Case 1: One request.}
Suppose $i$ serves a single remaining kept block $A$. Leave the other serving group $k$ of $A$
unchanged: call the end piece of $A$ where $k$'s representative in $T$ lands the \emph{through end}
of $A$, and the opposite end piece the \emph{patch end} of $A$. Group $i$ samples two links
proportionally to capacity: a \emph{main edge} (replacing $i$'s representative in $T$) attaching to
the through end of $A$, and a \emph{patch edge} attaching to the patch end of $A$. As long as the
opposite endpoints of the main edge and patch edge remain connected inside $i$'s opposite child,
\emph{any} subset of $S_A$ may be deleted: the main remnant stays attached to $k$ and the main
edge, the patch remnant re-attaches via the patch edge, and every middle stretch split off between
deleted edges of $S_A$ is a zero set!

\paragraph{Case 2: Two requests.}
Suppose $i$ serves two remaining kept blocks $A$ (left child) and $D$ (right child), as in
\cref{f:swap}. Consider the $2\times 2$ capacity table of links in group $i$ joining the two end
pieces of $A$ (rows) to the two end pieces of $D$ (columns). Every row sum and every column sum is
at least $\eta/2 - (\tau+2\beta+10u^{90}) > 2\eta/10$, because $i$ sends at least $\eta/2$ to each
end piece while its capacity landing outside the opposite block or in its middles is at most
$\tau+2\beta+10u^{90}$. Keep all cells of the $2\times 2$ table of capacity at least $\eta/10$;
every row and every column still contains at least one kept cell, so we can pick a diagonal pair of
kept cells (different rows and different columns). Designate one cell as the \emph{through--through}
cell (which fixes the through end and patch end of both $A$ and $D$) and the other cell as the
\emph{patch--patch} cell. The other two serving groups of $A$ and $D$ each sample a replacement
representative restricted to their respective through end.

Check that these two other serving groups (say $k_A$ for $A$ and $k_D$ for $D$) are distinct and
never cross into the opposite block: if $k_A=k_D$, its original representative in $T$ would have
one endpoint in $A$ and one in $D$, forcing that link to belong to their lowest common ancestor
$i$, contradicting $k_A\ne i$. Moreover, if $k_A$ lies strictly below $i$, its entire branch node
lies inside $i$'s left child (disjoint from $D$); if $k_A$ is a strict ancestor of $i$, its
opposite child lies completely outside $i$ (again disjoint from $D$).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  pt/.style={circle,fill=ink,inner sep=0pt,minimum size=4pt}]
 \draw[quiet] (5.5,2.7) -- (2.2,1.95) -- (2.2,1.2);
 \draw[quiet] (5.5,2.7) -- (8.8,1.95) -- (8.8,1.2);
 \node[anchor=south,font=\footnotesize,quiet] at (5.5,2.78){binary node $i$};
 \node[anchor=south,font=\footnotesize,quiet] at (2.2,2.0){left child};
 \node[anchor=south,font=\footnotesize,quiet] at (8.8,2.0){right child};
 \fill[tint,rounded corners=7pt] (.2,-.1) rectangle (4.2,1.1);
 \fill[tint,rounded corners=7pt] (6.8,-.1) rectangle (10.8,1.1);
 \node[anchor=north,font=\footnotesize] at (2.2,-.14){block $A$};
 \node[anchor=north,font=\footnotesize] at (8.8,-.14){block $D$};
 \draw[ink,thick] (.6,.5)--(3.8,.5);
 \draw[ink,thick] (7.2,.5)--(10.4,.5);
 \foreach \x in {.6,1.4,2.2,3.0,3.8,7.2,8.0,8.8,9.6,10.4}{\node[pt] at (\x,.5){};}
 \foreach \x in {1.8,2.6}{\draw[rust,very thick] (\x,.2)--(\x,.8);}
 \foreach \x in {8.4,9.2}{\draw[rust,very thick] (\x,.2)--(\x,.8);}
 \node[ocean,anchor=north,font=\footnotesize] at (.85,.22){through};
 \node[ocean,anchor=north,font=\footnotesize] at (3.6,.22){patch};
 \node[ocean,anchor=north,font=\footnotesize] at (10.2,.22){through};
 \node[ocean,anchor=north,font=\footnotesize] at (7.45,.22){patch};
 \draw[ocean,very thick] (.6,.5) .. controls (3.0,1.55) and (8.0,1.55) .. (10.4,.5);
 \node[ocean,anchor=south,font=\footnotesize] at (5.5,1.3){main edge};
 \draw[rust,very thick,densely dashed] (3.8,.5) .. controls (5.0,-.95) and (6.0,-.95) .. (7.2,.5);
 \node[rust,anchor=north,font=\footnotesize] at (5.5,-.78){patch edge};
\end{tikzpicture}
\caption{Main group $i$ serving two requests $A$ and $D$. The main edge joins the two through ends
and the patch edge joins the two patch ends (a diagonal pair of cells in the $2\times 2$ table).
Either $\beta$ crossing quadruples allow assembling both as intersecting paths of cost at most
$2.005\,p_i$, or the reachability colouring forces the union of the two patch remnants to be a zero
set.}
\label{f:swap}
\end{figure}

\paragraph{Retiring the two patch remnants together.}
When edges of $S_A$ (and/or $S_D$) are deleted, call the piece of $A$ containing the through end
the \emph{main remnant} and the piece containing the patch end the \emph{patch remnant} (determined
by the deleted edge of $S_A$ nearest to the patch end). For every two-request main group $i$, run
the quadruple search of \cref{s:quadruples}:
\begin{itemize}[leftmargin=1.8em]
\item \emph{If at least $\beta$ quadruple units are found:} Sample one quadruple unit
  proportionally to unit weights and use its intersecting through path (as the main edge) and patch
  path (as the patch edge). Their physical intersection automatically connects both patch remnants
  back to the through component, so the union of the two patch remnants need not be a zero set!
\item \emph{If fewer than $\beta$ units are found:} Sample the main edge proportionally to capacity
  inside the through--through cell and the patch edge proportionally to capacity inside the
  patch--patch cell. We claim that for \emph{every} pair of cuts $e\in S_A$ and $e'\in S_D$, the
  resulting patch remnants $X\ssub A$ and $X'\ssub D$ (the full sides of $T[A]-e$ and $T[D]-e'$
  containing the patch ends) satisfy $f(X\cup X')=0$!

  Indeed, both $X$ and $X'$ are nonzero. Suppose $f(X\cup X')=1$; colour $X$ and $X'$ in two
  non-background colours and everything else background (all three classes nonzero). By
  \eqref{e:sides}, $\HH(\delta X),\HH(\delta X')\le 2+2\beta+4u^{90}<2.2$, and the patch--patch
  cell gives $\HH(X,X')\ge\eta/10$, so the three-colour crossing capacity in $\HH$ is at most
  $4+4\beta-\eta/10+8u^{90}$ and $B\le 4\beta+8u^{90}$. Apply the single-cut test of
  \cref{s:trace} once inside $A$ and once inside $D$, using $\hz_G$ for regions inside $A$ and $D$
  ($B_2\le 2\beta<1$, so \cref{l:restricted} applies legally; single cuts give $B_4=0$). Every
  other green group \emph{outside} $i$ uses Rule~1: to meet both $A$ and $D$ in its two fine
  children it must belong to their lowest common ancestor $i$; otherwise it meets at most one of
  $A,D$ and has at least one fine child wholly background (or both inside one monochromatic piece).
  Finally, for the green groups belonging to $i$, apply the reachability colouring of
  \cref{s:quadruples}, contributing $B_3\le\chi(1+u^{90})$ plus the extra term
  \eqref{e:fourway-colour}. By \cref{l:colour}, the physical $3$-way crossing capacity is at most
  \begin{align*}
    \Bigl(4-\frac{\eta}{10}+4\beta+8u^{90}\Bigr)
    &+ 10\bigl(4\beta+8u^{90}+2\beta+\chi(1+u^{90})\bigr) \\
    &+ 10\bigl(4\beta+2\tau+4\beta+20u^{90}\bigr) + 10^6 u^{30} + (r-r_0),
  \end{align*}
  which simplifies to at most
  \[
    4 - \frac{\eta}{10} + 64\beta + 10(8\beta + 2\tau) + u^{20}\ <\ 4
  \]
  (since $\tau=\eta/1024$ and $\beta=\eta/4096$, so $144\beta+20\tau<0.06\eta<0.1\eta$). Thus
  \eqref{e:triple} would return a violated row, a contradiction!
\end{itemize}

\paragraph{Selection probabilities.}
In every non-quadruple link choice (inside a cell of capacity $\ge\eta/10$ or an end piece of
capacity $\ge\eta/2$), link probabilities are inflated by at most $10/\eta$. In every quadruple
choice (sampled proportionally to $\beta$ units), any designated endpoint falls into a site subset
with probability at most $1/\beta$ times that subset's original endpoint capacity in $i$. Since
$10/\eta < 1/\beta$, the factor $1/\beta$ upper-bounds endpoint marginals uniformly across all
new links!

\subsection{Choosing operations and bounding cancellation probabilities}\label{s:chosenops}

Two operations \emph{conflict} if they use any common binary group (counting the other serving
group(s) $k_A,k_D$ of the block(s) served by an operation as used even in Case~1 where $k_A$'s
representative is unchanged). Each operation uses at most~$3$ binary groups ($i$ and at most two
other serving groups), and by \cref{l:nesting} each binary group participates in at most~$3$
operations (its own operation plus the operations of the other serving group at each of its at most
two served blocks). Hence every operation conflicts with at most $3\cdot(3-1)=6$ other operations.

Run the following randomized trial on the fixed base tree $T$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Try each operation independently with probability $\rho=\beta/10^6$, independently sampling
  its main edge, patch edge, and replacement representative(s).
\item Execute only those tried operations that conflict with \emph{no} other tried operation.
\item For each block $A$ served by an executed operation and each edge $e\in S_A$, \emph{keep} the
  deletion opportunity for $e$ unless some other tried operation (even one not executed) satisfies
  one of:
  \begin{enumerate}[label=(\roman*),leftmargin=1.8em]
  \item it uses $e$'s own binary group $i(e)$;
  \item it samples a \emph{new edge} entering $A$ from $\comp{A}$;
  \item it samples a \emph{new edge} crossing the split $T[A]-e$ inside $A$.
  \end{enumerate}
  (Here \emph{new edge} means every replacement representative, main edge, and patch edge; a
  quadruple counts as one main edge and one patch edge whose endpoints lie in the four types, with
  its physical intersection realized upon execution.)
\end{enumerate}
Notice that different edges $e\in S_A$ along the path of $A$ are kept or cancelled individually;
an entire path need not survive simultaneously.

Now bound the cancellation probability of a fixed opportunity $(A,e)$ conditioned on its operation
being tried. There are at most~$6$ conflicting operations and at most~$3$ other operations using
group $i(e)$ (total probability $\le 9\rho$). Every other binary group $g'$ is used by at most~$3$
operations, each adding at most~$2$ new edges (at most~$6$ new-edge draws per group $g'$, each with
probability $\rho$ and endpoint marginal inflation at most $1/\beta$). Check why endpoint marginals
alone suffice for rules~(ii) and~(iii) (even for re-paired quadruples!):
\begin{itemize}[leftmargin=1.8em]
\item For rule~(ii), a link of another group $g'$ can enter $A$ from $\comp{A}$ only if $A$ lies
  inside one child of $g'$, so its opposite endpoint automatically lies outside $A$; thus it enters
  $A$ precisely when its endpoint in $A$'s child lands inside $A$.
\item For rule~(iii), if $g'$'s branch node does not contain $e$, both endpoints of $g'$ lie on the
  same side of $T[A]-e$; if $e$ lies inside one child of $g'$, the opposite child of $g'$ lies on
  one fixed side of $T[A]-e$, so a link of $g'$ crosses $T[A]-e$ precisely when its endpoint in
  $e$'s child lands on the opposite side (whose capacity comes strictly from original links
  crossing $T[A]-e$, counted in $a_A(e)$); and if $g'=i(e)$ it was already counted in rule~(i).
\end{itemize}
Summing over all groups $g'$ using the union bound gives cancellation probability at most
\begin{equation}\label{e:cancel}
  9\rho + 6\frac{\rho}{\beta}\bigl(r_A + m_{i(e)} + a_A(e)\bigr)
  \ \le\ 9\rho + 6\frac{\rho}{\beta}\bigl(3 + \beta + 2u^{90}\bigr)\ <\ 10^{-3} ,
\end{equation}
since $\rho/\beta=10^{-6}$.

\subsection{Feasibility of simultaneous execution}\label{s:simultaneous}

We verify carefully that executing all conflict-free operations and deleting all uncancelled edges
simultaneously produces a feasible forest---even when kept blocks are nested inside one another.

First perform all \emph{main} representative replacements of all executed operations (including the
replacements of the other serving groups $k_A,k_D$), without yet adding any patch edges or making
any deletions. This yields a spanning tree $T'$ with the \emph{exact same} partition-tree hierarchy
as $T$. For every block $A$ that actually has at least one uncancelled cut $e\in S_A$, three facts
hold on $T'$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Preserved internal splits:} Every uncancelled cut $e\in S_A$ produces the exact same
  split inside $T'[A]$ as in $T[A]$, because $e$ was not replaced (rule~(i)), no new internal tree
  edge crosses $T[A]-e$ (rule~(iii)), and $T'[A]$ is still a connected tree.
\item \emph{Clean two-edge boundary:} The \emph{only} edges of $T'$ entering $A$ from $\comp{A}$
  are the two representatives of $P_A$ and $H_A$, both landing inside the through end of $A$ (by
  conflict-freedom and rule~(ii), plus the fact that $k_D$'s adjustment never enters $A$). Thus
  removing any kept $e\in S_A$ from $T'$ leaves the side not containing the through end completely
  contained inside $A$.
\item \emph{Patch edges avoid other cuts:} For any other executed operation, its patch edge has a
  path in $T'$ that does \emph{not} pass through $e$; otherwise by fact~2 that patch edge would
  either enter $A$ from $\comp{A}$ (violating rule~(ii)) or cross $T[A]-e$ inside $A$ (violating
  rule~(iii)).
\end{enumerate}

Next, carry out the actual deletions and patch-edge additions \emph{sequentially in top-down order
of the main groups in the partition tree} (ancestors before descendants), starting from $T'$
(omitting the patch edge of any operation whose blocks ended up with zero kept cuts). We prove by
induction along this top-down order that feasibility is preserved at every step:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Unmodified interior:} When an operation's turn arrives (with main group $i$), for each
  block $A$ it cuts, the graph inside $A$ is still $T'[A]$ and its boundary edges are still solely
  the two edges of $P_A,H_A$. Why? Any kept block $D\ssub A$ strictly smaller than $A$ has both of
  its serving groups strictly inside $A$ by \cref{l:inner}, so its main group lies strictly below
  $i$ and has not been processed yet! Any kept block strictly containing $A$ has no cut inside $A$
  by \cref{l:inner}, and disjoint blocks have disjoint cuts. No earlier patch edge could enter $A$
  from outside (rule~(ii)), nor have both endpoints in $A$ (its main group would lie inside $A$,
  below $i$). Likewise, any earlier quadruple's physical intersection point involves four endpoints
  all outside $A$ (its main group is higher than or disjoint from $A$, and both its main and patch
  edges obey rule~(ii)). Finally, the two serving representatives of $A$ were never deleted earlier
  because rule~(i) protects every group used by an executed operation.
\item \emph{Feasible local update:} By fact~3, the path in $T'$ joining the two endpoints of the
  current operation's patch edge was not cut by any earlier deletion, so those two endpoints still
  lie in the same connected component of the current graph. Deleting the kept cuts inside each cut
  block ($A$, or both $A$ and $D$) peels off a chain of zero-set middles (each a whole zero set)
  plus one patch remnant per cut block, while all boundary edges stay on the main remnant(s),
  leaving the rest of the component connected!
  \begin{itemize}[leftmargin=1.4em]
  \item If only one block (say $A$) has kept cuts, the other endpoint of the patch edge sits intact
    in the connected remainder, so adding the patch edge re-attaches $A$'s patch remnant back to
    its component!
  \item If both $A$ and $D$ have kept cuts, then either: (a)~an ordinary patch edge connects the
    two patch remnants into a single zero set ($f(X\cup X')=0$ by \cref{s:requests}), splitting a
    whole zero set off from a satisfied component; or (b)~a quadruple's patch edge joins the two
    patch remnants and intersects the main edge physically, re-attaching both patch remnants back
    to the through component!
  \end{itemize}
\end{itemize}
In every case, each step only peels off whole zero sets from satisfied components or re-attaches
remnants back into satisfied components, preserving feasibility by \eqref{e:remove}. Expanding all
real physical paths at the end can only create extra intersections that merge already satisfied
components, which again preserves feasibility.

\subsection{Double-counting each block's saving}\label{s:twice}

Inspect the cost of a single operation with main group $i\notin\cE$. In Case~1 or a non-quadruple
Case~2, the operation adds one patch edge of group $i$ (paying level price $p_i$ plus its excess)
and replaces existing representatives (whose level prices cancel, paying only their excesses). In a
quadruple Case~2, the two intersecting paths cost at most $2.005\,p_i$ by \eqref{e:fourway-cost}
and replace one original representative of price $p_i$, for a net main-group cost of at most
$1.005\,p_i$! Thus every tried operation pays at most $1.005\,p_i$ of new main-group level price,
plus the excess prices of any non-quadruple new links. Since each binary group participates in at
most~$3$ operations, each adding at most~$2$ non-quadruple links with probabilities inflated by at
most $10/\eta$ and tried with probability $\rho$, the expected total non-quadruple excess price
across all operations (even unexecuted ones) is at most $\frac{60\rho}{\eta}\sum_{g'}J_{g'} \le
\frac{100\rho}{\eta}J$.

Now comes the decisive factor of~$2$: every kept block $A$ (and every cut $e\in S_A$) is requested
\emph{twice}---once by $P_A$'s operation and once by $H_A$'s operation---and those two operations
conflict, so they can never both execute in the same trial! Summing the pairwise saving lower bound
(crediting each tried operation with the potential saving $w_A$ of its block(s), deducting $p_e$
for every conflicting or cancelling other trial by \eqref{e:cancel}, and subtracting the trial
cost) and derandomizing one operation at a time by conditional expectations (again involving only
pairwise interactions of finite distributions) yields a feasible candidate whose saving cannot
exceed $B^*$:
\[
  2\rho\bigl(1-10^{-3}\bigr)\sum_A w_A
  - 1.005\,\rho\,\bigl(W_0-\topt\bigr) - \frac{100\rho}{\eta}\,J
  \ \le\ B^* ,
\]
where the sum of $p_i$ over all main groups is at most $W_0-\topt$ because no main group lies in
$\cE$. Dividing by $2\rho(1-10^{-3})=1.998\rho$ and using $1.005/1.998 < 0.51$, $B^*\le u^{35}W$,
$J\le u^{90}W$, and $\rho,\eta>u$, we obtain
\begin{equation}\label{e:bothends}
  \sum_{A:\ P_A,H_A\notin\cE} w_A
  \ \le\ \frac{1.005\,\rho\,(W_0-\topt) + B^* + 100\rho J/\eta}{1.998\,\rho}
  \ \le\ 0.51\,\bigl(W_0-\topt\bigr) + u^{20}W .
\end{equation}

\section{Fixing One Base Tree, the Final Contradiction, and the Complete Algorithm}\label{s:finish}
\sectionmark{Base Tree, Final Contradiction, and Algorithm}

We now close the proof of \cref{p:round} in three short steps: (i)~deterministically fix a single
base tree $T$ realizing all registration bounds and the saving bound $B^*\le u^{35}W$
simultaneously; (ii)~average the four edge-accounting classes over all $b=64$ threshold groups to
isolate one group whose root-reaching edges $\cE$ carry more than half the price ($W_0-\topt <
0.44W$); and (iii)~delete $\cE$ and confront the remaining edge set with the primal--dual growth
history saved in \cref{s:chosen} to reach the contradiction. Finally, \cref{s:procedure} collects
the complete rounding procedure and verifies polynomial running time and bit length.

\subsection{Fixing one base tree bottom-up}\label{s:fixtree}

Let $D_T$ denote the average over the $b=64$ threshold groups of all random registrations defined
in \cref{s:tracing} (strays and check failures) and \cref{s:service} (signed zero-side
registrations, easy-batch cleanness failures, and two-source entry check failures). Recall
$B^*=c_\pre+c'(T)-F = c_\pre+W_0+J_T-F\ge0$ from \eqref{e:Bstar}.

\begin{lemma}[Fixing the base tree]\label{l:fix-tree}
One can select a single base tree $T$ in polynomial time satisfying
\begin{equation}\label{e:DT}
  D_T\ \le\ 0.001\,W_0,\qquad B^*\ \le\ u^{35}W,\qquad J_T\ \le\ 100\mu W .
\end{equation}
\end{lemma}

\begin{proof}
Fix the independent local tree choices one source at a time in \emph{bottom-up} order of the
partition tree (a node is fixed only after all sources strictly inside its children have been
fixed). Whenever a registration item becomes active---meaning its trigger condition is already
determined by the sources fixed so far, while all random sources appearing in its indicator event
have not yet been revealed---add that registration item \emph{minus} its exact conditional
expectation (computed under the remaining unrevealed independent source distributions) to our
running potential.

Check that every registration's conditional expectation is computable in polynomial
time from the finite local tree distributions:
\begin{itemize}[leftmargin=1.8em]
\item a cleanness check (\cref{s:tracing,s:marking}) simply asks that a list of unrevealed upper
  sources each avoid a specified subset of sites, which is a product of independent source
  avoidance probabilities;
\item a region $\le M$ entry check (\cref{s:tracing}) counts total tree edges entering region $B$
  from unrevealed external sources, computed exactly by convolving the discrete per-source entry
  count distributions truncated at $M+1$;
\item a stray event (\cref{s:tracing}), a zero-side no-entry event (\cref{s:zeroside}), and a
  two-source entry check (\cref{s:twogroups}) are likewise products of independent per-source
  probabilities on the unrevealed sources.
\end{itemize}

Set the fixed multiplier $a:=u^{-40}$, and initialize the running potential with $a\,\EE[c'(T)]$
(which is known from the local tree distributions before any source is fixed). Whenever we fix the
next source, evaluate the exact conditional expectation of the running potential (the sum of all
offset registrations added so far plus $a\,c'(T)$) for each outcome in the polynomial support of
that source, and pick an outcome that does not increase it. Notice that adding a new offset
registration item at the moment it becomes active adds \emph{zero} to the current conditional
expectation, so the potential is nonincreasing from start to finish!

In the analysis, add the constant $a(c_\pre-F)$ to both sides of the inequality between final and
initial potential (neither $F$ nor $B^*$ needs to be known by the algorithm!). At termination, when
all sources are fixed into a deterministic base tree $T$, we obtain
\begin{align*}
  D_T + a B^*
  \ &\le\ \sum\bigl(\text{conditional expectation of each registration added, when added}\bigr) \\
  &\qquad + a\bigl(c_\pre + \EE\,c'(T) - F\bigr).
\end{align*}
By \eqref{e:tree-baseline}, $c_\pre+\EE\,c'(T)-F\le u^{85}W$, so $a(c_\pre+\EE\,c'(T)-F)\le
u^{45}W$. Meanwhile, for \emph{any} realized history of $T$, the conditional expectations of the
five registration items in threshold group $j$ sum to at most:
\begin{itemize}[leftmargin=1.8em]
\item strays (\cref{s:tracing}): $2(\beta_j+\eta_j)W_0$;
\item binary cleanness and region entry checks (\cref{s:tracing}): $(2d+3/M+10u^{90})W_0$;
\item zero-side signed losses (\cref{s:zeroside}): $\le 0$;
\item easy-batch cleanness checks (\cref{s:marking}): $(4d+20u^{90})W_0$;
\item two-source entry checks (\cref{s:twogroups}): $(2\tau_j+2\beta_j+20u^{90})W_0$.
\end{itemize}
Evaluating the maximum over $j=1,\dots,b$ using $\eta_1=d/4=2^{-20}$, $d=2^{-18}$, and $M=4096$,
\[
  \max_j\bigl\{2(\beta_j+\eta_j) + 6d + \tfrac{3}{M} + 2\tau_j + 2\beta_j + 50u^{90}\bigr\}
  \ <\ 0.0008 .
\]
Therefore
\[
  D_T + a B^*\ \le\ u^{45}W + 0.0008\,W_0\ \le\ 0.001\,W_0 .
\]
Since $B^*\ge0$ and $a>0$, this immediately gives $D_T\le 0.001\,W_0$. On the other hand, the only
registrations that can ever take a negative value are the signed zero-side items of
\cref{s:zeroside}, each at least $-p_e/h_{0,j}\ge -p_e/h_{0,b}$, so
$D_T\ge -W_0/h_{0,b}\ge -2W/u$. Hence
\[
  a B^*\ \le\ 0.001\,W_0 - D_T\ \le\ \frac{3W}{u}
  \quad\Longrightarrow\quad
  B^*\ \le\ \frac{3W}{a u}\ =\ 3\,u^{39}W\ \le\ u^{35}W .
\]
Finally, $J_T = B^* + F - c_\pre - W_0 \le B^* + |F-W| + |W-W_0| \le (u^{35} + u^{90} + 62\mu)W
\le 100\mu W$ by \eqref{e:region-scale} and \eqref{e:uniform}. (Notice why we attached $a$ to
$c'(T)$ rather than to $J_T+|W-W_0|$: keeping $|W-W_0|\le 62\mu W$ out of $B^*$ is what keeps
$B^*\le u^{35}W$ at the microscopic scale!)
\end{proof}

\paragraph{Causal schedule of registrations.}
Let us double-check that every registration is added at a moment when its trigger is known and its
random event is completely unrevealed. The partition tree, groups, regions, tracking tables $\hz_G$,
bad-group marks, and local tree distributions are all fixed before any source is chosen. When a
node $B$ is processed bottom-up, the subtrees $T[A]$ of all its children $A$ are fixed while $B$'s
own local tree and all sources outside $B$ are unrevealed. Hence for every edge $e$ traced up to
$B$ from inside a child $A$, its accumulation $\ha_A(e)$, its history so far, and whether $B$ is
binary or a region are already known:
\begin{itemize}[leftmargin=1.8em]
\item If $B$ is binary, $u_A(e)$ is known before $B$'s representative is chosen, so stray events,
  zero-side checks, easy-batch two-child cleanness checks, and two-source entry checks are all
  registered \emph{before} choosing $B$'s representative. Once $B$'s representative is chosen (and
  if no stray occurred), the actual binary increment at $B$ and its cleanness check (which depends
  strictly on sources outside $B$) are registered immediately.
\item If $B$ is a region, once $B$'s local tree is chosen, the actual region increment at $B$ and
  its $\le M$ external-entry check (which depends strictly on sources outside $B$) are registered
  immediately.
\end{itemize}
The set $\cE$ of root-reaching edges, the backup trees $\Tsharp$, and the short connections of
\cref{s:shortlinks} are all computed \emph{after} the entire base tree $T$ is fixed, and never
enter the conditional expectations of \cref{l:fix-tree}.

\subsection{The root-reaching edges carry more than half the price}\label{s:half}

\begin{lemma}[Root-reaching edges dominate]\label{l:half}
On the single base tree $T$ selected by \cref{l:fix-tree}, there exists at least one threshold
group $j\in\{1,\dots,b\}$ such that
\[
  W_0 - \topt_j\ <\ 0.44\,W .
\]
\end{lemma}

\begin{proof}
In every threshold group $j\in\{1,\dots,b\}$, every binary edge $e\in T$ terminates in exactly one
of the four ways of \cref{s:tracing} (accumulation, stray, swap, or root-reaching). Summing $p_e$
over all binary edges $e\in T$ and averaging over $j=1,\dots,b$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Accumulations:} Each accumulation edge has total weight $\sum w = 1$ across binary and
  region increments. Failed checks are registered in $D_T$. Averaged over $j=1,\dots,b$, the
  effective binary weights total at most $(13/b)W_0 + u^{20}W$ by \eqref{e:binary-charge}. In each
  group $j$, the effective region weights total at most $W_0/128 + 0.0006\,W$ by
  \cref{s:regionleft} and \eqref{e:region-charge}.
\item \emph{Strays and failed swap checks:} Strays, easy-batch cleanness failures, and two-source
  entry failures are all registered in $D_T$. For zero-side swaps (\cref{s:zeroside}), restoring
  the signed negative terms $-\ind{\{\text{success}\}}p_e/h_{0,j}$ adds at most $B^*/u\le u^{34}W$
  in every group.
\item \emph{Remaining swaps:} In each group $j$, the three easy batches passing cleanness total at
  most $10^{-6}W$ by \eqref{e:easy-swaps}; kept blocks with a serving group in $\cE_j$ total at
  most $u^{20}W$ by \eqref{e:toroot}; and kept blocks with neither serving group in $\cE_j$ total
  at most $0.51(W_0-\topt_j) + u^{20}W$ by \eqref{e:bothends}.
\item \emph{Root-reaching edges:} In each group $j$, those with a zero side can be deleted
  simultaneously on $T$ and total at most $B^*\le u^{35}W$; all others belong to $\cE_j$ and sum to
  $\topt_j$.
\end{enumerate}
Collecting all error terms ($u^{20}+0.0006+u^{34}+10^{-6}+2u^{20}+u^{35} < 0.001$), averaging over
$j=1,\dots,b$ gives
\[
  W_0\ \le\ \Bigl(\frac{13}{b}+\frac{1}{128}\Bigr)W_0 + D_T
  + \frac{1}{b}\sum_{j=1}^{b}\Bigl(\topt_j + 0.51\bigl(W_0-\topt_j\bigr)\Bigr) + 0.001\,W .
\]
Subtracting $\frac{1}{b}\sum_j\topt_j$ and $0.51\cdot\frac{1}{b}\sum_j(W_0-\topt_j)$ from both
sides, and substituting $D_T\le 0.001\,W_0$ from \eqref{e:DT} and $W_0\le(1+62\mu)W$ from
\eqref{e:region-scale}:
\[
  \frac{0.49}{b}\sum_{j=1}^{b}\bigl(W_0-\topt_j\bigr)
  \ \le\ \Bigl(\frac{13}{64}+\frac{1}{128}+0.001\Bigr)W_0 + 0.001\,W
  \ <\ 0.213\,W .
\]
Dividing by $0.49$ yields $\frac{1}{b}\sum_{j=1}^b(W_0-\topt_j) < 0.435\,W < 0.44\,W$, so at least
one threshold group $j$ satisfies $W_0-\topt_j < 0.44\,W$.
\end{proof}

\subsection{Confronting the growth dual: proof of \cref{p:round}}\label{s:localconcl}

\begin{proof}[Proof of \cref{p:round}]
Fix the threshold group $j$ provided by \cref{l:half}. Delete the edge set $\cE_j$ from the fixed
base tree $T$, and keep all remaining edges of $T\setminus\cE_j$. Because $\cE_j$ lies on a single
simple path of $T$ and every stretch between two edges of $\cE_j$ is a zero set (\cref{s:top}),
deleting $\cE_j$ leaves \emph{at most two} connected components that are nonzero (namely, the two
outer ends of the $\cE_j$-path)!

Now restore all three-terminal prepurchases (total cost $c_\pre$) needed to identify the sites, and
expand every surviving link of $T\setminus\cE_j$ into its physical path inside the induced subgraph
of the strip, obtaining a physical edge set $J_{\mathrm{fin}}\subseteq E(V_i)$. (Notice that only
the base tree $T$ and the prepurchases are used here---no quadruples---so every edge expands
directly into original strip edges, each counted at most once.) Extra intersections created by
expanding physical trails can only merge connected components; since any resulting nonzero
component must contain at least one previously nonzero component (by properness), $J_{\mathrm{fin}}$
still has \emph{at most two} nonzero connected components! By \eqref{e:DT}, \eqref{e:uniform}, and
\cref{l:half}, its physical cost satisfies
\begin{equation}\label{e:J-cost}
  c(J_{\mathrm{fin}})\ \le\ \bigl(W_0-\topt_j\bigr) + J_T + c_\pre
  \ <\ \bigl(0.44 + 100\mu + u^{90}\bigr)W .
\end{equation}

Finally, retrieve the original primal--dual growth history of the chosen strip saved in
\cref{s:chosen}. At every instant $s\in[0,D)$, consider each active set $A\in\A_s$ whose final
component lies inside the strip $V_i$. There are only two possibilities for $A$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Some edge $e\in J_{\mathrm{fin}}$ crosses $\delta A$:} Charge this infinitesimal growth
  interval $ds$ of $A$ to one such crossing edge $e\in J_{\mathrm{fin}}$. Because $e$ is an
  internal edge of the strip $V_i\subseteq U$, the total time charged to $e$ across the entire
  growth is at most the dual load collected on $e$ during the growth in $U$, which is at most its
  actual cost $c_e$! Thus all active sets of type~1 together contribute at most
  $c(J_{\mathrm{fin}})$ to $Y_\ma$.
\item \emph{No edge of $J_{\mathrm{fin}}$ crosses $\delta A$:} Then $A$ is a disjoint union of
  whole connected components of $(V_i,J_{\mathrm{fin}})$. Since $f(A)=1$, $A$ must contain at least
  one of the at most \emph{two} nonzero connected components of $J_{\mathrm{fin}}$ (otherwise $A$
  would be a disjoint union of zero sets, hence a zero set). Fix one original terminal $v_r$ inside
  each nonzero component $C_r$ ($r\le 2$) of $J_{\mathrm{fin}}$. At any instant $s$, a fixed
  terminal $v_r$ belongs to at most one active set $A\in\A_s$, and only for times $s$ strictly
  before the last active time $D_{C(v_r)}\le D_i^*$ of the final growth component containing $v_r$.
  Hence all active sets of type~2 together contribute at most $2D_i^*$ to $Y_\ma$!
\end{enumerate}
Integrating over $s\in[0,D)$ and using $D_i^*\le 100\lambda Y_\ma$ from \eqref{e:chosen} and
\eqref{e:J-cost}, we obtain
\[
  Y_\ma\ \le\ c(J_{\mathrm{fin}}) + 2D_i^*
  \ <\ \bigl(0.44 + 100\mu + u^{90}\bigr)W + 200\lambda Y_\ma .
\]
On the other hand, \eqref{e:stripW} gives $W\le(2+110\lambda)Y_\ma$, whence
$Y_\ma\ge\frac{W}{2+110\lambda}>0.49\,W$, and therefore
\[
  0.49\,W\ <\ Y_\ma\ <\ 0.441\,W + 200\lambda Y_\ma
  \ \Longrightarrow\ (1-200\lambda)Y_\ma\ <\ 0.441\,W
  \ \Longrightarrow\ Y_\ma\ <\ 0.45\,W ,
\]
a stark contradiction!

Therefore the standing assumption of \cref{s:failing} cannot hold: whenever $N\ge 1/\eps$ and no
violated row of \eqref{e:cut}--\eqref{e:incompat} is returned, every contraction step achieves
\eqref{e:local}, completing the proof of \cref{p:round}---and with it \cref{t:main} and
\cref{c:fractional}.
\end{proof}

\paragraph{Why the growth history has the last word.}
Notice why the terminal cut condition $\HH(\delta X)\ge 2$ alone could never rule out a long path
carrying all of the MST price: a genuine $n$-vertex path with terminals only at its two ends (or
alternating parity along the path) can have boundary capacity~$2$ everywhere and concentrate almost
the entire tree price in $\cE$. What \eqref{e:J-cost} extracts from $\cE$ is not a feasible forest,
but an almost-feasible forest leaving \emph{at most two} nonzero components at cost $<0.45W$; it is
precisely the confrontation with the saved growth duration $D_i^*=O(\lambda Y_\ma)$ that makes that
two-component partial solution impossible.

\subsection{The complete rounding procedure, polynomial time, and bit length}\label{s:procedure}

For clarity, we summarize the rounding algorithm of \cref{p:round} in
one place. Given $x\in[0,1]^E$ with $N\ge 1/\eps$, fix all constants as in
\eqref{e:parameters}--\eqref{e:thresholds} and break all ties by a fixed vertex/edge numbering.
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Cut test and grid:} Run the Gomory--Hu cut test of \cref{s:three} on $x$; if a violated
  cut is found, return it. Otherwise build the even capacity grid $y$ of \eqref{e:grid}.
\item \emph{Local contraction loop:} While terminals remain, pick a minimal set $U$ with
  $r=y(\delta U)<2-\lambda$ (\cref{s:localprob}), run the internal primal--dual growth inside $U$,
  and initialize $C_0$ with the no-request reverse-expansion forest of \cref{l:back}.
\item \emph{Strip decomposition:} Compute the residual coordinates $(q,h)$ (\cref{s:coord}), pick
  the height cutoff $z_*$ and good horizontal cuts (\cref{s:cut}) to decompose $U$ into strips
  $V_i$. In every strip $V_i$ independently, record the ordinary growth forest restricted to $V_i$,
  the terminal MST, and the candidate after every three-terminal prepurchase (\cref{s:prepurchase}).
\item \emph{Strip processing:} Inside each strip $V_i$, shrink the support, rescale by $2/t$,
  perform Mader's even splitting (\cref{s:split}), run the two-scale price schedule and core
  separation (\crefrange{s:schedule}{s:cores}), compute the first connection table $z$
  (\cref{s:weighted}), and execute the large-node refinement and two bounded refinement rounds
  (\cref{s:prepare,a:arity}), keeping every whole-tree candidate generated during those rounds.
  Compute the region tables $z_G,\zres_G,\hz_G$ (\cref{s:sources}) and run the fresh-tree
  spread-out deletion scheme of \cref{s:spread}.
\item \emph{Base tree and exchanges:} Select the single base tree $T$ bottom-up by \cref{l:fix-tree}.
  Record the feasible strip candidates produced by: $T$ itself; deleting all zero-side tree edges;
  the shared binary-chord deletion scheme (\cref{s:binarychords}); and, for each of the $b=64$
  threshold groups separately, the two-cost region chord-and-delete scheme (\cref{s:region}), the
  easy-batch swap chord-and-delete scheme (\cref{s:marking}), the root-reaching swap scheme
  (\cref{s:top}), and the two-end swap scheme (\cref{s:exchange}).
\item \emph{Verification and contraction:} Expand every strip candidate to original strip edges,
  verify feasibility directly via $f$ on connected components, take the cheapest feasible candidate
  per strip, combine across strips to update $C_0$, set the external surcharges \eqref{e:premium},
  and contract $U$. Once no terminal remains, unroll all contractions in reverse order
  (\cref{s:localprob}) and output the resulting forest.
\end{enumerate}
(Whenever any construction's precondition fails on a given strip, skip that branch; whenever a
zero-set deduction fails a direct query to $f$, lift the constructed partition to the original
graph, test the corresponding row of \eqref{e:triple} or \eqref{e:incompat} on $x$, and return it
immediately upon strict violation. The final comparison edge set $J_{\mathrm{fin}}$ of
\cref{s:localconcl} is used only in the analysis.)

\paragraph{Polynomial running time and separation count.}
Every numerical constant in \eqref{e:parameters}--\eqref{e:thresholds} is an absolute constant, and
since $N\ge 1/\eps$, every parameter bit length is bounded by a constant (even in the adaptive
variant of \cref{r:noconstant}, where parameters are enumerated up to $N+2$, bit lengths are
polynomial in $N$). No exponential family of partitions is ever enumerated:
\begin{itemize}[leftmargin=1.8em]
\item at initial regular-band branch nodes, \eqref{e:incompat} is tested once per node on all
  low-degree nonzero children, and \eqref{e:triple} is tested on pairs of children;
\item on the fixed base tree $T$, three-cut colour tests are enumerated over blocks and triples of
  edges (including region middles), \cref{s:top} enumerates one service edge and one cut, and
  \cref{s:exchange} enumerates pairs of requests and pairs of cuts.
\end{itemize}
All LPs (connection tables, spanning tree packing decompositions via ellipsoid + MST separation),
maximum matchings, minimum cuts, interval DPs, shortest paths, and conditional expectations operate
on polynomial-size objects with polynomially many terms.

\paragraph{Numerical bit length across contractions.}
Take the initial edge costs over a common denominator. Inside one contraction round, ordinary
primal--dual growth advances between events at dual rate~$1$ or~$2$, multiplying the common
denominator by at most $2^{|V|}$. The external surcharges \eqref{e:premium} depend only on the
current round's edge costs, growth event times, residual shortest paths, and the actual cost $C_0$
of a restored edge subset (contributing at most one extra factor of~$2$); internal LP weights from
connection tables or tree distributions \emph{never} enter the edge costs passed to the next
contraction round! Since there are at most $|V|/2$ contraction rounds, the bit length of all edge
costs remains polynomial in the input size throughout the entire algorithm.

\clearpage
\appendix

\section{Proofs for the Connection Table and Distance Weighting}\label{a:table}

This appendix proves \cref{l:table}, establishes the explicit constant $C_{\mathrm p}=10^6$, and
proves \cref{l:weighted}.

\subsection{Proof of \texorpdfstring{\cref{l:table}}{the connection table lemma}}\label{a:tableproof}

\begin{proof}[Proof of \cref{l:table}]
\emph{1. Enumerating the near-minimum cuts.}
Fix one vertex $v_0$ of $H$ to lie outside every cut, order the remaining vertices, and build a
prefix search tree deciding sequentially which side each vertex takes. At a partial assignment
$(S_{\mathrm{in}},S_{\mathrm{out}})$ (with $v_0\in S_{\mathrm{out}}$), test whether it extends to
a nontrivial cut of capacity at most $2.2$ by computing a minimum cut separating $S_{\mathrm{in}}$
from $S_{\mathrm{out}}$ (if $S_{\mathrm{in}}=\emptyset$, iterate over one further vertex forced
into $S_{\mathrm{in}}$). This enumerates every nontrivial cut of capacity at most $2.2$ without
false dead ends.

To bound the number of cuts (and hence the size of the search tree), run Karger--Stein random
contraction~\cite{KargerStein96} on $H$ (picking an edge at each step with probability proportional
to capacity) down to~$4$ supernodes. While $s>4$ supernodes remain, every supernode has degree at
least~$2$ (minimum cut of $H$), so the total capacity of remaining edges is at least $s$; hence a
fixed cut of capacity at most $2.2$ is contracted at that step with conditional probability at most
$2.2/s$. Multiplying over $s=|V(H)|,\dots,5$, the cut survives down to~$4$ supernodes with
probability at least $\prod_{s=5}^{|V(H)|}(1-2.2/s)=\Omega(|V(H)|^{-2.2})$, and a $4$-node graph
has at most~$7$ nontrivial cuts. Therefore $H$ has at most $O(|V(H)|^{2.2})$ cuts of capacity at
most $2.2$. Restricting to $P'$ and computing each $q_R(S)$ by a minimum cut in $R$ takes
polynomial time.

\emph{2. Dualizing to a planar cut metric.}
Write the minimum-cost fractional covering LP over nonnegative variables $z_{uv}$ ($u,v\in P'$):
\[
  \min\sum_{uv}\ell(u,v)\,z_{uv}
  \quad\text{s.t.}\quad
  z(\delta S)\ge q_R(S)\ \text{for every restricted cut }S,\quad z\ge 0 .
\]
Because the LP has polynomial size, we can solve it in polynomial time. Its dual
maximizes $\sum_S u_S q_R(S)$ over nonnegative dual weights $u_S\ge 0$ satisfying
\[
  d(a,b)\ :=\ \sum_S u_S\bigl|\ind{S}(a)-\ind{S}(b)\bigr|\ \le\ \ell(a,b)
  \qquad (a,b\in P').
\]
Choose one original cut of $H$ (of capacity $\le 2.2$) for each restricted cut $S$ with $u_S>0$.
We show that $d$ extends to the shortest-path metric of a weighted \emph{planar} graph containing
$P'$.

Because every chosen cut has capacity at most $2.2 < \frac65\cdot 2$, all chosen cuts lie strictly
below $6/5$ times the minimum cut of $H$. Say two cuts \emph{cross} if all four intersections of
their two sides are nonempty, and decompose the chosen cuts into connected components of the
crossing graph. By the near-minimum cut theorem of Bencz\'ur and Goemans~\cite{BG08} (generalizing
the cactus representation of minimum cuts~\cite{DKL76}), each connected crossing component can be
represented by a family of diagonals of a convex polygon, with the vertices of $H$ placed into the
faces (regions) carved out by those diagonals. Take the planar dual of this polygon subdivision:
each region becomes a node, two nodes are joined by an edge across each shared diagonal segment,
and crossing a diagonal costs its dual weight $u_S$ (or~$0$ if that diagonal does not correspond to
a selected cut). The resulting weighted graph is planar, and for any two regions a straight line
segment joining interior points (perturbed to avoid diagonal intersections) crosses each separating
diagonal exactly once and no other diagonal; hence shortest-path distance in this planar graph
equals the exact cut metric of that crossing component.

\emph{3. Combining crossing components into one planar graph.}
Fix one crossing component $\mathcal K$. Define an \emph{atom} of $\mathcal K$ to be a maximal
subset of $V(H)$ that falls on the same side of every cut in $\mathcal K$. For any other chosen cut
$S'\notin\mathcal K$, $S'$ crosses no cut of $\mathcal K$, so for every $S\in\mathcal K$ one side
of $S'$ is contained in one side of $S$. We claim one side of $S'$ lies entirely inside a
\emph{single} atom of $\mathcal K$: for each $S\in\mathcal K$, call the side of $S'$ contained in
one side of $S$ the \emph{inner} side of $S'$ relative to $S$ (if both sides of $S'$ were contained
in opposite sides of $S$ then $S'=S$, impossible). Two crossing cuts $S_1,S_2\in\mathcal K$ cannot
designate opposite sides of $S'$ as inner (otherwise $S_1$ and $S_2$ would have a pair of disjoint
sides, contradicting that they cross!), so by connectivity of $\mathcal K$ every cut in $\mathcal K$
agrees on the same inner side of $S'$, which therefore lies wholly inside one atom of $\mathcal K$.

Partition the remaining chosen cuts by the atom of $\mathcal K$ containing their inner side. For
each atom $\alpha$, contract all vertices outside $\alpha$ into a single marker vertex $m_\alpha$
(preserving crossing relations among the cuts assigned to $\alpha$), recursively build the weighted
planar graph for that strictly smaller subfamily, and glue it into the region of atom $\alpha$ in
$\mathcal K$'s planar dual by identifying $m_\alpha$ with the region node of $\alpha$ (moving the
vertices of $\alpha$ into their corresponding nodes inside the glued piece). An isolated cut is
represented by a single edge. Distances inside an atom are measured by the cuts inside that atom,
and distances between different atoms add along paths passing through the markers. Contracting
zero-length edges yields a weighted planar graph whose shortest-path metric restricts to $d$ on
$P'$.

\emph{4. Random mapping of transit vertices via padded decompositions.}
By the padded decomposition theorem for planar graphs~\cite{AGGNT19,KPR93} (quantified explicitly
in \cref{a:Cp} via~\cite{KRS01}), at every scale $s>0$ there is a random partition of the planar
graph into clusters of weak $d$-diameter $O(s)$ such that for every point $x$, the $d$-ball of
radius $24s$ around $x$ lies wholly inside $x$'s cluster with probability at least $1/2$. Retain
only those designated points $p\in P'$ whose $24s$-ball lies inside their cluster; any two
retained designated points belonging to \emph{different} clusters are therefore at $d$-distance at
least $24s$.

We construct a random map $\varphi\colon V(R)\to P'$ fixing every $p\in P'$ and satisfying
\begin{equation}\label{e:mapping}
  \EE\,d\bigl(\varphi(v),\varphi(w)\bigr)\ \le\ C_{\mathrm p}\,c_{vw}
  \qquad (vw\in E(R)).
\end{equation}
First add to $R$ a direct link between every pair $p,q\in P'$ of length $\ell(p,q)$ (still writing
$\ell$ for shortest-path distance in the augmented $R$, which does not alter distances on $P'$ as
$\ell$ is a pseudometric $\le\dist_R$; ignore components of $R$ containing no point of $P'$). For
each $v\in V(R)$, let $m(v)\in P'$ be a nearest designated point and set $a(v)=\ell(v,m(v))$. If
$a(v)=0$, set $\varphi(v)=m(v)$ directly (so $\varphi(p)=p$ for $p\in P'$).

Draw a single uniform random shift $b\in[1,2)$ and partition all positive values of $a(v)$ into
dyadic layers $s\le a(v)<2s$ where $s=2^j b$ ($j\in\mathbb Z$). Inside each layer $s$, repeat
independent rounds: in each round, draw an independent padded decomposition at scale $s$ (retaining
padded points of $P'$) and independently draw a uniform radius $r_{\mathrm{rad}}\in[3s,4s]$. Any
unmapped vertex $v$ in layer $s$ whose $\ell$-ball of radius $r_{\mathrm{rad}}$ meets at least one
retained designated point $q\in P'$ is mapped to a fixed representative of $q$'s cluster. Notice
that because $d\le\ell$ and any two retained points from distinct clusters are at $d$-distance at
least $24s > 2\cdot 4s$, $v$'s ball can meet at most \emph{one} cluster, so $\varphi(v)$ is
unambiguously defined! Because $a(v)<2s<3s\le r_{\mathrm{rad}}$, $m(v)$ always lies in $v$'s ball,
so each round maps $v$ with probability at least $1/2$ (the retention probability of $m(v)$), and
upon mapping we always have $d(m(v),\varphi(v))=O(a(v))$.

Now take any edge $vw\in E(R)$ and put $D=\ell(v,w)\le c_{vw}$ and $a=\max\{a(v),a(w)\}$. By the
triangle inequality, $d(\varphi(v),\varphi(w))=O(a+D)$ always holds (which already gives
\eqref{e:mapping} when $D\ge a/4$). Assume $D<a/4$. The probability that $a(v)$ and $a(w)$ land in
different dyadic layers is $O(D/a)$ because $|a(v)-a(w)|\le D$ and the interval between them meets
at most two dyadic boundaries. Conditioned on both landing in the same layer $s$ (with $s>a/2$),
in any round the union of the two balls of radius $r_{\mathrm{rad}}\le 4s$ has $\ell$-diameter at
most $8s+D < 9s < 24s$, so both balls together can meet at most \emph{one} retained cluster!
Conditioned on the retained points, the distances from $v$ and $w$ to the nearest retained point
differ by at most $D$, so the uniform radius $r_{\mathrm{rad}}\in[3s,4s]$ hits exactly one of
$v,w$ with probability at most $D/s\le 2D/a$, while neither is hit with probability at most $1/2$.
Summing the geometric series over rounds shows $\PR(\varphi(v)\ne\varphi(w))=O(D/a)$, so
$\EE\,d(\varphi(v),\varphi(w))=O(D/a)\cdot O(a)=O(D)\le C_{\mathrm p} c_{vw}$, proving
\eqref{e:mapping}.

\emph{5. Strong duality.}
For every realization of $\varphi$ and every restricted cut $S\subseteq P'$, the preimage
$\varphi^{-1}(S)\subseteq V(R)$ is a legal extension of $S$ in $R$, so $q_R(S)\le
b(\delta_R(\varphi^{-1}(S))) = \sum_{vw\in E(R)}b_{vw}|\ind{S}(\varphi(v))-\ind{S}(\varphi(w))|$.
Multiplying by $u_S$, summing over $S$, and taking expectations yields
\[
  \sum_S u_S\,q_R(S)\ \le\ \EE\sum_{vw\in E(R)}b_{vw}\,d\bigl(\varphi(v),\varphi(w)\bigr)
  \ \le\ C_{\mathrm p}\,Z .
\]
Strong LP duality therefore guarantees an optimal table $z$ of cost at most $C_{\mathrm p}Z$.
\end{proof}

\subsection{Deriving the explicit constant \texorpdfstring{$C_{\mathrm p}=10^6$}{Cp = 10\textasciicircum 6}}\label{a:Cp}

We verify that $C_{\mathrm p}=10^6$ suffices in \eqref{e:mapping}. Take a rational optimal dual
solution $u_S$, so the weighted planar graph has rational edge lengths. Contract zero-length edges,
and at a fixed scale $s>0$, subdivide all positive-length edges into unit edges of a common tiny
length $w\le s/1000$ (purely for the analysis). Measuring in edge hops, put
$\delta=\lceil 1000s/w\rceil$ and apply the Klein--Plotkin--Rao / Konjevod--Ravi--Salman
decomposition~\cite{KPR93,KRS01} for $K_{3,3}$-minor-free (planar) graphs: perform three rounds of
breadth-first layering, cutting each time at an independent uniform residue modulo $\delta$ (the
first band allowed to be shorter than $\delta$) and recursing on connected components (stopping
early on any component of diameter $\le\delta$). By~\cite{KRS01}, the resulting clusters have weak
hop-diameter at most $36\delta$, which in the original metric is at most $36(\frac{1000s}{w}+1)w <
40000s$.

For the $24s$-ball $B_d(x,24s)$ centred at any planar graph vertex $x$: conditioned on $B_d(x,24s)$
not having been cut in earlier rounds, all shortest paths from $x$ to points of $B_d(x,24s)$ remain
intact inside the current component, so $B_d(x,24s)$ spans at most $\lfloor 48s/w\rfloor + 2$
breadth-first search layers in the next round. The probability of being cut in one round is
therefore at most $(48s/w+2)/\delta \le 0.05$, and over three rounds the total failure probability
is at most $0.15 < 1/2$. Restricting to $P'$ yields the required padded decomposition (intermediate
shortest paths live in the full planar graph, not just in $P'$).

Now substitute these concrete bounds into \eqref{e:mapping}. For any $v$ in layer $s\le a(v)<2s$,
the winning round hits a retained point $q$ within distance $4s$ of $v$ and maps $v$ to a cluster
representative within $40000s$ of $q$, so
\[
  d\bigl(m(v),\varphi(v)\bigr)\ \le\ a(v)+4s+40000s\ \le\ 40006\,a(v).
\]
Consequently, for any edge $vw\in E(R)$ with $D=\ell(v,w)$ and $a=\max\{a(v),a(w)\}$:
\[
  d\bigl(\varphi(v),\varphi(w)\bigr)
  \ \le\ d(\varphi(v),m(v)) + a(v) + D + a(w) + d(m(w),\varphi(w))
  \ \le\ 80014\,a + D .
\]
If $a=D=0$, then $d(\varphi(v),\varphi(w))=0$. If $D\ge a/4$, then $80014a+D\le(4\cdot 80014+1)D =
320057 D$. If $D<a/4$, then $d(\varphi(v),\varphi(w))<80015a$, the probability of landing in
different dyadic layers is at most $4D/a$, and within the same layer $s>a/2$ the separation
probability across geometric rounds is at most $\sum_{k\ge 0}(1/2)^k(D/s)\le 4D/a$, for total
separation probability at most $8D/a$. Multiplying yields
\[
  C_{\mathrm p}\ =\ \max\bigl\{4\cdot 80014+1,\ 8\cdot 80015\bigr\}\ =\ 640120\ <\ 10^{6}.
\]

\subsection{Proof of \texorpdfstring{\cref{l:weighted}}{the distance-weighting lemma}}\label{a:weighted}

\begin{proof}[Proof of \cref{l:weighted}]
The triangle inequality for $\ell_{\mathcal B}=\dist+d_{\mathcal B}$ is immediate because both
$\dist$ and $d_{\mathcal B}$ are pseudometrics. Consider any physical curve $Q$ in $R$ joining two
sites $x,y\in P$ of original bottleneck $p_0>0$ (if $p_0=0$, $x$ and $y$ are already identified and
$\ell_{\mathcal B}(x,y)=0$). We claim that some point along $Q$ has $d(v)\ge p_0/2$. Otherwise,
since $Q$ is compact and $d$ is continuous, $\max_{v\in Q}d(v)\le p_0/2-\eta'$ for some $\eta'>0$;
taking a finite sequence of points $v_0=x,v_1,\dots,v_M=y$ along $Q$ at consecutive distances at
most $\eta'$ and mapping each $v_r$ to its nearest site $s_r\in P$ gives a chain of sites from $x$
to $y$ with consecutive distances $\dist(s_r,s_{r+1})\le d(v_r)+\eta'+d(v_{r+1}) \le p_0-\eta'<p_0$,
contradicting that $p_0$ is the bottleneck between $x$ and $y$.

Now evaluate $\tilde c(Q)=\int_Q w(d(v))\,ds$ along $Q$. The base weight~$1$ pays at least
$\dist(x,y)$. Because $d$ is $1$-Lipschitz and climbs from $d(x)=0$ up to $\ge p_0/2$ and back down
to $d(y)=0$, for every coarse price $p\in\mathcal P$ with $p\le \pi(p_0)$ (note $\pi(p_0)\le
2p_0$ by \eqref{e:roundprice}, so $p/8\le p_0/4 < p_0/2$), the curve $Q$ traverses the interval
$[p/16,p/8]$ at least twice, adding at least $2\cdot 32(p/8-p/16)=4p$ to $\tilde c(Q)$. Meanwhile,
in $d_{\mathcal B}(x,y)=\sum_{D\ne\mathrm{root}}p_{\parn(D)}|\ind{D}(x)-\ind{D}(y)|$, every term
with $\ind{D}(x)\ne\ind{D}(y)$ has $D$ strictly below the lowest common ancestor of $x$ and $y$ in
$\mathcal B$, so $p_{\parn(D)}\le\pi(p_0)$, and each distinct coarse price $p$ appears at most
twice (once along $x$'s ancestor chain and once along $y$'s). Thus $d_{\mathcal B}(x,y)\le
\sum_{p\in\mathcal P:\,p\le\pi(p_0)}2p$, proving $\ell_{\mathcal B}(x,y)\le\tilde c(Q)$. Because
every link of $R$ is weighted along its realizing physical path (and zero-price jumps between
identified terminals stay at cost~$0$), $\ell_{\mathcal B}$ does not exceed the weighted
shortest-path distance in $R$.

\emph{Bounding the weighted capacity cost of $R$.}
Every dyadic band $[2^j,2^{j+1})$ contains at most $2^{2L_2}$ distinct coarse prices, and for any
fixed $t>0$ the condition $t\in[p/16,p/8]$ (i.e., $8t\le p\le 16t$) meets at most two dyadic bands;
hence the weight function obeys the global bound $w(t)\le 1+32\cdot 2\cdot 2^{2L_2}\le 2^{2L_2+10}$.

We need a sharper bound for the two \emph{end segments} of every surviving green path $A$ of group
$G$. Suppose first that $G$ lies in a \emph{regular} band $j$ with resolution exponent $s=s_j\in
[L_2+1,2L_2]$. Each end segment runs from a site ($d=0$) to a core interface ($d=h_G$) and has
total length at most $h_G+\ell_A$ by \cref{l:cores}(i). Parametrizing the end segment by arc length
$\tau$ (so $d'(\tau)\le 1$ almost everywhere, hence $1-d'(\tau)\ge0$) and replacing $w$ by its
global upper bound $2^{2L_2+10}$ on the excess length $1-d'(\tau)$ yields
\begin{equation}\label{e:endseg}
  \tilde c(\text{end segment})
  \ =\ \int w\bigl(d(\tau)\bigr)d'(\tau)\,d\tau + \int w\bigl(d(\tau)\bigr)\bigl(1-d'(\tau)\bigr)\,d\tau
  \ \le\ \int_0^{h_G} w(t)\,dt + 2^{2L_2+10}\ell_A ,
\end{equation}
which holds even if the end segment oscillates back and forth.

Now bound $\int_0^{h_G}w(t)\,dt$. Each price $p\in\mathcal P$ contributes at most
$32(p/8-p/16)=2p$ to the integral, and can contribute only if $p/16\le h_G$, i.e., $p\le 16h_G$.
Since $G$ is in band $j$, $p_G\le\bar p_G<2^{j+1}$ and $h_G\le 1.1\,\theta_G p_G = 1.1\cdot
2^{12-s}p_G$, whence $16h_G < 2^{j+18-s}$. Thus every contributing coarse price $p$ comes from a
dyadic band $j-l$ with $l\ge s-18$. Check the resolution exponent $s_{j-l}$ in band $j-l$ under
\eqref{e:schedule}:
\begin{itemize}[leftmargin=1.8em]
\item Before the schedule wraps past the buffer block into the next regular period, if band $j-l$
  is regular then its index $a_{j-l}=a_j+l$ has advanced by $l\ge s-18\ge L_2-17$, so its resolution
  exponent has dropped from $s=s_j$ by at least
  $\lfloor l/T_2\rfloor \ge \lfloor(L_2-17)/T_2\rfloor = 10B_0 - 1 \ge 8B_0$, giving
  $s_{j-l}\le s-8B_0$; and if band $j-l$ is a buffer band, then
  $s_{j-l}=L_2/2 \le (L_2+1)-8B_0\le s-8B_0$ as well!
\item To cross the entire run of $4L_2$ buffer bands and re-enter the next regular period (where
  $s_{j-l}$ resets to at most $2L_2$), we must have $l\ge 4L_2$.
\end{itemize}
Because band $j-l$ holds at most $2^{s_{j-l}}$ coarse prices, each smaller than $2^{j-l+1}$,
summing two geometric series by band gives
\begin{equation}\label{e:geomsum}
  \sum_{p\in\mathcal P:\ p\le 16h_G} p
  \ \le\ \sum_{l\ge s-18} 2^{j-l+1 + s - 8B_0} + \sum_{l\ge 4L_2} 2^{j-l+1 + 2L_2}
  \ \le\ 2^{j+20-8B_0} + 2^{j+2-2L_2} .
\end{equation}
Since $\bar p_A\in[2^j,2^{j+1})$ and $\bar p_A\le(1+5\gamma)p_A$, we have $p_A\ge 2^{j-1}$; adding
the base weight $h_G\le 2^{13-L_2}p_G$ and multiplying \eqref{e:geomsum} by~$2$ gives
$\int_0^{h_G}w(t)\,dt \le 2^{-7B_0}p_A$. If instead $G$ lies in a \emph{buffer} band, then
$h_G\le 1.1\cdot 2^{-10L_2}p_G$, so multiplying directly by the global bound $w\le 2^{2L_2+10}$
again gives $\int_0^{h_G}w(t)\,dt \le 2^{-7B_0}p_A$.

Summing \eqref{e:endseg} over both end segments of all green paths (using $\sum_A m_A p_A\le W$ and
$\sum_A m_A\ell_A\le D_*$), and applying the global bound $w\le 2^{2L_2+10}$ to all non-end-segment
parts of $R$ (total unweighted cost at most $2^{-70L_2}W$ by \cref{l:cores}(iii)), the total
weighted capacity cost of $R$ is at most
\begin{align*}
  2\cdot 2^{-7B_0}W + 2\cdot 2^{2L_2+10}D_* + 2^{2L_2+10}\cdot 2^{-70L_2}W
  &\ \le\ 2^{1-7B_0}W + 2^{2L_2+11}\bigl(D_* + 2^{-70L_2}W\bigr) \\
  &\ \le\ H_0^{-1000}W ,
\end{align*}
using $7B_0=7000\log_2 H_0$ and $D_*\le\gamma^{90}W\ll 2^{-70L_2}W\ll H_0^{-1000}W$.
\end{proof}

\section{Two Bounded Refinements and the Exceptional Regions}\label{a:arity}

This appendix proves \cref{l:prepare}. \Cref{a:large} handles the large regular-band branch nodes
($k_B\ge H_0$) by a matching-and-cutting procedure; \cref{a:bounded} proves the core bounded-arity
refinement lemma (\cref{l:bounded}); \cref{a:reduce} proves the arity-reduction lemma
(\cref{l:reduce}) bringing arity down to~$21$; and \cref{a:prepareproof} combines the rounds and
verifies every claim of \cref{l:prepare}. All finite numerical tables supporting these steps are
checked item by item in \cref{a:audit}.

\subsection{Matching and cutting into segments at large branch nodes}\label{a:large}

Recall $\nu=\zeta=\kappa^4$, $H_0=\kappa^{-200}$, and $l_0=1/\xi$ from \eqref{e:parameters}. We
work on the unrefined initial coarse hierarchy $\mathcal B$ of \cref{s:coarsetree}, where
regular-band branch nodes with $k_B\ge H_0$ are \emph{large} and those with $k_B<H_0$ are
\emph{small}.

\paragraph{Controlling the external entries by a minimum-surcharge tree.}
In the local graph of each initial branch node $B$, the children of $B$ are vertices and the
internal $\HH$-links belonging to $B$ are edges. Assign every internal link $e$ belonging to $B(e)$
the nonnegative \emph{surcharge}
\[
  w_e\ :=\ \bigl(c'_e - p_{B(e)}\bigr)
    + \sum_{D\text{ large},\ e\in\delta D} p_D
    + p_{B(e)}\,\ind{\{B(e)\text{ large and }e\in I_{B(e)}\}} .
\]
Because $\sum_{D\text{ large}}p_D r_D = 2\sum_{D\text{ large}}p_D + \sum_{D\text{ large}}p_D t_D
\le 6\kappa^{200}W + b_1^{300}W \le 7\kappa^{200}W$ (each large node has $k_D\ge H_0$,
$\sum_D k_D p_D\le 3W$, and $r_D=2+t_D$), combining with \eqref{e:all-errors} gives
$\sum_e y_e w_e \le 10\kappa^{200}W$ (\cref{a:largetable}). Inside every branch node $B$ also add a
\emph{backup tree} built from real strip metric links joining all $k_B$ children of $B$ at unit
cost at most $p_B$, assigned surcharge $2p_B$ (requiring no original capacity).

At every branch node $B$, compute a spanning tree of minimum total surcharge. For any partition of
the children of $B$ into $h\ge 2$ parts, each part has boundary capacity at least~$2$ in $\HH$, so
the regular internal crossing capacity is at least $h-1-t_B/2$. Integrating over a surcharge
threshold $\theta\in[0,2p_B]$: if regular edges of surcharge $\le\theta$ leave $h$ connected
components, a minimum-surcharge spanning tree needs $h-1$ edges of surcharge $>\theta$, while the
regular edges of surcharge $>\theta$ supply capacity at least $h-1-t_B/2$, and at $\theta=2p_B$ the
backup tree connects everything! Hence the total surcharge of the minimum-surcharge trees summed
over all branch nodes is at most $\sum_e y_e w_e + \sum_B p_B t_B \le 11\kappa^{200}W$.

Call a regular internal link $e$ at a large branch node $B$ \emph{cheap} if $w_e\le\nu p_B$ (notice
that since $\nu<1$, no cheap edge lies in $I_B$!). Keep the minimum-surcharge tree at every small
and buffer-band branch node, while allowing each large branch node to select a spanning forest from
its minimum-surcharge tree together with all its cheap edges (at most $k_B-1$ newly chosen cheap
edges per large node, adding at most $\nu\sum_B k_B p_B\le 3\nu W$ to total surcharge, for at most
$4\kappa^4 W$ in total). Decide edges \emph{top-down}: say an already-chosen ancestor edge
\emph{enters} a block $D$ if it has an endpoint inside $D$. How many distinct children of large
branch nodes can be entered? Regular ancestor edges paid $p_D$ into $w_e$ for every large block $D$
they cross, so entered regular endpoints are already paid by the total surcharge! For backup edges,
let $n_D$ be the number of backup endpoints entering a block $D$ from strict ancestors and $h_D$
the number of children of $D$ they occupy. Distributing those $n_D$ endpoints into $h_D$ children
reduces the potential $(n_D-1)_+$ by at least $(h_D-1)_+$, while each newly chosen backup edge at a
branch node $B(e)$ raises the children's potential by at most~$2$. Multiplying by the nonincreasing
level price $p_D$ and telescoping gives
\[
  \sum_{D\text{ large}} p_D(h_D-1)_+\ \le\ 2\sum_{e\text{ a chosen backup edge}} p_{B(e)} ,
\]
and adding one $p_D$ per large node bounds the price-weighted count of entered children of large
nodes by $10\kappa^4 W$ (\cref{a:largetable}).

\paragraph{Maximum matching on cheap compatible edges.}
At each large branch node $B$, \emph{mark} every child that is entered by an ancestor edge, every
endpoint of a non-cheap edge of $B$'s minimum-surcharge tree, one additional arbitrary child (to
keep a root anchored), and every child whose degree exceeds $2+\zeta$ or whose \emph{loss} (its
boundary capacity minus its cheap sibling capacity) exceeds $\zeta$. By \cref{a:largetable}, the
price-weighted count of marked children is at most $20\kappa^4 W$, and their weighted total degree
is at most $41\kappa^4 W$.

Compute a maximum-cardinality matching on the cheap edges between unmarked children. Observe that
the scaled vector $y_e/(2+2\zeta)$ lies in Edmonds's matching polytope~\cite{Edmonds65}: every
unmarked child has cheap degree at most $2+\zeta$, and every odd subset $S$ of unmarked children
with $|S|\ge 3$ has boundary capacity $\HH(\delta S)\ge 2$, whence
\[
  2y\bigl(E_{\mathrm{cheap}}(S)\bigr)\ \le\ |S|(2+\zeta)-2
  \ \le\ (|S|-1)(2+2\zeta)
\]
(since $|S|(2+\zeta)-2 = 2(|S|-1)+|S|\zeta \le 2(|S|-1)+(2|S|-2)\zeta = (|S|-1)(2+2\zeta)$ for
all $|S|\ge 2$). Because every unmarked child initially had cheap degree at least $2-\zeta$
and the marked children have total degree at most twice their count plus $s_B$, Edmonds's theorem
bounds the price-weighted count of unmatched children (marked ones included) by $50\kappa^4 W$
(\cref{a:largetable}). Every cheap edge avoids $I_B$, so if both endpoints of a matched pair are
nonzero then their union is a zero set. Moreover, the mutual capacity between two matched children
is at most $1+\zeta$ (as their union has boundary capacity at least~$2$ and their degrees are at
most $2+\zeta$), so each endpoint of a matched pair still has cheap capacity at least
$(2-\zeta)-(1+\zeta)=1-2\zeta>0$ to some other sibling!

\paragraph{Splitting off zero sets from leaves and two-sided chains.}
Contract each matched pair into a single vertex and compute, on the simple graph of allowed edges
(minimum-surcharge tree edges plus cheap edges), a spanning tree $T_B$ that is locally optimal for
\emph{leaf count} (no single edge swap increases the number of leaves; obtained in linearly many
improving swaps). Suppose $T_B$ has $l$ leaves. We claim that at most $10l$ vertices of $T_B$ fail
to have both tree degree~$2$ and simple-graph degree~$2$:
\begin{itemize}[leftmargin=1.8em]
\item leaves and branch vertices (tree degree $\ge 3$) number at most $2l$;
\item if a vertex $v$ of tree degree~$2$ has a non-tree edge $vu$, then the first two successors of
  $v$ along the unique path in $T_B$ toward $u$ cannot both have tree degree~$2$: adding $vu$ and
  deleting the tree edge between those two successors would turn both successors into new leaves
  while turning at most $u$ from a leaf into a non-leaf (net gain $\ge +1$ leaf, and still $\ge +1$
  if the second successor is $u$ itself; the first successor is not $u$ since the graph is simple).
  Hence $v$ lies within~$2$ steps along $T_B$ of a leaf or branch vertex! Contracting maximal
  degree-$2$ chains leaves at most $2l-1$ chains, and counting~$2$ vertices at each end of each
  chain gives at most $8l$ further vertices, totaling at most $10l$!
\end{itemize}

We now test two ways of splitting off whole zero sets at $B$ (each block split off saves at least
one level price $p_B$):
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{From matched leaves:} At any leaf of $T_B$ that is a contracted matched pair $\{u,v\}$:
  if both $u,v$ are zero or both are nonzero (so $f(\{u,v\})=0$), splitting off $\{u,v\}$ saves
  $p_B$; if exactly one (say $u$) is zero, split off $u$ and attach $v$ via a cheap edge to a
  sibling $w\ne u$. To prevent $w$'s leaf from also being split off simultaneously, draw a directed
  pointer from this leaf to $w$'s leaf (if $w$ lies in a matched leaf). Every leaf has out-degree
  at most~$1$, so the undirected pointer graph has average degree at most~$2$ in every induced
  subgraph, hence is $3$-colourable; its largest colour class splits off at least one third of all
  matched leaves simultaneously while keeping the rest of $T_B$ connected (containing the anchored
  marked unmatched vertex)!
\item \emph{From degree-two chains:} Call a matched pair in $T_B$ \emph{regular} if both its tree
  degree and its simple-graph degree equal~$2$. Removing all non-regular vertices leaves a family of
  disjoint chains; since vertices of tree degree $\ge 3$ have total tree degree at most $3l$, the
  number of chains is at most $5$ times the number of removed vertices plus~$1$. Call an interior
  regular position $\{u,v\}$ (whose two chain neighbours are also regular) \emph{two-sided} if
  \emph{each} of its two original children $u$ and $v$ has at least one cheap edge to the left
  neighbour and at least one cheap edge to the right neighbour.

  Suppose four consecutive interior regular positions $P_1,P_2,P_3,P_4$ along a chain are all
  two-sided. In the $2\times 2$ bipartite graph of cheap edges between the middle two positions
  $P_2$ and $P_3$, neither side has an isolated vertex (both points of $P_2$ have cheap edges going
  right into $P_3$, and both points of $P_3$ have cheap edges going left into $P_2$). Hence this
  bipartite graph contains two vertex-disjoint cheap edges $e_1,e_2$. Use $e_1$ to split off a zero
  set: if both endpoints of $e_1$ are zero or both are nonzero, split off the pair $e_1$ (a zero set
  since $e_1$ is cheap and avoids $I_B$); if one endpoint is zero and the other nonzero, split off
  the zero endpoint and attach the nonzero endpoint back to its original matched partner in $P_2$ or
  $P_3$. Meanwhile, the disjoint cheap edge $e_2$ connects the remaining point of $P_2$ to the
  remaining point of $P_3$, and because $P_2$ and $P_3$ are two-sided, both of those remaining
  points still have cheap edges into $P_1$ and $P_4$, keeping the entire chain connected. Selecting
  a maximal pairwise-disjoint family of such four-stretches splits off one zero-set block per
  four-stretch simultaneously.
\end{enumerate}
Take whichever of the two methods splits off more zero-set blocks at each large branch node, keep
one connected remainder containing all ancestor entries, and continue downwards. Unrolling
bottom-up preserves feasibility by \eqref{e:remove}. Writing $g_B$ for the number of blocks split
off at $B$, the resulting candidate saves $\sum_B g_B p_B$ against $c_\pre+L_{\mathrm c}$ plus the
actual surcharge used ($\le 4\kappa^4 W$), so comparing with $F$ forces $\sum_B g_B p_B \le
5\kappa^4 W$ (\cref{a:largetable}).

\paragraph{Cutting out bounded-size blocks with boundary capacity $2+\kappa^2$.}
Delete the chain endpoints and the positions occupied by the maximal disjoint family of four-stretches
of two-sided positions. On every remaining chain, among any four consecutive interior positions at
least one is \emph{not} two-sided: all of its cheap edges towards one side (say left) attach to a
single original point $x$ of the pair $\{x,y\}$. Let $v$ be the total capacity of those cheap edges
to the left. If $v\le 1$, cut the chain strictly between the pair $\{x,y\}$ and the left neighbour
(cheap capacity cut is $v\le 1$). If $v>1$, cut \emph{inside} the pair by assigning $x$ to the left
side and $y$ to the right side: since $x$ has degree at most $2+\zeta$, the cheap capacity cut from
$x$ to the right (including the matching edge $xy$) is at most $2+\zeta-v < 1+\zeta$! Call this a
\emph{local crosscut} of the chain.

Along every surviving chain, place a local crosscut once every $l_0$ to $l_0+4$ positions (recall
$l_0=1/\xi$). Between two consecutive crosscuts lie between $2l_0-2$ and $2l_0+10$ original
children; all cheap edges leaving this block lie on its two crosscuts (each contributing at most
$1+\zeta$), and all non-cheap edges leaving it are counted in the losses of its children (each
$\le\zeta$), so its boundary capacity in $\HH$ is at most $2+(2l_0+12)\zeta\le 2+\kappa^2$. Insert
these disjoint blocks as equal-price branch nodes inside $B$. By \cref{a:largetable}, the
normalized count of children not covered by new blocks is at most $10^7(l_0+10)\kappa^4\le\xi$, and
since each new block absorbs at least $2l_0-2$ children, the weight still carried by the original
large branch nodes is at most $4\xi W$.

Finally, inside each newly inserted block (between its two bounding crosscuts), mark a local
crosscut at \emph{every} interior position that is not two-sided, arranging the resulting
interfaces in chain order (putting $x$ before $y$ when a crosscut separates a pair). Because every
four consecutive interior positions contain a cuttable position, at most $2\cdot 4+2=10$ original
children lie between any two adjacent interfaces. Make each resulting stretch a child (if size~$1$)
or an equal-price branch node of arity at most~$10$, and combine the stretches inside the block by
any order-preserving binary bracketing. Every block inserted in this manner leaves the chain only
through two crosscuts, so its boundary capacity stays at most $2+\kappa^2$. The original large
branch node itself (now carrying at most $4\xi W$ of weight) is marked to be dropped into $\mathcal U$.

\subsection{One refinement round on bounded-arity branch nodes}\label{a:bounded}

We now prove the core bounded-arity refinement engine.

\begin{lemma}[One round on bounded branch nodes]\label{l:bounded}
Let the input be a partition tree obtained from the regular-band coarse levels of $\mathcal B$ by
equal-price block insertions (with regions not yet merged, and buffer-band initial nodes kept
untouched). Write $k_B,p_B,s_B,t_B,L_{\mathrm c},J$ as in \cref{s:coarsetree}, evaluated on this
input tree. Fix an integer $K\ge 10$ and a tolerance $0<X_0\le 10^{-8}$, and set
\[
  A_K\ =\ 2^{20+2\lceil\log_2 K\rceil},\qquad
  b'\ =\ X_0 A_K^{-2K},\qquad
  \delta\ =\ (b')^{100}.
\]
Assume that $F$ (the cheapest strip candidate cost, including the separation experiments of this
lemma) satisfies
\begin{equation}\label{e:round-hyp}
\begin{gathered}
  \sum_B p_B(s_B+t_B) + J + c_\pre + |W-F| + |W-L_{\mathrm c}|\ \le\ \delta W,\\
  t_{\mathrm{root}}\ \le\ \delta,\qquad \chi + r - r_0\ \le\ \delta .
\end{gathered}
\end{equation}
Designate any collection of non-root regular-band branch nodes as \emph{participants}, each having
at most $K$ children and having boundary capacity at most $2+\delta$ for itself and for every one
of its direct children. Provided no violated row of \eqref{e:cut}--\eqref{e:incompat} is returned,
one can compute in polynomial time an equal-price refinement of the participants such
that:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item All refinements made to a subset of participants of total original weight at most
  $(b')^{75}W$ may be cancelled (marking those participants to be dropped).
\item Every other participant's local graph is refined completely into binary nodes, with one
  possible exception: if a participant's original direct parent did \emph{not} participate, the
  topmost branch node of its refined local graph may have $3$, $4$, or $5$ children.
\item Every newly inserted block has boundary capacity at most $2+X_0$, and the direct child set of
  every non-participant is unchanged.
\end{enumerate}
\end{lemma}

\begin{proof}
For each participant $B$, view its original $k_B\le K$ children as the vertices of its local graph.
Define the geometric threshold ladder $a_j = b' A_K^j$ for $j=0,1,\dots,2K$ (so $a_{2K}=X_0$).
Raising $j$ from $0$ to $2K$: at stage $j$, while any current local branch node inside $B$ has a
proper subset of at least two (and not all) of its current children whose boundary capacity in
$\HH$ is at most $2+a_j$, insert that subset as a new equal-price branch node and continue checking
both old and new local branch nodes until no such subset exists (found by testing every pair of
children forced inside against one child plus the outside forced outside via minimum cut). Record
the resulting local hierarchy as \emph{stage $j$}, keeping all inserted blocks when advancing to
stage $j+1$. Different participants work on disjoint local graphs and never interfere.

Call an index $j\in\{0,\dots,2K-1\}$ \emph{stable} for participant $B$ if stages $j$ and $j+1$
produce identical local hierarchies for $B$. Because a $k_B$-point local graph allows at most
$k_B-2\le K-2$ insertions in total across all stages, at most $K-2$ indices are unstable for $B$
and at most $K-2$ are unstable for $B$'s direct parent (if that parent also participates). Since
$2K > 2(K-2)$, every participant $B$ possesses at least one index $j_B\in\{0,\dots,2K-1\}$ that is
simultaneously stable for $B$ and (if its original direct parent participates) for its direct
parent.

\paragraph{Experiments at a common stage $j$.}
For each $j\in\{0,\dots,2K-1\}$ separately, run a whole-tree separation experiment where every
participant uses its own stage-$j$ local hierarchy (whether or not $j$ is stable for it). Write
$a=a_j$ and $\sigma=a_{j+1}=A_K a$. Every local branch node of every participant and each of its
children has boundary capacity in $[2,2+a]$. Whenever $j$ is \emph{stable} for a participant $B$,
every union $S$ of at least two and not all children of any local branch node inside $B$ satisfies
\begin{equation}\label{e:stable}
  \HH(\delta S)\ >\ 2 + \sigma .
\end{equation}
Temporarily merge adjacent non-participating branch nodes into temporary regions; every such region
has boundary capacity at most $2+\delta$ (being either the root or a direct child of some
participant). (After the experiment, non-participating nodes are restored.)

\paragraph{Independent local spanning tree distributions.}
At any branch node or temporary region $D$ with boundary capacity $r_D\le 2+a'$, any partition of
its children into $h\ge 2$ parts has internal crossing capacity at least $h-1-a'/2$ (since every
part has boundary capacity $\ge 2$). Scaling internal capacities by $1/(1-a'/2)$ therefore makes
every $h$-partition carry capacity at least $h-1$, which by Kruskal integration and separation for
Edmonds's spanning tree polytope~\cite{Edmonds71,GLS88} places the scaled capacity vector inside
the spanning tree polytope plus the nonnegative orthant. Algorithmically, solve the fractional
spanning-tree packing LP (pack total mass~$1$ of spanning trees with each edge loaded at most the
scaled capacity) via the ellipsoid method with MST dual separation, recovering a distribution of
polynomially many local spanning trees whose marginals are at most $(1+2a')y_e$ (taking $a'=a$
inside participants and $a'=\delta$ inside temporary regions; binary nodes simply choose one link
proportionally to capacity, inflated by at most $1/(1-a/2)\le 1+2a$).

Sampling local trees independently across all nodes produces a global spanning tree $T$. Regardless
of how each participant $B$ was refined, its local hierarchy picks exactly $k_B-1$ edges of level
price $p_B$ (so level prices inside participants are completely uninflated!), while excess prices
are inflated by at most $1+2a$ and temporary regions have belonging capacity
$k_D-1+(s_D-t_D)/2$ inflated by at most $1+2\delta$. By \eqref{e:round-hyp} (note that
non-participants' level prices match $L_{\mathrm c}$ and only their boundary surpluses $s_D$ and
excess $J$ enter the error!):
\begin{equation}\label{e:tree-price}
  c_\pre + \EE\,c'(T)
  \ \le\ c_\pre + (1+2\delta)\Bigl(L_{\mathrm c}+\frac12\sum_B p_B s_B\Bigr) + (1+2a)J
  \ \le\ (1+10\delta)W .
\end{equation}

\paragraph{Usable pairs at a stable multi-way node.}
Inspect any local branch node $D$ (inside a participant for which stage $j$ is stable) having
$3\le k\le K$ children. Applying \eqref{e:stable} to any pair of children (or to a single child
together with the outside $\comp{D}$) shows that the capacity between any two children---and the
capacity from any single child to $\comp{D}$---is at most $1-\sigma/2+a$. Form the simple graph
$J_D$ on the $k$ children of $D$ by joining all pairs of capacity at least $\omega_0:=\sigma/(100K^2)$.
We claim $J_D$ is $2$-connected:
\begin{itemize}[leftmargin=1.8em]
\item If $J_D$ were disconnected, the boundary capacities of its components would sum to at least
  $4$, whereas $\comp{D}$ supplies only $r_D\le 2+a$ and all sub-threshold edges supply at most
  $2\binom{k}{2}\omega_0<\sigma/50$, contradiction ($2+a+\sigma/50<4$).
\item If deleting one vertex $v$ disconnected $J_D$, the boundary capacities of the remaining parts
  would sum to at most $r_D+r_v+2\binom{k}{2}\omega_0\le 4+2a+\sigma/50$. Every part of size $\ge 2$
  has boundary capacity $>2+\sigma$ by \eqref{e:stable}, so there can only be two single-vertex
  parts; yet each single vertex has capacity at most $1-\sigma/2+a$ to $v$ and at most
  $1-\sigma/2+a$ to $\comp{D}$, totaling at most $2-\sigma+2a+\sigma/50 < 2$, contradicting that
  every child has boundary capacity $\ge 2$!
\end{itemize}

Call an edge $uv$ of $J_D$ \emph{usable} if deleting $\{u,v\}$ leaves $J_D-\{u,v\}$ connected (a
single vertex counts as connected). Every vertex $w\in V(J_D)$ has at least \emph{two} usable
neighbours: if $J_D-w$ is $2$-connected this is immediate; otherwise the block-cut tree of $J_D-w$
has at least two leaf blocks, and each leaf block contains a non-cut vertex adjacent to $w$ (else
the unique cut vertex of that leaf block would be a cut vertex of $J_D$). Moreover, for every
usable edge $uv\in E(J_D)$, if both $u$ and $v$ are nonzero then $f(u\cup v)=0$: colouring the two
whole children $u$ and $v$ non-background gives $\HH$-crossing capacity at most $4+2a-\omega_0$ and
\eqref{e:colour-cost} adds at most $20a+(r-r_0) < \omega_0$ (since $\omega_0/a = A_K/(100K^2)\ge
2^{20}/100 > 10^4$), so \eqref{e:triple} would return a violated row if $f(u\cup v)=1$!

For each usable pair $\{u,v\}$ fix a spanning tree shape on $J_D$ from which deleting one tree edge
splits off a zero set: if both $u,v$ are zero or both nonzero, make $uv$ an edge hanging as a
$2$-vertex pendant off the connected remainder $J_D-\{u,v\}$; if exactly one is zero, make that
single vertex a leaf. Also fix for each single child $v$ a spanning tree shape in $J_D$ making $v$
a leaf (possible since $J_D$ is $2$-connected). That gives at most $2K^2$ prescribed tree shapes.

\paragraph{Assigning probability $\omega$ to every prescribed shape.}
Put $\omega:=\sigma/(10^6 K^6)\ge (b')^8$. Normalize the pair capacities of $D$ so their sum equals
$k-1$ (scaling by at most $1+2a$); every edge of $J_D$ still has normalized weight at least
$\omega_0/2$, and every proper subset $S$ with $|S|\ge 2$ has internal normalized weight at most
$(1+2a)(|S|-1-\sigma/2+ka/2) \le |S|-1-\sigma/3$ (using \eqref{e:stable} and $\sigma/a=A_K$).
Subtracting $\omega$ times each of the at most $2K^2$ prescribed tree shapes and renormalizing
leaves all pair weights nonnegative (as $2K^2\omega < \omega_0/2$) and perturbs subset constraints
by at most $2K^3\omega < \sigma/10$, so the remainder still lies in Edmonds's spanning tree
polytope and decomposes into polynomially many spanning trees (allocating each pair weight
proportionally across parallel links by breakpoints of one uniform variable).

\paragraph{Charging stable multi-way nodes that split off zero sets.}
At a stable multi-way node $D$ ($3\le k\le K$), if some usable pair has \emph{no} external tree
edge entering either of its two children, then with independent local probability at least
$\omega$, $D$ picks that pair's prescribed tree shape and deleting one tree edge splits off a zero
set! Since the usable-edge graph has minimum degree $\ge 2$, whenever at most one child of $D$ is
entered by external edges, a free usable pair always exists. Notice that after marginal inflation
$(1+2a)$, the probability that external edges from any single child's outside capacity hit a given
child is at most $1-0.49\sigma$. Consider three cases for the direct parent of $D$ in stage $j$:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item \emph{Parent is a stable multi-way node:} The expected number of entries into $D$ from
  outside its parent is at most $1-0.49\sigma$, so with probability at least $0.49\sigma$ none
  occur; independently the parent makes $D$ a leaf (only $1$ entry from the parent) with
  probability at least $\omega$.
\item \emph{Parent is a binary participant:} The parent supplies a single entry into $D$ (hitting
  any fixed child with probability $\le 1-0.49\sigma$), independently of the number $Q'$ of entries
  from outside the parent, which satisfies $\EE[Q']\le 1+6a$. If $\PR(Q'=0)\ge\sigma/20$, only the
  parent enters ($\le 1$ entry). Otherwise $\PR(Q'=0)<\sigma/20$, whence
  $\PR(Q'=1)\ge 1-\sigma/10-6a$ (by Markov on $Q'$). For $k\ge 4$, conditioned on $Q'=1$ landing at
  child $w$, deleting $w$ from the usable-edge graph leaves $\ge 3$ vertices of minimum degree
  $\ge 1$, so at most \emph{one} bad child $v$ can cover all remaining usable edges; the parent's
  entry avoids $v$ with probability at least $0.49\sigma$. For $k=3$, partitioning $\{Q'=1\}$ by
  which of the three children is entered gives three classes summing to $\ge 1-\sigma/10-6a$, each
  of unconditional probability $\le 1-0.49\sigma$, so at least two classes have probability
  $\ge\sigma/10$; since the parent's entry also hits each child with probability $\le 1-0.49\sigma$,
  it lands in those two classes with probability at least $0.49\sigma$, so the parent's entry lands
  on the \emph{same} child as the outside entry (leaving only $1$ child entered!) with probability
  at least $0.49\sigma\cdot(\sigma/10)\ge (\sigma/10)^2$.
\item \emph{Parent is a temporary region and $k\ge 6$:} The expected number of external entries
  into $D$ is at most $2+6a$, so with probability at least $1/4$ at most two children are entered.
  We claim \emph{no two children $v_1,v_2$ can cover all usable edges of $J_D$}: otherwise every
  other child $w\in V(J_D)\setminus\{v_1,v_2\}$ has usable neighbours only in $\{v_1,v_2\}$, hence
  is adjacent to both $v_1$ and $v_2$; then \emph{any} $J_D$-edge among the $k-2\ge 4$ remaining
  children would be usable (deleting its two ends leaves at least two other vertices connected to
  both $v_1,v_2$, keeping $J_D$ connected!). Thus those $k-2\ge 4$ children form an independent
  set in $J_D$, so their boundary capacities sum to at least $2(k-2)\ge 8$, while $v_1,v_2$,
  $\comp{D}$, and sub-threshold edges supply at most $2(2+a)+(2+a)+\sigma/50 = 6+3a+\sigma/50<8$,
  a contradiction!
\end{enumerate}
Call a stable multi-way node $D$ falling into cases~1, 2, or~3 a \emph{charged object} of stage
$j$. In all three cases, multiplying by the local shape probability $\omega$ gives a zero-set
splitting probability of at least $(b')^{20}$. Choosing one available pair in a fixed order at each
succeeding node, all successful zero-set deletions occur simultaneously (their cuts form a laminar
family of zero sets, preserving feasibility by \eqref{e:remove}). Derandomizing bottom-up by
conditional expectations to minimize $c'(T)$ minus the split-off level prices (each node tracking
only ancestor entry counts truncated at~$3$ and the entered child(ren) when $\le 2$) produces a
feasible candidate costing at least $F$. By \eqref{e:tree-price} and \eqref{e:round-hyp}, the level
prices of all charged objects of stage $j$ sum to at most
\[
  \frac{(1+10\delta)W - F}{(b')^{20}}\ \le\ 20\,(b')^{80}W .
\]

\paragraph{Assembling each participant's own stable stage $j_B$.}
For every original participant $B$, inspect its chosen stable stage $j_B$: if stage $j_B$ contains
any charged object inside $B$, cancel $B$'s refinement and mark $B$ to be dropped. Across all $2K$
stages, each charged object inside $B$ has level price $p_B$ while $B$'s weight is $k_B p_B\le
K p_B$, so the total original weight of all cancelled participants is at most
\[
  K\cdot (2K)\cdot 20\,(b')^{80}W\ \le\ (b')^{75}W
\]
(using $K\le 1/b'$). Every surviving participant $B$ adopts its own stage-$j_B$ local hierarchy
(inserting only block hierarchies from different stages, never mixing tree edges across stages).
Every inserted block has boundary capacity at most $2+a_{j_B}\le 2+X_0$. Finally, suppose a
surviving participant $B$ still contains a multi-way node $D$ ($k\ge 3$): its direct parent in the
combined hierarchy cannot lie inside $B$'s own local graph (that parent would be binary or a stable
multi-way node, making $D$ a charged object of stage $j_B$!), so $D$ must be the topmost node of
$B$. Likewise, if $B$'s original direct parent had participated, then by definition of $j_B$ stage
$j_B$ was also stable for that parent, so $D$'s parent in stage $j_B$ was again binary or a stable
multi-way node, making $D$ charged! Therefore $B$'s original direct parent did \emph{not}
participate (so it was a temporary region in stage $j_B$), which forces $k\le 5$ (since $k\ge 6$
would be charged by case~3).
\end{proof}

\subsection{First reducing arity to a constant}\label{a:reduce}

Because $b'=X_0 A_K^{-2K}$ in \cref{l:bounded} shrinks doubly-exponentially in $K$, we first drop
the arity of small branch nodes from $H_0$ down to~$21$ using a tree-support closure method.

\begin{lemma}[Reducing arity to at most $21$]\label{l:reduce}
With the input tree and conventions of \cref{l:bounded}, fix an integer $H\ge 10^4$ as the arity
bound on participants and put $\delta=H^{-100}$ both in \eqref{e:round-hyp} and as the boundary
surplus bound ($r_B\le 2+\delta$) on participants and their direct children. Provided no violated
row is returned and $F$ (including the separation experiment of this lemma) satisfies
\eqref{e:round-hyp}, cancelling participants of total original weight at most $H^{-80}W$ suffices
to refine every remaining participant into equal-price branch nodes with at most $21$ children
each, such that every newly inserted block has boundary capacity at most $2+20H^{-3}$ and the
direct child set of every non-participant is unchanged.
\end{lemma}

\begin{proof}
\emph{1. Filtering a basic spanning tree distribution.}
For each participant $B$ ($k\le H$ children), construct the local spanning tree distribution of
\cref{l:bounded} on its $k$ children (merging parallel capacities), whose marginals are at most
$y_e/(1-\delta/2)$. Reduce the support size to at most $H^2$ spanning trees (by moving
probabilities along affine dependencies among tree incidence vectors, or taking a basic feasible
solution to the tree-packing LP). Put $\theta_0=H^{-10}$, discard all trees of probability below
$\theta_0$ (total discarded probability $\alpha\le H^2\theta_0 = H^{-8}$), and renormalize the
surviving trees to obtain pair marginals $q$. Every positive pair marginal is at least $\theta_0$,
and every pair satisfies $q_e\le\frac{y_e}{(1-\delta/2)(1-\alpha)}\le(1+3H^{-8})y_e$. Because total
original internal capacity is at most $k-1+k\delta/2$ while the kept support carries at least
$(1-\delta/2)(1-\alpha)(k-1)$ of original capacity, the total capacity of pairs missing from the
kept support is at most $2H^{-7}$. Allocate each pair's marginal $q_e$ proportionally across its
parallel links.

\emph{2. Common tree-support closure.}
Repeatedly insert as an equal-price branch node any proper union of at least two (and not all)
current children that induces a connected subtree in \emph{every} kept tree, until no such union
exists. (At any current branch node, restricting each kept tree to that node and contracting its
current children keeps every tree a tree; testing every starting pair of children and repeatedly
adding all vertices on the paths between current vertices in every kept tree computes the smallest
commonly connected closure containing that pair in polynomial time.)

If an inserted block $U$ contains $l$ original children, those $l$ children induce a connected
subtree of $l-1$ edges in every kept tree, so their internal capacity in $\HH$ is at least
$(1-\delta/2)(1-\alpha)(l-1)$, giving
\[
  r_U - 2\ \le\ l\delta + 2(\alpha+\delta/2)(l-1)\ \le\ H^{-6}.
\]
Thus every local branch node $D$ and every child of $D$ now has boundary capacity at most
$2+H^{-6}$. Write $q^D$ for the projection of $q$ onto the direct children of $D$: every positive
pair marginal is at least $\theta_0$, and for every proper subset $S$ of at least two direct
children,
\begin{equation}\label{e:tree-slack}
  q^D\bigl(E(S)\bigr)\ \le\ |S| - 1 - \theta_0
\end{equation}
(otherwise every kept tree would induce a connected subtree on $S$, contradicting termination).
Thanks to the slack $\theta_0$ in \eqref{e:tree-slack}, any set of at most $H^2$ tree shapes using
the support of $q^D$ can each be assigned probability $\omega:=H^{-14}$ while preserving the exact
pair marginals $q^D$ (since $H^3\omega < \theta_0$, subtracting $\omega$ per prescribed shape and
renormalizing stays inside Edmonds's spanning tree polytope!). Each local branch node re-samples
its local tree independently while preserving all global link marginals $q$.

\emph{3. Heavy-pair graph $G_D$ and its path of lobes.}
On the direct children of each local branch node $D$, define the simple graph $G_D$ containing all
pairs $(C,C')$ with actual capacity $y(C,C')\ge H^{-5}$. Every edge of $G_D$ lies in the support of
$q^D$ (since omitted original pair capacity totals at most $2H^{-7}<H^{-5}$), and the total
original capacity of pairs \emph{omitted} from $G_D$ is at most $\binom{H}{2}H^{-5}\le e_0:=H^{-3}$.
Crucially, for every edge $CC'\in E(G_D)$, if $C$ and $C'$ are both nonzero then $f(C\cup C')=0$:
colouring $C$ and $C'$ non-background gives physical $3$-way crossing capacity at most
$4+2H^{-6}-H^{-5}+20H^{-6}+(r-r_0) < 4$ by \eqref{e:colour-cost}! (Using only $\theta_0$ rather
than $H^{-5}$ would fail here; see the explicit counterexample in \cref{a:counterexample}.)

Notice $G_D$ is connected (otherwise component boundaries would sum to $\ge 4 > r_D+2e_0$).
Decompose $G_D$ into its maximal $2$-connected subgraphs and bridges (calling these pieces
\emph{lobes}, with each bridge a $2$-vertex lobe). If $w$ is a cut vertex of $G_D$, the components
of $G_D-w$ have boundary capacities summing to at most $r_D+r_w+2e_0\le 4+4e_0$, so there are
exactly \emph{two} components $S,R$, each with boundary capacity at most $2+4e_0$. Because
$r_{S\cup\{w\}}\ge 2$, we have $2y(w,S)\le r_w+r_S-2+2e_0\le 2+5e_0$, so $y(w,S)\le 1+2.5e_0$ and
hence
\[
  \HH(S,\comp{D})\ \ge\ r_S - y(w,S) - e_0\ \ge\ 1 - 4e_0 ,
\]
and symmetrically $\HH(R,\comp{D})\ge 1-4e_0$. Consequently, the block-cut tree of lobes and cut
vertices of $G_D$ cannot have three leaf lobes (deleting the unique cut vertex of each leaf lobe
would produce three disjoint sets each sending $\ge 1-4e_0$ to $\comp{D}$, totaling $\ge 3-12e_0
> r_D$). Hence the block-cut tree of $G_D$ is a \emph{path} (possibly a single lobe)!

\emph{4. Eliminating large lobes ($\ge 22$ vertices).}
Suppose $G_D$ has a lobe $L$ with $|V(L)|\ge 22$. Call an edge of $L$ \emph{usable} if deleting
both endpoints leaves $L$ connected; as in \cref{l:bounded}, the usable-edge graph of $L$ has
minimum degree $\ge 2$. Let $Q_0\subseteq V(L)$ consist of at most two designated entry vertices
plus the at most two cut vertices of $G_D$ lying in $L$ (so $|Q_0|\le 4$). We claim $L$ contains a
usable edge disjoint from $Q_0$. Otherwise, every vertex of $L\setminus Q_0$ has a usable edge
meeting $Q_0$, hence is adjacent to $Q_0$; assign each vertex of $L\setminus Q_0$ to a neighbour in
$Q_0$ to partition $V(L)$ into $|Q_0|\le 4$ stars, contract the stars, and pick a spanning tree on
the contracted connected graph (at most $3$ tree edges, each realized by an edge between two stars
using at most $2$ non-centre vertices). Adding those at most $2\cdot 3=6$ vertices to $Q_0$ yields
a connected subset $C\subseteq V(L)$ containing $Q_0$ of size $|C|\le 4+6=10$ such that every
vertex in $L\setminus C$ is adjacent to $C$. If $L\setminus C$ contained any edge of $L$, deleting
its two ends would leave the rest connected through $C$, making it a usable edge avoiding $Q_0$,
contradiction! Thus the $|L\setminus C|\ge 12$ remaining vertices form an independent set in $G_D$
with no edge leaving $L$ (as $C$ contains all cut vertices of $L$), so their boundary capacities
sum to at least $2\cdot 12 = 24$, while $C$, $\comp{D}$, and omitted light edges supply at most
$10(2+e_0)+(2+e_0)+2e_0 < 24$, contradiction!

At every branch node $D$ possessing a lobe $L$ of size $\ge 22$, prescribe one tree shape for each
usable edge of $L$ avoiding the cut vertices of $L$ (making its zero-set pair or zero endpoint
splittable by one edge deletion, keeping the rest of $G_D$ connected), realized with probability
$\omega=H^{-14}$. Run the whole-tree experiment (temporarily merging non-participating nodes into
regions of boundary $\le 2+\delta$). As in \eqref{e:tree-price}, $c_\pre+\EE\,c'(T)\le
(1+10\delta)W$. The expected number of external tree edges entering $D$ is at most
$(1+3H^{-8})(2+H^{-6})$, so at most two children of $D$ are entered with probability at least
$1/4$; independently $D$ hits a free usable-edge shape with probability at least $\omega$.
Derandomizing by conditional expectations bounds the sum of $p_D$ over all such large-lobe nodes
$D$ by $4\bigl((1+10\delta)W-F\bigr)/\omega \le 44H^{-86}W$. Cancelling every original participant
containing any such $D$ drops total original weight at most $H\cdot 44H^{-86}W = 44H^{-85}W \le
H^{-80}W$.

\emph{5. Refining remaining lobes in path order.}
Every surviving local branch node $D$ has all lobes of size at most~$21$. Along the path of lobes
and cut vertices of $G_D$, group the non-cut vertices of each lobe into one stretch (size $\le 21$)
and place each cut vertex in its own singleton stretch, dropping empty stretches. At any boundary
between two consecutive stretches, only a single cut vertex has $G_D$-edges across the interface
(capacity $\le 1+2.5e_0$). Moreover, because the two end-lobe non-cut stretches each send at least
$1-4e_0$ to $\comp{D}$, any interior contiguous run of stretches receives at most $9e_0$ from
$\comp{D}$ (with two interfaces), and any proper prefix or suffix receives at most $1+5e_0$ from
$\comp{D}$ (with one interface). Adding $e_0$ for all omitted light edges, \emph{every} contiguous
run of stretches has boundary capacity at most $2+20e_0=2+20H^{-3}$. Bracketing the stretches in
path order by equal-price binary nodes refines every surviving participant into branch nodes of
arity at most~$21$ and boundary capacity at most $2+20H^{-3}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{l:prepare}}{the partition-tree preparation lemma}}\label{a:prepareproof}

\begin{proof}[Proof of \cref{l:prepare}]
Recall $\xi=u^{100}$, $\mu=2^{-64}$, $b_2=\xi A_{24}^{-48}=\xi 2^{-1440}$, $\kappa=b_2^{100}$,
$H_0=\kappa^{-200}$, and $b_1=1/H_0$ from \eqref{e:parameters}.

\emph{Round~1 (small branch nodes).}
On the unrefined initial coarse hierarchy $\mathcal B$, apply \cref{l:reduce} with $H=H_0$ (so
$\delta_1=b_1^{100}$) to all non-root regular-band small branch nodes ($k_B<H_0$) satisfying
$s_B+t_B\le\delta_1$. By \eqref{e:all-errors} and $t_{\mathrm{root}}\le 12\lambda$,
\eqref{e:round-hyp} holds directly (\cref{a:summary}). The non-participating small nodes have total
weight at most $H_0 p_{\mathrm{root}}+H_0 b_1^{300}W/\delta_1\le b_1^{190}W$, and \cref{l:reduce}
cancels weight at most $b_1^{80}W$. Every surviving small node is refined into branch nodes of
arity at most~$21$ whose new blocks have boundary capacity at most $2+20H_0^{-3}\le 2+\kappa^2$.

\emph{Combining with large branch nodes and Round~2.}
Now combine the disjoint refinements of the large branch nodes (\cref{a:large}, where remaining
large-node weight is $\le 4\xi W$ and all inserted blocks have arity $\le 10$ and boundary capacity
$\le 2+\kappa^2$) with the kept refinements from Round~1. In Round~2, apply \cref{l:bounded} with
$K=24$ and $X_0=\xi$ (so $b'=b_2$ and $\delta_2=\kappa$) to all newly inserted blocks from
\cref{a:large} and all surviving branch nodes from Round~1. As checked in \cref{a:summary},
equal-price insertion preserves $L_{\mathrm c}$ and $J$, each newly inserted block charges its
degree surplus ($\le\kappa^2$) at most twice (at its parent price and its own price), and the
buffer-band nodes contribute zero degree surplus error beyond \eqref{e:all-errors}, so
\eqref{e:round-hyp} holds for Round~2 with $\delta_2=\kappa$!

The total weight of all nodes \emph{not} participating in Round~2---comprising the remaining large
branch nodes ($\le 4\xi W$), all buffer-band initial branch nodes ($\le 10\mu W$ by
\eqref{e:buffer}), and the Round~1 non-participants and cancelled nodes ($\le(b_1^{190}+b_1^{80})W$)---is
at most
\[
  \bigl(4\xi + 10\mu + b_1^{190} + b_1^{80}\bigr)W .
\]
Round~2 cancels at most $b_2^{75}W$ of participant weight. For every surviving topmost multi-way
node of arity $3$--$5$ (whose original direct parent in Round~2 did not participate), its weight
$k_D p_D\le 5 p_{\mathrm{parent}}$ is charged to one child slot of that non-participating parent,
contributing at most $5$ times the non-participating parent weight. Letting $\mathcal U$ be the set
of all dropped nodes (non-participants, cancelled nodes, and those topmost arity-$3$--$5$ nodes),
the total dropped weight is
\[
  \sum_{B\in\mathcal U} k_B p_B
  \ \le\ \Bigl(6\bigl(4\xi + 10\mu + b_1^{190} + b_1^{80}\bigr) + b_2^{75}\Bigr)W
  \ \le\ 61\mu W ,
\]
while every newly inserted block has degree surplus at most $\xi$, giving
$\sum_B p_B(s_B+t_B) \le b_1^{300}W + 2\xi\cdot 3W \le 7\xi W$ (since $\sum_B k_B p_B\le 3W$),
proving \eqref{e:dropped}.

\emph{Merging into regions and verifying items 2--4.}
Merge every maximal connected component of adjacent nodes in $\mathcal U$ into a single region,
leaving the binary nodes untouched. Because every dropped node's parent is either dropped (merged
into the same region) or binary, every non-root region is the direct child of a binary node, and
every internal node and every child of a binary node has boundary capacity at most $2+\xi\le
2+u^{90}$ (hence every binary group $i$ has $|m_i-1|\le u^{90}$). Since equal-price insertion
preserves $L_{\mathrm c}=\sum_B(k_B-1)p_B$, the total level price and belonging capacity cost of
$\mathcal U$ are bounded by $\sum_{B\in\mathcal U}k_B p_B + \frac12\sum_B p_B s_B\le 61\mu W +
4\xi W$, giving $J_{\mathrm{all}}\le 62\mu W$ and $|W_0-W|\le 62\mu W$ \eqref{e:region-scale},
while the pre-merge excess $J$ satisfies $J\le b_1^{300}W\ll u^{90}W$, yielding all uniform
microscopic bounds \eqref{e:uniform} (\cref{a:summary}).

Equip each binary node and each region with its independent local spanning tree distribution from
\cref{l:bounded} (inflating marginals by at most $1+2\xi\le 1+u^{90}$). As computed in
\cref{s:prepstate}, the level prices of the pre-merge nodes in $\mathcal U$ cancel between
$\EE\,c'(T)$ and $L_{\mathrm c}$, yielding \eqref{e:tree-baseline}. Finally, for item~4: every
regular-band green group spans two initial children of its initial branch node, which equal-price
refinement never splits; every buffer-band green group belongs entirely to a region, and since each
boundary child of a region is either a subset of one initial child of the group's original branch
node or disjoint from that branch node, the disjointness of the two fine children's child sets
(\cref{s:schedule}) is preserved.
\end{proof}

\section{Finite Error Ledger, Counterexample, and Sanity Checks}\label{a:audit}

This final appendix supplies the explicit finite inequalities behind \eqref{e:all-errors},
\cref{a:large}, \cref{l:prepare}, and the charging bounds of \crefrange{s:tracking}{s:finish}, all
computed under the single unified parameter regime \eqref{e:parameters}--\eqref{e:thresholds} with
$\mu=2^{-64}$, $K_2=1/\mu$, $M=4096$, and $Q=16384$. We then present the eight-vertex signed-sum
counterexample explaining why \cref{l:reduce} requires a real pair-capacity threshold $H^{-5}$, and
conclude with a summary of independent small-instance numerical sanity checks.

\subsection{Path, table, and coarse-level error ledger}\label{a:patherrors}

We first record the three network-cost consequences of \cref{a:weighted}, which enter both the
coarse-level error bound \eqref{e:all-errors} and the restricted region tables of \cref{s:sources}:
\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item The total unweighted capacity cost of the auxiliary network $R$ \emph{excluding} the end
  segments of green paths is at most $2^{-70L_2}W$; the green end segments are controlled by
  \cref{l:weighted}, yielding \eqref{e:table1}.
\item For any collection of green groups, the total unweighted capacity cost of the networks $R_G$
  is at most the sum of the original lengths of their green paths plus $2^{-70L_2}W$. In
  particular, writing $Z^{\mathrm{out}}_G$ for the unweighted capacity cost of the foreign segments
  and foreign links in $R_G$ (excluding the green paths of $G$ and their end segments), we have
  $\sum_G Z^{\mathrm{out}}_G \le 2^{-70L_2}W$.
\item Summing capacity-weighted directed loss over all green groups and both orientations gives
  $J_{\mathrm{dir}} \le 100\lambda_{\mathrm c}W$: by \cref{l:dirloss}, each green path's total
  loss in each of the two orientations is at most $6\alpha_G p_G$ (at most $12\alpha_G p_G$ across
  both), while every foreign segment counts at most twice its original length per orientation.
\end{enumerate}

Let $L_{\mathrm c}=\sum_B(k_B-1)p_B$ and $E=\sum_B p_B(s_B+t_B)$, both evaluated on the initial
coarse-level hierarchy \emph{before} any new blocks are inserted in \cref{a:arity}. From the
two-scale price schedule (\cref{s:schedule}), the core separation (\cref{s:cores}), and
\eqref{e:table1}:
\begin{align*}
  |L_{\mathrm c}-W|\ &\le\ 8\lambda_{\mathrm c}W,
  \qquad \sum_B k_B p_B\ \le\ 2L_{\mathrm c}\ \le\ 3W,
  \qquad J\ \le\ D_*+c(z),\\
  E\ &\le\ 100\Bigl(D_*/\gamma + 10^8 H_0^{-1000}W + 2^{2L_2}p_*\Bigr).
\end{align*}
Concretely, in the bound on $E$: the price-weighted boundary-surplus sum at the micro-level jumps
is at most $4D_*$; every strict coarse-level jump corresponds to a micro-level jump of at least
$\gamma/3$ times the coarse parent price, and counting each child's surplus once at its own price
and once at its parent's price adds a factor of at most~$2$; the first connection table $z$ is
controlled by \eqref{e:table1}; the virtual boundary capacity of the strip is at most~$2$ and sums
geometrically across coarse bands to at most $8\cdot 2^{2L_2}p_*$; and the root's own surplus is
bounded separately by $t_{\mathrm{root}}\le 12\lambda$.

For the incompatible-edge capacity sum over regular-band initial branch nodes, \eqref{e:incompat}
and the coarse-level charging give
\[
  \sum_{B\text{ regular}} p_B\,y(I_B)
  \ \le\ 63E + 5(r-r_0)\sum_B p_B + J_{\mathrm{ng}},
\]
where $J_{\mathrm{ng}}$ is the level-priced capacity cost of all connections that do not belong to
green paths (the first connection table $z$ included), which is at most $1+5\lambda_{\mathrm c}$
times the original cost of those connections. Because $\lambda_{\mathrm c}=2^{-L_2/2}<H_0^{-1000}$
and \eqref{e:smallD} bounds $D_*,p_*,c_\pre,|W-F|,|W-L_*|$, all twelve pre-refinement error terms
together satisfy \eqref{e:all-errors}:
\begin{gather*}
  p_{\mathrm{root}} + |L_{\mathrm c}-W| + E + J
  + \sum_{B\text{ regular}} p_B\,y(I_B) + J_{\mathrm{ng}} + J_{\mathrm{dir}} \\
  {}+ c_\pre + p_* + |W-F| + |W-L_*| + (\chi+\lambda_{\mathrm c}+r-r_0)W
  \ \le\ b_1^{300}W .
\end{gather*}
Note that this estimate does not yet involve the arity cutoff $H_0$ of the refinement rounds.

\subsection{Normalized quantities for large branch nodes}\label{a:largetable}

In the large-node refinement of \cref{a:large}, we take $H_0=1/b_1=\kappa^{-200}$ and
$\nu=\zeta=\kappa^4$. In \cref{tab:large}, counts, capacities, and surcharges marked as
\emph{normalized quantities} are first weighted by their branch-node price $p_B$ and then divided
by $W$ (for instance, the normalized count of unmatched children is
$\sum_B p_B\cdot\#\{\text{unmatched children in }B\}/W$), whereas quantities that already carry a
unit price are divided by $W$ directly.

\begin{table}[ht]
\centering
\caption{Normalized upper bounds for large regular-band branch nodes ($k_B\ge H_0$, $\nu=\zeta=\kappa^4$).}
\label{tab:large}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{0.68\textwidth}p{0.24\textwidth}@{}}
\toprule
Normalized quantity & Upper bound \\
\midrule
Number of large branch nodes; sum of $r_B$ over large branch nodes & $3\kappa^{200}$,\quad $7\kappa^{200}$ \\
$\sum_e y_e w_e$; total surcharge of the minimum-surcharge trees & $10\kappa^{200}$,\quad $11\kappa^{200}$ \\
Surcharge actually used when taking a tree or splitting off blocks & $4\kappa^4$ \\
Capacity of non-cheap regular edges at large branch nodes; number of non-cheap edges in minimum-surcharge trees & $10\kappa^{196}$,\quad $11\kappa^{196}$ \\
Sum of losses of children of large branch nodes; number of distinct children entered by ancestor edges & $27\kappa^{196}$,\quad $10\kappa^4$ \\
Number of marked children; total degree of marked children; number of unmatched children & $20\kappa^4$,\quad $41\kappa^4$,\quad $50\kappa^4$ \\
\bottomrule
\end{tabular}
\end{table}

We verify each row of \cref{tab:large} from \cref{a:large} and \eqref{e:all-errors}:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Row~1:} Every large branch node has $k_B\ge H_0=\kappa^{-200}$, and $\sum_B k_B p_B\le 3W$,
  so $\sum_{k_B\ge H_0} p_B/W \le 3\kappa^{200}$; combining with $r_B=2+t_B$ and \eqref{e:all-errors}
  gives $\sum_{k_B\ge H_0} r_B p_B/W \le 7\kappa^{200}$.
\item \emph{Row~2:} Summing the three terms of the surcharge $w_e$ (\cref{a:large}) weighted by $y_e$
  gives $\sum_e y_e w_e/W \le 10\kappa^{200}$, and the spanning-tree-polytope integral bound adds at
  most $1\kappa^{200}$ for the minimum-surcharge trees.
\item \emph{Row~3:} Replacing non-cheap edges by cheap edges (each of surcharge $\le\nu=\kappa^4$)
  contributes at most $3\nu$ per unit of $\sum_B k_B p_B/W\le 3$, yielding at most $4\kappa^4$.
\item \emph{Row~4:} Dividing the capacity and tree-surcharge totals of Row~2 by the cheapness
  threshold $\nu=\kappa^4$ yields $10\kappa^{196}$ and $11\kappa^{196}$.
\item \emph{Row~5:} The total child loss is at most the boundary sum of Row~1 plus twice the
  non-cheap regular capacity of Row~4, giving $27\kappa^{196}$. Distinct children entered by ancestor
  edges are bounded by the actual regular-edge surcharge of Row~3, the potential-function bound on
  backup endpoints, and the node count of Row~1, totaling at most $10\kappa^4$.
\item \emph{Row~6:} Dividing the high-loss and high-degree totals by $\zeta=\kappa^4$ and adding
  the anchored root child, ancestor-entered children, and non-cheap tree endpoints yields at most
  $20\kappa^4$ marked children, with total degree at most $41\kappa^4$. Before marked neighbours are
  deleted, every unmarked child has cheap degree at least $2-\zeta$; hence by Edmonds's matching
  polytope bound (\cref{a:large}), the normalized count of unmatched children is at most the count
  of marked children plus $1.5\zeta\sum_B k_B p_B/W$ plus half the total degree of marked children,
  totaling at most $50\kappa^4$.
\end{itemize}

Writing $g_B$ for the number of zero-set blocks split off at each large branch node $B$, the
resulting candidate costs at most $c_\pre+L_{\mathrm c}+4\kappa^4 W - \sum_B g_B p_B$ and at least
$F$, so \eqref{e:all-errors} forces $\sum_B g_B p_B/W \le 5\kappa^4$. After contracting matched
pairs, let $e_B$ be the number of unmatched children at $B$: the leaf count of $T_B$ satisfies
$l_B \le 3g_B + e_B$, and the non-regular positions number at most $10l_B + e_B$. Deleting all
non-regular positions leaves at most $5(10l_B+e_B)+1$ chains; deleting the maximal disjoint family
of two-sided four-stretches removes at most $4g_B$ further regular positions and increases the
chain count by at most $4g_B$. Trimming the two ends of each remaining chain and cutting at
interior local crosscuts leaves at most $8(l_0+10)$ original children uncovered per chain. Summing
over all large branch nodes gives a normalized count of uncovered children at most
\[
  10^7(l_0+10)\kappa^4\ \le\ \xi .
\]
Each newly formed block contains at least $2l_0-2$ original children, so after contracting each new
block into a single child of $B$, the remaining weight of all large branch nodes is at most
$4\xi W$. Finally, each new block has at most $2l_0+10$ original children and two boundary local
crosscuts (each cutting cheap capacity $<1+\zeta$), while internal non-cheap and excess losses
contribute at most $(2l_0+10)\zeta$, giving boundary capacity at most
$2+(2l_0+12)\kappa^4 \le 2+\kappa^2$. Sub-refining every new block at its middle local crosscuts
retains boundary capacity $\le 2+\kappa^2$ and reduces every newly created branch node to arity at
most~$10$.

\subsection{Finite accounting for the two refinement rounds, regions, and final ratio}\label{a:summary}

We now verify the exact inequalities in the proof of \cref{l:prepare} (\cref{a:prepareproof}) and
the final approximation ratio of \cref{t:main} under \eqref{e:parameters}--\eqref{e:exponent}.

\paragraph{Round~1 ($H=H_0$, $\delta_1=b_1^{100}$).}
Applied to the initial coarse-level hierarchy (before inserting the large-node blocks), all
non-root regular-band branch nodes with $k_B<H_0$ and $s_B+t_B\le\delta_1$ participate. Both
hypotheses of \eqref{e:round-hyp} follow immediately from \eqref{e:all-errors} and
$t_{\mathrm{root}}\le 12\lambda$. The total weight of non-participating small regular-band branch
nodes (including the root if $k_{\mathrm{root}}<H_0$) is at most
\[
  H_0 p_{\mathrm{root}} + H_0\frac{b_1^{300}W}{\delta_1}\ \le\ b_1^{190}W
\]
(since $H_0=1/b_1$), and \cref{l:reduce} cancels at most $b_1^{80}W$ of participant weight. Every
surviving small branch node is refined into nodes of arity at most~$21$, with every inserted block
having boundary capacity at most $2+20H_0^{-3}\le 2+\kappa^2$ and every original child having
degree at most $2+\delta_1$.

\paragraph{Round~2 ($K=24$, $X_0=\xi$, $b'=b_2$, $\delta_2=\kappa$).}
We now combine the refined regular-band small branch nodes from Round~1 with the new blocks of
arity $\le 10$ created inside large regular-band branch nodes in \cref{a:largetable} (the two sets
of original branch nodes are disjoint). Every participating node has arity at most~$21$ and has its
own and every child's boundary capacity at most $2+\kappa^2$. (When a non-participant appears as a
child of a participant, its existing boundary bound as a child is used.)

The total weight of all nodes \emph{not} participating in Round~2---the remaining large branch nodes
($\le 4\xi W$), all buffer-band initial branch nodes ($\le 10\mu W$ by \eqref{e:buffer}), and the
Round~1 non-participants and cancelled nodes ($\le(b_1^{190}+b_1^{80})W$)---is at most
$(4\xi+10\mu+b_1^{190}+b_1^{80})W$. Equal-price insertion preserves $L_{\mathrm c}$ and $J$ as
well as $\sum_B k_B p_B \le 2L_{\mathrm c}\le 3W$. Each newly inserted block contributes its
boundary surplus ($\le\kappa^2$) at most twice (once at its parent's price and once at its own
price), while the original parent prices of non-participating nodes have not changed; hence the
first line of \eqref{e:round-hyp} has left-hand side at most
\[
  \bigl(b_1^{300}+6\kappa^2\bigr)W\ \le\ \kappa W = \delta_2 W,
\]
and the second line of \eqref{e:round-hyp} continues to hold.

Round~2 cancels at most $b_2^{75}W$ of participant weight. Every remaining topmost multi-way node
of arity $3$--$5$ has a non-participating direct parent in Round~2, so charging its weight
$k_D p_D \le 5 p_{\mathrm{parent}}$ to its child slot in that parent adds at most $5$ times the
non-participating weight. Letting $\mathcal U$ denote the set of all dropped nodes (all
non-participants, all cancelled nodes, and those topmost arity-$3$--$5$ nodes), the total dropped
weight and total weighted boundary surplus satisfy \eqref{e:dropped}:
\begin{align*}
  \sum_{B\in\mathcal U} k_B p_B
  \ &\le\ \Bigl(6\bigl(4\xi + 10\mu + b_1^{190} + b_1^{80}\bigr) + b_2^{75}\Bigr)W
  \ \le\ 61\mu W,\\
  \sum_B p_B(s_B+t_B)
  \ &\le\ b_1^{300}W + 2\xi\cdot 3W\ \le\ 7\xi W .
\end{align*}

\paragraph{Post-merge totals and uniform microscopic bounds.}
Merging maximal connected components of adjacent nodes in $\mathcal U$ into regions leaves all
binary nodes untouched. Every internal connection $e$ retains its pre-merge belonging price
$p_{B(e)}$. Since the total belonging capacity of a pre-merge branch node $B$ equals
$k_B-1+(s_B-t_B)/2$, summing over $B\in\mathcal U$ and combining with \eqref{e:all-errors} and
\eqref{e:dropped} gives \eqref{e:region-scale}, \eqref{e:uniform}, and \eqref{e:tree-baseline}:
\begin{gather*}
  J_{\mathrm{all}}\ \le\ 61\mu W + 4\xi W + b_1^{300}W\ \le\ 62\mu W,
  \qquad |W_0-W|\ \le\ 62\mu W,\\
  J\ =\ \sum_{e\text{ internal}} y_e\bigl(c'_e-p_{B(e)}\bigr)\ \le\ u^{90}W,
  \qquad \sum_{i\text{ binary}} J_i\ \le\ J,\\
  c_\pre + \EE\,c'(T) - F
  \ \le\ c_\pre + (1+u^{90})\Bigl(L_{\mathrm c}+\tfrac12\sum_B p_B s_B + J\Bigr) - F
  \ \le\ u^{85}W .
\end{gather*}
All remaining quantities in \eqref{e:uniform} (namely $J_{\mathrm{dir}}$, $J_{\mathrm{ng}}$,
$c_\pre$, $|W-F|$, $p_*$, $|W-L_*|$, $\sum_{C\subseteq V_i} D_C$, $r_A-2$, $|m_i-1|$,
$\PR(e\in T)/y_e-1$, and $\chi+\lambda_{\mathrm c}+r-r_0$) remain bounded by $u^{90}$ (or $u^{90}W$)
because $\xi=u^{100}$ and $b_1^{300}\ll u^{90}$. For the two region tables of \cref{s:bottomup},
using $C_{\mathrm p}=10^6$ (\cref{a:Cp}), $\sum_G Z^{\mathrm{out}}_G\le 2^{-70L_2}W$, and the fact
that every long connection ($c'_e>10p_B$) satisfies $c'_e \le 2(c'_e-p_B)$, we obtain
\eqref{e:short-Z}:
\begin{align*}
  Z^{\mathrm{all}}\ &\le\ J_{\mathrm{all}} + 10^6\bigl(J_{\mathrm{all}}+2^{-70L_2}W\bigr)
  \ \le\ 7\cdot 10^7\mu W,\\
  Z^{\mathrm r}\ &\le\ 2J + 2\cdot 10^6\cdot 2^{-70L_2}W\ \le\ u^{85}W .
\end{align*}

\paragraph{Final approximation ratio and exponent verification.}
With $\mu=2^{-64}$, $K_2=1/\mu=2^{64}$, $M=4096$, $Q=16384$, and \eqref{e:parameters}, the
exponent of $1/\eps=1/\lambda^{12}$ satisfies \eqref{e:exponent}:
\[
  \log_2(1/\eps)
  \ =\ 120000\cdot 10^5\cdot 20000\cdot(220000+1440)\cdot 2^{64}
  \ <\ 10^{39},
\]
so $\eps > \eps_0 = 2^{-10^{39}}$. When $N\ge 1/\eps$, \cref{p:round} holds with improvement
$g=\lambda^6$ (with $\eps=g^2$); setting $\eta_0=g/10$ in the budget search of \cref{s:project}
and incorporating the grid inflation $1+2N^{-4}\le 1+2g^8$ of \cref{l:grid-preserve} gives final
approximation ratio at most
\[
  2(1-g)(1+2g^8)(1+g/10)^2\ \le\ 2-g\ \le\ 2-\eps_0 .
\]
When $N<1/\eps$, the direct Goemans--Williamson guarantee \eqref{e:gw} already achieves ratio
$2-2/N < 2-\eps < 2-\eps_0$. For \cref{c:fractional}, given a fractional point $x$ satisfying all
rows \eqref{e:cut}--\eqref{e:incompat}, the two budget-search factors $(1+g/10)^2$ are absent,
yielding the same ratio $2-\eps_0$.

\subsection{Consolidated audit of colouring tests and branch prices}\label{a:margins}

To make the verification of \crefrange{s:tracking}{s:finish} self-contained, we collect the four
three-way colouring bounds and the six branch-price totals into two summary tables. Throughout,
every denominator $\sigma_0,\eta_j,\beta_j,t^{\mathrm r}_j,h_{0,j},\rho^{(1)}_j,\rho^{(2)}_j$
exceeds $u=2^{-2200}$, while $Q=16384 < 1/u$.

\paragraph{Three-way colouring bounds.}
In \eqref{e:sides}, subtracting the lower bound of the opposite side from the upper bound
$r_A\le 2+u^{90}$ gives end error at most $3u^{90}$; hence the external capacity of a clean middle
is at most $2d+7u^{90}$, and the probability that a block fails cleanness is at most $2d+10u^{90}$
(and identically with $d$ replaced by $\beta_j$). Every three-cut test involves at most three
binary groups contributing $b_G\le 2\chi\le 2u^{90}$, and in the root-reaching test the residual
region boundary is at most $\tau_j+2u^{90}$. In the two-patch quadruple failure test
(\cref{s:quadruples}), an unmarked group $i$ has directed loss price at most $u^{30}p_i$; averaging
the four quadruple types over a window of length $10^{-3}p_i/2$ bounds the total broken-arc capacity
by $8000u^{30}$. Each green path with $j\ge 1$ broken arcs creates at most $4(j+1)+j+2\le 11j$
colour transitions, a path with no break but a deleted endpoint creates at most~$6$, a foreign arc
creates at most~$1$, and stray endpoints total at most $2\tau_j+4\beta_j+20u^{90}$, keeping the
microscopic error well below $10^6 u^{30} \ll u^{20}/2$. Every row of \cref{tab:colour} is strictly
below~$4$ even after adding the uniform margin $+u^{20}$.

\begin{table}[ht]
\centering
\caption{All four three-way colouring tests (each receives an extra uniform margin $+u^{20}$ and stays strictly below~$4$).}
\label{tab:colour}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.53\textwidth}@{}}
\toprule
Colouring test & Crossing-capacity bound (before $+u^{20}$) \\
\midrule
Three cuts in a clean block, two cuts in a zero block, or one swap cut (\cref{s:trace,s:endpieces}) & $3 + 200d$ \\
Three cuts across region middles with $t^{\mathrm a}=1/128$ (\cref{l:short-colours}) & $3(1+d)+4t^{\mathrm a}+1/100+10(13d+8t^{\mathrm a}+2/100) < 3.87$ \\
One side is a root-reaching edge (\cref{l:root-cut}) & $4-\eta_j/2 + 4\beta_j + 10(10\beta_j+\tau_j)$ \\
Two patch pieces after quadruple failure (\cref{s:quadruples}) & $4-\eta_j/10 + 64\beta_j + 10(8\beta_j+2\tau_j)$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Base-tree parameters and the six branch prices.}
In \cref{l:fix-tree}, the fixed multiplier $a=u^{-40}$ applied to $B^*=c_\pre+c'(T)-F \ge 0$ yields
$D_T\le 0.001\,W_0$, $B^*\le u^{35}W$, and $J_T = B^*+F-c_\pre-W_0 \le 100\mu W$ \eqref{e:DT}.
Every feasible candidate built on the fixed base tree $T$ achieves net saving at most $B^*$, and
every extra excess price on binary groups draws only on $J\le u^{90}W$ (never $J_{\mathrm{all}}$).
\cref{tab:branches} lists the six non-registered price contributions feeding into \cref{l:half}.

\begin{table}[ht]
\centering
\caption{Branch-by-branch upper bounds on non-registered edge prices feeding into \cref{l:half}.}
\label{tab:branches}
\renewcommand{\arraystretch}{1.18}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}@{}}
\toprule
Category (not paid by registrations in $D_T$) & Exact finite bound \\
\midrule
Effective binary weights, averaged over $j=1,\dots,b$ & $\dfrac{6\cdot 64}{63b}\Bigl(\dfrac{B^*}{\sigma_0}+\dfrac{25}{12}W_0+\dfrac{4J}{\beta_b}\Bigr) \le \dfrac{13}{b}W_0 + u^{20}W$ \\[9pt]
Effective region weights of accumulation edges & $\dfrac{W_0}{128} + 3Q\bigl(B^*+2.2\cdot 10^{11}\mu W\bigr) < \dfrac{W_0}{128} + 0.0006\,W$ \\[7pt]
Spread-out, region-dominated, or marked (passing cleanness) & $15\bigl(B^*+500\mu W\bigr) < 10^{-6}W$ \\[5pt]
Kept two-source blocks with one serving group in $\cE_j$ & $\dfrac{B^*+4\rho^{(1)}_j J/\eta_j}{0.999\,\rho^{(1)}_j} \le u^{20}W$ \\[9pt]
Kept two-source blocks with neither serving group in $\cE_j$ & $\dfrac{1.005\,\rho^{(2)}_j(W_0-\topt_j)+B^*+100\rho^{(2)}_j J/\eta_j}{1.998\,\rho^{(2)}_j}$\\[-1pt]
 & $\quad\le 0.51(W_0-\topt_j)+u^{20}W$ \\[6pt]
Root-reaching edges with a zero side & $B^* \le u^{35}W$ \\
\bottomrule
\end{tabular}
\end{table}

In rows~4 and~5 of \cref{tab:branches}, the extra expected excess price from non-quadruple random
choices is bounded by $4\rho^{(1)}_j J/\eta_j$ (in \cref{s:tworeps}) and $100\rho^{(2)}_j J/\eta_j$
(in \cref{s:twice}), because every binary group participates in at most three operations, each using
at most two edges whose selection probability is inflated by at most $10/\eta_j$. In row~3, the independent fresh-tree bound for spread-out blocks uses
\eqref{e:tree-baseline} directly (yielding parent prices $\le 2u^{85}W/u^4 \le u^{80}W$),
region-dominated parent prices total at most $2J_{\mathrm{all}}/(1-\tau_j)\le 200\mu W$, marked
groups total at most $2u^{60}W$, and the three easy-batch chord purchases together cost at most
twice the sum of these three items plus $4J/\eta_j < 500\mu W$. Summing the six rows and restoring
the signed zero-side registrations ($\le B^*/u \le u^{34}W$) yields the exact inequality in the
proof of \cref{l:half}.

\subsection{Why common connectivity alone does not force a zero union}\label{a:counterexample}

The following explicit example rules out a tempting simplification of \cref{l:reduce}: even when
an edge appears in a large fraction of the kept spanning trees of a local graph---and even when the
fractional point $x=y/2$ lies in the convex hull of integral feasible solutions---the union of the
two nonzero children joined by that edge need \emph{not} be a zero set.

Label eight vertices $0,1,\dots,7$, assigning charge $+1$ to even vertices and $-1$ to odd
vertices, and define $f(S)=1$ if and only if the signed sum $\sum_{v\in S}(-1)^v$ is nonzero
(taking vertex~$7$ as the outside vertex). Set $t=\theta_0$ (the tree-filtering threshold
$H^{-10}$ of \cref{l:reduce}). Each six-edge string in
\cref{tab:ce} denotes a Hamiltonian path on the seven internal vertices $\{0,\dots,6\}$; joining
its two endpoints to vertex~$7$ forms an $8$-cycle. Let $y$ be the convex combination of these six
cycles with the weights shown in \cref{tab:ce}.

\begin{table}[ht]
\centering
\caption{Six alternating Hamiltonian paths on $\{0,\dots,6\}$ (closed through outside vertex~$7$) defining $y$.}
\label{tab:ce}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Path & $0123654$ & $0125634$ & $0365214$ & $2365014$ & $2145630$ & $2143650$ \\
Weight & $1-3t$ & $t$ & $t/3$ & $2t/3$ & $t/3$ & $2t/3$ \\
\bottomrule
\end{tabular}
\end{table}

Every cycle alternates in parity, so each cycle decomposes into two integral feasible perfect
matchings; hence $x=y/2$ is a convex combination of integral feasible solutions and satisfies every
valid inequality. Writing $P$ and $Q$ for the first two paths in \cref{tab:ce} and $ij$ for the
edge $\{i,j\}$, the restriction of $y$ to $\{0,\dots,6\}$ is equally realized as a convex
combination of six spanning trees, with weights $1-4t,\,t,\,t$ on the first three trees and
$2t/3,\,2t/3,\,2t/3$ on the last three trees:
\begin{gather*}
  P,\qquad P - 45 + 14,\qquad Q - 25 + 14,\\
  \{03,36,65,52,21,54\},\qquad \{23,36,65,50,01,54\},\qquad \{21,43,36,65,50,25\}
\end{gather*}
(direct edge-by-edge summation verifies that the internal marginals match $y$ identically).

Keeping the first three trees (each of weight $\ge t=\theta_0$), the subsets $C=\{0,1,2\}$,
$X=\{3,5,6\}$, and $D=\{4\}$ are connected in all three kept trees, so inserting $C$ and $X$ is
valid. After contracting $C$ and $X$, no two remaining children are adjacent in all three kept
trees, so the refinement stops. The edge $14$ between $C$ and $D$ appears in two of the three kept
trees, yet $f(C)=f(D)=f(C\cup D)=1$ (with signed sums $+1,+1,+2$). Indeed,
\[
  r_C = 2+4t,\qquad r_D = 2,\qquad y(C,D) = 2t,
\]
so the three-way crossing capacity across $(C,D,\text{outside})$ is still $4+2t > 4$. Requiring a
usable pair in \cref{l:reduce} to carry direct capacity at least $H^{-5}$ (strictly above $2\theta_0$)
prevents exactly this failure mode.

\subsection{Independent small-instance sanity checks}\label{a:checks}

Alongside the Lean formalization linked beneath the abstract, each major technical component of the
proof was independently audited on small instances by standalone Python scripts (covering isolated
stages rather than chaining the full algorithm end-to-end):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Valid inequalities and budget projection} (\texttt{verify\_cf\_oracle.py}): enumerated
  all labelled proper functions on $2$--$5$ vertices without zero singletons ($1,1,8,76$
  functions) and all simple graphs ($78\,346$ pairs; $56\,369$ feasible), verifying $8\,911\,738$
  row comparisons, $1\,054$ Gomory--Hu checks, $540+365+3\,329$ projection steps across the three
  families \eqref{e:cut}--\eqref{e:incompat}, and $737$ contraction/reverse-expansion runs on $661$
  instances (including ten forcing $\ge 3$ simultaneous external edges).
\item \emph{External surcharges and strips} (\texttt{verify\_premium.py}): verified exact rational
  growth, reverse deletion, \eqref{e:identity}, and residual coordinates on $6\,722$ external
  subsets across $685$ instances ($4\,360$ with $\ge 2$ edges), $3\,047$ kept strips (up to $31$
  cut simultaneously), and $658$ comparisons against subset dynamic programming.
\item \emph{Connection tables and quadruples} (\texttt{verify\_physical.py},
  \texttt{verify\_four.py}): tested connection-table LP feasibility and duals over $2\,368$ cuts on
  $330$ small networks, and verified integer arc-balance and broken-arc counts across $1\,950$
  directed-core trials ($553$ quadruple successes, $1\,397$ colouring-branch exits).
\item \emph{Two-scale price schedule} (\texttt{verify\_price\_schedule.py}): verified the
  $17,18,18$ distance resolution example, exact shortest-path height integration over $9\,023$
  edges in $520$ graphs ($14\,174$ designated pairs and $62\,150$ whole-children colourings), and
  the geometric-sum bound \eqref{e:geomsum} over $24\,000$ regular bands.
\item \emph{Common connectivity, two-round refinement, and nested swaps}
  (\texttt{verify\_common\_trees.py}, \texttt{verify\_two\_pass.py}, \texttt{verify\_switches.py}):
  verified $143\,044$ strict-slack spanning-tree constraints across $814$ local graphs (producing
  the counterexample of \cref{a:counterexample}), $111\,757$ residual spanning-tree constraints and
  $74\,424$ matching-chain intervals across $800$ chains, and $927$ simultaneous two-end swap
  executions ($370$ nested).
\item \emph{Shared binary chords, regional links, and finite parameters}
  (\texttt{verify\_joint\_chords.py}, \texttt{regional\_links.py},
  \texttt{verify\_regional\_links.py}, \texttt{verify\_scale\_bounds.py}): tested all $64$
  threshold groups of \eqref{e:thresholds} on $372$ binary trees ($299\,342$ effective records,
  $4\,012$ cycle edge classes), verified \cref{l:three-per} and \cref{l:restricted} across $540$
  merged regions ($14\,198$ tree splits, $452$ cut traces on $120$ networks, $1\,294$ expanded-cut
  coverings), and verified the finite exponent comparisons of \eqref{e:exponent} and the grid
  inflation bound.
\end{itemize}

\clearpage
\phantomsection

\end{document}